\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  english,
  11pt,
  reqno]{amsart}
\usepackage{xcolor}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\ifLuaTeX
\usepackage[bidi=basic,shorthands=off]{babel}
\else
\usepackage[bidi=default,shorthands=off]{babel}
\fi
\ifLuaTeX
  \usepackage{selnolig} % disable illegal ligatures
\fi
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{mathtools}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{listings}
\usepackage{microtype}
\usepackage{centernot}
\usepackage{newunicodechar}

\ifPDFTeX
  \usepackage{mathrsfs}
  \newunicodechar{α}{\ensuremath{\alpha}}
  \newunicodechar{β}{\ensuremath{\beta}}
  \newunicodechar{γ}{\ensuremath{\gamma}}
  \newunicodechar{δ}{\ensuremath{\delta}}
  \newunicodechar{ε}{\ensuremath{\varepsilon}}
  \newunicodechar{θ}{\ensuremath{\theta}}
  \newunicodechar{λ}{\ensuremath{\lambda}}
  \newunicodechar{μ}{\ensuremath{\mu}}
  \newunicodechar{π}{\ensuremath{\pi}}
  \newunicodechar{σ}{\ensuremath{\sigma}}
  \newunicodechar{ω}{\ensuremath{\omega}}
  \newunicodechar{ℂ}{\ensuremath{\mathbb{C}}}
  \newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
  \newunicodechar{ℚ}{\ensuremath{\mathbb{Q}}}
  \newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
  \newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
  \newunicodechar{∞}{\ensuremath{\infty}}
  \newunicodechar{∈}{\ensuremath{\in}}
  \newunicodechar{∅}{\ensuremath{\emptyset}}
  \newunicodechar{⊂}{\ensuremath{\subset}}
  \newunicodechar{⊆}{\ensuremath{\subseteq}}
  \newunicodechar{∩}{\ensuremath{\cap}}
  \newunicodechar{∪}{\ensuremath{\cup}}
  \newunicodechar{≤}{\ensuremath{\leq}}
  \newunicodechar{≥}{\ensuremath{\geq}}
  \newunicodechar{≠}{\ensuremath{\neq}}
  \newunicodechar{→}{\ensuremath{\rightarrow}}
  \newunicodechar{↦}{\ensuremath{\mapsto}}
  \newunicodechar{⇒}{\ensuremath{\Rightarrow}}
  \newunicodechar{⇔}{\ensuremath{\Leftrightarrow}}
  \newunicodechar{−}{\ensuremath{-}}
\fi
\newunicodechar{□}{\ensuremath{\square}}

\newcommand{\rightqedsquare}{%
  \ifhmode
    \unskip\nobreak\hfill\ensuremath{\square}%
  \else
    \noindent\hfill\ensuremath{\square}%
  \fi
}
\newunicodechar{∎}{\rightqedsquare}

\makeatletter
\newcommand{\paperdisplaynext}{%
  \let\paper@savedstartsection\@startsection
  \def\@startsection##1##2##3##4##5##6{%
    \let\@startsection\paper@savedstartsection
    \@tempskipa ##5\relax
    \ifdim\@tempskipa<\z@
      \def\paper@afterskip{.35\baselineskip}%
    \else
      \def\paper@afterskip{##5}%
    \fi
    \@startsection{##1}{##2}{##3}{##4}{\paper@afterskip}{##6}}}
\newcommand{\paperdisplaysection}{\paperdisplaynext\subsection}
\newcommand{\paperleadspace}{%
  \par\if@nobreak\else
    \addpenalty{\@secpenalty}\addvspace{.5\baselineskip}%
  \fi}
\newcommand{\paperleadin}[1]{%
  \ifvmode\paperleadspace\fi
  \textbf{#1}}
\newcommand{\pandocstatementheading}[1]{%
  \par\if@nobreak\else
    \addpenalty{\@beginparpenalty}%
    \addvspace{.5\baselineskip plus .2\baselineskip minus .2\baselineskip}%
  \fi
  {\normalfont\bfseries #1\par}%
  \nobreak\@afterindenttrue\@afterheading
}
\makeatother
\usepackage{etoolbox}
\newcommand{\pandocabstractheading}{%
  \par\begingroup
    \let\scshape\bfseries
    \section*{\abstractname}%
  \endgroup
  \nobreak\noindent\ignorespaces
}
\makeatletter
\patchcmd{\abstract}
  {\item[\hskip\labelsep\scshape\abstractname.]}
  {\item[]\pandocabstractheading}
  {}%
  {\PackageError{studio-ams-abstract}
     {Unsupported amsart abstract definition}
     {Check the installed class before updating the abstract-heading patch.}}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={Global wave completion and recognition of smooth twistor sources},
  pdfauthor={Lior Isthmus},
  pdflang={en},
  colorlinks=true,
  linkcolor={blue},
  filecolor={Maroon},
  citecolor={blue},
  urlcolor={blue},
  pdfcreator={LaTeX via pandoc}}

\makeatletter
\let\originalsettitle\@settitle
\def\@settitle{\begingroup\let\uppercasenonmath\@gobble\originalsettitle\endgroup}
\makeatother
\title[Global wave completion]{Global wave completion and recognition of smooth twistor sources}
\author[Lior Isthmus]{Lior Isthmus\textsuperscript{1}}
\date{2026-11-22}

\usepackage{needspace}
\newcommand{\paperblockheading}[2][.45\baselineskip]{%
  \par\Needspace{6\baselineskip}%
  \addvspace{\baselineskip}%
  \noindent{\normalfont\bfseries #2}\par\nobreak
  \vskip#1\relax\nobreak
}
\hypersetup{pdfsubject={Paper 4, version 1.1}}
\begin{document}
\begin{abstract}
\phantomsection\label{sec:abstract}
We give a correspondence for smooth connected, oriented and
time-oriented globally hyperbolic Ricci-flat four-manifolds with
specified spin structures. The soldering and Lorentz form on the source
point manifold determine a metric required to be globally hyperbolic.
The Cartan and incidence equations recover its vacuum geometry and full
rays with their realized intervals. Under the local smooth source
hypotheses, full arrows correspond to causally convex isometric open
embeddings with specified spin lifts. Physical scale and both Weyl
chiralities are retained. A scalar wave kernel compares Cauchy carriers
and their point evaluations. Four traces on the entire square of one
possibly noncompact spacelike Cauchy hypersurface determine its
bisolution class modulo globally smooth kernels. Each ordinary-pair
atlas passing the quotient and causal tests has a unique completion up
to marked full comparison. Universal presentation uses the local
coverage theorem. The classical maximal development gives a terminal
source for fixed marked vacuum data. Completion commutes with smooth
base change for spacetime bundles over finite-dimensional bases with
local common-Cauchy presentations; these exist locally for fibers with
compact Cauchy hypersurfaces. For compact connected analytic vacuum
data, persistence identifies the analytic and smooth marked geometric
developments on their full point domains. With the analytic source and
calibration inputs, completion compares whole-real source germs with the
analytic metric locus and identifies the marked terminal sources.
\end{abstract}
\maketitle
\footnotetext[1]{Email: \href{mailto:lioristhmus@proton.me}{lioristhmus@proton.me}. ORCID: \href{https://orcid.org/0009-0004-7908-9876}{0009-0004-7908-9876}.}
\setcounter{footnote}{1}
\clearpage
\phantomsection\label{sec:contents}
{\setcounter{tocdepth}{1}\tableofcontents}
\removelastskip

\protect\phantomsection\label{sec:scope-and-main-result}

\section{1. Introduction}\label{introduction}

The local twistor correspondence retains both Weyl chiralities of a
smooth vacuum metric. To extend it to a whole spacetime, one must
identify every point on each null ray, its realized affine interval, and
the singularities of a wave kernel between points that need not lie in
one chart. Our spacetimes are connected, oriented and time-oriented,
globally hyperbolic Ricci-flat four-manifolds at physical scale, with a
specified principal spin structure.

Recognition starts on the point manifold of the source. Its soldering
and Lorentz form determine the candidate metric, whose global
hyperbolicity is an admission condition (Definition 6.1). The Cartan
equations identify its vacuum connection and curvature (Proposition
6.2), and the maximal connected leaves identify its full ray incidence
(Theorem 6.4). Under the local inputs of §1.1 the complete source
comparisons are precisely the orientation- and
time-orientation-preserving isometric open embeddings with causally
convex image and specified spin lift (Theorems 7.7 and 9.4). Their lifts
intertwine evaluation and point differentiation and satisfy the stored
overlap equations.

The normalized mixed traces of a scalar wave kernel compare the carrier
algebras and carry a point evaluation from one Cauchy surface to
another. To make these comparisons globally we need its singularity
class on the whole spacetime product. In
\hyperref[ex:torus-remote-bisolution]{Example 4.7}, an exact bisolution
vanishes near the entire diagonal but remains singular between distant
points. Thus agreement on sufficiently small neighborhood squares does
not determine a global distribution class. We construct the canonical
class \([\Lambda_g^+]\in\mathcal D'(M\times M)/C^\infty(M\times M)\) and
characterize it, among bisolutions modulo smooth kernels, by its four
Cauchy traces on the entire square \(\Sigma\times\Sigma\) of one whole
spacelike Cauchy hypersurface (Theorems 4.4--4.5). Extending the local
carrier comparisons also requires controlled compositions on noncompact
Cauchy hypersurfaces and an incidence that retains each spacetime point
and the actual domain of each null geodesic. Relative Cauchy carriers
provide the full comparisons on these retained domains.

We call the analytic projective correspondence \emph{Paper 1}, its
analytic global extension \emph{Paper 2}, and the local smooth
correspondence \emph{Paper 3}
(\hyperref[ref-IsthmusProjective2026]{Isthmus 2026a};
\hyperref[ref-IsthmusGlobal2026]{Isthmus 2026b};
\hyperref[ref-IsthmusSmooth2026]{Isthmus 2026c}). Section 1.1 collects
the smooth local inputs. In particular, Paper 3, §6.6, gives complete
Cauchy factorization and carrier comparisons on common retained wave
neighborhoods.

An ordinary pair consists of two cohomology classes of weights \(2\) and
\(-6\) in the admissible domain of Paper 3, represented in its
coefficient complexes for the real CR geometry of the initial sphere
bundle. Executing such a pair gives a local chart; the charts and their
overlap comparisons form the global presentation. Theorem 1.4 completes
each given globally admitted atlas and is fully faithful on its arrows.
To present every independently admitted full source this way, we also
invoke the local coverage theorem of Paper 3.

The twistor motivation is to retain both interacting gravitational
chiralities in a single source description. Penrose's formulation of the
googly problem asks for the opposite interacting helicity within the
same twistor conventions, and his palatial proposal enlarges holomorphic
functions by twistor differential operators
(\hyperref[ref-Penrose2015]{Penrose 2015}). The use of an operator
algebra is therefore compatible with that proposal, although an algebra
attached to an already given metric alone would not supply a source
construction of general Einstein solutions.

The contact description of the light-ray space and its identification
with a Cauchy cosphere bundle are established Lorentzian geometry; the
Cauchy contact-form multiplier is the redshift formula of Chernov and
Nemirovski (\hyperref[ref-ChernovNemirovski2018]{Chernov and Nemirovski
2018}, §1, Theorem 1.2). The global Cauchy and Fourier-integral
ingredients used below likewise come from the standard hyperbolic and
microlocal theory (\hyperref[ref-BarGinouxPfaeffle2007]{Bär, Ginoux and
Pfäffle 2007}, §3; \hyperref[ref-BarStrohmaier2019]{Bär and Strohmaier
2019}, Appendix A; \hyperref[ref-Duistermaat1972]{Duistermaat 1972}, §1,
Theorem 1.1). The global Hadamard existence theorem is an external input
(\hyperref[ref-GerardWrochna2014]{Gérard and Wrochna 2014}, §8.2). We
retain the relevant proofs and normalizations where they are needed to
compare the actual point labels, physical scales and realized ray
domains of the sources.

Functorial assignment of algebras to globally hyperbolic spacetimes and
the time-slice property have an established formulation in locally
covariant quantum field theory
(\hyperref[ref-BrunettiFredenhagenVerch2003]{Brunetti, Fredenhagen and
Verch 2003}, Definition 2.1 and Theorem 2.2). Here the carrier algebra
belongs to a larger classical source that also retains the physical
geometry, point incidence, spin lift, evaluation and connection. In
particular, an invertible Cauchy carrier comparison need not be an
isomorphism of the full point-labelled sources (Example 9.6). The source
equivalence concerns those complete classical records; a quantum state
and gravitational quantization require additional structures described
in §17.2.

We call the admission tests independent because they can be applied
before an ordinary-pair atlas is known. Definition 7.1 tests the
supplied algebra, full evaluation and point connections against the
native model of the metric read from the source, with compatible
normalizations on overlaps.

For fixed smooth marked vacuum data, the classical Einstein
maximal-development theorem transfers through the full source
correspondence to a terminal marked source development
(\hyperref[ref-Sbierski2016]{Sbierski 2016}, Theorem 2.8). With the
separate local coverage input, it also gives a terminal atlas
development. The construction and full comparisons extend to supplied
smooth locally trivial spacetime bundles over finite-dimensional bases
with local common-Cauchy presentations, joint smoothing, full descent
and arbitrary smooth base change. Fibers with compact Cauchy
hypersurfaces admit these local presentations automatically (Theorem
1.5).

Independently of the source correspondence, Appendix A proves that every
smooth globally hyperbolic vacuum development of compact connected real
analytic constraint data admits a unique compatible analytic structure
on its entire point manifold, making the metric and prescribed initial
embedding analytic. It retains the given principal spin bundle and makes
the initial spin marking analytic. The proof combines a classical
analytic Cauchy construction
(\hyperref[ref-FouresBruhat1952]{Fourès-Bruhat 1952}, Chapter IV, §1)
with Grauert approximation (\hyperref[ref-Grauert1958]{Grauert 1958},
Proposition 8), uniform local wave-coordinate control and
Alinhac--Métivier propagation
(\hyperref[ref-AlinhacMetivier1984]{Alinhac and Métivier 1984}, Theorem
1.2.2). This identifies the analytic and smooth marked geometric
development categories and their maximal spacetime under the canonical
marked comparison (Theorem 16.8). Under its separate analytic inputs,
the calibrated source correspondence then identifies the marked terminal
sources, preserving their complete records (Corollary 16.9).

We first construct the wave class and recognize the fields and their
arrows. We then treat marked developments, presentations by ordinary
pairs and variation in families. The comparison on the analytic locus
comes last; §17.1 records which earlier results each step uses.

\protect\phantomsection\label{sec:local-inputs-and-conventions}

\subsection{1.1. Local inputs and
conventions}\label{local-inputs-and-conventions}

All manifolds are smooth, Hausdorff and second countable, and have no
boundary unless stated otherwise. A spacetime is connected, oriented and
time-oriented, with Lorentzian signature \((+---)\). Its metric is
retained at its physical scale. The gravitational application has
dimension four, \(\operatorname{Ric}(g)=0\), and an actual principal
\(\operatorname{Spin}^+(1,3)\) lift of the oriented and time-oriented
orthonormal frame bundle. No self-duality condition is imposed on the
Weyl curvature. The constructions of §§2--4 and the scalar family
theorem in §13 require neither the Einstein equation nor a spin
structure; §5 uses the complete calculus and module normalization of
Paper 3 on a Ricci-flat background.

By a \emph{whole Cauchy hypersurface} we mean a smooth spacelike
hypersurface met exactly once by every inextendible causal curve in the
spacetime under consideration. Its induced Riemannian metric need not be
complete, and the hypersurface need not be compact. The existence of a
smooth spacelike Cauchy hypersurface follows from Bernal--Sánchez,
Theorem 1.1 (\hyperref[ref-BernalSanchez2005]{Bernal and Sánchez 2005}).
Global hyperbolicity does not imply affine completeness of the null
geodesics; the domains retained below can have finite endpoints.

For kernels on \(X\times Y\), the complete quotient identifies
distributions whose difference is smooth on the whole product. It
imposes no decay condition on that difference. A kernel representative
is \emph{properly supported} if both projections of its support to the
factors are proper. Whole-carrier operators are composed using properly
supported representatives; their smooth kernels form a two-sided ideal
for these compositions. For the relative carriers of §8, products are
first localized in interior conic charts and only then passed to the
complete quotient. Example 8.5 shows why an arbitrary relative
comparison need not have a representative proper over both entire
carriers. The exact spacetime bidistribution, the proper representatives
of its carrier classes, and the class modulo all globally smooth kernels
are different objects.

The symbol \(\dagger\) denotes the physical conjugate-linear Hermitian
adjoint. Paper 3 also equips its integer-order complete algebra with a
complex-linear internal adjoint \(*\). The proof of preservation of
\(*\) will use Paper 3, Lemma 6.13; it does not follow from physical
unitarity alone. Half-density and phase-transition lines are carried by
the actual operators, and spin lifts remain separate geometric data.

The additional local inputs are taken from the pinned version of Paper 3
(\hyperref[ref-IsthmusSmooth2026]{Isthmus 2026c}). A \emph{retained
parent} is a larger coordinate, wave or phase domain on which the fields
and comparison maps are defined, with a positive buffer around the
smaller domains used in the conclusion. Local carrier statements retain
every null direction over their point core and the connecting segments
required by the comparison. The imported results are used in the
following forms.

{\def\LTcaptype{none} % do not increment counter
\par\medskip\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.31\linewidth}@{\hspace{.035\linewidth}}>{\raggedright\arraybackslash}p{.655\linewidth}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Local input and location in Paper 3
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Form used here
\end{minipage} \\
\midrule\noalign{}
\textbf{Geometry and complete models.} Theorem 2.9; Propositions
6.2--6.3, 7.4--7.5. & The Cartan equations identify the metric,
connection and Weyl tensor. Soldering and the spin connection determine
the optical and finite-rank models. The half-density algebra and shifted
whole-sky module have classical realizations. \\
\addlinespace[.4em]
\textbf{Wave and full comparison.} Theorems 6.10, 6.14, 7.11; Lemma
6.13. & The selected kernel determines carrier comparisons on common
retained parents. After common restriction, a physical isometry with
specified spin lift lifts uniquely, preserving evaluation, every point
direction of the connections and the stored comparison equations. Lemma
6.13 controls the internal adjoint. \\
\addlinespace[.4em]
\textbf{Execution.} Theorem 4.18; Corollary 2.12; Proposition 5.6;
Definition 8.1. & Executing an admissible weighted pair gives the
initial source and recovers the input exactly. The derived data develop
locally; the retained positive scale restores the physical metric and
spin identification. \\
\addlinespace[.4em]
\textbf{Coverage and family selection.} Theorem 5.7; Propositions 5.8,
8.4. & Each marked smooth Lorentzian Ricci-flat germ has an
ordinary-pair presentation. In a supplied smooth finite-dimensional
family on common representatives, one can select presentations locally
with one radius, one extension branch and common buffered parents.  \\
\bottomrule\end{tabular}\par\medskip
}

The family clauses use the finite calculus and comparison estimates of
Paper 3, Lemma 6.4 and Proposition 7.12, together with the family
estimates in the cited construction results. Each prescribed finite
coefficient depth and derivative order uses finitely many input
seminorms and the retained nondegeneracy margins. The parents are fixed
before those output orders; constants and required input orders may
depend on the requested output orders and on the fixed retained data. A
smooth comparison family is supplied when a comparison between different
geometric families is requested.

Coverage is an additional input for the essential surjectivity of
ordinary-atlas presentations. Completion of a supplied admitted atlas
uses its execution and local comparisons, followed by the global
constructions proved here. The analytic inputs are stated separately in
§15--§16; the detailed dependency table is in §17.1.

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:overview-main-results}
\paperdisplaysection{1.2. Main results}\label{main-results}
\pandocstatementheading{\protect\phantomsection\label{thm:global-wave-completion-overview}Theorem 1.1 (Geometric and wave completion on a fixed background).}

Let \((M,g)\) be a smooth globally hyperbolic oriented and time-oriented
Ricci-flat Lorentzian four-manifold, with an actual spin structure. With
the local complete symbols, internal adjoint, and module conventions of
Paper 3, the following data are canonically associated to it.

\begin{enumerate}
\tightlist
\item
  The global bisolution, selected-frequency and commutator tests select
  a unique scalar class \([\Lambda_g^+]\)
  (\hyperref[thm:p4-global-canonical-wave-class]{Theorem 4.4}). Exact
  double evolution by transposition on compactly supported tests applies
  to arbitrary distributional Cauchy matrices. Applied to the properly
  supported classical Hermitian matrix of Lemma 4.2, it gives an exact
  Hermitian representative. Among bisolutions modulo smooth kernels, the
  four traces on the entire square of one Cauchy hypersurface determine
  the class (Theorem 4.5).
\item
  The ray space \(\mathcal N(M)\) is a Hausdorff cooriented contact
  five-manifold. Its full point-labelled incidence is properly embedded
  in \(\mathcal N(M)\times M\), and each Cauchy hypersurface gives
  global ray coordinates with the actual maximal affine interval on
  every ray.
\item
  For any two whole spacelike Cauchy carriers, the normalized mixed
  traces give invertible complete graph operators \(T_{ab}\) satisfying
  \(T_{ab}T_{bc}=T_{ac}\). They identify the filtered complete algebras
  and their internal adjoints, the whole sky modules, the degree-one
  evaluations, and the point connections of §5.
\end{enumerate}

These constructions are natural under orientation- and
time-orientation-preserving isometries. Their scalar classes and
geometric incidence restrict naturally to causally convex globally
hyperbolic open subspacetimes.

\emph{Proof.} The scalar construction, uniqueness and Cauchy
characterization are Theorems 4.4--4.5; its restriction law is Corollary
4.6. The ray and incidence statements are Theorem 3.2 and Proposition
3.3, with the restriction law of Proposition 3.6. Lemma 5.2 supplies the
proper global graph factorizations, Theorem 5.3 proves the normalized
carrier identities, and Theorem 5.5 proves evaluation and connection
covariance. The scalar and ray constructions use the metric; the spin
structure is carried with the geometry. ∎

Section 4 uses the global Hadamard existence theorem of Gérard and
Wrochna to identify the singularity class constructed from the local
source symbols. The whole Cauchy trace condition excludes remote
singularities. The source retains the resulting class modulo smooth
kernels.

Sections 6--7 pass from this construction over a recognized metric to
independent global admission and comparison. The geometric fields obey
finite Cartan and incidence equations. Stored operator and module
presentations come with invertible model normalizations and their
overlap cells, tested on the entire point-labelled incidence above each
ray chart. These are the normalized sources of the next theorem.
Arbitrary algebroids that are merely locally standard, without such
evaluation- and connection-compatible records, form a different class of
objects.

\pandocstatementheading{\protect\phantomsection\label{thm:global-normalized-correspondence-overview}Theorem 1.2 (Independent global recognition and full comparison).}

For the global normalized full sources of
\hyperref[def:global-independent-normalized-wave-packet]{Definitions
7.1--7.2}, recognition induces an equivalence
\begin{equation}\protect\phantomsection\label{eq:global-correspondence-overview}{
R:\mathsf{FullSrc}^{\infty}_{\mathrm{GH},0}
\longrightarrow\mathsf{Vac}^{\infty}_{\mathrm{GH},0}.
}\end{equation} The target is the groupoid of smooth globally hyperbolic
oriented and time-oriented Ricci-flat Lorentzian four-manifolds at
physical scale, with actual spin structures and global physical
isometries carrying specified spin lifts. Every such isometry has
exactly one full source lift modulo the normalized presentation cells,
and every full source arrow is obtained this way. The correspondence
retains the actual point and affine domains, both Weyl chiralities,
finite-rank diagrams, full evaluation, point connections, native roots,
and stored source and target associators. No compactness assumption on
the Cauchy hypersurface or self-duality condition is imposed.

\emph{Proof.} Proposition 6.2 recognizes the geometric Cartan fields,
Theorem 6.4 recognizes the entire null incidence, and Lemma 6.5
identifies the independently initialized finite-rank models. Theorem 6.8
recovers the scalar fields by the global kernel tests. Theorem 7.7
proves the full Hom bijection with explicit stored overlap maps, and
Corollary 7.8 constructs the two inverse comparisons and proves their
triangle identities. ∎

In Example 7.9 a flat line twist changes the wave equation of the
specified point evaluation. This obstructs a full normalization over
every admissible algebra vertex. Sections 8--10 extend the
correspondence to causally convex open embeddings and to maximal
developments. Sections 11--12 give ordinary-pair atlas presentations,
their effective descent and global completion. Universal atlas coverage
invokes the additional local coverage theorem of Paper 3. Sections
13--14 first prove the varying-metric extension in common-Cauchy
presentations and then descend it to supplied spacetime bundles, using
joint smoothing classes and estimates on retained compact sets. The
common-Cauchy presentations exist locally without further assumptions
when the fibers have compact Cauchy hypersurfaces. Sections 15--16 prove
the comparison with the analytic sources of Papers 1--2 under their
separately stated analytic inputs.

\pandocstatementheading{\protect\phantomsection\label{thm:global-causal-development-overview}Theorem 1.3 (Causal embeddings and maximal developments).}

The following statements hold for the independently normalized full
sources of Definition 7.1.

Restricting all fields to a causally convex globally hyperbolic open
point domain, and transporting their supplied normalizations by the
relative carriers of §8, gives an admitted source. These restrictions
are coherent under composition. Recognition extends to an equivalence
\begin{equation}\protect\phantomsection\label{eq:global-causal-correspondence-overview}{
R:\mathsf{FullSrc}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}
\longrightarrow
\mathsf{Vac}^{\infty,\mathrm{cc}}_{\mathrm{GH},0},
}\end{equation} where the source arrows are the full open comparisons of
Definition 9.3 and the target arrows are physical-spin isometric open
embeddings with causally convex image. Every such embedding has exactly
one full source lift with its specified actual spin map. Cauchy arrows
give invertible comparisons of the entire ray carriers, while retaining
their point-domain inclusions and actual affine intervals.

For each smooth marked vacuum initial datum
\(\mathfrak d=(\Sigma,h,K,P_\Sigma)\) satisfying the constraints and
conventions of Definition 10.1, the category
\(\mathsf{Dev}_{\mathrm{src}}(\mathfrak d)\) has a terminal object. Its
recognized spacetime is a classical maximal globally hyperbolic
development. Every other marked source development has exactly one full
embedding into it, preserving the entire initial point and spin
markings.

The initial manifold may be noncompact, and its Riemannian metric need
not be complete. Maximality is taken within the stated category of
smooth globally hyperbolic developments; realized null intervals may
have finite endpoints.

\emph{Proof.} The relative factorization and packet comparison are Lemma
8.2 and Theorem 8.3; Corollary 8.4 supplies their cocycle. Proposition
9.2 verifies all admission and stored-cell conditions for the restricted
source, and Theorem 9.4 proves the embedding equivalence. Proposition
8.6 and Corollary 9.5 identify its Cauchy case. For the second
assertion, Lemma 10.2 extends the actual initial spin structure, and
Theorem 10.4 combines the embedding correspondence with the classical
smooth maximal-development theorem of Sbierski, Theorem 2.8
(\hyperref[ref-Sbierski2016]{Sbierski 2016}). ∎

The global wave completion, full-source recognition and marked
maximal-development statements do not require an ordinary-pair atlas as
input. The next theorem presents these objects by atlases of the
ordinary two-class inputs of Paper 3 and identifies where its local
coverage theorem is used. The independent source definition retains the
global scalar admission condition. As Example 4.7 shows, agreement on
the squares of sufficiently small point neighborhoods does not determine
the kernel class on the whole spacetime product.

\pandocstatementheading{\protect\phantomsection\label{thm:ordinary-atlas-completion-overview}Theorem 1.4 (Ordinary-pair atlases and global completion).}

Let \(\mathsf{PairAtl}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}\) be the
category of executed ordinary-pair atlases and full open comparisons in
Definitions 11.2 and 11.4. The quotient must pass the effective chart
and topology tests of Definition 11.2(3), the principal spin transitions
obey a strict cocycle, and the descended cone field satisfies the global
hyperbolicity test.

Every supplied atlas admits a global completion by an independently
normalized full source. The completion is unique up to the unique full
comparison preserving its geometric marking and local atlas comparisons.
Completion gives a fully faithful functor
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-completion-overview}{
\mathcal C:
\mathsf{PairAtl}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}
\longrightarrow
\mathsf{FullSrc}^{\infty,\mathrm{cc}}_{\mathrm{GH},0},
}\end{equation} preserving and reflecting Cauchy arrows and
isomorphisms. Atlases with compatible full comparisons descend
effectively over a prescribed effective point and spin gluing whenever
the resulting quotient satisfies the global admission tests. These
assertions use the execution and local comparison theorems of Paper 3,
without its assertion that every smooth Ricci-flat germ has an
ordinary-pair presentation.

Assuming additionally Paper 3, Theorem 5.7, \(\mathcal C\) is
essentially surjective, and hence
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-three-categories-overview}{
\mathsf{PairAtl}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}
\simeq
\mathsf{FullSrc}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}
\simeq
\mathsf{Vac}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}.
}\end{equation} The inverse comparisons retain all actual point and spin
maps, physical scales, realized affine domains, complete evaluations,
point connections and stored associators. The equivalence restricts to
marked developments and presents the terminal source development of
Theorem 1.3 by an ordinary-pair atlas.

\emph{Proof.} Proposition 11.3 establishes geometric descent with the
quotient and causal tests, Theorem 11.5 gives the full atlas Hom
bijection, and Proposition 11.6 proves effective descent of already
supplied atlases. Theorem 12.2 constructs the global completion and its
unique comparisons, and Proposition 12.3 proves full faithfulness on
actual atlas arrows. The only additional input for universal atlas
coverage is the local coverage theorem applied in Theorem 11.7. Theorem
12.4 then constructs the source recovery and inverse comparisons;
Corollary 12.5 transfers marked maximal development. ∎

Each chart retains its own whole ordinary input and auxiliary exterior
extension. Its overlap maps compare the executed local fields, as in
Paper 3, Definition 8.1. The atlas theorem neither selects one global
ordinary pair nor assumes one global maximal initial hypersurface. The
protected extension in Paper 3, Appendix B, is a dependency of universal
coverage; completion and comparison of a supplied admitted atlas use the
separate local execution and comparison inputs. The global scalar class
is constructed after geometric descent and compared with the atlas on
compatible causal refinements, rather than inferred solely from kernels
on the original chart squares.

\pandocstatementheading{\protect\phantomsection\label{thm:global-family-correspondence-overview}Theorem 1.5 (Finite-dimensional source families and spacetime bundles).}

Let \(B\) be a finite-dimensional smooth parameter manifold, and let
\(g_\lambda\) be a jointly smooth family of globally hyperbolic,
oriented and time-oriented Lorentzian metrics on one smooth
four-manifold \(M\). Supply a single smooth hypersurface
\(\Sigma\subset M\) that is spacelike and Cauchy for every member, with
the common future coorientation. Then the scalar completion is defined
as one class in the joint smoothing quotient on \(B\times M^2\). This
class has an exact Hermitian bisolution family representative. Among the
locally uniform classical phase families specified in Theorem 13.6, with
nonzero null covectors at both endpoints and jointly smooth residuals in
both wave equations, the four Cauchy traces on the entire
\(B\times\Sigma^2\) characterize its joint class.

Suppose now that the metrics are Ricci-flat and carry a specified smooth
family of spin structures. The native full source construction and
recognition give an equivalence
\begin{equation}\protect\phantomsection\label{eq:global-family-correspondence-overview}{
\mathsf{FullSrc}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B)
\simeq
\mathsf{Vac}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B)
}\end{equation} in the family categories of Theorem 14.4. Each object
has its own fixed manifold and common Cauchy hypersurface over \(B\).
Every supplied smooth physical-spin isometric open embedding family with
causally convex images has a unique smooth full lift. Its complete
carrier maps, evaluations, point connections, actual spin maps and
stored cells satisfy finite coefficient and derivative estimates on
compact subsets of the retained parameter, point and homogeneous
direction domains. The geometric parents are selected before the output
orders. Neither a compact Cauchy hypersurface nor an exterior region on
which the metrics are fixed is required.

A supplied ordinary-pair atlas family of Definition 14.5 has a joint
full completion, unique up to the unique full comparison preserving its
atlas marking and local comparisons, and completion is fully faithful.
Assuming the smooth local coverage and selection results of Paper 3,
Propositions 5.8 and 8.4, the ordinary-pair atlas category is also
equivalent to both categories in the display. Its charts may have
different parameter neighborhoods and spatial radii; they form a
countable locally finite cover of \(B\times M\).

More generally, let \(\pi:\mathfrak M\to B\) be a supplied smooth
locally trivial physical-spin vacuum bundle whose connected fibers are
globally hyperbolic and which admits local common-Cauchy trivializations
as in Definition 14.10. The joint scalar class is defined on
\(\mathfrak M\times_B\mathfrak M\), and the local full sources descend
to an intrinsic source family. Recognition and completion give the
equivalences of Theorem 14.15, with the same separate ordinary-coverage
input. They are independent of the adapted cover and local Cauchy
carriers and commute with arbitrary smooth base change. If every fiber
has a compact Cauchy hypersurface, local common-Cauchy trivializations
exist automatically. In this compact-Cauchy sector every supplied smooth
fiberwise physical-spin isometric open embedding is a Cauchy embedding
with causally convex image and has a unique full family lift.

\emph{Proof.} Lemma 13.2 proves compact causal control and common causal
comparison parents from the supplied common Cauchy hypersurface. Lemmas
13.3--13.4 establish the parameterized exact evolution and its joint
microlocal calculus; Proposition 13.5 constructs the canonical Cauchy
matrix family. Theorem 13.6 constructs and characterizes the global
scalar class, and Proposition 13.7 gives its finite estimates.
Proposition 14.2 supplies the actual geometric and spin transports,
Theorem 14.3 proves the relative carrier family identities, and Theorem
14.4 gives the full Hom bijection and equivalence. Theorem 14.6 proves
the atlas assertions, separating completion of supplied atlases from the
additional local coverage input. Theorems 14.13 and 14.15 prove
intrinsic scalar and full descent, including arbitrary smooth base
change. Proposition 14.12 and Corollary 14.16 establish automatic
admission and the embedding assertion for compact Cauchy fibers. ∎

The bundle statement uses common-Cauchy representatives only locally in
the parameter space and allows geometric and spin monodromy. Its
smoothness is in the parameterized complete calculus, with jointly
smooth remainders; unrelated fiberwise smoothing errors cannot be
discarded, as Example 13.8 demonstrates. Smoothness on the open realized
ray domain does not imply continuity of its maximal affine endpoint
functions, even for flat metrics (Example 14.8). Likewise, the
fixed-data terminal development of Theorem 1.3 does not by itself
produce a smooth family of entire maximal developments. These
distinctions determine the scope of the family correspondence.
Proposition 16.6 compares the common-Cauchy family construction with
supplied conditioned analytic families, requiring the common Cauchy
hypotheses on their real restrictions.

\pandocstatementheading{\protect\phantomsection\label{thm:global-analytic-comparison-overview}Theorem 1.6 (Comparison with global analytic source germs).}

Let \(\mathsf{AnOp}^{\mathrm{germ},\mathrm{cc}}_{\mathrm{GH},0}\) be the
unmarked analytic operator source category of Definition 15.1, with its
whole-sky analytic admission, actual root and frame data, and compatible
Lorentz reality. Representatives are complex neighborhoods of the entire
real globally hyperbolic spacetime; restriction recomputes null-path
monodromy. Let
\(\mathsf{FullSrc}^{\infty,\mathrm{cc}}_{\mathrm{GH},0;\omega}\) be the
full subcategory of smooth normalized sources whose recognized physical
metrics admit a compatible real analytic structure. Under the analytic
recognition and existence inputs of Papers 1--2 and the calibration of
Paper 3, §9, on each admitted local model and its physical comparison
arrows as specified in §16, there is an equivalence
\begin{equation}\protect\phantomsection\label{eq:global-analytic-comparison-overview}{
\mathcal W_\omega:
\mathsf{AnOp}^{\mathrm{germ},\mathrm{cc}}_{\mathrm{GH},0}
\longrightarrow
\mathsf{FullSrc}^{\infty,\mathrm{cc}}_{\mathrm{GH},0;\omega}.
}\end{equation} It has compatible calibrated local comparisons from the
sectorwise real restriction and smooth complete enrichment of the
analytic representatives to the global wave source. They preserve the
original root squares and base factors, whole-family frames, physical
scales, spin maps, chiral records and coupled Lorentz square. Comparison
cells relate the stored associators. Pulling the smooth evaluation and
point connections back through the vertices defines the full fields on
the enriched real presentation. The corrected transitions and arrows
intertwine these fields on all complete sections. The real phase and
designated real-path groupoid identify with the real ray incidence of §3
and its fiberwise pair groupoid, including the actual affine intervals.
These comparisons are natural under causal open embeddings, and the
original-source and geometric analytic realizations give the same
equivalence through Theorem 15.2.

For supplied conditioned holomorphic families whose real restrictions
satisfy Definition 13.1 on a common smooth manifold with a supplied
common spacelike Cauchy hypersurface, Proposition 16.6 gives the finite
smooth jet comparison on retained finite diagrams. This assertion
retains the analytic bounds of the supplied representatives; the new
interfaces belong to the smooth complete calculus.

Independently of these source inputs, let \(\mathfrak d\) be compact
connected real analytic vacuum constraint data with the actual initial
spin marking of Definition 10.1. The classical analytic-persistence
argument of Appendix A and Theorem 16.8 give
\begin{equation}\protect\phantomsection\label{eq:analytic-development-equivalence-overview}{
\mathsf{Dev}^{\omega}_{\mathrm{geom}}(\mathfrak d)
\simeq\mathsf{Dev}^{\infty}_{\mathrm{geom}}(\mathfrak d).
}\end{equation} Under the analytic source inputs stated above, Corollary
16.9 gives
\begin{equation}\protect\phantomsection\label{eq:analytic-terminal-isomorphism-overview}{
\mathcal W_\omega(\mathcal A^{\max}_\omega(\mathfrak d))
\cong S^{\max}_\infty(\mathfrak d).
}\end{equation} This source comparison is the unique marked full
isomorphism, is natural under analytic initial-data isomorphisms with
their actual spin lifts, and identifies the entire maximal point domains
and realized affine intervals.

\emph{Proof.} Theorem 15.2 proves the required unmarked whole-real germ
correspondence, and Lemma 15.3 identifies its geometric image as a full
subcategory of the smooth category. Proposition 15.5 proves the
intrinsic real-path and affine comparison. Lemma 16.2 places the
calibrated local interface on a global Cauchy carrier. Proposition 16.3
proves its descent using the actual quadratic-root and framed-overlap
equations, with both associators and the Lorentz square retained.
Theorem 16.4 constructs the equivalence and its inverse comparisons.
Corollary 16.5 and Proposition 16.6 establish the restriction and
conditioned-family assertions. Theorem 16.8 uses the classical analytic
persistence of Appendix A to establish the geometric marked development
equivalence. Corollary 16.9 combines that equivalence with the
calibrated analytic source correspondence to establish the
maximal-source isomorphism. ∎

\protect\phantomsection\label{sec:global-cauchy-regularity}

\section{2. Global Cauchy evolution and
regularity}\label{global-cauchy-evolution-and-regularity}

Let \((M,g)\) be a smooth, connected, time-oriented globally hyperbolic
Lorentzian manifold without boundary, and let \(\Sigma\subset M\) be a
smooth spacelike Cauchy hypersurface. Compactness of \(\Sigma\) is not
assumed. The scalar wave operator is \(P=\Box_g\). Scalar distributions
are paired using the physical volume density. Write \[
\gamma_0u=u|_\Sigma,\qquad \gamma_1u=n(u)|_\Sigma,
\] where \(n\) is the future unit normal. Multiplying both traces by the
positive spatial half-density gives the convention of Paper 3; all
regularity and uniqueness statements below are unchanged by this
invertible smooth multiplication.

We use the following precise external inputs. Bär--Ginoux--Pfäffle,
Theorems 3.2.11--3.2.12, give the smooth compact-data Cauchy solution,
its support property, and continuity. Their Theorem 3.1.1 gives
uniqueness for distributional homogeneous solutions with past-compact or
future-compact support. The Fourier integral description of the exact
Cauchy operators, with nonzero covectors at both endpoints, is
Bär--Strohmaier, Theorem A.1 (\hyperref[ref-BarGinouxPfaeffle2007]{Bär,
Ginoux and Pfäffle 2007}; \hyperref[ref-BarStrohmaier2019]{Bär and
Strohmaier 2019}).

We pass from compactly supported smooth data to arbitrary distributions
by transposing the Cauchy operators on test functions. Compact causal
shadows control the support needed for this transposition.

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:support-and-distributional-evolution}
\paperdisplaysection{2.1. Compact support control and distributional
evolution}\label{compact-support-control-and-distributional-evolution}
\pandocstatementheading{\protect\phantomsection\label{lem:compact-cauchy-shadows}Lemma 2.1 (Compact Cauchy shadows and propagation strips).}

For every compact \(K\subset M\) and every spacelike Cauchy hypersurface
\(\Sigma\), the sets \[
J^+(K)\cap\Sigma,\qquad J^-(K)\cap\Sigma,\qquad
J^+(K)\cap J^-(\Sigma),\qquad
J^-(K)\cap J^+(\Sigma)
\] are compact. In particular, the causal segments between \(K\) and
\(\Sigma\) are contained in a compact subset of \(M\).

\emph{Proof.} This is Corollary A.5.4 of Bär--Ginoux--Pfäffle
(\hyperref[ref-BarGinouxPfaeffle2007]{Bär, Ginoux and Pfäffle 2007}).
Its hypotheses require global hyperbolicity, a Cauchy hypersurface and
compact \(K\), and do not require compactness of \(\Sigma\). The union
of the last two compact sets contains all the stated segments. ∎

\pandocstatementheading{\protect\phantomsection\label{lem:distributional-zero-cauchy}Lemma 2.2 (Uniqueness for distributional Cauchy data).}

Suppose \(u\in\mathcal D'(M)\) satisfies \(Pu=0\). Its two spacelike
Cauchy traces are defined. If \(\gamma_0u=\gamma_1u=0\), then \(u=0\) on
\(M\).

\emph{Proof.} Microlocal elliptic regularity gives \[
\operatorname{WF}(u)\subset
\{(x,\xi)\in T^*M\setminus0:g^{-1}_x(\xi,\xi)=0\}.
\] Every nonzero conormal to \(\Sigma\) is timelike. Thus the pullbacks
defining the two Cauchy traces exist. The same observation allows
multiplication of \(u\) by the characteristic function of the future of
\(\Sigma\): the singular covectors of that characteristic function are
timelike conormals to \(\Sigma\), and cannot cancel a characteristic
covector of \(u\).

Choose a smooth defining function \(t\) increasing towards the future
near \(\Sigma\), and write \(H(t)\) for the future characteristic
function. In Gaussian coordinates near any point of \(\Sigma\), \[
P=\partial_t^2+b(t,x)\partial_t+P_t,
\] where \(P_t\) differentiates only tangentially. Distributional
differentiation gives \[
P(Hu)
=H Pu+\delta'(t)\,\gamma_0u
+\delta(t)\bigl(\gamma_1u+b(0,x)\gamma_0u\bigr).
\] The formula follows by differentiating the distribution-valued
function in the normal variable; its normal traces of every order exist
by the same wavefront criterion. Equivalently, one can first regularize
in tangential coordinates and then pass to the trace topology. The two
prescribed zero traces make every boundary term vanish. The local
formulas agree, so the globally defined future extension
\(u_+=\mathbf1_{J^+(\Sigma)}u\) satisfies \(Pu_+=0\).

The support of \(u_+\) is past-compact: its intersection with \(J^-(K)\)
is contained in the compact set \(J^+(\Sigma)\cap J^-(K)\) for each
compact \(K\). The hypotheses of Bär--Ginoux--Pfäffle, Theorem 3.1.1,
hold on a globally hyperbolic spacetime. Hence \(u_+=0\). Applying the
same argument with time reversed gives \(u_-=0\) for the past extension.
Their sum is \(u\), and therefore \(u=0\). ∎

The coefficient of \(\delta(t)\) depends on the chosen normal-coordinate
form, but vanishes whenever both Cauchy traces vanish. The proof
consequently applies unchanged to a normally hyperbolic operator with
smooth lower-order terms, and to a smooth rescaling of the trace
convention.

\pandocstatementheading{\protect\phantomsection\label{lem:distributional-cauchy-evolution}Lemma 2.3 (Exact Cauchy evolution of distributions).}

The exact smooth Cauchy solution operator extends to a linear map \[
\mathcal U:\mathcal D'(\Sigma)\oplus\mathcal D'(\Sigma)
\longrightarrow\mathcal D'(M).
\] It satisfies \[
P\mathcal U f=0,\qquad
(\gamma_0,\gamma_1)\mathcal U f=f.
\] The extension is unique. For each compact \(K\subset M\), its
restriction to \(K\) depends only on initial data in a compact
neighborhood of \(J(K)\cap\Sigma\).

\emph{Proof.} Write \(\mathcal U=(\mathcal U_0,\mathcal U_1)\) on smooth
compactly supported initial data. Each \(\mathcal U_i\) has a
distribution kernel. The exact Cauchy Fourier integral theorem places
its wavefront set on the null relation from \(\Sigma\) to \(M\), with
both endpoint covectors nonzero. Consequently its transpose takes a
smooth compactly supported spacetime test density to a smooth initial
test density.

Finite propagation gives \[
\operatorname{supp}(\mathcal U_i^t\phi)
\subset J(\operatorname{supp}\phi)\cap\Sigma.
\] The right-hand side is compact. The transpose is therefore a
continuous map \(\mathcal D(M)\to\mathcal D(\Sigma)\): on a fixed
compact spacetime support, its initial support lies in one compact set,
and local Fourier integral continuity gives all required seminorm
estimates. One may also identify this transpose by the Green formula as
a signed Cauchy trace of the smooth causal solution \(E\phi\); the signs
depend on the convention for \(E\) and are not needed here.

For arbitrary distributional data, define \[
\langle\mathcal U f,\phi\rangle
=\sum_{i=0}^1\langle f_i,\mathcal U_i^t\phi\rangle.
\] Continuity of the transpose makes this a distribution on \(M\). The
operator identities \(P\mathcal U_i=0\) and
\(\gamma_j\mathcal U_i=\delta_{ij}I\) are identities of kernels: they
hold on smooth test data, and the kernel theorem identifies the
operators. Their compositions with arbitrary initial distributions are
defined by the nonzero endpoint wavefront condition and the
compact-support localization just described. Thus the stated equation
and Cauchy data hold. Lemma 2.2 proves uniqueness.

If two initial data agree near \(J(K)\cap\Sigma\), their pairings
against all \(\mathcal U_i^t\phi\) with
\(\operatorname{supp}\phi\subset K\) agree, which proves the last
assertion. ∎

\pandocstatementheading{\protect\phantomsection\label{prop:proper-cauchy-evolution}Proposition 2.4 (Proper support between arbitrary Cauchy hypersurfaces).}

Let \(P\) be a smooth normally hyperbolic operator on a finite-rank
bundle over \(M\). Let \(\mathcal S_{ba}\) be its exact homogeneous
Cauchy evolution matrix from \(\Sigma_a\) to \(\Sigma_b\), using field
and future-normal traces. Each entry has a distribution kernel whose
support is proper over both Cauchy hypersurfaces. The same assertion
holds after multiplication by the physical half-density factors.

For evolution from \(\Sigma_a\) to all of \(M\), the kernel support is
proper over the spacetime factor. Properness over the initial factor is
not asserted.

\emph{Proof.} The smooth Cauchy theorem and continuous dependence give
the evolution operator and its distribution kernel
(\hyperref[ref-BarGinouxPfaeffle2007]{Bär, Ginoux and Pfäffle 2007},
Theorems 3.2.11--3.2.12). Finite propagation puts the support of every
entry of \(\mathcal S_{ba}\) in the closed relation \[
\mathcal R_{ba}
=\{(y,x)\in\Sigma_b\times\Sigma_a:y\in J(x)\}.
\] Normal differentiation and multiplication by a smooth density do not
enlarge support. For compact \(K_b\subset\Sigma_b\), the part of this
support lying over \(K_b\) is a closed subset of \[
K_b\times\bigl(J(K_b)\cap\Sigma_a\bigr),
\] which is compact by Lemma 2.1. Interchanging \(a\) and \(b\) proves
properness of the other projection. This uses neither an ordering nor
disjointness of the two hypersurfaces. For a compact spacetime set
\(K\), the same argument uses \(J(K)\cap\Sigma_a\). A solution from
compact initial data can persist for arbitrarily long times, so this
argument gives no properness over the initial factor for evolution to
all of \(M\). ∎

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:smooth-and-passive-regularity}
\paperdisplaysection{2.2. Smooth forcing and passive
variables}\label{smooth-forcing-and-passive-variables}
\pandocstatementheading{\protect\phantomsection\label{lem:smooth-noncompact-cauchy}Lemma 2.5 (Smooth data and forcing without support assumptions).}

For arbitrary smooth Cauchy data and arbitrary smooth forcing \(f\) on
\(M\), the Cauchy problem \(Pu=f\) has a unique smooth solution. On
every compact output set, every finite output seminorm is controlled by
finitely many input seminorms on compact sets. The solution operation
therefore preserves smooth dependence on passive finite-dimensional
parameters when \(P\) is fixed.

\emph{Proof.} Fix a compact output set and place it in the interior of a
larger compact set \(K\). The construction below then controls a
neighborhood of the original output set. The part of its causal past or
future between \(K\) and \(\Sigma\) is \[
\mathcal H_\Sigma(K)
=\bigl(J^-(K)\cap J^+(\Sigma)\bigr)
\cup\bigl(J^+(K)\cap J^-(\Sigma)\bigr).
\] It is compact by Corollary A.5.4 of Bär--Ginoux--Pfäffle. Choose
compactly supported smooth cutoffs equal to one near this set and near
\(J(K)\cap\Sigma\). Apply the smooth compact-data Cauchy theorem to the
cut-off forcing and data. Domain of dependence makes the solution near
\(K\) independent of these choices. For two output compacts the
constructions agree on their overlap by the same property. They
therefore define a smooth solution on all of \(M\).

The usual compact-data Cauchy continuity, applied with the fixed
cutoffs, gives the stated finite seminorm dependence. Uniqueness follows
by subtracting two solutions and applying Lemma 2.2. Differentiation in
a passive parameter commutes with the fixed linear Cauchy operation; its
compact seminorm continuity gives every mixed derivative. ∎

\pandocstatementheading{\protect\phantomsection\label{lem:passive-cauchy-regularity}Lemma 2.6 (Cauchy regularity with distributional passive variables).}

Let \(X\) be a smooth finite-dimensional manifold and let
\(v\in\mathcal D'(X\times M)\). Suppose \[
P_Mv\in C^\infty(X\times M)
\] and both Cauchy traces on \(X\times\Sigma\) are smooth jointly in
\((x,y)\). Then \(v\in C^\infty(X\times M)\).

\emph{Proof.} The two trace distributions exist automatically. Indeed,
at a nonzero conormal to \(X\times\Sigma\) the \(X\) covector vanishes
and the \(M\) covector is timelike. The principal symbol of \(P_M\) is
nonzero there, whereas the equation makes \(v\) microlocally smooth at
every such covector.

Use Lemma 2.5 with the smooth forcing and the two smooth initial traces
to construct \(w\in C^\infty(X\times M)\) with the same equation and
data. Here \(P\) is independent of \(x\), so the passive-parameter
assertion of that lemma applies on each compact parameter chart.

The distribution \(z=v-w\) solves the homogeneous wave equation with
zero Cauchy data. For any \(\psi\in\mathcal D(X)\), integrate the \(X\)
variable against \(\psi\) to obtain \(z_\psi\in\mathcal D'(M)\). This
pushforward is proper after multiplication by \(\psi\), and commutes
with \(P\) and the spacelike traces. Therefore \(Pz_\psi=0\) and its
Cauchy data vanish. Lemma 2.2 gives \(z_\psi=0\).

Pairing further with arbitrary \(\phi\in\mathcal D(M)\) shows that \(z\)
vanishes on every tensor-product test function. Finite sums of such test
functions are dense in \(\mathcal D(X\times M)\) on each product of
compact coordinate supports. Hence \(z=0\). ∎

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:double-cauchy-evolution}
\paperdisplaysection{2.3. Double Cauchy evolution and
smoothing}\label{double-cauchy-evolution-and-smoothing}
\pandocstatementheading{\protect\phantomsection\label{lem:global-double-cauchy-smoothing}Lemma 2.7 (Global double-Cauchy smoothing).}

Let \(D\in\mathcal D'(M\times M)\) satisfy \[
P_pD,\ P_qD\in C^\infty(M\times M).
\] Its four double Cauchy traces exist. If \[
(\gamma_i\otimes\gamma_j)D
\in C^\infty(\Sigma\times\Sigma),
\qquad i,j\in\{0,1\},
\] then \(D\in C^\infty(M\times M)\).

\emph{Proof.} The principal symbols of the partial operators are
\(g_p^{-1}(\xi,\xi)\) and \(g_q^{-1}(\eta,\eta)\). A nonzero conormal to
\(\Sigma\times M\) has \(\eta=0\) and timelike \(\xi\), so \(P_p\) is
elliptic there. The analogous statement holds for \(M\times\Sigma\). At
a nonzero conormal to \(\Sigma\times\Sigma\), at least one endpoint
covector is a nonzero timelike conormal, and the corresponding partial
operator is elliptic. Thus all the required restrictions, including
normal derivatives, are defined.

Set \[
d_i=(\gamma_i\otimes I)D
\in\mathcal D'(\Sigma\times M),\qquad i=0,1.
\] The commutation of differential operators in distinct variables with
these restrictions gives \[
P_qd_i=(\gamma_i\otimes I)(P_qD)\in C^\infty(\Sigma\times M).
\] Ellipticity of \(P_q\) and smoothness of \(P_qd_i\) exclude nonzero
timelike second covectors from \(\operatorname{WF}(d_i)\) even when the
first covector vanishes, so the second restriction is transverse and
composition of pullbacks identifies its two Cauchy data with the
prescribed smooth product traces. Apply Lemma 2.6 with \(X=\Sigma\) and
the second copy of \(M\) as the active spacetime. It follows that both
\(d_0\) and \(d_1\) are jointly smooth.

Now regard the second copy of \(M\) as the passive manifold and the
first copy as the active spacetime. The residual \(P_pD\) is smooth and
the two first-variable Cauchy data of \(D\) are \(d_0,d_1\). A second
application of Lemma 2.6 gives \(D\in C^\infty(M\times M)\). ∎

This proof permits a zero covector at one endpoint before regularity is
established. A proof that propagates two nonzero characteristic
covectors from the outset would omit these possible singularities.

\pandocstatementheading{\protect\phantomsection\label{cor:double-evolution-quotient}Corollary 2.8 (Double evolution modulo smooth kernels).}

For a \(2\times2\) matrix \(A\) of distribution kernels on
\(\Sigma\times\Sigma\), double exact Cauchy evolution defines \[
\mathcal E_\Sigma(A)
=\sum_{i,j=0}^1
(\mathcal U_i\otimes\mathcal U_j)A_{ij}
\in\mathcal D'(M\times M).
\] This is an exact bisolution with double Cauchy matrix \(A\). If
\(A-\widetilde A\) is globally smooth, then
\(\mathcal E_\Sigma(A)-\mathcal E_\Sigma(\widetilde A)\) is globally
smooth. Every exact bisolution is the double evolution of its four
Cauchy traces. More generally, a bisolution modulo smooth kernels
differs smoothly from the double exact evolution of its four traces.

\emph{Proof.} On a test function on \(M\times M\), apply the two
transpose Cauchy operators. Their compact support and smoothness
properties give a smooth compactly supported test matrix on
\(\Sigma\times\Sigma\), against which \(A\) can be paired. For product
compact output supports, the resulting initial support is contained in
the product of two compact causal shadows. The tensor-product operation
extends continuously to all test functions by the kernel theorem.

The exact equations and trace identities follow from Lemma 2.3 in each
variable. If the initial matrix is smooth, successive application of
Lemma 2.5 makes its double evolution jointly smooth. For an arbitrary
bisolution modulo smooth kernels, subtract the constructed exact
bisolution. The difference has smooth wave residuals and zero double
traces, so Lemma 2.7 applies. In the exact homogeneous case, successive
use of Lemma 2.2 makes the difference zero. ∎

For a Hermitian covariance matrix the same construction is written
\(\mathcal U A\mathcal U^\dagger\), with the chosen density convention.
The tensor formula above states explicitly which two variables are
evolved. No support assumption on an arbitrary distributional initial
matrix is required for this operation. Proper representatives are needed
later for the unrestricted composition of carrier operators.

\protect\phantomsection\label{sec:global-null-incidence}

\section{3. Global null incidence and realized affine
domains}\label{global-null-incidence-and-realized-affine-domains}

Let \((M,g)\) be a smooth oriented and time-oriented globally hyperbolic
Lorentzian four-manifold. The local incidence models are those of Paper
3, Lemma 7.2 and Theorem 7.3, and the affine normalization agrees with
Paper 2, Proposition 3.2 (\hyperref[ref-IsthmusSmooth2026]{Isthmus
2026c}; \hyperref[ref-IsthmusGlobal2026]{Isthmus 2026b}). Here the
metric and its causal geometry determine the incidence on the full
smooth spacetime, including rays with finite affine endpoints.

The contact identification of the light-ray space with a Cauchy cosphere
bundle and the Legendrian sky spheres belong to the established geometry
of globally hyperbolic spacetimes; see Chernov and Rudyak, §1, equation
(1.5) and Definition 1.11 (\hyperref[ref-ChernovRudyak2008]{Chernov and
Rudyak 2008}). The contact-form change between Cauchy hypersurfaces is
the redshift identity of Chernov and Nemirovski, Theorem 1.2
(\hyperref[ref-ChernovNemirovski2018]{Chernov and Nemirovski 2018}). The
proofs below fix the signs, physical affine normalizations and maximal
domains needed by the global source comparisons.

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:null-rays-and-affine-domains}
\paperdisplaysection{3.1. Rays, contact structure, and affine
normalization}\label{rays-contact-structure-and-affine-normalization}
\pandocstatementheading{\protect\phantomsection\label{def:global-null-ray-data}Definition 3.1 (Null phase and rays).}

Let \(F\) be the bundle of future null tangent lines, equivalently the
positive projectivization of the past null covectors through
\([k]_+\mapsto[-g(k,\cdot)]_+\). Its projection is denoted by
\(p:F\to M\). A ray is a maximal future-oriented null geodesic, modulo
positive affine reparametrization. Let \(\mathcal N(M)\) be the set of
rays and let \(q:F\to\mathcal N(M)\) send a phase point to its ray.
Initially give \(\mathcal N(M)\) the quotient topology of \(q\).

Fix a spacelike Cauchy hypersurface \(\Sigma\), its future unit normal
\(n\), and \(h=-g|_{T\Sigma}\). A normalized initial tangent has the
form \(n+v\) with \(h(v,v)=1\). We identify this tangent with the unit
spatial covector \(h(v,\cdot)\in S_h^*\Sigma\).

\pandocstatementheading{\protect\phantomsection\label{thm:global-real-ray-flow}Theorem 3.2 (Global ray coordinates and actual affine domain).}

The map assigning the normalized Cauchy hit identifies \(\mathcal N(M)\)
with the smooth manifold \(S_h^*\Sigma\). Let \(\gamma_z:I_z\to M\) be
the maximal affine geodesic with normalized initial data
\(z\in S_h^*\Sigma\), with \(0\in I_z\). Then
\begin{equation}\protect\phantomsection\label{eq:global-real-affine-domain}{
D_{M,\Sigma}=\{(z,s)\in S_h^*\Sigma\times\mathbb R:s\in I_z\}
}\end{equation} is open, each \(I_z\) is an open interval, and
\begin{equation}\protect\phantomsection\label{eq:global-real-affine-flow}{
\Phi_\Sigma:D_{M,\Sigma}\longrightarrow F,
\qquad
\Phi_\Sigma(z,s)=\bigl(\gamma_z(s),[\dot\gamma_z(s)]_+\bigr)
}\end{equation} is a diffeomorphism. Under this identification \(q\) is
the projection to \(z\). In particular \(q\) is an open surjective
submersion with connected interval fibers, and its smooth quotient is
Hausdorff and second countable.

The quotient carries a cooriented contact structure. The identification
with \(S_h^*\Sigma\) carries it to the kernel of the tautological
contact form \(\lambda_\Sigma\).

\emph{Proof.} We first justify that a maximal affine null geodesic is
inextendible as an unparametrized causal curve. Suppose it had a causal
endpoint in \(M\). On a relatively compact coordinate neighborhood of
that endpoint choose a coordinate \(t\) with timelike differential. The
future null directions normalized by \(\mathrm dt(k)=1\) form a compact
sphere bundle over the closure of a smaller neighborhood. In these
normalized variables the projective geodesic equation is a smooth
ordinary differential equation with bounded coefficients.
Parametrization by \(t\) therefore gives a limiting direction at a
finite limiting value of \(t\). For the affine tangent \(k\), the
equation for \(\log k^t\) has the form \[
\frac{\mathrm d}{\mathrm dt}\log k^t
=-\Gamma^t_{\alpha\beta}w^\alpha w^\beta,
\qquad w=\frac{k}{k^t},\qquad w^t=1.
\] The right-hand side is bounded on that compact normalized bundle.
Thus \(k^t\) has a finite positive limit, the affine parameter has a
finite limiting value, and the full tangent has a finite nonzero limit.
The ordinary geodesic equation extends the solution through the
endpoint, contradicting maximality. The past endpoint is treated in the
same way.

Every maximal null geodesic consequently meets \(\Sigma\) exactly once.
Its future tangent can be uniquely normalized by \(g(k,n)=1\), giving
the stated element of \(S_h^*\Sigma\). Smooth ordinary differential
equation theory gives the open maximal domain \(D_{M,\Sigma}\) and
interval fibers.

Existence and uniqueness for the geodesic equation and the unique Cauchy
hit make \(\Phi_\Sigma\) surjective and injective. In checking
injectivity, a repeated phase point on one geodesic would give a closed
causal segment, which global hyperbolicity excludes. The inverse is
smooth near each phase point: follow the finite geodesic segment to
\(\Sigma\) through finitely many flow boxes and use the implicit
function theorem at the transverse hit. Transversality follows from
\(g(k,n)>0\). Normalization at the hit and the elapsed affine parameter
are smooth. These local inverses agree by uniqueness. Hence
\(\Phi_\Sigma\) is a diffeomorphism. Projection from its open domain
onto \(S_h^*\Sigma\) is open and surjective, which also verifies the
asserted quotient topology.

Transport the normalized affine tangent \(k\) from \(\Sigma\) along
every ray and define the one-form \(\eta=-g(k,\mathrm dp\,\cdot)\) on
\(F\). For a variation through the normalized affine geodesics, its
variation field \(J\) satisfies \[
\frac{\mathrm d}{\mathrm ds}g(k,J)
=g(k,\nabla_Jk)
=\frac12Jg(k,k)=0.
\] The \(s\)-direction also pairs to zero because \(g(k,k)=0\). At the
initial hit, \(J\) is tangent to \(\Sigma\) and
\(-g(k,J)=h(v,J)=\lambda_\Sigma(J)\). It follows that
\begin{equation}\protect\phantomsection\label{eq:global-contact-form-flow}{
\Phi_\Sigma^*\eta
=\operatorname{pr}_{S_h^*\Sigma}^*\lambda_\Sigma.
}\end{equation} The tautological form on a unit cosphere bundle is a
contact form. Thus its contact kernel descends from the null phase.
Replacing the normalization multiplies \(\eta\) by a positive function
constant along each ray, so the contact distribution and its
coorientation are intrinsic. ∎

\pandocstatementheading{\protect\phantomsection\label{prop:global-incidence-embedding}Proposition 3.3 (Embedded skies and point-labelled incidence).}

For each \(x\in M\), the sky \(Q_x=q(p^{-1}(x))\) is an embedded
Legendrian two-sphere in \(\mathcal N(M)\). The map
\begin{equation}\protect\phantomsection\label{eq:global-point-labelled-incidence}{
(q,p):F\longrightarrow\mathcal N(M)\times M
}\end{equation} is a proper closed embedding. Its image records the full
point-labelled incidence, even when two distinct skies intersect or
coincide as subsets of the ray space.

\emph{Proof.} A ray cannot pass through the same spacetime point twice,
because the intervening segment would be a closed causal curve. Hence
\(q|_{p^{-1}(x)}\) is injective. The kernel of \(\mathrm dq\) is the
geodesic line and projects to a nonzero vector under \(\mathrm dp\); it
therefore has zero intersection with \(\ker\mathrm dp\). The sky map is
an immersion. Its domain is the compact sphere \(p^{-1}(x)\) and its
target is Hausdorff, so it is an embedding. The contact-normal identity
in Theorem 3.2 vanishes on the vertical tangent of \(p\). The sky is
thus an integral two-dimensional submanifold of a contact distribution
in dimension five, hence Legendrian.

The map \((q,p)\) is injective by the same ray uniqueness. Its
differential is injective because
\(\ker\mathrm dp\cap\ker\mathrm dq=0\). The sphere bundle \(p\) is
proper. For a compact subset \(K\subset\mathcal N(M)\times M\), the
preimage \((q,p)^{-1}(K)\) is a closed subset of the compact set
\(p^{-1}(\operatorname{pr}_M K)\). Thus \((q,p)\) is proper. A proper
injective immersion between Hausdorff manifolds is a closed embedding.

The point label is retained in the second factor. The proof makes no
injectivity assumption on the map \(x\mapsto Q_x\) into the set of
unlabelled subsets of \(\mathcal N(M)\). ∎

\pandocstatementheading{\protect\phantomsection\label{prop:global-cauchy-affine-change}Proposition 3.4 (Changes of Cauchy normalization).}

Let \(\Sigma_a\) and \(\Sigma_b\) be two smooth spacelike Cauchy
hypersurfaces, with future unit normals \(n_a,n_b\). Identify their ray
spaces by the underlying rays. Let \(k_a\) be the affine tangent
normalized at \(\Sigma_a\), and define \[
\tau_{ab}(\gamma)=s_a(\gamma\cap\Sigma_b),
\qquad
r_{ab}(\gamma)=g(k_a,n_b)|_{\gamma\cap\Sigma_b}>0.
\] Then \(\tau_{ab}\) and \(r_{ab}\) are smooth. The normalized affine
parameters and tangents obey
\begin{equation}\protect\phantomsection\label{eq:global-cauchy-affine-change}{
k_b=r_{ab}^{-1}k_a,
\qquad
s_b=r_{ab}(s_a-\tau_{ab}).
}\end{equation} The corresponding contact diffeomorphism
\(\chi_{ab}:S_{h_a}^*\Sigma_a\to S_{h_b}^*\Sigma_b\) satisfies
\begin{equation}\protect\phantomsection\label{eq:global-cauchy-contact-multiplier}{
\chi_{ab}^*\lambda_b=r_{ab}^{-1}\lambda_a.
}\end{equation} Its homogeneous lift to the positive symplectizations is
\begin{equation}\protect\phantomsection\label{eq:global-cauchy-homogeneous-lift}{
(z,\rho_a)\longmapsto
\bigl(\chi_{ab}(z),r_{ab}(z)\rho_a\bigr),
}\end{equation} and preserves the tautological one-form \(\rho\lambda\).
The changes carry the actual affine domains onto each other and satisfy
the identity, inverse and triple laws. With all coefficients regarded as
functions of the common ray,
\begin{equation}\protect\phantomsection\label{eq:global-cauchy-affine-cocycle}{
r_{ac}=r_{ab}r_{bc},
\qquad
\tau_{ac}=\tau_{ab}+r_{ab}^{-1}\tau_{bc}.
}\end{equation} \emph{Proof.} Every ray has a unique transverse hit on
\(\Sigma_b\). Around any fixed ray, finitely many flow boxes cover the
segment from \(\Sigma_a\) to that hit. The implicit function theorem for
the final transverse intersection gives smooth dependence of the hit
time and tangent. The stated functions are therefore smooth at every
ray, including rays whose two hits coincide. No bound uniform over the
whole ray space is used.

Multiplying \(k_a\) by the constant \(r_{ab}^{-1}\) gives the normalized
initial tangent at \(\Sigma_b\). The affine parameter with that tangent
and zero at the new hit is exactly \(r_{ab}(s_a-\tau_{ab})\). This
identifies the maximal intervals, since either extension would extend
the same geodesic in \(M\).

The contact-normal one-form of Theorem 3.2 changes from
\(-g(k_a,\mathrm dp)\) to \(r_{ab}^{-1}(-g(k_a,\mathrm dp))\).
Restriction to the two Cauchy sections gives the contact multiplier. The
displayed homogeneous lift then satisfies \[
(r_{ab}\rho_a)\chi_{ab}^*\lambda_b
=\rho_a\lambda_a.
\] At the hit on \(\Sigma_c\), normalization gives
\(r_{bc}=r_{ac}/r_{ab}\). Evaluating the parameter change at that hit
gives \(\tau_{bc}=r_{ab}(\tau_{ac}-\tau_{ab})\). These are the two
triple laws. The identity and inverse laws follow by taking repeated
indices, or directly from the normalized parameter identities. ∎

The contact multiplier in
\hyperref[eq:global-cauchy-contact-multiplier]{the contact-normalization
formula~(\ref*{eq:global-cauchy-contact-multiplier})} is the redshift relation of Chernov and Nemirovski
(\hyperref[ref-ChernovNemirovski2018]{Chernov and Nemirovski 2018},
Theorem 1.2). With the normalization \(g(k_a,n_a)=1\) at the initial
hit, the ratio of the frequency at \(\Sigma_a\) to that at \(\Sigma_b\)
is \(r_{ab}^{-1}\). The accompanying affine-origin and interval formulas
fix its use in the retained source domains.

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:causal-restriction-and-geometric-comparison}
\paperdisplaysection{3.2. Causal restriction and geometric
comparison}\label{causal-restriction-and-geometric-comparison}
\pandocstatementheading{\protect\phantomsection\label{lem:common-cauchy-causal-convexity}Lemma 3.5 (A common Cauchy hypersurface gives causal convexity).}

Let \(U\subset M\) be open, and suppose a hypersurface \(S\subset U\) is
Cauchy both for \(U\) and for \(M\). Then \(U\) is causally convex in
\(M\).

\emph{Proof.} Let \(\gamma:I\to M\) be an inextendible causal curve. For
each connected component \(J\) of \(\gamma^{-1}(U)\), the curve
\(\gamma|_J\) is inextendible in \(U\). At a finite endpoint of \(J\) in
\(I\), continuity puts the ambient point outside \(U\) by maximality of
the component. At an endpoint of \(I\), a causal extension in \(U\)
would also extend \(\gamma\) in \(M\). Thus neither type of endpoint
permits an extension in \(U\).

Every nonempty component \(J\) consequently contains a hit on \(S\). The
ambient Cauchy property gives exactly one such hit for \(\gamma\), so
\(\gamma^{-1}(U)\) has at most one component. Any causal segment in
\(M\) extends in both directions to an inextendible causal curve. If
both its endpoints belong to \(U\), its parameter interval lies in that
single component. The entire segment belongs to \(U\). ∎

\pandocstatementheading{\protect\phantomsection\label{prop:global-ray-restriction}Proposition 3.6 (Restriction and Cauchy embeddings).}

Let \(U\subset M\) be a causally convex globally hyperbolic open
subspacetime. Extension of geodesics induces a contact diffeomorphism
\begin{equation}\protect\phantomsection\label{eq:global-ray-restriction}{
\mathcal N(U)\longrightarrow
\mathcal N_U(M):=\{\gamma\in\mathcal N(M):\gamma\cap U\ne\varnothing\},
}\end{equation} where \(\mathcal N_U(M)\) is open in \(\mathcal N(M)\).
The incidence over \(U\) is the restriction of the point-labelled
incidence of \(M\). In ambient affine coordinates, each realized
interval is \(\{s\in I_\gamma:\gamma(s)\in U\}\), a nonempty open
interval.

If \(U\) contains a common Cauchy hypersurface of \(U\) and \(M\), then
\(\mathcal N_U(M)=\mathcal N(M)\). An orientation- and
time-orientation-preserving isometric embedding identifying marked
Cauchy hypersurfaces therefore induces a contact diffeomorphism of their
ray spaces and an inclusion of their actual affine domains. A specified
spin lift is retained as additional morphism data, with its central sign
unchanged.

\emph{Proof.} Causal convexity makes the intersection of any ambient ray
with \(U\) connected. It is open in the affine parameter and is maximal
as a null geodesic in \(U\). Conversely every maximal null geodesic of
\(U\) has a unique maximal geodesic extension in \(M\). These operations
are inverse on rays. Since \(p^{-1}(U)\) is open in \(F\) and \(q\) is
an open submersion, its image \(\mathcal N_U(M)\) is open. The quotient
of \(p^{-1}(U)\) by its connected null leaves is both \(\mathcal N(U)\)
and this open submanifold, proving the smooth and contact assertions.
The incidence and interval statements follow from the same
identification.

Every ambient ray meets a common Cauchy hypersurface, so it meets \(U\).
For a marked development embedding, identify its image with an open
subspacetime; an isometric embedding of equal-dimensional manifolds is a
local diffeomorphism and has open image. Lemma 3.5 gives causal
convexity. Geodesic uniqueness preserves the marked normalized tangents
and affine parameters, hence gives interval inclusion. Isometries
preserve the contact-normal identity. The spin map is transported as the
given principal-bundle map, so no quotient of its sign is introduced.
All constructions commute with composition by uniqueness of geodesics. ∎

\pandocstatementheading{\protect\phantomsection\label{prop:global-geometric-recognition}Proposition 3.7 (Global geometric comparison from labelled skies).}

For \(j=0,1\), let \((M_j,g_j)\) have its full null incidence as above
and physical volume density \(\mu_j\). Suppose \(f:M_0\to M_1\) is an
orientation-preserving diffeomorphism and
\(\Psi:\mathcal N(M_0)\to\mathcal N(M_1)\) is a coorientation-preserving
contact diffeomorphism satisfying \[
\Psi(Q_x)=Q_{f(x)},\qquad f^*\mu_1=\mu_0.
\] Then \(f\) is a time-orientation-preserving isometry, and \(\Psi\) is
its induced ray map. Conversely every such isometry induces this unique
geometric comparison. Any specified compatible principal spin lift is
preserved, including its central sign.

\emph{Proof.} By Proposition 3.3, the product map \((\Psi,f)\) restricts
to a diffeomorphism \(\Phi:F_0\to F_1\) of the embedded incidence
manifolds. Let \(\alpha_j\) be positive contact forms on corresponding
ray charts, with \(\Psi^*\alpha_1=a\alpha_0\) and \(a>0\). The
contact-normal identity yields \[
\ell_{1,\Phi(u)}\circ\mathrm df_x
=a(q_0(u))\ell_{0,u},
\] where each \(\ell_{j,u}\) is a nonzero past null covector. As \(u\)
runs over the whole point fiber, these covectors contain every past null
direction. Thus \(\mathrm df_x\) identifies the complete null cones.

A real quadratic form vanishing on every \((1,v)\) with \(|v|=1\) is
proportional to the Lorentz form: comparison at \(v\) and \(-v\) removes
its mixed terms, and constancy of its spatial quadratic part on the
sphere makes that part a scalar multiple of the Euclidean form.
Consequently \(f^*g_1=cg_0\) for a smooth nonzero scalar \(c\). The
common signature \((+---)\) excludes \(c<0\). In four dimensions the
volume density scales by \(c^2\), so density preservation gives \(c=1\).
The positivity in the contact-normal identity preserves the past
component and hence time orientation.

The incidence lift is now the covector lift of \(f\). Its action on each
ray is determined by geodesic uniqueness, so surjectivity of \(q_0\)
fixes \(\Psi\). The converse follows by applying the actual covector
lift of the isometry and descending through the connected null leaves. ∎

\pandocstatementheading{\protect\phantomsection\label{rem:global-geometry-proof-scope}Remark 3.8 (Scope of the geometric results).}

The preceding results establish the global real geometric carriers and
their actual affine domains. The complete carrier and evaluation
comparisons are constructed in §5. In particular, the contact sky
\(Q_x\) is a smooth embedded Legendrian even when its projection to the
base of a chosen carrier develops caustics. Such caustics concern the
choice of phase presentation; they do not invalidate the incidence
embedding. No assertion that distinct points have distinct unlabelled
skies is used.

\protect\phantomsection\label{sec:p4-global-wave-completion}

\section{4. Global wave completion from Cauchy
data}\label{global-wave-completion-from-cauchy-data}

Let \((M,g)\) be a smooth, oriented and time-oriented, globally
hyperbolic Lorentzian four-manifold without boundary. The signature is
\((+---)\), and \(P=\Box_g\) acts on scalar functions. Kernels in the
spacetime variables use the physical volume density. Write
\(E=E^{\mathrm{ret}}-E^{\mathrm{adv}}\) for the causal propagator. The
scalar results in this section require no Einstein equation or spin
structure. Their application to the gravitational source uses the metric
recognized from its Cartan fields.

The primed wavefront set is \[
\operatorname{WF}'(K)=
\{(p,\xi;q,\eta):(p,\xi;q,-\eta)\in\operatorname{WF}(K)\}.
\] Let \(\mathcal C_g^+\) consist of pairs of nonzero null covectors on
the same null bicharacteristic, with the frequency component used in
Paper 3: in a future Gaussian coordinate, the temporal component of the
first covector is \(-|\xi|_h\). Both covectors in a pair are nonzero.
Reversing both covectors gives the disjoint relation \(\mathcal C_g^-\).
We use the quotient by \(C^\infty(M\times M)\), with no support or decay
condition on a smooth representative of the zero class.

Fix a smooth spacelike Cauchy hypersurface \(\Sigma\) with future unit
normal \(n\). If \(\rho_\Sigma=|\mathrm dV_h|^{1/2}\) denotes its
positive half-density, multiplication of the two scalar traces of §2 by
\(\rho_\Sigma\) gives the half-density traces \[
\gamma_0u=\rho_\Sigma u|_\Sigma,
\qquad
\gamma_1u=\rho_\Sigma n(u)|_\Sigma.
\] Thus each entry of the double trace matrix
\begin{equation}\protect\phantomsection\label{eq:p4-double-trace-matrix}{
\Gamma_\Sigma K=
\bigl((\gamma_i\otimes\gamma_j)K\bigr)_{i,j=0,1}
}\end{equation} is a kernel on spatial half-densities. A matrix kernel
is called smooth if all four entries are smooth on the whole of
\(\Sigma\times\Sigma\).

The global distributional Cauchy theorem and the double-Cauchy
regularity lemma used below are proved in §2. We use their following
consequences. Exact Cauchy evolution \(\mathcal U_\Sigma\) extends to
arbitrary distributional data; its transpose sends compactly supported
test functions on \(M\) continuously to compactly supported pairs on
\(\Sigma\). Double evolution of a smooth initial matrix is jointly
smooth. If a bidistribution has smooth residuals for both wave equations
and all four double traces are smooth, then the bidistribution is smooth
on \(M\times M\). These assertions use compact causal shadows and impose
no growth condition at spatial infinity.

\protect\phantomsection\label{sec:p4-local-wave-input}

\subsection{4.1. Local scalar input and its Cauchy
class}\label{local-scalar-input-and-its-cauchy-class}

The local input from Paper 3 is its scalar construction in §6.3--§6.5:
the positive normal symbol, the real charge, and Theorem 6.10
(\hyperref[ref-IsthmusSmooth2026]{Isthmus 2026c}). On a sufficiently
small causally convex globally hyperbolic neighborhood \(V\), it
supplies a classical kernel \(L_V\) such that
\begin{equation}\protect\phantomsection\label{eq:p4-local-wave-input}{\begin{gathered}
P_pL_V,\ P_qL_V\in C^\infty(V^2), \\
L_V-L_V^T+iE_V\in C^\infty(V^2), \\
\operatorname{WF}'(L_V)\subset\mathcal C_{g|V}^+.
\end{gathered}}\end{equation} The proof of uniqueness in Paper 3 uses only these three
tests. In particular, it applies when one of the compared distributions
is supplied by another construction, without first assuming an
oscillatory representation for that distribution. For a small open disk
\(O\subset\Sigma\cap V\), its four Cauchy traces have a classical
pseudodifferential matrix representative with orders \[
\begin{pmatrix}-1&0\\0&1\end{pmatrix}.
\] In the notation of Paper 3, their complete class is
\begin{equation}\protect\phantomsection\label{eq:p4-canonical-local-cauchy-matrix}{
A_O^{\mathrm{can}}=J_OR_O^{-1}J_O^\dagger,
\qquad
J_O=\begin{pmatrix}I\\-Q_O\end{pmatrix}.
}\end{equation} The formula includes the physical normal trace and the
spatial half-density factors. The symbol of
\((A_O^{\mathrm{can}})_{00}\) has leading term \((2|\xi|_h)^{-1}\). All
equalities between these classical representatives are modulo smooth
kernels. The local normal-symbol and charge calculations are expressions
in the smooth metric and its derivatives; no vacuum identity enters
these scalar calculations.

These local classes agree on overlaps. Indeed, around each point of an
overlap choose a smaller causally convex globally hyperbolic
neighborhood contained in both local parents. Causal compatibility
identifies both restricted causal propagators with the propagator of
that neighborhood. The difference of the two local kernels is symmetric
modulo a smooth kernel, while its wavefront set lies in
\(\mathcal C_g^+\). Transposition puts that same wavefront set in
\(\mathcal C_g^-\). Their intersection is empty, so the difference is
smooth. Taking its four noncharacteristic traces proves agreement of the
complete Cauchy classes. The neighborhood may depend on the overlap
point; a uniform collar width over a noncompact \(\Sigma\) is not used.

\pandocstatementheading{\protect\phantomsection\label{def:p4-canonical-cauchy-class}Definition 4.1 (Canonical global Cauchy class).}

A distributional matrix \(A\) on \(\Sigma\times\Sigma\) has the
canonical Cauchy class if it is smooth off the diagonal and, near every
diagonal point, it agrees modulo a smooth matrix with the complete class
of \hyperref[eq:p4-canonical-local-cauchy-matrix]{the local Cauchy
matrix~(\ref*{eq:p4-canonical-local-cauchy-matrix})}. Equivalently, it is locally a classical pseudodifferential
matrix with the prescribed complete symbols and is smooth off the
diagonal.

The definition is a condition on all of \(\Sigma\times\Sigma\).
Prescribing the complete symbol near the diagonal does not allow
additional singularities away from it.

\pandocstatementheading{\protect\phantomsection\label{lem:p4-proper-cauchy-representative}Lemma 4.2 (Proper realization of the Cauchy class).}

There is a properly supported classical matrix \(A_\Sigma\) in the
canonical Cauchy class. Any two distributional matrices in this class
differ by a globally smooth matrix. The representative can be chosen
Hermitian.

\emph{Proof.} Choose a countable locally finite cover \(\{O_i\}\) of
\(\Sigma\) by relatively compact coordinate disks on which the local
Cauchy class is defined. Choose a smooth partition of unity
\(\{\phi_i\}\) with \(\operatorname{supp}\phi_i\Subset O_i\) and
functions \(\chi_i\in C_c^\infty(O_i)\) equal to one on a neighborhood
of \(\operatorname{supp}\phi_i\). Let \(A_i\) be a classical
representative of the local matrix on \(O_i^2\). Extend each cut-off
kernel by zero and put
\begin{equation}\protect\phantomsection\label{eq:p4-proper-cauchy-gluing}{
A_\Sigma(x,y)=\sum_i\phi_i(x)A_i(x,y)\chi_i(y).
}\end{equation} The sum is locally finite. Its support is contained in
the union of the compact products
\(\operatorname{supp}\phi_i\times\operatorname{supp}\chi_i\). A compact
set in either factor meets only finitely many \(O_i\), so both support
projections are proper.

Fix \(x_0\in\Sigma\) and a local representative \(A_0\) near
\((x_0,x_0)\). Only finitely many summands occur near that point. In a
neighborhood of the diagonal, the factors \(\chi_i\) equal one wherever
\(\phi_i\) is nonzero. The local compatibility established above
therefore gives \[
A_\Sigma-A_0
=\sum_i\phi_i(A_i-A_0)
\quad\bmod C^\infty
\] near \((x_0,x_0)\), and the right side is smooth. This also verifies
the full symbol, rather than only its principal term. Each summand is
smooth away from the diagonal; local finiteness gives the same property
for their sum.

If \(A\) and \(B\) satisfy Definition 4.1, their difference is smooth
near every point of the diagonal and is smooth at every off-diagonal
point. Hence \(A-B\) is smooth on the entire product. Finally, Paper 3's
local canonical matrix is Hermitian modulo smooth kernels. The matrix
\((A_\Sigma+A_\Sigma^\dagger)/2\) is properly supported, has the same
canonical class, and is Hermitian. ∎

\protect\phantomsection\label{sec:p4-global-hadamard-witness}

\subsection{4.2. A global comparison
distribution}\label{a-global-comparison-distribution}

We use the established existence of a Hadamard two-point distribution
for a scalar normally hyperbolic operator with a smooth real potential
on an arbitrary smooth globally hyperbolic spacetime. The potential is
zero here. The deformation argument for Hadamard existence goes back to
\hyperref[ref-FullingNarcowichWald1981]{Fulling, Narcowich and Wald
1981}. For the operator and sign conventions used below we follow
\hyperref[ref-GerardWrochna2014]{Gérard and Wrochna 2014}, §8.2. To
match conventions, use the operator
\(P_{\mathrm{GW}}=-\nabla^a\nabla_a\) of their §8.2 with metric
\(g_{\mathrm{GW}}=-g\) and zero potential. It equals \(\Box_g\); the
positive volume density and the advanced and retarded operators are
unchanged. Their positive temporal covectors have the opposite sign from
the component denoted \(\mathcal C_g^+\) here. Their charged covariances
satisfy \(H_+-H_-=iE\), with the negative temporal component carried by
\(H_-\). Set
\begin{equation}\protect\phantomsection\label{eq:p4-witness-sign-conversion}{
H=\frac12\bigl(H_-+(H_+)^T\bigr).
}\end{equation} Since \(E^T=-E\), this gives a global distribution
satisfying
\begin{equation}\protect\phantomsection\label{eq:p4-global-hadamard-witness}{
P_pH=P_qH=0,
\qquad
H-H^T=-iE,
\qquad
\operatorname{WF}'(H)\subset\mathcal C_g^+.
}\end{equation} This existence result is used to verify the global
singularities of a kernel constructed below. Neither \(H\) nor its
state-dependent smooth part is an input to that construction.

\pandocstatementheading{\protect\phantomsection\label{lem:p4-witness-cauchy-traces}Lemma 4.3 (Cauchy traces of a global comparison distribution).}

The four traces \(\Gamma_\Sigma H\) exist and have the canonical Cauchy
class of Definition 4.1.

\emph{Proof.} The conormal covectors to a spacelike hypersurface are
timelike. They cannot equal either nonzero null endpoint covector of
\(\operatorname{WF}(H)\). The distributional pullback criterion
therefore gives every field and normal trace. The same criterion
estimates the wavefront set of the trace by restricting the endpoint
covectors to \(T\Sigma\).

Two distinct points of a spacelike Cauchy hypersurface cannot be joined
by a causal curve. Consequently, the restricted null relation has no
points over \((x,y)\in\Sigma^2\) with \(x\ne y\). All four trace kernels
are smooth off the diagonal.

Near a point of the diagonal, choose a local parent \(V\) as in §4.1.
Causal compatibility gives \(E|_{V^2}=E_V\). Thus \(H|_{V^2}\) and
\(L_V\) have the same commutator modulo smooth kernels and the same
selected frequency relation. The transposition argument in §4.1 gives
\(H-L_V\in C^\infty(V^2)\). Taking all four traces identifies the
complete matrix class with
\hyperref[eq:p4-canonical-local-cauchy-matrix]{the local Cauchy matrix~(\ref*{eq:p4-canonical-local-cauchy-matrix})}.
∎

The pullback criterion used here is the standard wavefront-set
restriction theorem. Only restriction to a noncharacteristic spacelike
hypersurface is needed; the proof does not compose long-ray Fourier
integral operators.

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:p4-canonical-global-kernel}
\paperdisplaysection{4.3. Construction and independent
characterization}\label{construction-and-independent-characterization}
\pandocstatementheading{\protect\phantomsection\label{thm:p4-global-canonical-wave-class}Theorem 4.4 (Canonical global wave class).}

There is exactly one class \[
[\Lambda_g^+]\in\mathcal D'(M\times M)/C^\infty(M\times M)
\] satisfying
\begin{equation}\protect\phantomsection\label{eq:p4-global-wave-admission}{\begin{gathered}
P_p\Lambda_g^+,\ P_q\Lambda_g^+\in C^\infty(M^2), \\
\Lambda_g^+-(\Lambda_g^+)^T+iE\in C^\infty(M^2), \\
\operatorname{WF}'(\Lambda_g^+)\subset\mathcal C_g^+.
\end{gathered}}\end{equation} For any spacelike Cauchy hypersurface \(\Sigma\), choose
the properly supported Hermitian matrix \(A_\Sigma\) of Lemma 4.2. Exact
double Cauchy evolution constructs a representative
\begin{equation}\protect\phantomsection\label{eq:p4-double-cauchy-construction}{
\Lambda_\Sigma
=\mathcal U_\Sigma A_\Sigma\mathcal U_\Sigma^\dagger.
}\end{equation} This representative is an exact bisolution and can be
chosen Hermitian. Its class is independent of the local parents, cover,
partition, cutoffs, classical realizations, and Cauchy hypersurface.

\emph{Proof.} Write \(\mathcal U_\Sigma=(U_0,U_1)\) for the row of exact
solution operators initialized by the two Cauchy data.
\hyperref[eq:p4-double-cauchy-construction]{The double Cauchy
construction~(\ref*{eq:p4-double-cauchy-construction})} means the bidistribution whose two-variable evolution is
\[
\Lambda_\Sigma
=\sum_{i,j=0}^1(U_i\otimes U_j)(A_\Sigma)_{ij}.
\] The real Cauchy operators are complex-linearly extended. On test
functions this is the kernel of the displayed operator expression with
the physical volume pairing and the spatial half-density pairing. Its
definition is legitimate for arbitrary initial distributional matrix
entries because \(\mathcal U_\Sigma^t\) maps compactly supported
spacetime tests continuously to compactly supported initial tests. The
Schwartz kernel theorem, or the tensor product of these continuous
test-function maps, then defines a distribution on \(M^2\). A compact
endpoint set uses only its compact causal shadow on \(\Sigma\); no
global integral of an unbounded smoothing tail is taken.

Exact Cauchy evolution gives \(P_p\Lambda_\Sigma=P_q\Lambda_\Sigma=0\)
and \(\Gamma_\Sigma\Lambda_\Sigma=A_\Sigma\). It commutes with complex
conjugation, so the Hermitian choice in Lemma 4.2 makes
\(\Lambda_\Sigma\) Hermitian.

Choose the global comparison distribution \(H\) from §4.2. Lemmas 4.2
and 4.3 give \[
A_\Sigma-\Gamma_\Sigma H\in C^\infty(\Sigma^2;M_2(\mathbb C)).
\] Both \(H\) and \(\Lambda_\Sigma\) are exact bisolutions. Their
difference has the displayed smooth double Cauchy data. The
double-Cauchy regularity lemma therefore yields
\begin{equation}\protect\phantomsection\label{eq:p4-construction-witness-smoothing}{
\Lambda_\Sigma-H\in C^\infty(M^2).
}\end{equation} \hyperref[eq:p4-global-hadamard-witness]{The comparison
identities~(\ref*{eq:p4-global-hadamard-witness})} now prove both the global frequency condition and the
commutator condition in \hyperref[eq:p4-global-wave-admission]{the
admission equations~(\ref*{eq:p4-global-wave-admission})}. This comparison checks long null propagation on
the whole product, including pairs outside every single local
construction chart.

For uniqueness, let \(D\) be the difference of two admitted kernels.
Their commutator equations give \(D-D^T\in C^\infty(M^2)\). Hence \(D\)
and \(D^T\) have the same wavefront set. The former is contained in the
selected frequency relation, while transposition of that relation puts
the latter in the opposite component. Both endpoint covectors are
nonzero, so these components are disjoint. Thus \(\operatorname{WF}(D)\)
is empty and \(D\) is smooth globally.

All choices in the construction, including the choice of \(\Sigma\),
produce kernels satisfying the same three global tests. Their classes
are equal by uniqueness. ∎

\pandocstatementheading{\protect\phantomsection\label{thm:p4-global-cauchy-characterization}Theorem 4.5 (Cauchy characterization).}

Let \(\Lambda\in\mathcal D'(M^2)\) satisfy \[
P_p\Lambda,\ P_q\Lambda\in C^\infty(M^2).
\] Then the following conditions are equivalent.

\begin{enumerate}
\tightlist
\item
  The class of \(\Lambda\) satisfies the global frequency and commutator
  conditions in \hyperref[eq:p4-global-wave-admission]{the admission
  equations~(\ref*{eq:p4-global-wave-admission})}.
\item
  For one entire spacelike Cauchy hypersurface \(\Sigma\), the four
  traces \(\Gamma_\Sigma\Lambda\) have the canonical Cauchy class of
  Definition 4.1.
\item
  For every entire spacelike Cauchy hypersurface \(\Sigma\), the four
  traces have that class.
\end{enumerate}

No Riemannian metric completeness is required. In conditions 2 and 3,
the trace matrix has a properly supported classical representative
modulo a globally smooth matrix.

\emph{Proof.} Apply the noncharacteristic trace argument of Lemma 2.7 to
the smooth residuals in both wave variables. For example, a conormal
covector to \(\Sigma\times M\) has a nonzero timelike first component
and zero second component, so \(P_p\) is elliptic at that covector.
Smoothness of \(P_p\Lambda\) excludes it from
\(\operatorname{WF}(\Lambda)\). Put \(d_i=(\gamma_i\otimes I)\Lambda\).
Then \(P_qd_i=(\gamma_i\otimes I)P_q\Lambda\) is jointly smooth, so the
same ellipticity argument gives both second-variable Cauchy traces of
\(d_i\). Taking a normal derivative does not enlarge the wavefront set.
This argument also permits wavefront covectors whose other endpoint
component is zero before the traces are taken.

Assume condition 1. Theorem 4.4 identifies \(\Lambda\) modulo a globally
smooth kernel with the representative constructed on any chosen
\(\Sigma\). Taking the four traces proves condition 3. Condition 3
implies condition 2.

Assume condition 2, and construct \(\Lambda_\Sigma\) by Theorem 4.4 on
the stated hypersurface. By Lemma 4.2, \[
\Gamma_\Sigma(\Lambda-\Lambda_\Sigma)
\in C^\infty(\Sigma^2;M_2(\mathbb C)).
\] The two wave residuals of \(\Lambda-\Lambda_\Sigma\) are smooth. The
double-Cauchy regularity lemma gives
\(\Lambda-\Lambda_\Sigma\in C^\infty(M^2)\). Therefore \(\Lambda\) has
the same global wavefront and commutator class, proving condition 1. The
proper-representative statement follows from Lemma 4.2. ∎

The bisolution condition is a premise of Theorem 4.5. A condition on
initial traces alone does not control a bidistribution added away from
the initial hypersurface. The off-diagonal smoothness in Definition 4.1
is likewise part of the condition; a symbol near the diagonal does not
determine it.

\pandocstatementheading{\protect\phantomsection\label{cor:p4-causal-wave-naturality}Corollary 4.6 (Causal naturality and local comparison).}

Let \(f:(N,h)\to(M,g)\) be an orientation- and
time-orientation-preserving isometric open embedding between smooth
globally hyperbolic spacetimes, with causally convex image. Then \[
(f\times f)^*[\Lambda_g^+]=[\Lambda_h^+].
\] In particular, on every retained causally convex local wave parent of
Paper 3, the restriction of the global class is its canonical local
scalar class. These comparisons preserve identities, compositions, and
further causally convex restrictions.

\emph{Proof.} The scalar operator and physical volume are invariant
under \(f\). The support characterization and uniqueness of advanced and
retarded Green operators identify the restricted causal propagator with
\(E_h\) (\hyperref[ref-BarGinouxPfaeffle2007]{Bär, Ginoux and Pfäffle
2007}, Proposition 3.5.1). A null segment in \(M\) with both endpoints
in \(f(N)\) remains in \(f(N)\) by causal convexity. The restricted
global frequency relation is therefore the frequency relation of \(N\).
Pullback of the global class satisfies all three tests of Theorem 4.4 on
\(N\) and hence is the unique such class. Local comparison is the same
uniqueness argument using the local kernel of §4.1. The composition
assertions follow from functoriality of pullback and equality of the
resulting classes. ∎

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:whole-cauchy-condition}
\paperdisplaysection{4.4. The role of the whole Cauchy
condition}\label{the-role-of-the-whole-cauchy-condition}
\pandocstatementheading{\protect\phantomsection\label{ex:torus-remote-bisolution}Example 4.7 (A symmetric remote bisolution).}

Take \[
M=\mathbb R_t\times T^3,\qquad
g=\mathrm dt^2-(\mathrm dx^1)^2-(\mathrm dx^2)^2-(\mathrm dx^3)^2.
\] Let \(x^1\) have period \(L\), put \(u=t-x^1\pmod L\), and choose
\(0<a<L/2\). Define \[
K(p,q)=
\delta_{S^1}\bigl(u(p)-u(q)-a\bigr)
+\delta_{S^1}\bigl(u(p)-u(q)+a\bigr).
\] Then \(K\) is a real symmetric exact bisolution, vanishes on an open
neighborhood of the whole spacetime diagonal, and is globally singular.
It violates the global positive null relation. Its field--field trace on
\(\{t=0\}^2\) is singular away from the diagonal even though this Cauchy
surface is compact.

\emph{Proof.} The maps \(u(p)-u(q)\mp a\) to the circle are submersions,
so the pullback delta distributions are defined. Locally \(u\) is affine
and \(\mathrm du=\mathrm dt-\mathrm dx^1\) is null. Differentiating a
distributional function of this affine null coordinate therefore gives
\[
P_pK=P_qK=0.
\] Transposition interchanges the two summands; the evenness of the
circle delta gives \(K^T=K\). The set \[
\{(p,q):d_{S^1}(u(p),u(q))<a/2\}
\] is an open neighborhood of the full diagonal on which both summands
vanish.

The two support hypersurfaces are disjoint because \(0<a<L/2\). On
either one, the wavefront covectors are \[
(p,q;\lambda\,\mathrm du_p,-\lambda\,\mathrm du_q),
\qquad\lambda\ne0.
\] After priming the second endpoint they become
\((p,\lambda\,\mathrm du_p;q,\lambda\,\mathrm du_q)\). The vector dual
to \(\mathrm du\) is \(\partial_t+\partial_{x^1}\); its null
trajectories keep \(u\) constant modulo \(L\). The support condition
\(u(p)-u(q)=\pm a\) therefore prevents these endpoint covectors from
lying on one null bicharacteristic. Both signs of \(\lambda\) occur as
well.

On \(\Sigma=\{t=0\}\) the field--field trace is \[
K_{00}(x,y)
=\delta_{S^1}(y^1-x^1-a)
+\delta_{S^1}(y^1-x^1+a).
\] Its support is disjoint from the diagonal and its hypersurface
singularities are nonzero. A classical pseudodifferential kernel is
smooth off the diagonal, so \(K_{00}\) is not such a kernel modulo a
globally smooth remainder. Proper support is automatic on
\(\Sigma\times\Sigma\) because \(\Sigma\) is compact; it does not remove
this example. ∎

For any admitted global kernel \(H\), the kernel \(H+K\) has the same
local restrictions as \(H\) on sufficiently small point neighborhoods,
the same wave equations, and the same commutator. It fails the global
wavefront and Cauchy tests.

The local-to-global singularity theorem of Radzikowski assumes positive
type for both the reference and compared two-point distributions, a
wavefront-set condition on the reference, and agreement of the
antisymmetric parts modulo smooth kernels and of the local singularity
structure (\hyperref[ref-RadzikowskiVerch1996]{Radzikowski 1996}). The
admission used here imposes no positive-type condition. Example 4.7
identifies why the whole-Cauchy test is needed in this larger class.

\pandocstatementheading{\protect\phantomsection\label{rem:p4-wave-proof-scope}Remark 4.8 (Scope of the fixed-background result).}

Theorem 4.4 constructs one actual global bidistribution before passing
to complete classes. The metric and causal propagator are exact, while
the kernel class discards globally smooth terms. The theorem is proved
for a fixed smooth metric. A result for varying metrics requires joint
smoothness in the parameter and both spacetime variables, with common
compact causal domains for the local estimates; pointwise application of
the theorem does not establish that additional assertion. Section 13
proves it under the supplied common Cauchy hypotheses, including the
compact causal control needed on noncompact spacetimes.

The scalar result supplies the common kernel needed to compare distant
carriers. Section 5 proves preservation of Paper 3's internal
complex-linear adjoint, full moving modules and point connections on
this fixed background. Sections 6--7 give the independent admission and
source comparison results, retaining the stored associator cells.

\protect\phantomsection\label{sec:global-carrier-completion}

\section{5. Global carrier comparisons and
evaluation}\label{global-carrier-comparisons-and-evaluation}

The scalar construction of §4 applies to a general globally hyperbolic
metric. Here we assume that \(g\) is Ricci-flat in order to use the
local normalizations and complete modules of Paper 3. We retain the
physical scale. All equalities of operator classes are modulo smooth
kernels, and all products use properly supported representatives or the
compact-local Cauchy construction of §2.

For the Fourier integral description of exact Cauchy evolution we use
Bär--Strohmaier, Appendix A, Theorem A.1
(\hyperref[ref-BarStrohmaier2019]{Bär and Strohmaier 2019}). Transverse
composition uses Duistermaat, §1, Theorem 1.1, with its properness
hypotheses on both the canonical-relation projection and the projection
of the intersected kernel supports
(\hyperref[ref-Duistermaat1972]{Duistermaat 1972}). The whole-carrier
graph maps supply the transverse relation composition, while Proposition
2.4 and the proper representatives used below supply the required kernel
support. Lemma 5.2 applies these inputs to the selected local normal
branch.

For a spacelike Cauchy hypersurface \(\Sigma_a\), let
\(\mathcal H_a=|\Lambda^3T^*\Sigma_a|^{1/2}\) be its half-density line.
Write \(\gamma_0^a u=u|_{\Sigma_a}\mu_a^{1/2}\) and
\(\gamma_1^a u=n_a(u)|_{\Sigma_a}\mu_a^{1/2}\), where \(\mu_a\) is the
volume density of \(h_a=-g|_{T\Sigma_a}\). A subscript \(ab\) on an
operator means that it acts from the \(b\) carrier to the \(a\) carrier;
its ray map runs in the direction inverse to \(\chi_{ab}\) of
Proposition 3.4. Denote the fixed-background canonical class of Theorem
4.4 by \([\Lambda_g^+]\).

\pandocstatementheading{\protect\phantomsection\label{def:global-mixed-carrier-traces}Definition 5.1 (Mixed traces and positive roots).}

For two whole Cauchy hypersurfaces, define
\begin{equation}\protect\phantomsection\label{eq:global-mixed-carrier-traces}{
C_{ab}=(\gamma_0^a\otimes\gamma_0^b)\Lambda_g^+,
\qquad C_a=C_{aa},\qquad W_a=C_a^{-1/2}.
}\end{equation} The inverse square root is taken in the classical
complete-symbol calculus, with positive physical principal symbol. The
normalized comparison is
\begin{equation}\protect\phantomsection\label{eq:global-normalized-carrier}{
T_{ab}=W_aC_{ab}W_b.
}\end{equation} These classes are well defined. The wavefront
restriction is permitted because a nonzero null covector cannot be
conormal to a spacelike hypersurface. The Cauchy characterization
identifies \(C_a\) with the canonical scalar operator of order \(-1\) on
\(\Sigma_a\), with \[
\sigma_{-1}(C_a)(x,\xi)=\frac{1}{2|\xi|_{h_a}}.
\] It is Hermitian in the quotient. Symbol recursion therefore gives a
unique Hermitian complete class \(W_a\) with positive principal symbol,
\(W_a^2=C_a^{-1}\), and \(W_aC_aW_a=I\). Existence of properly supported
representatives uses locally finite quantization; no uniform ellipticity
constant at spatial infinity is asserted.

\pandocstatementheading{\protect\phantomsection\label{lem:global-positive-graph-factorization}Lemma 5.2 (Positive-branch factorization).}

Fix a reference Cauchy hypersurface \(\Sigma\). There are globally
defined complete classes \(Q\in\Psi^1(\Sigma;\mathcal H)\) and
\(R\in\Psi^1(\Sigma;\mathcal H)\), with \(R\) Hermitian and positive
elliptic principal symbol, such that the canonical four-trace class is
\begin{equation}\protect\phantomsection\label{eq:global-positive-initial-factorization}{
A_\Sigma=JR^{-1}J^\dagger,\qquad
J=\begin{pmatrix}I\\-Q\end{pmatrix}.
}\end{equation} Let \(\mathcal U_\Sigma\) be exact Cauchy evolution with
the two half-density traces as initial data. Put \[
E_a=\gamma_0^a\mathcal U_\Sigma J.
\] Then \(E_a\) has a properly supported representative and is an
elliptic classical Fourier integral operator of order zero on the full
homogeneous null-flow graph from \(T^*\Sigma\setminus0\) to
\(T^*\Sigma_a\setminus0\). It has a properly supported inverse in the
complete graph calculus. Moreover,
\begin{equation}\protect\phantomsection\label{eq:global-positive-graph-factorization}{
C_{ab}=E_aR^{-1}E_b^\dagger.
}\end{equation} \emph{Proof.} Write \(A_{ij}\) for the four entries of
the canonical initial matrix. Since \(A_{00}\) is elliptic, define its
complete inverse \(R=A_{00}^{-1}\) and set \(Q=-A_{10}R\). In a Gaussian
patch these are exactly the normal root and charge classes of Paper 3,
Theorem 6.6 and Proposition 6.7. The local factorization there is
\(A=JR^{-1}J^\dagger\) (\hyperref[ref-IsthmusSmooth2026]{Isthmus 2026c},
Theorem 6.10 and §6.6). It holds to every degree at every nonzero
cotangent point. Each of its entries is pseudodifferential and smooth
off the diagonal, so it is a global complete-class identity. The local
Hermiticity and positive principal symbol of \(R\) give the stated
global properties. Choose proper representatives by cutting off near the
diagonal.

The exact Cauchy transfer from \(\Sigma\) to \(\Sigma_a\) is properly
supported in both variables by Proposition 2.4. Composing its field row
with proper representatives of \(I\) and \(Q\) therefore gives a proper
representative of \(E_a\).

We identify the spacetime Cauchy kernel before taking the target trace.
Bär--Strohmaier, Theorem A.1, places the two exact Cauchy operators in
the classical Fourier integral calculus on the union of the two
spacetime null-flow relations (\hyperref[ref-BarStrohmaier2019]{Bär and
Strohmaier 2019}). Composition with the proper pseudodifferential column
\(J\) preserves that wavefront containment. Denote the selected and
opposite components by \(\mathcal R_\Sigma^{\mathrm{sel}}\) and
\(\mathcal R_\Sigma^{\mathrm{opp}}\). Thus
\begin{equation}\protect\phantomsection\label{eq:global-cauchy-two-branch-relation}{
\operatorname{WF}'(\mathcal U_\Sigma J)
\subset \mathcal R_\Sigma^{\mathrm{sel}}
\cup\mathcal R_\Sigma^{\mathrm{opp}}.
}\end{equation} Both endpoint covectors are nonzero. This global
assertion excludes additional singularities away from these relations,
including any arising from distant point pairs.

On a sufficiently small Cauchy domain of dependence of a larger initial
disk, the exact evolution of \(J\) agrees with the positive-branch
parametrix of Paper 3, Theorem 6.6, modulo a smooth kernel. Use a full
short Cauchy parametrix on that domain, with the initial coordinate
retained as a passive variable. The field and normal traces agree modulo
smoothing and the wave residual is smooth, so Lemma 2.6 applies. Carrier
and coordinate cutoffs are chosen to equal one on this entire smaller
domain of dependence. Consequently the complete amplitude on
\(\mathcal R_\Sigma^{\mathrm{opp}}\) vanishes in the initial collar, and
the initialized leading amplitude on
\(\mathcal R_\Sigma^{\mathrm{sel}}\) is nonzero.

The exact spacetime kernel satisfies \(P(\mathcal U_\Sigma J)=0\). Along
either component, its leading Fourier integral symbol therefore obeys
the homogeneous transport equation of the Cauchy FIO calculus. On the
opposite component it has zero initial value and hence vanishes along
each null segment. After lowering the order, the next symbol has the
same homogeneous transport equation, because the earlier coefficients
and the wave residual vanish. Induction proves vanishing at every
homogeneous order. Each segment from the initial hit to a specified
spacetime covector is compact, so finitely many flow and phase charts
carry out this induction through any caustics. On the selected
component, the nonzero initialized leading symbol solves an invertible
scalar transport equation and remains nonzero. We have therefore
obtained a classical elliptic kernel on
\(\mathcal R_\Sigma^{\mathrm{sel}}\), modulo a kernel smooth on the
whole spacetime--initial product.

For the composition with restriction, the restriction kernel is
supported on the graph of the embedding
\(\iota_a:\Sigma_a\hookrightarrow M\). On the intersection of the two
kernel supports in \(\Sigma_a\times M\times\Sigma\), the intermediate
point is \(m=\iota_a(x)\). Projection to the outer variables \((x,y)\)
is a homeomorphism onto the closed preimage of
\(\operatorname{supp}(\mathcal U_\Sigma J)\) under
\((x,y)\mapsto(\iota_a(x),y)\) and is therefore proper. The selected
null branch meets the spacelike section transversely, giving the
homogeneous return graph of Proposition 3.4 and an order-zero field
propagator by Duistermaat's composition theorem
(\hyperref[ref-Duistermaat1972]{Duistermaat 1972}, §1, Theorem 1.1). All
local phase expressions are expressions for this same exact kernel, so
their half-density and phase-transition factors agree on overlaps.
Several rays may connect the same pair of base points; their distinct
cotangent data are retained. A one-ray phase expression represents the
kernel only on its retained conic neighborhood, whereas the global
wavefront containment and the branch elimination above control the rest
of the product. The argument also applies when the two Cauchy
hypersurfaces intersect.

For the inverse, form \(H_a=E_a^\dagger E_a\). Proper graph composition
puts \(H_a\) in \(\Psi^0(\Sigma;\mathcal H)\), and its principal symbol
is the positive squared norm of the elliptic Fourier integral symbol.
Let \(G_a\) be a properly supported complete parametrix of \(H_a\) and
put \(F_a=G_aE_a^\dagger\). Then \(F_aE_a=I\) in the complete quotient.
The class \(\Pi_a=E_aF_a\) is an order-zero pseudodifferential
idempotent on the target, with principal symbol one. Hence
\(Z_a=I-\Pi_a\) is an idempotent of order at most \(-1\). The identity
\(Z_a=Z_a^2\) first lowers its order to at most \(-2\) and, by
repetition, to every negative order. Thus \(Z_a\) has a smooth kernel,
and \(E_aF_a=I\) in the quotient. This proves both-sided invertibility
with proper representatives. The construction uses the actual operator
and its adjoint, so it requires no choice of a global scalar phase or
independent trivialization of a Maslov line.

Finally, the global initial factorization and exact double evolution
give \[
\Lambda_g^+=\mathcal U_\Sigma JR^{-1}J^\dagger\mathcal U_\Sigma^\dagger
\quad\bmod C^\infty(M^2).
\] Taking the two field traces proves the asserted mixed factorization.
The change from the original glued initial representative to this
factorized representative is globally smooth, so Lemma 2.7 justifies
this replacement before taking traces. ∎

\pandocstatementheading{\protect\phantomsection\label{thm:global-carrier-cocycle}Theorem 5.3 (Normalized comparisons between whole Cauchy surfaces).}

The classes \(T_{ab}\) are properly supported elliptic Fourier integral
classes of order zero on the full homogeneous null-flow graphs.
Composing properly supported representatives and taking their complete
classes gives
\begin{equation}\protect\phantomsection\label{eq:global-carrier-cocycle}{
\begin{aligned}
C_{ab}C_b^{-1}C_{bc}&=C_{ac},\\
T_{aa}&=I,\qquad T_{ab}T_{bc}=T_{ac},\\
T_{ab}^{-1}&=T_{ba}=T_{ab}^\dagger .
\end{aligned}
}\end{equation} Conjugation by \(T_{ab}\) identifies the complete
pseudodifferential algebra sheaves on the two ray carriers. It preserves
filtration and the complex-linear internal adjoint of Paper 3. It acts
on the whole sky modules and obeys the same inverse and cocycle laws
there. The comparisons are natural under time-oriented isometries and
restrict to their local carrier counterparts. The two Cauchy
hypersurfaces may intersect.

\emph{Proof.} By Lemma 5.2, the complete inverse of
\(C_b=E_bR^{-1}E_b^\dagger\) is \[
C_b^{-1}=(E_b^\dagger)^{-1}R E_b^{-1}.
\] Inserting this expression between \(C_{ab}\) and \(C_{bc}\) cancels
the inverse factors and proves the first identity. The identities for
\(T\) follow from \(W_b^2=C_b^{-1}\) and \(W_aC_aW_a=I\). Hermiticity
gives \(C_{ab}^\dagger=C_{ba}\) and \(W_a^\dagger=W_a\), hence the
adjoint formula. All compositions are defined with proper
representatives. The proper smooth kernels form a two-sided ideal in
these compositions, so the computations hold in the stated quotient.

The graph composition theorem gives a filtered algebra isomorphism under
conjugation. The physical Hermitian-adjoint identity alone would not
prove preservation of the complex-linear internal adjoint. For that
assertion, fix a ray segment between the two carrier hits. Cover it by
finitely many causally convex globally hyperbolic neighborhoods
contained in Gaussian coordinate charts. Subdivide the segment and
choose its successive carrier disks inside these neighborhoods. In each
neighborhood use moving spacelike disks through the successive hits, and
in the overlaps join the incoming and outgoing disks by the spacelike
isotopies of Paper 3, Lemma 6.13. If the endpoint hits coincide, only a
local interpolation is needed. Transverse intersection and compactness
of this finite segment give smaller ray neighborhoods and positive
boundary margins for all the required disks.

The global kernel restricted to each of these causally convex
neighborhoods has the local canonical class, by Corollary 4.6. Thus the
normalized comparison on each short step is the comparison of Paper 3,
Theorem 6.14. Its conjugation preserves the internal adjoint by the
formally real, internally skew normalized generator of Lemma 6.13. The
mixed-factorization cancellation also holds for these localized disk
carriers, because their return maps are invertible on the retained ray
neighborhood. Consequently the finite product equals the restriction of
the global \(T_{ab}\). It preserves the internal adjoint on that
neighborhood. Such neighborhoods cover the whole ray space, proving the
assertion globally.

Graph Fourier integral operators take the complete Lagrangian module of
a sky to the module of that sky on the other carrier. Their action
contains the full classical amplitude. Actual operator composition
proves semilinearity and all inverse and cocycle identities on these
modules. The local phase transitions, including their native
half-density factors, are those of the actual Fourier integral
distributions.

An isometry carries the scalar canonical class to its counterpart by
Corollary 4.6 and carries the physical half-density traces to the
corresponding traces. It therefore carries \(C_{ab}\). The uniqueness of
the positive-principal complete root carries \(W_a\), and their defining
product carries \(T_{ab}\). Restriction to a retained ray domain
restricts these same formulas. ∎

\pandocstatementheading{\protect\phantomsection\label{def:global-point-evaluation}Definition 5.4 (Point evaluation and moving module).}

For a fixed whole Cauchy carrier \(\Sigma_a\), retain the point slot as
a scalar and put
\begin{equation}\protect\phantomsection\label{eq:global-point-evaluation}{
C_{ap}=\gamma_0^a\Lambda_g^+(\,\cdot\,,p),
\qquad e_a(p)=W_aC_{ap}.
}\end{equation} Let \(L_{a,p}\subset T^*\Sigma_a\setminus0\) be the
conic Lagrangian obtained by returning all chosen-branch null covectors
at \(p\) to \(\Sigma_a\). Let \(\mathscr M_a\) be the sheaf, in the
point variable, of smooth classical Lagrangian distribution families on
these \(L_{a,p}\), valued in \(\mathcal H_a\), with locally uniform
symbol estimates after every finite point derivative. The permitted
orders form the integer lattice of Paper 3: in point-conormal charts the
homogeneous amplitude degrees are \(j-\tfrac32\), \(j\in\mathbb Z\), or
equivalently \(\tau^{j-1/2}\) in its normalized angular charts. The
upper integer order is locally bounded. The actual half-density and
Maslov transition factors are retained. Take the quotient by kernels
smooth jointly in the point and carrier variables. Use the shifted
module filtration of Paper 3, Proposition 6.3 and Definition 6.18.

The point label is retained in this definition. Its microlocal support
is the labelled incidence in Proposition 3.3, or its homogeneous lift.
It is not a single module obtained by identifying all points on a ray.

\pandocstatementheading{\protect\phantomsection\label{thm:global-evaluation-and-point-connection}Theorem 5.5 (Full evaluation and point differentiation).}

The family \(e_a\) is a well-defined global class of distribution-valued
smooth families. It is elliptic and locally cyclic along every sky, with
shifted filtration degree one. For every \(p\in M\),
\begin{equation}\protect\phantomsection\label{eq:global-evaluation-covariance}{
T_{ab}e_b(p)=e_a(p).
}\end{equation} Actual differentiation in the point variable defines a
connection on \(\bigcup_\ell F_\ell\mathscr M_a\). With
\(\nabla_X^{\mathrm{alg}}P=XP\) for point-dependent operator families,
it satisfies
\begin{equation}\protect\phantomsection\label{eq:global-point-connection}{
\begin{aligned}
\nabla_X^{\mathrm{amb}}(fm)&=(Xf)m+f\nabla_X^{\mathrm{amb}}m,\\
\nabla_X^{\mathrm{amb}}(Pm)&=(XP)m+P\nabla_X^{\mathrm{amb}}m,\\
\nabla_X^{\mathrm{amb}}F_\ell\mathscr M_a&\subset F_{\ell+1}\mathscr M_a,\\
[\nabla_X^{\mathrm{amb}},\nabla_Y^{\mathrm{amb}}]
&=\nabla_{[X,Y]}^{\mathrm{amb}}.
\end{aligned}
}\end{equation} The carrier maps intertwine these connections on every
module section and every operator section.

\emph{Proof.} The positive null relation has a nonzero carrier covector
after restriction to \(\Sigma_a\). Therefore fixing the point variable
has no wavefront obstruction. The same absence of covectors purely
conormal to a point slice gives a smooth distribution-valued family. For
a compact set of points, the full phase fiber above it is compact
because \(p:F\to M\) is a sphere bundle and is proper. Its image under
the Cauchy-hit map is therefore compact as well. A finite collection of
the flow and phase neighborhoods used in Lemma 5.2 covers these
directions and their retained compact segments. It supplies smooth
nondegenerate phase charts with locally uniform symbol estimates for the
whole family over that point set.

The mixed factorization remains valid when the second spacetime variable
is retained as a point variable. The inverse cancellation in Theorem 5.3
gives \[
C_{ab}C_b^{-1}C_{bp}=C_{ap}.
\] Multiplication by \(W_a\) proves the full evaluation identity. The
operator \(T_{ab}\) depends on the two fixed carriers and the
background, not on the evaluated point.

If \(p=b\in\Sigma_a\), the point column is
\(C_a(\rho_a(b)^{-1}\delta_b)\) in local half-density coordinates, where
\(\rho_a=(\det h_a)^{1/4}\). Thus \[
e_a(b)=W_a^{-1}\bigl(\rho_a(b)^{-1}\delta_b\bigr).
\] Its physical amplitude is nonzero with principal factor
\((2|\xi|_{h_a})^{-1/2}\rho_a(b)^{-1}\), and with the Fourier
normalization of Paper 3 the additional constant is \((2\pi)^{-3/2}\).
This has shifted degree one. For a point away from \(\Sigma_a\), use a
small spacelike disk through it and the localized carrier comparison of
Theorem 5.3. The preceding calculation and invertibility of that
comparison establish ellipticity and local cyclicity in every sky
direction. This is the all-order module calculation of Paper 3,
Proposition 6.16, transported by the actual comparison.

For the connection, differentiate an actual local representative \[
m(p,x)=\int e^{i\phi(p,x,\vartheta)}
a(p,x,\vartheta)\,\mathrm d\vartheta\,|\mathrm dx|^{1/2}.
\] The differentiated amplitude is \(Xa+i(X\phi)a\). The phase is
homogeneous of degree one, so this raises the order by at most one.
Differentiating a jointly smooth remainder keeps it jointly smooth. The
operation is therefore independent of representatives and of phase
coordinates. The scalar and algebra Leibniz rules, and the commutator
identity, hold for actual distributions before passage to the quotient.
They give the asserted connection laws.

Finally \(T_{ab}\) is point-independent. Differentiation commutes with
its action on every family, using properly supported representatives on
each retained carrier chart. Thus the carrier operator intertwines both
connections. The point derivative raises filtration order; covariance
across carriers comes from the mixed kernel. ∎

\pandocstatementheading{\protect\phantomsection\label{rem:scalar-completion-scope}Remark 5.6 (Scope of the wave completion).}

The wave enrichment compares whole Cauchy carriers and point-labelled
modules over a recognized metric. Its scalar operators cannot
distinguish the two central spin lifts. Sections 6--7 therefore retain
the principal spin map as independent geometric data in a full
comparison.

\protect\phantomsection\label{sec:global-independent-geometric-admission}

\section{6. Independent geometric and scalar
admission}\label{independent-geometric-and-scalar-admission}

We first describe the geometric base without choosing a global Gaussian
clock or a maximal hypersurface. We use the full finite Cartan equations
obtained in Paper 3, Theorem 2.9
(\hyperref[ref-IsthmusSmooth2026]{Isthmus 2026c}), and formulate them
directly on the point manifold. This removes the initialized collar from
the global definition while retaining its actual soldering, connection,
curvature and principal spin data. The ordinary-pair construction and
its local coverage theorem are not inputs to the recognition argument
below.

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:global-cartan-base}
\paperdisplaysection{6.1. The unmarked Cartan
base}\label{the-unmarked-cartan-base}
\pandocstatementheading{\protect\phantomsection\label{def:global-cartan-base}Definition 6.1 (Global vacuum Cartan data).}

Let \(M\) be a connected oriented smooth four-manifold. The data consist
of an oriented and time-oriented real rank-four bundle
\((\mathbb E,\eta)\) of Lorentzian signature \((+---)\), an actual
principal \(\operatorname{Spin}^+(1,3)\) lift \(\mathcal P\) of its
oriented and time-oriented orthonormal frame bundle, and the following
smooth fields:

\begin{enumerate}
\tightlist
\item
  An orientation-preserving bundle isomorphism
  \(\theta:TM\to\mathbb E\).
\item
  A real \(\eta\)-metric connection \(D\) on \(\mathbb E\), with its
  induced connection on the specified spin lift.
\item
  A real algebraic Weyl tensor \(C\) on \(\mathbb E\).
\item
  A positive point density \(\mu\).
\end{enumerate}

As in Paper 3, put \[
\eta\bigl(\mathcal C(u,v)z,w\bigr)=C(u,v,z,w).
\] The finite differential and normalization tests are
\begin{equation}\protect\phantomsection\label{eq:global-cartan-admission}{
\begin{aligned}
D_X\theta(Y)-D_Y\theta(X)-\theta([X,Y])&=0,\\
\Omega_D(X,Y)&=\mathcal C(\theta X,\theta Y),\\
\mu&=\mu_\theta,
\end{aligned}
}\end{equation} where \(\mu_\theta\) is the pullback by \(\theta\) of
the positive Lorentzian volume density of \(\eta\). Causality is defined
directly by the inverse image under \(\theta\) of the future cone of
\(\eta\). Require this cone field to be strongly causal and to have
compact causal diamonds. These are the global hyperbolicity tests for
the supplied causal cone.

Every field in this definition is supplied on all of \(M\). The
algebraic Weyl condition includes the curvature symmetries, the first
algebraic Bianchi identity and vanishing Ricci contraction. It imposes
no vanishing condition on either Weyl chirality. The definition contains
no ordinary pair, extension operator, prior spacetime development, or
existential assertion that these fields arise from a constructor.

\pandocstatementheading{\protect\phantomsection\label{prop:global-cartan-recognition}Proposition 6.2 (Global Cartan recognition).}

On the given point manifold, the soldering and Lorentz form determine
the physical metric; the bundle connection induces a tangent connection
by the same identification. Explicitly,
\begin{equation}\protect\phantomsection\label{eq:global-cartan-readout}{
g(X,Y)=\eta(\theta X,\theta Y),
\qquad
\nabla_XY=\theta^{-1}D_X(\theta Y).
}\end{equation} This is a smooth, oriented and time-oriented globally
hyperbolic Ricci-flat metric at its specified scale. The connection
\(\nabla\) is its Levi--Civita connection, the supplied \(C\) is its
actual Weyl curvature, and \(\mathcal P\) becomes an actual spin
structure for \(g\) by the frame map induced by \(\theta^{-1}\). Its two
chiral curvature blocks are the two blocks of the actual Weyl tensor.

Conversely, every spacetime in the stated gravitational scope gives such
data by taking \(\mathbb E=TM\), \(\theta=I\), \(D=\nabla^g\),
\(C=\operatorname{Weyl}(g)\), and its actual spin bundle and volume
density. These constructions are inverse up to the explicit soldering
identification. A specified orientation- and time-orientation-preserving
spin isometry determines its unique Cartan comparison, and these
comparisons preserve identities, inverses and composition.

\emph{Proof.} The invertible soldering makes the displayed \(g\) a
smooth nondegenerate metric of the required signature. Its time
orientation is exactly the supplied cone. Metric compatibility of \(D\)
gives \(\nabla g=0\). Its torsion is \[
T^\nabla(X,Y)
=\theta^{-1}\bigl(D_X\theta(Y)-D_Y\theta(X)-\theta([X,Y])\bigr)=0.
\] Thus \(\nabla\) is the Levi--Civita connection. Conjugating its
curvature by \(\theta\) gives \[
\theta\bigl(R^\nabla(X,Y)Z\bigr)
=\Omega_D(X,Y)\theta Z
=\mathcal C(\theta X,\theta Y)\theta Z.
\] The algebraic Weyl trace condition therefore gives
\(\operatorname{Ric}(g)=0\), and \(C\) is precisely the Weyl curvature
under the soldering. The differential Bianchi identity follows from the
Levi--Civita connection and need not be supplied as additional freely
prescribed curvature data. The density equality gives the actual
physical volume. The causal curves and diamonds defined by \(\theta\)
are those of \(g\), so the global causal tests give global
hyperbolicity.

An oriented \(\eta\)-orthonormal frame of \(\mathbb E\) becomes an
oriented \(g\)-orthonormal frame of \(TM\) by composition with
\(\theta^{-1}\). Composing the supplied principal spin projection with
this frame isomorphism gives the recognized actual spin structure. This
operation is an isomorphism of the given bundles and retains their
central action. On the complexified two-form bundle, the Hodge operator
has eigenvalues \(\pm i\); the Weyl endomorphism preserves the two
eigensubbundles. The two restrictions of the supplied real \(C\) are
consequently the actual, Lorentz-related chiral Weyl fields.

For the converse, the torsion and curvature equations are the standard
identities of \(\nabla^g\), and the remaining tests are its given
metric, spin and causality conditions. Starting instead with supplied
Cartan data, the canonical data of the recognized metric are identified
with them by \(\theta\), with the corresponding actual principal spin
map. The connection identity follows from the definition of \(\nabla\),
and the curvature identity was just proved.

For an isometry \(f:(M_0,g_0)\to(M_1,g_1)\), the only possible
soldering-compatible Lorentz map is
\begin{equation}\protect\phantomsection\label{eq:global-cartan-comparison-map}{
L=\theta_1\circ\mathrm df\circ\theta_0^{-1}.
}\end{equation} It preserves \(\eta\). The isometry preserves the
Levi--Civita connection and curvature, so \(L\) intertwines the supplied
\(D\) and \(C\). The specified actual spin lift is transported through
the same two frame identifications. Conversely a Lorentz bundle
comparison with this soldering identity preserves \(g\). All formulas
are functorial under composition. ∎

The use of the full Cartan identities in Definition 6.1 is equivalent to
the geometric part of the initialized collar after its subsidiary
argument. It does not require that one initialized collar cover \(M\).
In local Gaussian coordinates for the recognized metric, parallel
transport of a spatial frame recovers the temporal equations of Paper 3,
Definition 2.7. The extra choice of a maximal initial disk belongs to an
ordinary-pair presentation, not to the global Cartan base.

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:global-independent-incidence}
\paperdisplaysection{6.2. Independent full
incidence}\label{independent-full-incidence}
\pandocstatementheading{\protect\phantomsection\label{def:global-independent-incidence}Definition 6.3 (Global incidence admission).}

Over the data of Definition 6.1, supply a cooriented contact
five-manifold \((Z,\mathcal H)\) and smooth maps
\begin{equation}\protect\phantomsection\label{eq:global-admitted-double-fibration}{
M\xleftarrow{\ p\ }F\xrightarrow{\ q\ }Z.
}\end{equation} Require \(p\) to be a proper surjective submersion with
connected fibers diffeomorphic to \(S^2\), and \(q\) to be a surjective
submersion with connected one-dimensional fibers. For every \(x\in M\),
the map \(q|_{p^{-1}(x)}\) is an embedded Legendrian sphere.

For a positive local contact form \(\alpha\) on \(Z\), the covector
\(\ell_u\in T^*_{p(u)}M\) is determined by
\begin{equation}\protect\phantomsection\label{eq:global-admitted-contact-normal}{
q^*\alpha=\ell\circ\mathrm dp.
}\end{equation} Require \(\ell\) to be nonzero and to be a past null
covector of the cone and quadratic form supplied by \(\theta\).
Equivalently, \(\ell\circ\theta^{-1}\) is past null for \(\eta\). A
change of positive contact form multiplies \(\ell\) by a positive
function pulled back from \(Z\).

The maps and tests are imposed on the entire supplied manifolds. In
particular, \(F\) contains every supplied point fiber, and a fiber of
\(q\) is a connected fiber of the global map, not a selected subinterval
with a deleted endpoint in \(F\). No prior identification with the ray
space of the recognized metric is included in the definition.

\pandocstatementheading{\protect\phantomsection\label{thm:global-incidence-recognition}Theorem 6.4 (Recognition of the complete ray incidence).}

The data of Definition 6.3 admit a canonical diffeomorphism over \(M\)
\begin{equation}\protect\phantomsection\label{eq:global-incidence-recognition-map}{
\iota:F\longrightarrow\mathbb P_+\mathcal N^*_{\mathrm{past}}M,
\qquad
u\longmapsto(p(u),[\ell_u]_+).
}\end{equation} Under this map, \(\ker\mathrm dq\) is the null-geodesic
line distribution. Each entire fiber of \(q\) is one maximal connected
null leaf. Consequently \(Z\) is canonically contact diffeomorphic to
the full ray space \(\mathcal N(M)\) of §3, and all point-labelled skies
agree with their geometric counterparts.

Every whole Cauchy hypersurface of the recognized metric therefore gives
the realized affine domain \(D_{M,\Sigma}\) and the exact transition
laws of Proposition 3.4 for the supplied incidence. No further ray
cover, identification of distinct rays, or choice of incomplete leaf
interval survives the admission tests. Conversely, the complete
incidence constructed in §3 satisfies Definition 6.3.

\emph{Proof.} Let \(\lambda=q^*\alpha\). Because \(q\) is a submersion
and \(\alpha\) is nowhere zero, \(\lambda\) is nonzero. The Legendrian
hypothesis makes \(\lambda\) vanish on \(\ker\mathrm dp\), so the
displayed semibasic covector exists uniquely and depends smoothly on
\(u\). Rescaling \(\alpha\) changes only its positive scale; hence
\(\iota\) is globally defined.

The contact condition implies \[
\operatorname{rad}\bigl(\mathrm d\lambda|_{\ker\lambda}\bigr)
=\ker\mathrm dq.
\] Indeed, \(\mathrm dq\) maps \(\ker\lambda\) onto \(\mathcal H\) and
\(\mathrm d\alpha\) is symplectic on that contact plane. Consider a
vector \(v\in\ker\mathrm dp\) whose derivative under the projective
covector map is zero. In a local scale this means \(v(\ell)=c\ell\) for
a scalar \(c\). For \(w\in\ker\lambda\), \[
\mathrm d\lambda(v,w)=v(\ell)(\mathrm dp(w))=c\lambda(w)=0.
\] It follows that \(v\in\ker\mathrm dq\). The vertical sky map is an
immersion, so \(v=0\). Thus \(\iota\) is an immersion on each point
fiber. Its image lies in the past projective null sphere of \(g\), which
is a two-sphere. The fiber map is a local diffeomorphism between
two-dimensional manifolds. Compactness of the fiber makes its image
closed, while the local diffeomorphism makes it open. The target is
connected, so the image is the entire sphere. The resulting covering has
one sheet because its source is connected and its target is simply
connected. Each point-fiber map is therefore a diffeomorphism. Since the
map covers the identity and has an invertible vertical derivative, it is
a local diffeomorphism on \(F\); fiberwise bijectivity then makes it a
global diffeomorphism.

To identify the line distribution, let \(\vartheta=\xi_a\,\mathrm dx^a\)
be the Liouville form on \(T^*M\setminus0\), and let \[
G(x,\xi)=\frac12g_x^{-1}(\xi,\xi),
\qquad
\iota_{X_G}\mathrm d\vartheta=-\mathrm dG.
\] On the nonzero null cone, the symplectic orthogonal of the common
kernel of \(\mathrm dG\) and \(\vartheta\) is spanned by \(X_G\) and the
radial Euler field. Both belong to that common kernel there: homogeneity
gives \(\vartheta(X_G)=2G\) and \(\mathrm dG(E)=2G\). Projectivization
removes the Euler direction. The remaining characteristic line is the
projectivized null Hamiltonian line. The covector map preserves the
tautological hyperplane, so the radical identity above identifies it
with \(\ker\mathrm dq\).

Let \(L\) be the maximal connected null leaf through \(u\). Its tangent
lies in \(\ker\mathrm dq\), so \(q\) is locally constant along it and
therefore constant on the whole connected leaf. Thus
\(L\subset q^{-1}(q(u))\). In the other direction, the connected fiber
\(q^{-1}(q(u))\) is a one-dimensional integral submanifold of the same
line distribution. Every point of that fiber lies on the maximal leaf
through \(u\). Hence the fiber equals \(L\). This argument uses the
global map \(q\); a hypothetical boundary separating two fibers on one
maximal leaf would contradict constancy of \(q\) on that leaf.

Theorem 3.2 identifies the smooth quotient by these full leaves with
\(\mathcal N(M)\). Both quotient maps are surjective submersions and
open maps. Their common fibers give a bijection between the two
quotients; local sections of the submersions make that bijection and its
inverse smooth. The contact hyperplanes agree because their pullbacks
agree with the tautological hyperplane on \(F\). This proves the contact
assertion and the equality of point-labelled skies. Transporting the
geodesic flow coordinates of Theorem 3.2 now gives the actual maximal
affine intervals and their transition laws, without any completeness
assertion.

For the converse, §3 gives the sphere bundle \(p\), the open submersion
\(q\) with connected interval fibers, and embedded Legendrian skies. Its
contact-normal formula supplies the required past null covectors and the
coorientation. All admission conditions are therefore satisfied. ∎

The global fiber hypotheses have separate roles. Compactness and
connectedness of the point sphere give every null direction exactly
once. Connectedness of the ray fibers prevents a quotient from
identifying disconnected null leaves. Surjectivity excludes unused
additional rays. These conditions do not follow merely from checking the
contact-normal equation in isolated flow boxes.

\protect\phantomsection\label{sec:global-finite-rank-normalization}

\subsection{6.3. Finite-rank normalization on the whole
incidence}\label{finite-rank-normalization-on-the-whole-incidence}

The Cartan fields and actual spin bundle define the canonical tractor,
local-twistor, infinity, optical-plane and screen models by the explicit
formulas of Paper 3, Propositions 7.4--7.5. Those formulas are tensorial
under actual spin changes and hence define global bundles and
connections. The following lemma gives an independent global test for
supplied copies. Initial comparison data are retained on a whole Cauchy
ray section, which can be noncompact. A smooth spacelike Cauchy
hypersurface exists for the recognized globally hyperbolic metric by
Bernal--Sánchez, Theorem 1.1 (\hyperref[ref-BernalSanchez2005]{Bernal
and Sánchez 2005}); choosing one here does not impose a global Gaussian
or maximal slicing.

The future affine generator \(K\) below uses the normalization of §3.
For its Cauchy-normalized contact form, the contact-normal covector is
\(\ell=-g(\mathrm dp(K),\cdot)\). The optical generator in Paper 3,
Proposition 7.4, has base projection \(g^{-1}\ell\) and is therefore
\(-K\) in this contact frame. For a contact form multiplied by a
positive ray function \(c\), that generator is \(-cK\). The
value-and-slope states and companion affine parameters are converted by
this equality. In particular the physical selected value remains one,
while its companion parameter has derivative \(-c^{-1}\) with respect to
the future affine parameter. These generator conventions are not
identified without that conversion.

\pandocstatementheading{\protect\phantomsection\label{lem:global-initialized-finite-rank-normalization}Lemma 6.5 (Global initialized connection test).}

Let \(\Sigma\) be a whole Cauchy hypersurface and let
\(F_\Sigma=p^{-1}(\Sigma)\). Let \(K\) be the future affine null
generator normalized at \(\Sigma\) as in Theorem 3.2. Supply finite-rank
bundles \(V^{\mathrm{can}},V^{\mathrm{s}}\) over \(F\) with smooth
connections \(D^{\mathrm{can}},D^{\mathrm{s}}\), and an actual bundle
isomorphism \(J_0\) over all of \(F_\Sigma\). There is a unique smooth
invertible field \(J\) on all of \(F\) satisfying
\begin{equation}\protect\phantomsection\label{eq:global-initialized-finite-rank-transport}{
\nabla^{\operatorname{Hom}}_KJ
=D^{\mathrm{s}}_KJ-JD^{\mathrm{can}}_K=0,
\qquad J|_{F_\Sigma}=J_0.
}\end{equation} It intertwines the full connections if and only if both
of the following tests hold:

\begin{enumerate}
\item
  The pullback connections on \(F_\Sigma\) agree under \(J_0\) in every
  tangent direction of \(F_\Sigma\), including its vertical sphere
  directions.
\item
  The computed \(J\) satisfies, at every point of \(F\) and for every
  tangent vector \(W\) there (the component along \(K\) drops out by
  antisymmetry),
  \begin{equation}\protect\phantomsection\label{eq:global-finite-rank-curvature-test}{
  R^{\mathrm{s}}(K,W)J=JR^{\mathrm{can}}(K,W).
  }\end{equation}
\end{enumerate}

If both bundles and connections are pullbacks by \(p\) of point bundles
and point connections, the resulting full intertwiner descends to a
unique bundle isomorphism over \(M\). Parallel tensor identities and
selected initialized optical, tractor and Jacobi states are preserved
when their complete initial identities and corresponding actual
differential equations are included. The construction preserves inverses
and compositions with compatible initial data.

\emph{Proof.} In the global flow coordinates of Theorem 3.2,
\(K=\partial_s\) and each fiber interval contains \(s=0\). Along every
finite segment from \(0\) to \(s\), solve the two ordinary
parallel-transport equations. If their transport maps are denoted by
\(P^{\mathrm{s}}_{s,0}\) and \(P^{\mathrm{can}}_{s,0}\), then
\begin{equation}\protect\phantomsection\label{eq:global-finite-rank-transport-formula}{
J(z,s)=P^{\mathrm{s}}_{s,0}J_0(z)
\bigl(P^{\mathrm{can}}_{s,0}\bigr)^{-1}.
}\end{equation} Each segment is compact and lies inside its actual open
flow domain. Smooth linear ordinary differential equations have an
invertible solution along it. Local smooth dependence on \((z,s)\) makes
the displayed field smooth everywhere on \(D_{M,\Sigma}\), hence on
\(F\). No estimate uniform over all rays or at an omitted affine
endpoint is required. Uniqueness along each ray gives global uniqueness.

Choose a local frame of transverse vector fields transported from
\(F_\Sigma\), so that \([K,W]=0\). For the transverse connection defect
\[
E(W)=\nabla_W^{\operatorname{Hom}}J
=D_W^{\mathrm{s}}J-JD_W^{\mathrm{can}},
\] the curvature commutator gives
\begin{equation}\protect\phantomsection\label{eq:global-finite-rank-defect}{
\nabla_K^{\operatorname{Hom}}E(W)
=R^{\mathrm{s}}(K,W)J-JR^{\mathrm{can}}(K,W).
}\end{equation} The initial tangential test makes \(E(W)\) zero at
\(s=0\), and the mixed-curvature test makes its derivative zero.
Uniqueness of the homogeneous finite ODE makes it zero along every ray
segment. The transported transverse fields and \(K\) span \(TF\), so
\(J\) intertwines the full connections. For a nontransported frame the
commutator contains its bracket term; expressing it in the transported
frame gives the same assertion. Conversely, full intertwining restricts
to the initial test and commutes with curvature, proving necessity.

Suppose now that the connections are pulled back from \(M\). In a
point-bundle trivialization, their covariant derivatives along a vector
vertical for \(p\) are ordinary vertical derivatives. The full
intertwining identity therefore makes the matrix of \(J\) constant along
each connected fiber \(p^{-1}(x)\). It determines a single point-bundle
map \(j_x\). Local sections of \(p\) show that \(j\) is smooth, and the
full intertwining identity descends to the point connections. A second
descended map would have the same pullback and hence would be equal.
Invertibility follows from that of \(J\).

An identity between parallel tensors propagates along \(K\) from its
given initial identity. The selected nonparallel states are tested by
their actual initialized systems. For example, the tractor positions
obey \(D_KX=V\), \(D_KV=0\) and \(D_KI=0\), and the screen Jacobi pair
obeys \(D_KY=Q\), \(D_KQ=-\mathcal RY\). Equality of the compared tidal
endomorphisms makes the corresponding differences a homogeneous linear
system with zero initial value. Thus these states agree as well. Tensor
products, contractions and the stipulated real structures commute with
the parallel comparisons.

The inverse of \(J\) solves the reverse comparison equation with initial
value \(J_0^{-1}\). The product of two compatible comparisons solves the
composite equation with the composite initial value. Their equality to
the respective initialized solutions follows from the same uniqueness.
Principal spin comparisons can be treated by actual principal parallel
transport with a specified initial principal spin map. Their central
sign is fixed by that initial map and is never quotiented. ∎

\pandocstatementheading{\protect\phantomsection\label{def:global-normalized-finite-rank-data}Definition 6.6 (Normalized global finite-rank data).}

A supplied realization of one of the canonical finite-rank diagrams
consists of its actual bundles, connections, selected tensors and
states, together with its normalization on the whole \(F_\Sigma\) and
the tests of Lemma 6.5. The prescribed canonical model is built from
\(\theta,D,C\) and the actual spin bundle. For point-bundle copies the
initial normalization is a point-bundle normalization over \(\Sigma\),
pulled back to \(F_\Sigma\). The initial connection test is nevertheless
imposed on every tangent direction of \(F_\Sigma\).

The selected positions, infinity forms, optical roots and screen states
obey their complete canonical tensor identities and the initialized
equations of Paper 3, Propositions 7.4--7.5. In particular, equality of
the screen tidal endomorphisms is part of the state comparison test. A
normalization described on several initial charts includes its actual
transition compatibility on all overlaps. Only the named canonical
models and their tested copies are retained; an additional unnormalized
local system is not a source datum of this definition.

By Lemma 6.5, these tests determine a global normalization. Choosing
another Cauchy section and restricting that normalization to it gives
the same global map on re-evolution, by uniqueness. Conversely the
canonical models satisfy the tests with identity normalization. This
condition controls global holonomy through the entire initial section.
Requiring a connection equation locally and fixing a comparison at only
one point would not provide the same conclusion.

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:global-independent-scalar-admission}
\paperdisplaysection{6.4. Independent scalar wave data and
recovery}\label{independent-scalar-wave-data-and-recovery}
\pandocstatementheading{\protect\phantomsection\label{def:global-independent-scalar-wave}Definition 6.7 (Independent global scalar wave class).}

Over Definitions 6.1 and 6.3, supply a scalar class \[
[\Lambda]\in\mathcal D'(M\times M)/C^\infty(M\times M)
\] satisfying the global tests
\begin{equation}\protect\phantomsection\label{eq:global-independent-scalar-tests}{\begin{gathered}
\Box_{g,p}\Lambda,\ \Box_{g,q}\Lambda\in C^\infty(M^2), \\
\Lambda-\Lambda^T+iE_g\in C^\infty(M^2), \\
\operatorname{WF}'(\Lambda)\subset\mathcal C_g^+.
\end{gathered}}\end{equation} Here \(g=\eta(\theta,\theta)\) is the algebraic readout
of the supplied fields, \(E_g\) is the retarded-minus-advanced operator
of its scalar wave operator with its supplied physical density, and the
null relation is computed on the full incidence recognized in Theorem
6.4. The selected covectors are past directed, as in §4.

Equivalently, one may impose the two smooth wave residuals and the
canonical four-trace class of Definition 4.1 on one whole Cauchy
hypersurface. Theorem 4.5 proves equivalence of these two admission
descriptions. The second description includes global off-diagonal
smoothness on the entire Cauchy product; checking only diagonal germs is
not the same test.

In a whole Cauchy half-density presentation, the supplied inverse,
positive-principal root, mixed comparison, evaluation and
point-connection fields are tested by the complete formulas of
Definitions 5.1 and 5.4 and Theorem 5.5. In particular, the root obeys
its complete square-root equation and positive principal normalization,
\(T_{ab}=W_aC_{ab}W_b\), \(e_a(p)=W_aC_{ap}\), and the point connection
acts by actual point differentiation on every complete coefficient
family. Alternative stored algebra and module presentations require the
invertible normalizations and overlap equations of the full source
definition below.

These are sheaves of complete classes. On a noncompact ray carrier, the
upper integer order is required to be locally bounded on the retained
charts; no single upper order over the whole ray space is imposed. The
integer module lattice and actual density and phase-transition factors
are those of Definition 5.4.

\pandocstatementheading{\protect\phantomsection\label{thm:global-geometric-scalar-recovery}Theorem 6.8 (Geometric and scalar construction and recovery).}

Every smooth globally hyperbolic oriented and time-oriented Ricci-flat
four-manifold with actual spin has the independently admitted geometric,
finite-rank and scalar data of Definitions 6.1, 6.3, 6.6 and 6.7.
Conversely, such supplied data recover that enrichment of their
recognized spacetime, in their supplied normalizations.

The geometric and scalar identifications preserve the actual point
domain, full ray incidence, physical density, both Weyl chiralities,
realized affine domains, specified spin structure, normalized
finite-rank data, complete scalar classes, carrier maps, evaluations and
all point directions of the connections. The constructions and
identifications commute with physical spin isometries. On a causally
convex globally hyperbolic open subspacetime, restrict the point and
spin fields, the realized ray intervals, the normalized finite-rank
identifications and the scalar kernel class. Sections 8--9 construct the
corresponding relative carrier and whole-module comparisons.

\emph{Proof.} Starting with a spacetime, Proposition 6.2 supplies its
Cartan data. Section 3 supplies the incidence admitted by Theorem 6.4
and retains the actual affine intervals. The finite-rank formulas of
Paper 3, Propositions 7.4--7.5, are global tensorial constructions from
these fields and the actual spin structure. Their canonical copies with
identity initial normalization satisfy Lemma 6.5. Theorem 4.4 constructs
an actual representative of the independently tested scalar class. The
complete inverse and positive-root recursions, followed by Theorems 5.3
and 5.5, give all the tested carrier and point fields.

Now start with the supplied data. Proposition 6.2 identifies their
Cartan fields with the actual metric, connection and Weyl tensor of
their readout, retaining the actual spin lift. Theorem 6.4 identifies
their entire incidence with the full geometric incidence, rather than
merely with local plaques. Lemma 6.5 identifies each normalized
finite-rank copy with its canonical model on all of \(F\), and descends
the point models to \(M\). Its initialized tensor and state equations
identify the selected finite-rank records.

Theorem 4.4 identifies the supplied scalar class with \([\Lambda_g^+]\).
Its mixed and point traces therefore agree with the canonical ones. The
complete inverse and positive-principal square root are unique in their
specified calculus, so their tested identities identify the supplied
\(C_a^{-1}\) and \(W_a\). The defining products then identify every
\(T_{ab}\) and \(e_a\). Equality of the point derivative on every
coefficient family identifies both point connections. These
identifications hold in the quotient by smooth kernels.

The construction followed by recognition is the identity on a spacetime
and its actual spin structure. Recognition followed by construction has
the explicit soldering, incidence, initialized finite-rank and complete
scalar identifications just proved. Their naturality follows from the
actual tensor and covector maps, uniqueness of initialized ordinary
differential equations, and Corollary 4.6. The carrier and point
comparisons are those of Theorems 5.3 and 5.5. On a causally convex
subspacetime the geometric ray interval is restricted, the Green
operators and scalar class restrict as in Corollary 4.6, and the already
constructed finite-rank normalizations restrict as actual bundle maps.
Reinitializing those restricted maps on a Cauchy section of the
subspacetime returns them by Lemma 6.5. ∎

\protect\phantomsection\label{sec:global-normalized-full-sources}

\section{7. Independently normalized full sources and their
comparisons}\label{independently-normalized-full-sources-and-their-comparisons}

Starting with the spacetime, principal spin structure and full null
incidence recovered in §6, we now impose tests on the wave packet and
its stored presentations. The normalization records in this definition
are part of the supplied data, as in Paper 3, Definitions 6.23 and 7.7
(\hyperref[ref-IsthmusSmooth2026]{Isthmus 2026c}).

Fix one whole spacelike Cauchy hypersurface \(\Sigma\) of the
reconstructed metric and identify its nonzero cotangent bundle with the
homogeneous ray carrier. It serves as a presentation carrier. Sections
4--5 identify the resulting constructions for every other whole Cauchy
carrier. Write \(\mathcal A_\Sigma\) for the sheaf of integer-order
complete half-density operators and \(\mathcal M_\Sigma\) for the sheaf
of smooth point families of §5. The latter is microlocal on the full
point-labelled incidence. Upper orders of general sheaf sections are
locally bounded; no one upper order is required on a noncompact ray
space. Every equality below is an equality of complete classes, with the
point-family quotient taken by kernels jointly smooth in the carrier and
point variables.

\protect\phantomsection\label{sec:global-wave-admission-records}

\subsection{7.1. Global wave admission and stored
records}\label{global-wave-admission-and-stored-records}

The smooth packet uses the first two root structures below. The third is
retained only in the separately admitted analytic comparison of §16.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Root datum
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Type and defining comparison
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Physical Cauchy normalizer & The complete operator
\(W_\Sigma\in\Psi^{1/2}(\Sigma;\mathcal H_\Sigma)\) satisfies
\(W_\Sigma^2=C_\Sigma^{-1}\) with positive physical principal symbol, as
in Definition 5.1. It is reconstructed on each carrier. \\
Native density root & The carrier and conormal half-density lines retain
their actual density-line squares. Their comparison uses the actual
coordinate pushforward and the initialized leading symbol of the graph
operator, including its phase-transition factors. \\
Calibrated analytic root & The analytic line \(R_X\) retains its
supplied square, relative quadratic base factor and factor frame. Its
comparison with the native wave data is the additional calibrated
interface of §16.1. \\
\end{longtable}
}

For the carrier line, the native square is
\(\mathcal H_\Sigma^{\otimes2}\simeq\lvert\Lambda^3T^*\Sigma\rvert\).
Under a coordinate change \(y=b(x)\), half-density pushforward uses the
positive Jacobian factor \(\lvert\det D b^{-1}(y)\rvert^{1/2}\). The
conormal square and radial normalization are those of Paper 3,
Proposition 6.3. On a graph, the corresponding leading half-density
symbol is initialized by the identity short-carrier transport; its
continuation and composition are those of the actual mixed-kernel
operators. Preservation of the native root means compatibility with
these square maps, branches and phase-transition factors in the supplied
model normalizations. Paper 3, Definition 7.7 and the proof of Theorem
7.11, specify this convention. The physical normalizer on the new
carrier is computed from its own Cauchy kernel; conjugation of
\(W_\Sigma\) by the comparison need not give that normalizer.

Central specialization has a separate meaning. In a normalized local
parameter chart, it restricts the complete symbol or amplitude
coefficients, and their phase family, to a chosen parameter value. The
kernel of this restriction is the ideal of smooth parameter functions
vanishing there times the family algebra or module; the module assertion
is Paper 3, Proposition 6.3, and the algebra assertion follows
coefficientwise from the same argument. The required comparison test is
that restriction before or after the supplied comparison gives the same
fixed-parameter map under the supplied parameter identification, which
is the identity for maps over a fixed base. These are maps in the joint
smoothing quotient. They introduce no connection in external parameter
directions; the point connections are still tested on every section of
the full point family.

\pandocstatementheading{\protect\phantomsection\label{def:global-independent-normalized-wave-packet}Definition 7.1 (Independent global normalized wave packet).}

\emph{Native fields.} The packet includes the geometric, normalized
finite-rank and scalar data of Definitions 6.1, 6.3, 6.6 and 6.7. In
particular the scalar kernel is tested on all of \(M^2\), and its
complete inverse, positive root, mixed carrier maps, evaluation and
point connections obey the global formulas. Retain the native
half-density roots, full homogeneous ray maps and central-specialization
maps of Paper 3, Propositions 6.2--6.3 and Definition 7.7, with the
scalar enrichment tests of Definition 6.23. These fields form the native
packet in the fixed Cauchy presentation; the following records allow
independently supplied stored presentations of that packet.

\emph{Local presentations and descent.} Choose an open conic cover
\(\{\Omega_i\}\) of \(T^*\Sigma\setminus0\). On it supply algebras
\(\mathcal A_i\), complete modules \(\mathcal M_i\), algebra transitions
\(\varphi_{ij}\), normalized associators
\(C_{ijk}\in1+F_{-1}\mathcal A_i\) with \(C_{ijk}^*C_{ijk}=1\), and
semilinear transitions \(\tau_{ij}\). All transitions are invertible.
Their domains include the full point-labelled incidence above
\(\Omega_i\), rather than a separately chosen small point core. Require
the stored descent equations
\begin{equation}\protect\phantomsection\label{eq:global-stored-source-descent}{
\begin{aligned}
\varphi_{ij}\varphi_{jk}
 &=\operatorname{Ad}(C_{ijk})\varphi_{ik},\\
C_{ijk}C_{ikl}
 &=\varphi_{ij}(C_{jkl})C_{ijl},\\
\tau_{ij}\tau_{jk}&=C_{ijk}\tau_{ik}.
\end{aligned}
}\end{equation} \emph{Normalization tests.} Supply invertible maps
\begin{equation}\protect\phantomsection\label{eq:global-stored-normalization-vertices}{
n_i:\mathcal A_i\longrightarrow\mathcal A_\Sigma|_{\Omega_i},
\qquad
v_i:\mathcal M_i\longrightarrow\mathcal M_\Sigma|_{\Omega_i}.
}\end{equation} Here \(F_m\) denotes the filtration by order at most
\(m\). The algebra maps are unital and complex-linear, and \(v_i\) is
semilinear over \(n_i\). Test the maps and their inverses on the
complete products, filtrations, internal adjoints, module actions, full
homogeneous characteristic maps, native roots and central
specializations. In these normalizations the supplied evaluation is the
entire family \(e_\Sigma\) and the supplied connections act as actual
point differentiation on every algebra and module section. In a
point-dependent change of coordinates \(m\mapsto Fm\), write the old and
new connection operators as \(X+A_X\) and \(X+A'_X\), respectively.
Intertwining them gives \[
A'_X=F A_XF^{-1}-(XF)F^{-1}.
\] The normalization records include overlap units
\(u_{ij}\in1+F_{-1}\mathcal A_\Sigma\), with \(u_{ij}^*u_{ij}=1\),
satisfying
\begin{equation}\protect\phantomsection\label{eq:global-stored-normalization-edges}{
n_i\varphi_{ij}=\operatorname{Ad}(u_{ij})n_j,
\qquad
v_i\tau_{ij}=u_{ij}v_j.
}\end{equation} The units \(u_{ij}\) are sections of the fixed-carrier
algebra and are therefore basic in the point variable. Require the
normalized algebra edge comparisons to commute with the algebra point
connection on every smooth family of coefficients. These algebra
families are defined on the point manifold times the carrier chart; they
are not tested only after restriction to one sky. The displayed
change-of-coordinates law applies on overlaps.

\emph{Compatibility on overlaps.} Put \(h_{ij}=n_i^{-1}(u_{ij})\). The
corrected transitions are
\begin{equation}\protect\phantomsection\label{eq:global-corrected-stored-transitions}{
\begin{aligned}
\bar\varphi_{ij}
 &=\operatorname{Ad}(h_{ij}^{-1})\varphi_{ij}
 =n_i^{-1}n_j,\\
\bar\tau_{ij}
 &=h_{ij}^{-1}\tau_{ij}
 =v_i^{-1}v_j.
\end{aligned}
}\end{equation} The stored evaluation is \(e_i=v_i^{-1}e_\Sigma\), and
hence \(\bar\tau_{ij}e_j=e_i\). The corrected transitions also
intertwine the full stored point connections. The corrected transitions
compose strictly. The raw transitions carry the specified units and
associators.

All these maps are sheaf maps, with their specified inverses, and the
point-family maps act smoothly on each fixed finite filtration quotient.
Algebra point families are sections of the pullback of the carrier
algebra to \(M\times\Omega_i\); the module families have their stated
microsupport on the labelled incidence there. The algebra
point-connection equation applies to every smooth point family of
carrier coefficients, including basic coefficients independent of the
point. Smooth functions of the point act by ordinary multiplication and
are preserved by the normalization maps. The normalization of the
complete overlap cells is tested as in Paper 3, Definition 7.7. Its
triple equation follows from algebra descent and uniqueness of
normalized implementing units in Lemma 7.5 below; the module descent
equation verifies that the same cell acts on the whole module family.

\emph{Resulting identification.} A \emph{global normalized full source}
consists of an admitted geometric source of §6, this packet, its
finite-rank normalization records and its specified spin structure. A
representative uses a whole Cauchy carrier and stored charts. Definition
7.2 identifies presentations by transporting their fields and
normalization records together.

\pandocstatementheading{\protect\phantomsection\label{def:global-full-source-arrows}Definition 7.2 (Full arrows and presentation equivalence).}

A global geometric comparison consists of an orientation-preserving
point diffeomorphism \(f:M_0\to M_1\), a coorientation-preserving
contact diffeomorphism \(\Psi:Z_0\to Z_1\), and the tests
\begin{equation}\protect\phantomsection\label{eq:global-geometric-arrow-tests}{
\Psi(Q_x)=Q_{f(x)},\qquad f^*\mu_1=\mu_0.
}\end{equation} Theorem 6.4 and Proposition 3.7 identify this \(f\) as a
time-orientation-preserving physical isometry and determine its ray map.
Supply an actual principal spin lift of the corresponding soldered
orthonormal-frame map. The finite-rank comparison maps must preserve the
normalized initial identifications; Lemma 6.5 then determines their full
extensions. The initial values on another Cauchy section are the
restrictions of those constructed normalizations.

The scalar vertices are invertible filtered algebra comparisons \(k_i\)
and invertible semilinear whole-module comparisons \(\Xi_i\) over the
full homogeneous ray comparison. They preserve the internal adjoint,
native roots and central specializations. On every graded piece the
algebra map is the homogeneous cotangent lift specified by the geometric
comparison; its radial normalization is not free. The algebra vertices
are unital and complex-linear. The module vertices act on smooth point
functions by pullback under \(f\); after target pullback they are linear
over the source point functions.

After pulling the target sheaves back by \(f\), require preservation of
the evaluation and intertwining of the module and algebra point
connections on every complete section
\begin{equation}\protect\phantomsection\label{eq:global-full-arrow-point-tests}{
\Xi e_0=e_1\circ f,
\qquad
\nabla^{\mathrm{amb},1}_{f_*X}\Xi
 =\Xi\nabla^{\mathrm{amb},0}_X,
\qquad
\nabla^{\mathrm{alg},1}_{f_*X}k
 =k\nabla^{\mathrm{alg},0}_X.
}\end{equation} On a common refinement of the source and target ray
covers, the vertices have normalized overlap units \(a_{ij}\) satisfying
\begin{equation}\protect\phantomsection\label{eq:global-full-arrow-overlap-tests}{
\begin{aligned}
k_i\varphi^0_{ij}
 &=\operatorname{Ad}(a_{ij})\varphi^1_{ij}k_j,\\
a_{ij}\varphi^1_{ij}(a_{jk})C^1_{ijk}
 &=k_i(C^0_{ijk})a_{ik},\\
\Xi_i\tau^0_{ij}
 &=a_{ij}\tau^1_{ij}\Xi_j.
\end{aligned}
}\end{equation} Both stored associators occur in this definition.
Representatives are identified by common refinement and the normalized
changes of presentation of Paper 3, Definition 7.7. In target
coordinates, fix the raw target transitions
\(\varphi^1_{ij},\tau^1_{ij}\) and the associator \(C^1_{ijk}\).
Changing the comparison representative by \(U_i\in1+F_{-1}\),
\(U_i^*U_i=1\), then gives
\begin{equation}\protect\phantomsection\label{eq:global-full-arrow-normalized-change}{
k'_i=\operatorname{Ad}(U_i)k_i,
\qquad
\Xi'_i=U_i\Xi_i,
\qquad
a'_{ij}=U_i a_{ij}\varphi^1_{ij}(U_j^{-1}),
}\end{equation} Changing the reference Cauchy carrier from \(\Sigma\) to
\(\Sigma'\) is another permitted presentation change. Reindex the conic
domains by its full homogeneous return map and put
\(T=T_{\Sigma',\Sigma}\). The normalization records change by
\begin{equation}\protect\phantomsection\label{eq:global-carrier-presentation-change}{
n'_i=\operatorname{Ad}(T)n_i,
\qquad v'_i=T v_i,
\qquad u'_{ij}=T u_{ij}T^{-1}.
}\end{equation} The inverse and triple laws for these changes are
Theorem 5.3. The finite-rank initial normalizations on the new Cauchy
section are obtained by restricting the unique global normalizations of
Lemma 6.5.

A change of target coordinates transports the target evaluation,
connections and normalization records along with the arrow vertices. For
example, the new evaluation is \(U_i e_1\) in those coordinates. To
compare representatives, first use their supplied normalizations and the
canonical carrier changes to express them in common native coordinates.
Common refinement and compatible normalized cells identify those
expressions. The actual point and principal spin maps must agree for
representatives to be identified. In particular the two central spin
lifts remain different arrows. The resulting quotient groupoid is
\(\mathsf{FullSrc}^{\infty}_{\mathrm{GH},0}\); the theorem below is
stated for this quotient groupoid.

\protect\phantomsection\label{sec:global-normalized-rigidity}

\subsection{7.2. Global normalized
rigidity}\label{global-normalized-rigidity}

The following arguments use the local complete calculus of Paper 3,
Lemmas 7.8--7.10, on the full conic incidence domains fixed above.

\pandocstatementheading{\protect\phantomsection\label{lem:global-normalized-inner-rigidity}Lemma 7.3 (Inner rigidity on a conic ray domain).}

Let \(\Omega\subset T^*\Sigma\setminus0\) be open and conic. An
automorphism \(\Phi\) of \(\mathcal A_\Sigma|_\Omega\) covering the
identity, preserving \(*\) and acting identically on every graded piece
has a unique expression \[
\Phi=\operatorname{Ad}(U),
\qquad U\in1+F_{-1},\qquad U^*U=1.
\] The construction commutes with restriction and applies to smooth
finite-dimensional coefficient families. If \(\Phi\) commutes with the
algebra point connection, \(U\) is basic in the point variable.

\emph{Proof.} Work first on a conic coordinate neighborhood. If the
first nonzero discrepancy lowers order by \(k\), multiplicativity makes
its leading term a derivation of homogeneous functions, and commutator
preservation makes it a Poisson derivation. The leading internal adjoint
on degree \(m\) is multiplication by \((-1)^m\). Its preservation
excludes odd \(k\), so the first possible discrepancy has even
\(k\ge2\).

As in Paper 3, Lemma 7.8, this derivation is a smooth homogeneous
symplectic vector field \(V\). Let \(E\) be the Euler field,
\(\lambda=\xi\,\mathrm dx\) and \(\omega=\mathrm d\lambda\). Then
\([E,V]=-kV\) and the one-form \(\iota_V\omega\) is closed with Euler
weight \(1-k\). Its primitive is fixed by
\begin{equation}\protect\phantomsection\label{eq:global-negative-weight-primitive}{
b=\frac{\lambda(V)}{1-k},
\qquad
\mathrm db=-\iota_V\omega.
}\end{equation} The denominator is nonzero. Consequently this step has
no period obstruction on a multiply connected ray domain.
Skew-symmetrize a complete operator with principal symbol \(b\) to
obtain \(B^*=-B\) and remove the discrepancy by conjugation with
\(\exp(-B)\). Repeating produces a product convergent in each finite
filtration quotient, with normalized unit \(U\) and \(U^*U=1\).

Two implementing units differ by a central unit in \(1+F_{-1}\).
Commutation with coordinate multiplication and differentiation makes
every local central coefficient independent of the active cotangent
coordinates. Such coefficients have degree zero, so a central unit in
\(1+F_{-1}\) is one. Local constructions therefore agree on every
overlap and glue as a sheaf section on \(\Omega\). Neither simple
connectivity nor a global bound on unrelated operator orders is needed.

At each finite depth the recursion uses finitely many coefficient
derivatives and divisions by nonzero integers, so it preserves smooth
coefficient families. If \(\Phi\) commutes with the point connection,
its value on every basic carrier coefficient is independent of the
point. The same is then true of each recursive coefficient of its unique
normalized implementing unit. ∎

\pandocstatementheading{\protect\phantomsection\label{lem:global-full-incidence-faithfulness}Lemma 7.4 (Faithfulness of full incidence and evaluations).}

Let \(\Omega\subset T^*\Sigma\setminus0\) be open and conic, and let
\(P\) be a basic complete carrier operator on \(\Omega\). If \[
P e_\Sigma(p)=0
\] on the full labelled incidence above \(\Omega\), as a joint
complete-family identity, then \(P=0\) on \(\Omega\).

Suppose also that \(\Phi=\operatorname{Ad}(U)\) is as in Lemma 7.3 and
\(\Phi\) preserves the algebra point connection. Let \(F\) be a
semilinear module comparison over \(\Phi\) that preserves the evaluation
and the module point connection in every direction. Then \(U=I\) and
\(F=I\) on that full incidence whenever the underlying geometric
comparison is the identity.

\emph{Proof.} Fix any carrier covector in \(\Omega\) and a relatively
compact conic neighborhood on which \(P\) has an upper order \(m\). The
leading module symbol of the first identity is \[
\sigma_m(P)|_{L_p}\,\sigma_1(e_\Sigma(p))=0.
\] The evaluation symbol is nonzero. Every covector in \(\Omega\) is
tested by at least one of these skies: its base point on the whole
Cauchy hypersurface is itself an allowed evaluation point. Thus
\(\sigma_m(P)\) vanishes on the neighborhood. Drop the order and repeat.
Every homogeneous coefficient vanishes, so the complete class is zero
there. Such neighborhoods cover \(\Omega\).

For the second statement, the algebra point-connection equation and
Lemma 7.3 make \(U\) basic. The map \(U^{-1}F\) is a module automorphism
over the identity algebra. On each connected flattened angular cap, the
calculation in Paper 3, Lemma 7.9, shows that it is multiplication by a
smooth scalar \(c\) depending only on point parameters.

The smooth-coefficient step in this calculation can be seen directly in
the normalized angular model of Paper 3, Proposition 6.3. Flatten the
local sky, write \(q=(q^1,q^2)\) for its angular coordinates and
\(\tau\) for the positive radial variable, and let \(u\) be its
degree-zero generator. On a formal section \(b(q,\tau)u\), the exact
actions on the coefficient \(b\) are
\begin{equation}\protect\phantomsection\label{eq:global-flattened-module-rigidity-actions}{
D_z=\tau,
\qquad D_{q^a}=\partial_{q^a},
\qquad z=-\partial_\tau+\frac{1}{2\tau}.
}\end{equation} Put \(G=U^{-1}F\) and write \(G(u)=a(q,\tau)u\).
Semilinearity over the identity algebra makes \(G\) commute with every
smooth angular multiplier \(f(q)\) and every integer power of the
invertible \(D_z\). Hence, for every integer \(j\),
\begin{equation}\protect\phantomsection\label{eq:global-module-smooth-coefficient-commutant}{
G\bigl(f(q)\tau^j u\bigr)
=f(q)\tau^j a(q,\tau)u.
}\end{equation} Finite sums establish this identity on each finite
filtration quotient. Preservation of the filtration and coefficientwise
completeness extend it to an arbitrary complete section. Thus \(G\) is
multiplication by \(a\). This uses all smooth coefficient multipliers
and requires no polynomial approximation argument. Commutation with
\(D_{q^a}\) and with the operator \(zD_z+\tfrac12\), both of which
annihilate \(u\), gives
\begin{equation}\protect\phantomsection\label{eq:global-module-residual-scalar-equations}{
\partial_{q^a}a=0,
\qquad \tau\partial_\tau a=0.
}\end{equation} The homogeneous expansion of \(a\) therefore contains
only a degree-zero term, constant on the connected cap. That term is the
scalar \(c\); the stipulated smooth family structure allows it to depend
smoothly on the passive point parameters. Invertibility makes it
nonzero.

The scalar may initially depend on the cap or the component of the
sky-chart intersection. Preservation of the full evaluation gives
\(cUe_\Sigma(p)=e_\Sigma(p)\) on each such cap. Since the principal
symbol of \(U\) is one and the evaluation is elliptic of degree one, its
leading term gives \(c=1\) on that cap. Thus \((U-I)e_\Sigma(p)=0\) on
every incidence chart. The first part makes \(U=I\) throughout
\(\Omega\), and then \(F=I\) on every module chart. This proof does not
assume that a sky intersects \(\Omega\) in a connected set. ∎

\pandocstatementheading{\protect\phantomsection\label{lem:global-normalization-coherence}Lemma 7.5 (Coherence and absence of an additional normalized twist).}

The normalization records of Definition 7.1 obey
\begin{equation}\protect\phantomsection\label{eq:global-normalization-triple-identity}{
u_{ij}u_{jk}=n_i(C_{ijk})u_{ik}.
}\end{equation} They therefore give a comparison, in the quotient of
Definition 7.2, between the stored packet and its native presentation on
a whole Cauchy hypersurface. The comparison retains the actual stored
associators. A normalized automorphism of fixed comparison vertices is
trivial.

\emph{Proof.} Conjugate the algebra descent equation by the two
normalization vertices. The edge equations give \[
\operatorname{Ad}(u_{ij}u_{jk})
=\operatorname{Ad}\bigl(n_i(C_{ijk})u_{ik}\bigr).
\] Both implementing elements are normalized units: their principal term
is one and their remaining terms have negative order. Their ratio is
therefore a central normalized unit. The center calculation in Lemma 7.3
makes that ratio the identity, proving the triple equation. This also
proves that \(n_i(C_{ijk})\) is basic, since it equals
\(u_{ij}u_{jk}u_{ik}^{-1}\).

The module equation verifies that precisely the same cell acts on the
whole module family. Indeed, semilinearity gives \[
u_{ij}u_{jk}v_k
 =v_i\tau_{ij}\tau_{jk}
 =v_i C_{ijk}\tau_{ik}
 =n_i(C_{ijk})u_{ik}v_k.
\] Together with the two edge equations, the derived triple equation is
exactly the full comparison equation from the stored packet to its
native presentation. It holds in every complete degree and on the entire
specified incidence. The corrected transitions of Definition 7.1 are its
strict presentation in the normalized coordinates.

For a normalized automorphism of fixed vertices, the algebra equation
gives \(\operatorname{Ad}(U)=I\) with \(U\in1+F_{-1}\). The center
argument in Lemma 7.3 gives \(U=I\). ∎

The full-incidence domain in these lemmas is essential. A unit that is
tested only on rays through one small point core is determined only on
the corresponding tested open ray set. Here every ray of every
normalization overlap is tested at its hit on the whole Cauchy
hypersurface. The global kernel condition is equally essential:
normalization on all small point squares alone would not exclude Example
4.7.

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:global-full-hom-proof}
\paperdisplaysection{7.3. The global full Hom
theorem}\label{the-global-full-hom-theorem}
\pandocstatementheading{\protect\phantomsection\label{prop:global-native-isometry-lift}Proposition 7.6 (Native lift of a global isometry).}

Let \(f:(M_0,g_0)\to(M_1,g_1)\) be an orientation- and
time-orientation-preserving global isometry. Choose whole Cauchy
carriers \(\Sigma_0\subset M_0\) and \(\Sigma_1\subset M_1\), and let
\(C_f\) denote physical half-density pushforward from \(\Sigma_0\) to
\(f(\Sigma_0)\). Then
\begin{equation}\protect\phantomsection\label{eq:global-native-isometry-lift}{
F_f=T^1_{\Sigma_1,f(\Sigma_0)}C_f,
\qquad
J_f(P)=F_f P F_f^{-1}
}\end{equation} give a full comparison of the native scalar packets.
They preserve the complete evaluation, all point connections,
filtration, internal adjoint, full homogeneous characteristic map and
native half-density roots. They have identity, inverse and composition
laws in the complete quotient.

\emph{Proof.} The image \(f(\Sigma_0)\) is a whole spacelike Cauchy
hypersurface of \(M_1\), so the comparison operator in the formula is
supplied by Theorem 5.3. Its graph is the full null return graph. Actual
half-density pushforward has the homogeneous cotangent graph of
\(f|_{\Sigma_0}\) and the positive Jacobian square root. Its composition
with the normalized carrier operator is therefore defined with proper
representatives and has the required graph and root.

Corollary 4.6 identifies the two global scalar kernel classes under
\(f\). It follows, by taking the physical half-density traces and the
unique positive-principal complete roots, that \[
C_f e_{\Sigma_0}^0(p)
 =e^1_{f(\Sigma_0)}(f(p)).
\] Theorem 5.5 then gives
\(F_f e^0_{\Sigma_0}(p)=e^1_{\Sigma_1}(f(p))\). Both factors in \(F_f\)
are independent of the evaluated point. The point chain rule
consequently proves the connection identities on every module section
and, by conjugation, on every algebra section. Internal-adjoint
preservation follows from Theorem 5.3 and physical half-density
coordinate covariance in Paper 3's complete calculus.

For a second global isometry \(h:M_1\to M_2\), naturality of the mixed
traces and roots gives \[
C_h T^1_{\Sigma_1,f(\Sigma_0)}
 =T^2_{h(\Sigma_1),hf(\Sigma_0)}C_{h|_{f(\Sigma_0)}}.
\] Therefore the carrier cocycle and ordinary half-density composition
give
\begin{equation}\protect\phantomsection\label{eq:global-native-isometry-composition}{
\begin{aligned}
F_hF_f
 &=T^2_{\Sigma_2,h(\Sigma_1)}C_h
   T^1_{\Sigma_1,f(\Sigma_0)}C_f\\
 &=T^2_{\Sigma_2,hf(\Sigma_0)}C_{hf}
 =F_{hf}.
\end{aligned}
}\end{equation} The identity comparison is \(I\) and the comparison for
\(f^{-1}\) is the inverse. Changing a chosen whole carrier conjugates
this formula by the canonical \(T\) operators, so the packet comparison
is independent of that presentation choice. ∎

\pandocstatementheading{\protect\phantomsection\label{thm:global-full-source-hom}Theorem 7.7 (Global full Hom).}

Let \(S_0,S_1\) be global normalized full sources of Definitions
7.1--7.2, with recognized spacetimes and actual spin structures.
Recognition induces a bijection
\begin{equation}\protect\phantomsection\label{eq:global-full-source-hom-bijection}{
\operatorname{Hom}_{\mathsf{FullSrc}^{\infty}_{\mathrm{GH},0}}(S_0,S_1)
\longrightarrow
\operatorname{Isom}^{+,\uparrow,\mathrm{spin}}(R S_0,R S_1).
}\end{equation} The right side consists of global physical isometries
with specified principal spin lifts. The full lift carries the optical
and finite-rank fields, scalar kernel class and native root diagrams.
Its vertices intertwine the algebra and module actions to every order,
the full evaluation and both point connections. On overlaps the
normalized units relate the two stored associators by the triple
equation of Definition 7.2. Identity, inverse and composition are exact
in the stated quotient groupoid.

\emph{Proof.} A geometric source comparison has a point diffeomorphism
preserving the full labelled contact incidence, its coorientation and
physical density. Proposition 3.7, together with the geometric
recognition in §6, identifies that map as a physical isometry. The
actual principal spin lift is retained in the arrow data. Thus
recognition is defined on arrows.

Conversely, let \((f,\widetilde f)\) be a physical isometry with its
specified spin lift. Section 6 identifies the source incidences with the
full metric null incidence; geodesic uniqueness gives their ray
comparison and its affine-domain map. The canonical finite-rank
constructions and their supplied initialized intertwining maps give the
comparison of those fields. All these maps are actual bundle maps,
including the central sign of \(\widetilde f\).

For the scalar part, kernel uniqueness in Theorem 4.4 first identifies
each independently supplied kernel class with the canonical one of its
recognized metric. The inverse and square-root tests and the
point-section and connection tests then identify every other native
field with §4--§5. Use Proposition 7.6 to obtain \(F_f\) and \(J_f\)
between these native packets.

We give the stored comparison explicitly. Pull the target cover back
under the full homogeneous ray map and choose a common refinement.
Suppress these pullbacks in the notation. Write
\((n_i^r,v_i^r,u_{ij}^r)\) for the normalization records of source
\(r=0,1\). Set
\begin{equation}\protect\phantomsection\label{eq:global-stored-full-lift}{
\begin{aligned}
k_i&=(n_i^1)^{-1}J_f n_i^0,\\
\Xi_i&=(v_i^1)^{-1}F_f v_i^0,\\
a_{ij}&=(n_i^1)^{-1}
 \left(J_f(u_{ij}^0)(u_{ij}^1)^{-1}\right).
\end{aligned}
}\end{equation} The first and third arrow equations follow directly by
inserting the two normalization edge equations. All products are in the
same complete carrier model on the refined ray overlap. For the triple
equation put \(V_{ij}=n_i^1(a_{ij})\). Lemma 7.5 gives \[
u_{ij}^r u_{jk}^r=n_i^r(C_{ijk}^r)u_{ik}^r.
\] Consequently
\begin{equation}\protect\phantomsection\label{eq:global-stored-full-lift-triple-check}{
\begin{aligned}
n_i^1\!\left(a_{ij}\varphi_{ij}^1(a_{jk})C_{ijk}^1\right)
 &=V_{ij}u_{ij}^1V_{jk}(u_{ij}^1)^{-1}n_i^1(C_{ijk}^1)\\
 &=J_f(u_{ij}^0u_{jk}^0)(u_{ik}^1)^{-1}\\
 &=J_f(n_i^0(C_{ijk}^0))V_{ik}\\
 &=n_i^1\!\left(k_i(C_{ijk}^0)a_{ik}\right).
\end{aligned}
}\end{equation} Invertibility of \(n_i^1\) proves the middle arrow
equation with both associators. The scalar, root and connection
identities at the vertices follow by transporting them through the
supplied normalizations; point-dependent coordinate changes contribute
exactly the derivative term in Definition 7.1.

For uniqueness, compose a second lift with the inverse of the
constructed lift. Its geometric and actual spin labels are identities.
Lemma 7.5 transports it to the native presentation, allowing a conic
refinement for its vertices. On each such chart, the point-connection
equation makes the vertex's action on basic algebra coefficients basic.
Its graded action is the identity, so Lemma 7.3 supplies a unique basic
implementing unit \(U_i\) on that chart. On every connected angular cap
the remaining module comparison is \(cU_i\). The full evaluation makes
\(c=1\) at leading order; Lemma 7.4 then gives \(U_i=I\) on the whole
ray chart. Thus all native algebra and whole-module vertices are
identities.

Its remaining finite-rank maps are identities by their initialized
uniqueness in §6. Any residual normalized change of stored vertices or
overlap cells is trivial by Lemma 7.5, after the allowed common
refinement. Hence the original two arrows are equal in the quotient of
Definition 7.2. In particular there is no additional flat scalar or
normalized inner automorphism over a fixed point map and a fixed spin
lift.

The native identity and composition laws are Proposition 7.6. In stored
coordinates, if \(f:S_0\to S_1\) and \(h:S_1\to S_2\) are composable,
choose the same intermediate normalization on one refinement. Their
composite has vertices \(k_i^h k_i^f\), \(\Xi_i^h\Xi_i^f\) and overlap
units
\begin{equation}\protect\phantomsection\label{eq:global-stored-arrow-composition}{
a_{ij}^{hf}=k_i^h(a_{ij}^f)a_{ij}^h.
}\end{equation} Substituting the two triple equations gives \[
a_{ij}^{hf}\varphi_{ij}^2(a_{jk}^{hf})C_{ijk}^2
 =(k_i^h k_i^f)(C_{ijk}^0)a_{ik}^{hf}.
\] The middle associator is eliminated by its actual transition
equation, not omitted. A change of intermediate presentation inserts a
normalization and its inverse; their vertices cancel and the formula in
Definition 7.2 gives the same quotient arrow. The unique lift is
therefore functorial. ∎

\pandocstatementheading{\protect\phantomsection\label{cor:global-full-source-equivalence}Corollary 7.8 (The native correspondence and its two inverse
comparisons).}

Let \(\mathsf{Vac}^{\infty}_{\mathrm{GH},0}\) be the groupoid of smooth
oriented and time-oriented globally hyperbolic Ricci-flat Lorentzian
four-manifolds at physical scale, with actual spin structures and global
physical-spin isometries. Recognition gives an equivalence
\begin{equation}\protect\phantomsection\label{eq:global-native-source-equivalence}{
R:\mathsf{FullSrc}^{\infty}_{\mathrm{GH},0}
\longrightarrow\mathsf{Vac}^{\infty}_{\mathrm{GH},0}.
}\end{equation} Its inverse is the geometric and wave construction of
§3--§6, including the independently tested normalization records. The
units and counits preserve all source fields and satisfy both triangle
identities. The statement concerns these normalized full sources; their
presentation by atlases of ordinary input pairs is established
separately in §11--§12 under the named local coverage input.

\emph{Proof.} For a spacetime \(M\), take its actual metric Cartan
fields, full null incidence and canonical finite-rank diagrams. Sections
4--5 construct its native wave packet and its comparisons between whole
Cauchy carriers. Identity normalizations in intrinsic carrier
coordinates, or their actual chart expressions with the induced cells,
satisfy Definition 7.1. Thus the geometric and wave construction gives a
source \(N M\) and an actual physical-spin identification
\(\varepsilon_M:R N M\to M\).

For a physical-spin isometry \(f:M\to M'\), define \(Nf\) to be the
unique lift of \(\varepsilon_{M'}^{-1}f\varepsilon_M\) provided by
Theorem 7.7. Its identity and composition laws make \(N\) a functor, and
\(\varepsilon:RN\Rightarrow1\) is natural. Define \(\eta_S:S\to NRS\) as
the unique full arrow over \(\varepsilon_{RS}^{-1}\). The Hom bijection
makes \(\eta\) natural. Applying \(R\) to the first triangle gives \[
\varepsilon_{RS}\,R\eta_S=I_{RS}.
\] For the second triangle, the arrow \(N(\varepsilon_M)\eta_{NM}\) has
identity physical-spin image by the defining arrow formula for \(N\).
Faithfulness of \(R\) makes it the identity of \(NM\). Thus both
triangles hold with every actual spin map and every stored complete
comparison retained.

Changing a reference Cauchy hypersurface or stored presentation gives
another such construction and another identification \(\varepsilon'_M\).
The unique full lift of \((\varepsilon'_M)^{-1}\varepsilon_M\) compares
the two constructions naturally, and composition follows from the same
Hom bijection. ∎

\pandocstatementheading{\protect\phantomsection\label{ex:global-flat-line-normalization}Example 7.9 (A flat line twist obstructs normalization of a fixed
evaluation).}

Let \(M=\mathbb R\times T^3\) with the flat product metric
\(\mathrm dt^2-\sum_{j=1}^3(\mathrm dx^j)^2\), and let \(x^1\) have
period \(L\). On the trivial complex line bundle choose \[
\nabla^L=\mathrm d+i\frac{\vartheta}{L}\,\mathrm dx^1,
\qquad \vartheta\notin2\pi\mathbb Z.
\] It is flat, but its parallel transport around the first spatial
circle is multiplication by \(e^{-i\vartheta}\). Tensor the native
point-module family with this line and equip it with \[
\nabla^{\mathrm{tw}}_X
=\nabla^{\mathrm{native}}_X\otimes1
 +1\otimes\nabla^L_X.
\] Keep the native algebra and scalar kernel, and fix the evaluation
\(e^{\mathrm{tw}}=e\otimes1\) in the global line frame \(1\), where
\(e=e_\Sigma\) is the point evaluation for the carrier
\(\Sigma=\{t=0\}\). This evaluation is elliptic of degree one.

No semilinear normalization over any algebra vertex allowed by
Definition 7.1 can carry this specified evaluation to the native
evaluation and intertwine the point connections on all sections.

\emph{Verification.} Write \(a=\vartheta/L\). Take the exact bisolution
representative of Theorem 4.4. In Definition 5.4 the field trace and
\(W_\Sigma\) act on its first variable, so \(\Box_p e=0\) in the joint
complete class. Suppose the normalization records exist. Use Theorem 5.5
to express them on \(\Sigma\), and take a vertex \(v\) in a chart
containing a carrier direction with \(\xi_1\ne0\). Each point derivative
raises the filtration order by at most one, so the all-section
connection identity applies again to the differentiated section.
Contracting the two derivatives with the flat inverse metric gives
\(v(\Box_{\mathrm{tw}}e^{\mathrm{tw}})=\Box_p e=0\). Invertibility would
make the twisted residual zero in every chart.

In the global frame the first spatial derivative is
\(\partial_{p^1}+ia\). With signature \((+---)\) the residual is
therefore \[
\Box_{\mathrm{tw}}e^{\mathrm{tw}}
=\bigl(-2ia\,\partial_{p^1}e+a^2e\bigr)\otimes1.
\] Restrict the point to \(b\in\Sigma\). The derivative is tangential
there, and Theorem 5.5 gives \(W_\Sigma e(b)=\delta_b\) modulo joint
smoothing in flat half-density coordinates. Acting on the carrier
variable of the restricted residual thus gives
\(-2ia\,\partial_{b^1}\delta_b+a^2\delta_b\) in the line frame. Its
first-order conormal symbol is nonzero wherever \(\xi_1\ne0\), since
\(a\ne0\). This incidence is among those tested on the chart; conic and
point cutoffs can be chosen equal to one near it. A zero complete class
would give a smooth kernel there after carrier action. This
contradiction uses only the evaluation, the point connections and
invertibility of \(v\). ∎

\protect\phantomsection\label{sec:relative-carrier-restriction}

\section{8. Relative carriers and causal
restriction}\label{relative-carriers-and-causal-restriction}

Let \(U\subset M\) be a causally convex globally hyperbolic open
subspacetime. The metric is smooth and Ricci-flat, and the orientations
and physical scale on \(U\) are the restrictions of those on \(M\). The
background metrics and inclusions are fixed throughout this section;
central specializations concern the passive coefficient families of
their specified models. Write \(\Lambda_M\) and \(\Lambda_U\) for
representatives of the canonical classes of Theorem 4.4. Proposition 3.6
identifies \(\mathcal N(U)\) with the open set \(\mathcal N_U(M)\) of
ambient rays meeting \(U\), and Corollary 4.6 gives
\begin{equation}\protect\phantomsection\label{eq:relative-native-kernel-restriction}{
[\Lambda_U]=[\Lambda_M|_{U\times U}].
}\end{equation} The latter equality is a global equality modulo
\(C^\infty(U\times U)\). Causal convexity is used both for the
restriction of the advanced and retarded Green operators and for
identifying the restricted null relation with the intrinsic null
relation of \(U\).

Choose whole smooth spacelike Cauchy hypersurfaces \(\Sigma_M\subset M\)
and \(\Sigma_U\subset U\). The second hypersurface need not be Cauchy in
\(M\). Let \(\Omega_U^M\subset T^*\Sigma_M\setminus0\) be the positive
homogeneous lift of \(\mathcal N_U(M)\). Following a covector along its
selected null bicharacteristic to \(\Sigma_U\) defines a homogeneous
symplectic diffeomorphism
\begin{equation}\protect\phantomsection\label{eq:relative-homogeneous-ray-map}{
\kappa_{U,M}:\Omega_U^M\longrightarrow T^*\Sigma_U\setminus0.
}\end{equation} Indeed, an ambient ray meeting \(U\) has exactly one
maximal connected portion in \(U\), and that portion has exactly one
transverse Cauchy hit. The argument of Proposition 3.4 gives smoothness,
the positive normal multiplier, and preservation of the tautological
one-form. In particular, the radial variable in this map is fixed by the
physical covector transport. It is not an additional choice of a
homogeneous lift.

The relative affine change is defined on precisely these rays. Let
\(k_M\) and \(s_M\) be their future affine tangent and parameter
normalized at \(\Sigma_M\), and put \[
\tau_{U,M}(\gamma)=s_M(\gamma\cap\Sigma_U),
\qquad
r_{U,M}(\gamma)=g(k_M,n_U)|_{\gamma\cap\Sigma_U}>0.
\] Then
\begin{equation}\protect\phantomsection\label{eq:relative-affine-normalization}{
\begin{aligned}
k_U&=r_{U,M}^{-1}k_M,
&s_U&=r_{U,M}(s_M-\tau_{U,M}),\\
I_{\gamma,U}^{\Sigma_U}
&=r_{U,M}\bigl(I_{\gamma,U}^{\Sigma_M}-\tau_{U,M}\bigr),
&I_{\gamma,U}^{\Sigma_M}
&=\{s\in I_{\gamma,M}^{\Sigma_M}:\gamma_M(s)\in U\}.
\end{aligned}
}\end{equation} The hitting time and multiplier are smooth by the
finite-flow-box and transverse-intersection argument of Proposition 3.4.
Rescaling an affine tangent by the ray-constant factor \(r_{U,M}^{-1}\)
and shifting its origin proves the displayed formulas. This gives the
relative version of that proposition without assuming that \(\Sigma_U\)
is Cauchy in \(M\). The actual contact forms and finite-rank fields can
be retained by restriction; replacing their Cauchy normalization uses
these same coordinate and scale changes.

\pandocstatementheading{\protect\phantomsection\label{def:relative-graph-comparison}Definition 8.1 (A relative graph comparison).}

A relative graph comparison over \(\kappa_{U,M}\) is a section of the
sheaf of complete classical Fourier integral classes on its graph. Its
action and products are defined locally as follows. About a graph point
choose source and target conic neighborhoods with compact cosphere
closures, contained in larger neighborhoods on which the graph is a
diffeomorphism. Choose properly supported order-zero microlocal cutoffs
with compact base supports and full symbol one near the smaller conic
sets. Form the cut-off kernels and their products first; then take the
complete class on the smaller sets. Two kernels represent the same
section when their difference is smoothing there.

The resulting class is independent of the cutoffs. The inserted
differences vanish microlocally near the retained graph, and all the
cut-off compositions are properly supported, so the usual
smoothing-ideal argument applies. This is the graph version of
restricting the complete operator sheaves of §7 to an open conic domain.
An arbitrary global integral involving an unrestricted smooth remainder
is not part of this definition.

For a conic set with noncompact cosphere closure, the definition is made
on a cover of the indicated kind. Symbol orders and seminorm estimates
are local on that cover. A representative defined on the full carrier
product can determine a section of this sheaf even when its support is
not proper over both carrier factors.

Use the physical half-density traces of §5, and set
\begin{equation}\protect\phantomsection\label{eq:relative-mixed-traces}{
\begin{aligned}
C_{U,M}&=(\gamma_0^U\otimes\gamma_0^M)\Lambda_M,&
C_M&=(\gamma_0^M\otimes\gamma_0^M)\Lambda_M,\\
C_U&=(\gamma_0^U\otimes\gamma_0^U)\Lambda_U,&
W_M&=C_M^{-1/2},\qquad W_U=C_U^{-1/2}.
\end{aligned}
}\end{equation} All traces exist by the noncharacteristic restriction
criterion. The positive-principal complete roots \(W_M,W_U\) are
constructed separately on their respective whole Cauchy hypersurfaces by
Definition 5.1. Proper representatives of these pseudodifferential roots
act in the two variables of \(C_{U,M}\) and define the normalized mixed
kernel
\begin{equation}\protect\phantomsection\label{eq:relative-normalized-carrier}{
T_{U,M}=W_U C_{U,M}W_M.
}\end{equation} It will be used as a relative graph comparison. We write
\(T_{M,U}=T_{U,M}^{\dagger}\) for its reverse graph class; the dagger is
the physical Hermitian adjoint, distinct from the complex-linear
internal adjoint on the complete algebra.

\pandocstatementheading{\protect\phantomsection\label{lem:relative-positive-factorization}Lemma 8.2 (Relative positive-branch factorization).}

The mixed kernel \(C_{U,M}\) is, modulo a globally smooth kernel on
\(\Sigma_U\times\Sigma_M\), a classical elliptic Fourier integral kernel
on the graph of \(\kappa_{U,M}\). In the notation of Lemma 5.2 the field
block is \(C_M=R_M^{-1}\). With \(A_M=J_MC_MJ_M^{\dagger}\), put
\begin{equation}\protect\phantomsection\label{eq:relative-positive-field-transfer}{
E_U=\gamma_0^U\mathcal U_{\Sigma_M}J_M.
}\end{equation} There is a representative of \(E_U\) proper over
\(\Sigma_U\). It has order zero on the selected graph, and the following
identities hold as global kernel classes whenever expressed by this
Cauchy construction, and as localized complete classes:
\begin{equation}\protect\phantomsection\label{eq:relative-positive-factorization}{
C_{U,M}=E_U C_M,
\qquad
C_U=E_U C_M E_U^{\dagger}.
}\end{equation} The operator \(E_U\) has an inverse in the relative
graph sheaf. Consequently \(T_{U,M}\) has order zero and satisfies
\begin{equation}\protect\phantomsection\label{eq:relative-carrier-inverse}{
T_{M,U}T_{U,M}=I_{\Omega_U^M},
\qquad
T_{U,M}T_{M,U}=I_{T^*\Sigma_U\setminus0}.
}\end{equation} The two inverse identities mean localized products as in
Definition 8.1.

\emph{Proof.} Exact ambient Cauchy evolution can be restricted to the
spacelike hypersurface \(\Sigma_U\). For a compact output set
\(K\subset\Sigma_U\), Lemma 2.1 places the relevant ambient initial
support in a compact subset of \(\Sigma_M\). Composing with proper
representatives of the two entries of \(J_M\) retains this property.
Hence \(E_U\) has a representative proper over \(\Sigma_U\).

Apply the spacetime Cauchy-kernel argument of Lemma 5.2 with initial
surface \(\Sigma_M\), before taking the output trace. The exact kernel
\(\mathcal U_{\Sigma_M}J_M\) is a classical elliptic kernel on its
selected spacetime null relation and is smooth off that relation. This
includes elimination of the opposite branch to every order. Its
restriction to the spacelike \(\Sigma_U\) is noncharacteristic. Every
resulting canonical-relation point comes from a ray meeting
\(\Sigma_U\), hence from an initial covector in \(\Omega_U^M\).
Conversely, every ray in this open domain meets \(\Sigma_U\) exactly
once, by causal convexity and the Cauchy property in \(U\). The
restricted relation is therefore exactly the graph of \(\kappa_{U,M}\).
Transverse restriction gives order zero and preserves the nonzero
leading amplitude. These statements describe the whole wavefront set of
\(E_U\) on \(\Sigma_U\times\Sigma_M\), not only its germs at selected
graph points. The local phase expressions and their transition factors
come from the same restricted exact distribution. Several base-point
paths are allowed and are distinguished by their cotangent data.

Use the factorized representative of the ambient wave class from Lemma
5.2, \[
\Lambda_M
=\mathcal U_{\Sigma_M}J_M C_MJ_M^{\dagger}
  \mathcal U_{\Sigma_M}^{\dagger}
\quad\bmod C^\infty(M^2).
\] Taking one field trace on \(\Sigma_M\) gives the identity field row,
and taking the other on \(\Sigma_U\) gives \(E_U\). Taking both on
\(\Sigma_U\) gives the second formula, using the native kernel
restriction above. These products are legitimate in the displayed
factorized representative: compact output sets on each copy of
\(\Sigma_U\) have compact ambient initial shadows, and the intervening
complete operators have proper representatives. The initial replacement
error is globally smooth before either trace is taken, so its two
restrictions remain globally smooth. In particular, no integration of a
freely chosen nonproper smoothing tail is used to establish the
factorization.

For graph inversion fix retained conic sets as in Definition 8.1 and
insert their cutoffs. The elliptic graph calculus supplies a local
parametrix \(E_U^{-1}\) in the reverse graph. Equivalently, the
construction in Lemma 5.2 using an elliptic parametrix of
\(E_U^{\dagger}E_U\) applies on these conic sets; the idempotent
order-lowering argument makes the inverse two-sided. In the resulting
local calculus, \[
C_U^{-1}
=(E_U^{\dagger})^{-1}C_M^{-1}E_U^{-1}.
\] Insert this identity between \(C_{M,U}=C_{U,M}^{\dagger}\) and
\(C_{U,M}\). It gives \[
C_{M,U}C_U^{-1}C_{U,M}=C_M
\quad\text{on }\Omega_U^M.
\] The other cancellation uses \(C_{U,M}=E_UC_M\) and gives
\(C_{U,M}C_M^{-1}C_{M,U}=C_U\). Multiplying by the endpoint roots proves
both inverse identities. The roots have order \(1/2\) and \(C_{U,M}\)
has order \(-1\), so the normalized class has order zero. This proof is
local on the graph after the cutoffs have been inserted, and hence
establishes the identities on the whole relative domain by sheaf
compatibility. ∎

\pandocstatementheading{\protect\phantomsection\label{thm:relative-wave-packet-comparison}Theorem 8.3 (Restriction of the complete native wave packet).}

The class \(T_{U,M}\) identifies the ambient complete algebra restricted
to \(\Omega_U^M\) with the complete algebra on
\(T^*\Sigma_U\setminus0\):
\begin{equation}\protect\phantomsection\label{eq:relative-algebra-comparison}{
\operatorname{Ad}(T_{U,M}):
\mathcal A_{\Sigma_M}|_{\Omega_U^M}
\longrightarrow \mathcal A_{\Sigma_U}.
}\end{equation} The identification is understood over \(\kappa_{U,M}\).
It preserves the filtration, complex-linear internal adjoint and native
carrier-change structure. It gives an invertible semilinear map of the
whole point-labelled module families over \(p\in U\), including their
native half-density, phase-transition, root and central-specialization
structures. The graph action carries the native density-line squares and
phase factors. The physical inverse square roots in the mixed kernel are
computed separately on its two carriers (Definition 8.1). In particular,
\begin{equation}\protect\phantomsection\label{eq:relative-full-evaluation}{
T_{U,M}e_M(p)=e_U(p),\qquad p\in U.
}\end{equation} It intertwines the algebra point connection and the
module point connection on every section. The construction is
independent of the representatives, local cutoff systems and local phase
choices. Its inverse is \(T_{M,U}\), with the inverse identities
interpreted as in Lemma 8.2.

\emph{Proof.} The localized graph Egorov theorem and Lemma 8.2 give the
filtered algebra isomorphism and its inverse. Graph Fourier integral
action gives the corresponding semilinear maps on classical Lagrangian
modules. Every operation is formed on cut-off representatives on the
retained conic sets; smooth remainders are then a two-sided ideal. Thus
these operations give well-defined maps of the complete sheaves.

For the internal adjoint and the native extra structure, fix the finite
ray segment from \(\Sigma_M\) to \(\Sigma_U\). Choose the short carrier
disks, overlapping Gaussian neighborhoods, and interpolating spacelike
isotopies used in Theorem 5.3. Each small neighborhood can be chosen
causally convex in \(M\), so Corollary 4.6 identifies its scalar class
with the local canonical class. Near the endpoint in \(U\), this is also
the scalar class of \(U\). The localized cancellation of Lemma 8.2
identifies \(T_{U,M}\) with the finite product of the normalized
short-carrier comparisons of Paper 3, Theorem 6.14. Each such factor
preserves the complex-linear internal adjoint by the internally skew
normalized generator of Paper 3, Lemma 6.13. Their product therefore
preserves that adjoint. The actual half-density and phase-transition
factors are retained by the graph action of Paper 3, Proposition 6.3;
the actual mixed distribution fixes their product. Central point
functions commute with these point-independent operators, and
restricting a smooth parameter coefficient commutes with each localized
action. This proves the central-specialization identities of Definition
6.23 of that paper (\hyperref[ref-IsthmusSmooth2026]{Isthmus 2026c}).

The native density squares are carried by the graph action. The physical
normalizers \(W_M\) and \(W_U\) in the mixed formula are computed
separately from their endpoint Cauchy kernels.

For evaluation, the factorization in Lemma 8.2 is valid with the second
spacetime variable retained as a point in \(U\). On each retained
incidence chart it gives
\begin{equation}\protect\phantomsection\label{eq:relative-point-factorization}{
C_{U,M}C_M^{-1}C_{Mp}=C_{Up},
\qquad p\in U.
}\end{equation} One can obtain this identity by taking the appropriate
traces of the factorized ambient wave class. For a compact point set,
its ambient initial shadow is compact; equivalently one can insert the
same local graph cutoffs before the three factors are composed. The
right-hand side agrees with the point column of \(\Lambda_U\) by the
global restriction identity. Multiplication by \(W_U\) proves the full
evaluation formula.

To check the entire point family, let \(K\subset U\) be compact. The
phase sphere bundle above \(K\) is compact. Its ambient ray image is a
compact subset of the open domain \(\Omega_U^M/\mathbb R_+\), and its
\(U\)-Cauchy image is compact as well. Finitely many retained conic
charts with positive margins therefore cover all its sky directions. On
each chart choose the carrier cutoffs independently of the point on a
neighborhood of the relevant portion of \(K\). The graph operators
preserve every classical amplitude and have the required locally uniform
symbol estimates after every finite point derivative. Consequently their
action is defined on all module sections, with locally bounded upper
order, and respects the quotient by remainders smooth jointly in the
point and carrier variables.

The action is also defined on every conic chart with compact cosphere
closure in \(\Omega_U^M\), whether or not it meets those skies. On a
smaller such chart, use matched nested cutoffs on both carriers as in
Definition 8.1. The resulting forward and reverse graph operators
preserve jointly smooth remainders and are inverse on all module
families by Lemma 8.2. Their cutoffs are fixed in the point variable. On
smaller charts whose compact cosphere closures are disjoint from the
skies over \(K\), both module families have zero complete class, jointly
over a neighborhood of \(K\), by the uniform phase estimates; the
homogeneous ray map carries this disjointness to the other carrier.
Applying the local inverse to the forward evaluation formula therefore
gives
\begin{equation}\protect\phantomsection\label{eq:relative-inverse-full-evaluation}{
T_{M,U}e_U(p)=e_M(p),\qquad p\in U,
}\end{equation} as an identity of the complete module sheaves on the
entire retained conic domain. All products and smoothing statements here
are localized on the smaller charts. The identities agree on refinements
by Definition 8.1.

Finally, the two carriers and the background are fixed: \(T_{U,M}\) has
no point dependence. Actual point differentiation commutes with every
localized operator and with its action on every family. It follows that
\begin{equation}\protect\phantomsection\label{eq:relative-all-section-connections}{
\begin{aligned}
\nabla_X^{\mathrm{amb},U}(T_{U,M}m)
 &=T_{U,M}\nabla_X^{\mathrm{amb},M}m,\\
\nabla_X^{\mathrm{alg},U}
  \bigl(T_{U,M}PT_{M,U}\bigr)
 &=T_{U,M}(\nabla_X^{\mathrm{alg},M}P)T_{M,U}
\end{aligned}
}\end{equation} for every smooth point vector field and every admitted
algebra or module section on \(U\). This is an identity on all sections,
not only on the distinguished evaluation family. Cutoff and phase
independence follows from the common mixed kernel and the local
smoothing-ideal argument in Definition 8.1. ∎

\pandocstatementheading{\protect\phantomsection\label{cor:relative-carrier-coherence}Corollary 8.4 (Nested restriction and change of presentation).}

Let \(V\subset U\subset M\) be causally convex globally hyperbolic open
inclusions, and choose whole Cauchy hypersurfaces in the three
spacetimes. On the ray domain of \(V\) in the ambient carrier,
\begin{equation}\protect\phantomsection\label{eq:relative-carrier-cocycle}{
T_{V,U}T_{U,M}=T_{V,M},
\qquad
\kappa_{V,U}\kappa_{U,M}=\kappa_{V,M}.
}\end{equation} The comparison for an identity inclusion and an
unchanged carrier is the identity. Replacing either Cauchy hypersurface
changes the relative comparison by the whole-Cauchy comparisons of
Theorem 5.3. All these identities hold for the complete algebra, the
whole point-labelled modules over \(V\), the full evaluation, and both
point connections. They are natural under orientation- and
time-orientation-preserving physical isometries.

\emph{Proof.} Geodesic uniqueness gives the homogeneous identity. Causal
convexity is transitive, and Corollary 4.6 identifies the two successive
restricted kernel classes with \([\Lambda_M|_{V^2}]\). On a retained
conic ray neighborhood use the ambient initial carrier \(\Sigma_M\) in
the factorization of Lemma 8.2. The mixed factors then have the forms \[
C_{V,U}=E_VC_ME_U^{\dagger},
\quad C_{U,M}=E_UC_M,
\quad C_{V,M}=E_VC_M.
\] The local graph inverse of \(E_U\) gives \[
C_{V,U}C_U^{-1}C_{U,M}=C_{V,M}.
\] Choose the cutoffs for all three factors on nested conic sets before
performing this cancellation. All intermediate graph points then lie in
the retained interiors, so contributions from the cutoff complements are
smoothing there. Multiplication by the three endpoint roots gives the
normalized cocycle. This local identity covers the whole domain of
\(V\).

The same computation with two choices of a carrier proves the
presentation-change law, and repeated indices give the identity. Theorem
8.3 transports these actual graph-class products to every algebra and
module section; its full evaluation and point-connection identities
consequently obey the same cocycle. An isometry carries the canonical
scalar class, the physical half-density traces and the
positive-principal roots to their counterparts. It therefore carries the
displayed mixed kernel and every retained local product to the
corresponding mixed kernel and product. This proves naturality. ∎

\pandocstatementheading{\protect\phantomsection\label{ex:relative-carrier-nonproperness}Example 8.5 (A relative comparison need not be proper over the ambient
carrier).}

Take Minkowski space \(M=\mathbb R^{1+3}\) and the open double cone \[
U=\{(t,x):|t|+|x|<1\}.
\] It is causally convex and globally hyperbolic. The hypersurfaces
\(\Sigma_M=\{t=0\}\) and \(\Sigma_U=\{t=0,\ |x|<1\}\) identify with
\(\mathbb R^3\) and \(B_1\). The relative conic domain is
\(T^*B_1\setminus0\) inside \(T^*\mathbb R^3\setminus0\), and the
normalized carrier comparison is the restriction class. Its kernel is \[
\delta(x-y),\qquad (x,y)\in B_1\times\mathbb R^3,
\] modulo a smooth kernel on that product. Its support is proper over
\(B_1\) but is not proper over \(\mathbb R^3\). In fact, over the
compact ambient closed unit ball the singular graph contains a sequence
\((x_k,x_k)\) with \(x_k\to\partial B_1\), which has no convergent
subsequence in \(B_1\times\mathbb R^3\). Adding a smooth kernel cannot
remove these singular graph points. Thus no representative of this
complete graph class can have support proper over the ambient carrier.

\emph{Verification.} The double cone is \(I^+((-1,0))\cap I^-((1,0))\),
and each of its inextendible causal curves meets the displayed ball at
\(t=0\). An ambient null line meets \(U\) precisely when its \(t=0\) hit
is in \(B_1\): if it meets \((t,x)\in U\), its hit \(x_0\) satisfies
\(|x_0|\le |x|+|t|<1\), and the converse follows at the hit itself. The
two carrier hypersurfaces and their physical half-density data agree on
\(B_1\). The local native Cauchy kernel and its root consequently give
the identity complete symbol on that ball. Both carrier hypersurfaces
are ambient acausal, so the mixed kernel has no off-diagonal
singularity. It is therefore the stated restriction class. The
compactness argument proves the support assertion. ∎

\pandocstatementheading{\protect\phantomsection\label{prop:cauchy-open-whole-carriers}Proposition 8.6 (Whole carriers for a Cauchy inclusion).}

Suppose in addition that \(U\) contains a Cauchy hypersurface of \(M\).
Then every whole Cauchy hypersurface \(\Sigma_U\) of \(U\) is a whole
Cauchy hypersurface of \(M\). The relative ray domain is all of
\(T^*\Sigma_M\setminus0\), and \(T_{U,M}\) is the whole-Cauchy
comparison of Theorem 5.3. In particular it has a representative proper
over both carriers, with its two-sided inverse and all the identities of
that theorem.

Although this comparison acts on the entire ray space, the point domain
of the restricted source is still \(U\). Each ray retains precisely the
affine interval specified by Proposition 3.6.

\emph{Proof.} Extend a maximal causal curve in \(U\) to a maximal causal
curve in \(M\). Its ambient extension meets the Cauchy hypersurface
contained in \(U\). Causal convexity makes the ambient curve's
intersection with \(U\) connected, so the given maximal portion in \(U\)
is precisely that intersection and meets the ambient Cauchy
hypersurface. Thus this hypersurface is also Cauchy for \(U\).

Conversely, every maximal causal curve of \(M\) has a nonempty connected
portion in \(U\), since it meets that common Cauchy hypersurface. This
portion is maximal in \(U\): an endpoint of the portion at an ambient
interior parameter lies outside \(U\), and an extension beyond an
ambient maximal endpoint would extend the ambient curve. It consequently
meets \(\Sigma_U\) exactly once. Hence \(\Sigma_U\) is Cauchy for \(M\).
Every ambient ray meets \(U\), so the ray domain is full by Proposition
3.6. Corollary 4.6 identifies the intrinsic Cauchy kernel and root on
\(\Sigma_U\) with the ambient ones. The mixed formula is therefore
exactly that of Definition 5.1 for two whole Cauchy hypersurfaces of
\(M\), and Theorem 5.3 applies. The point and affine-domain assertions
are those of Proposition 3.6. ∎

\protect\phantomsection\label{sec:global-source-open-embeddings}

\section{9. Restrictions and full source
embeddings}\label{restrictions-and-full-source-embeddings}

The global Hom theorem concerns isomorphisms of whole sources. For an
embedding, we compare the source with the fields of the target over the
image of the point map and the open set of rays meeting that image.
Theorem 8.3 constructs the native scalar restriction and compares its
carriers. We now restrict the supplied geometric fields and stored
complete records, prove their admission and coherence, and use this full
restriction to define source embeddings and prove their Hom theorem. All
objects retain their actual point domains, and a map of ray carriers
alone is not an arrow.

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:global-source-restriction-coherence}
\paperdisplaysection{9.1. Coherent restriction of complete
records}\label{coherent-restriction-of-complete-records}
\pandocstatementheading{\protect\phantomsection\label{def:global-admissible-source-open}Definition 9.1 (Admissible open restriction).}

Let \(S\) be a global normalized full source with recognized point
manifold \(M\). An \emph{admissible open} is a nonempty connected open
subset \(U\subset M\) that is causally convex in \(M\) and globally
hyperbolic with its restricted metric. Define the fieldwise restriction
\(S|_U\) by the following data; Proposition 9.2 verifies its full source
admission. Its point incidence is \(p^{-1}(U)\), its ray space is the
open subset \(Z(U)\) consisting of rays meeting \(U\), and its scalar
kernel is \([\Lambda|_{U\times U}]\). Its geometric and finite-rank
bundles, connections and invariant tensors are their actual
restrictions. The original contact forms and normalized finite-rank
fields may be retained by restriction. When a selected state is
expressed using the new Cauchy contact scale or affine origin, it is
re-expressed by the \hyperref[eq:relative-affine-normalization]{relative
affine law~(\ref*{eq:relative-affine-normalization})} and the conventions of §6.3. In each ray the incidence fiber
is the connected maximal interval lying in \(U\); it is not replaced by
the longer ambient interval.

For clarity we give the restriction of the stored complete records. Let
\(\Sigma_M\) be a whole Cauchy presentation for \(S\), let \(\Sigma_U\)
be a whole Cauchy hypersurface of \(U\), and let
\(\Omega_U\subset T^*\Sigma_M\setminus0\) be the homogeneous open set of
ambient rays meeting \(U\). Write \[
T_{U,M}:\mathcal M_{\Sigma_M}|_{U,\Omega_U}
\longrightarrow\mathcal M_{\Sigma_U}
\] for the relative carrier comparison of
\hyperref[thm:relative-wave-packet-comparison]{Theorem 8.3}. Its inverse
is defined as a complete graph-operator sheaf class on the corresponding
open domains. Restrict the original conic charts and all point families
to \(\Omega_U\) and \(U\), respectively, and reindex their ray domains
by the homogeneous ray map. The normalization records of the restricted
source are
\begin{equation}\protect\phantomsection\label{eq:global-open-restriction-records}{
\begin{aligned}
n_i^U&=\operatorname{Ad}(T_{U,M})n_i^M,\\
v_i^U&=T_{U,M}v_i^M,\\
u_{ij}^U&=T_{U,M}u_{ij}^M T_{U,M}^{-1}.
\end{aligned}
}\end{equation} The stored transitions, associators, sections and
connections are their restrictions in the original stored coordinates,
with ray indices relabelled by the homogeneous ray map. The three
displayed formulas change the native carrier in which the normalization
vertices and overlap units take values. Finite-rank initial
normalizations on \(F_{\Sigma_U}\) are the restrictions of the actual
global normalizations supplied by Lemma 6.5. Their selected position,
companion and Jacobi states take their actual values at the new hit; no
independent reset of those values is made. For example, if the ambient
contact form is retained, its optical generator is \(D_M=-r_{U,M}K_U\),
so the companion derivative with respect to \(s_U\) is \(-r_{U,M}^{-1}\)
with its inherited initial value, exactly as in §6.3. Thus restriction
keeps the supplied records and their initialized states.

The products in this definition are sheaf compositions on interior conic
charts of the retained open graph. They use the local proper
representatives of Definition 8.1 and Lemma 8.2. No extension by zero
across \(\partial\Omega_U\), no globally proper mixed carrier operator,
and no behavior at an omitted affine endpoint enters the definition.

\pandocstatementheading{\protect\phantomsection\label{prop:global-open-restriction-coherence}Proposition 9.2 (Restriction of complete records and transitivity).}

Definition 9.1 gives an admitted global normalized full source with
recognized spacetime \(U\). If \(V\subset U\subset M\) are successive
admissible opens, then \(V\) is admissible in \(M\) and there is a
canonical full comparison
\begin{equation}\protect\phantomsection\label{eq:global-open-restriction-transitivity}{
\rho_{V,U,M}:(S|_U)|_V\longrightarrow S|_V
}\end{equation} over the identity point and spin maps. These comparisons
are independent of Cauchy presentations and satisfy the unit and
associativity coherence identities. Restriction of a full isomorphism to
corresponding admissible opens is a full isomorphism of their restricted
sources.

\emph{Proof.} The geometric restriction is Proposition 3.6, and the
native scalar admission and carrier tests restrict by Corollary 4.6 and
Theorem 8.3. The actual finite-rank comparisons are restricted and
reinitialized using Lemma 6.5, with the relative affine and contact
changes of §8. The new carrier is a whole Cauchy carrier for \(U\), so
the coverage of the incidence required by Definition 7.1 holds there.
The stored descent equations restrict to the reindexed domains. Applying
the carrier comparison to the native sides of the normalization edge and
triple equations gives their counterparts on the new carrier. In
particular, \[
u_{ij}^Uu_{jk}^U
=n_i^U(C_{ijk}|_U)u_{ik}^U.
\] The internal adjoint, native roots and central specializations are
preserved by the relative comparison. Its full evaluation and
all-section connection identities give the corresponding admission tests
in the new carrier. The corrected stored transitions are the ratios of
the restricted vertices in Definition 7.1; the common carrier factors
cancel. Actual finite-rank restriction followed by reinitialization
returns the same maps by Lemma 6.5. All fields of an admitted source are
therefore present and satisfy their required equations.

For a causal curve in \(M\) with endpoints in \(V\), causal convexity of
\(U\) first puts the curve in \(U\), and causal convexity of \(V\) in
\(U\) then puts it in \(V\). Thus \(V\) is causally convex in \(M\); its
assumed global hyperbolicity is unchanged. On the ray domain meeting
\(V\), the nested relative carrier identity of
\hyperref[cor:relative-carrier-coherence]{Corollary 8.4} is
\begin{equation}\protect\phantomsection\label{eq:global-open-carrier-nested-identity}{
T_{V,U}T_{U,M}=T_{V,M}.
}\end{equation} Substitution into the three formulas of Definition 9.1
makes successive and direct restrictions identical in common carrier
coordinates. Geometric fields, scalar restrictions on \(V^2\), actual
finite-rank maps, point connections and stored cells have the same
transitivity. Their equality gives the displayed full comparison.

With different chosen Cauchy presentations, compare to one common
presentation using Corollary 8.4. The resulting comparison has identity
geometric and actual spin labels. Theorem 7.7 on \(V\) makes it unique.
For a chain of three inclusions, both composites of the \(\rho\) maps
have these same labels, so they coincide. The same argument gives the
unit identity and independence of auxiliary presentations. This use of
Theorem 7.7 is on the entire restricted source over \(V\); its whole
Cauchy carrier is \(\Sigma_V\), whose evaluation points lie in \(V\).

Finally, restrict a full isomorphism and all its comparison equations to
the corresponding opens, then express the two sides in their relative
Cauchy carriers. Theorem 8.3 preserves the full module, evaluation and
connection identities, and restriction preserves the normalized overlap
equations. The resulting maps are inverses on the retained domains and
give the claimed full isomorphism. ∎

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:global-source-embedding-hom}
\paperdisplaysection{9.2. The embedding category and its full Hom
theorem}\label{the-embedding-category-and-its-full-hom-theorem}
\pandocstatementheading{\protect\phantomsection\label{def:global-full-source-open-embedding}Definition 9.3 (Full open comparison).}

The objects of \(\mathsf{FullSrc}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}\)
are those of Definition 7.1. A \emph{full open comparison}
\(A:S_0\to S_1\) consists of an orientation-preserving smooth open
embedding \(f:M_0\to M_1\) with admissible image \(U=f(M_0)\), together
with a full comparison
\begin{equation}\protect\phantomsection\label{eq:global-source-open-comparison}{
\widehat A:S_0\longrightarrow S_1|_U
}\end{equation} of Definition 7.2 whose point diffeomorphism is
\(f:M_0\to U\). In particular its ray map is a contact diffeomorphism
\(Z_0\to Z_1(U)\), its incidence map covers \(f\) and retains each
realized interval, and it includes an actual principal spin lift. Its
complete algebra and whole-module vertices are invertible on these
restricted target domains, preserve the full homogeneous map and native
roots, and obey all evaluation, point-connection and stored overlap
equations of Definition 7.2. They are not required to be invertible over
rays or points outside the image.

Representatives are identified by the common refinements and normalized
presentation changes of Definition 7.2 on the retained domains. The
point map and actual spin map must agree. Changing a relative carrier
presentation uses the canonical comparisons of Corollary 8.4 and
Proposition 9.2. These changes transport the sections and connections
along with their records.

If \(A:S_0\to S_1\) lies over \(f\) and \(B:S_1\to S_2\) lies over
\(h\), restrict \(B\) to \(f(M_0)\), compose the resulting full
comparisons, and use Proposition 9.2 to identify the iterated
restriction with \(S_2|_{hf(M_0)}\). This defines \(B A\). The identity
is the full identity comparison with image the entire point manifold.

Let \(\mathsf{Vac}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}\) have the
recognized physical-spin spacetimes as objects and orientation-,
time-orientation- and scale-preserving isometric open embeddings with
causally convex image and specified principal spin lifts as arrows. A
\emph{Cauchy arrow} in either category is an arrow whose image contains
a whole Cauchy hypersurface of its target.

\pandocstatementheading{\protect\phantomsection\label{thm:global-full-source-embedding-hom}Theorem 9.4 (Full Hom for open embeddings).}

Definition 9.3 defines a category, and recognition extends to an
equivalence
\begin{equation}\protect\phantomsection\label{eq:global-source-embedding-equivalence}{
R:\mathsf{FullSrc}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}
\longrightarrow
\mathsf{Vac}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}.
}\end{equation} More precisely, for every pair of objects it gives a
bijection
\begin{equation}\protect\phantomsection\label{eq:global-source-embedding-hom}{
\operatorname{Hom}(S_0,S_1)
\cong
\operatorname{Emb}^{+,\uparrow,\mathrm{spin}}_{\mathrm{cc}}
(RS_0,RS_1).
}\end{equation} The bijection preserves composition, restrictions,
Cauchy arrows and actual principal spin maps. The native construction is
a quasi-inverse; recognizing a native source returns the given spacetime
and spin structure. The unit and counit of Corollary 7.8 are natural
also for these open comparisons, and their triangle identities continue
to hold. A full open comparison is an isomorphism precisely when its
point map is surjective.

\emph{Proof.} A full open comparison is a full comparison onto the
admitted restriction \(S_1|_U\). The target metric \(RS_1\) determines
admissibility of the image \(U\) and the restriction there. The sky and
density tests of Definition 7.2 and Proposition 3.7 then identify the
point map as a physical isometry from \(RS_0\) onto \(U\). The arrow
supplies the principal spin lift of its frame map. Causal convexity is
part of the image condition. Recognition is thus defined on arrows
without assuming an isometry in the source-side definition.

Conversely, let \((f,\widetilde f)\) be a physical-spin isometric
embedding with causally convex image \(U\). Since \(RS_0\) is globally
hyperbolic, its isometric image \(U\) is globally hyperbolic.
Proposition 9.2 makes \(S_1|_U\) an admitted source, and Theorem 7.7
supplies exactly one full comparison \(S_0\to S_1|_U\) over
\((f,\widetilde f)\). This gives the required open comparison and proves
bijectivity. It also proves that the unique comparison uses the actual
restricted records rather than only an object with the same recognized
metric.

We record its native and stored formulas. Choose whole Cauchy carriers
\(\Sigma_0\subset M_0\) and \(\Sigma_1\subset M_1\). The hypersurface
\(f(\Sigma_0)\) is a whole Cauchy hypersurface of \(U\), and physical
half-density pushforward along \(f|_{\Sigma_0}\) is denoted by \(C_f\).
On the open target ray domain meeting \(U\), set
\begin{equation}\protect\phantomsection\label{eq:global-native-open-embedding-lift}{
F_f=T^{1}_{\Sigma_1,f(\Sigma_0)}C_f,
\qquad
J_f=\operatorname{Ad}(F_f).
}\end{equation} Here the first factor is the inverse relative-carrier
comparison of Theorem 8.3, not an asserted globally proper operator
between the two entire carriers. Its inverse exists on the retained
conic domains. Its graph is the homogeneous ray embedding, and for every
\(p\in M_0\), \[
F_f e^0_{\Sigma_0}(p)=e^1_{\Sigma_1}(f(p)).
\] The full connection identities follow because the graph comparison is
basic in the evaluated point and the chain rule applies on each finite
coefficient quotient. The inverse on the image, adjoint, root and full
homogeneous normalization identities follow from Lemma 8.2, Theorem 8.3
and physical half-density pushforward.

Refine the source ray cover against the pullback of the target cover to
that open ray image, and restrict all target point families to \(U\).
With the normalization records written in these native coordinates, the
stored vertices and overlap units are
\begin{equation}\protect\phantomsection\label{eq:global-open-stored-comparison}{
\begin{aligned}
k_i&=(n_i^1)^{-1}J_f n_i^0,\\
\Xi_i&=(v_i^1)^{-1}F_f v_i^0,\\
a_{ij}&=(n_i^1)^{-1}
\left(J_f(u_{ij}^0)(u_{ij}^1)^{-1}\right).
\end{aligned}
}\end{equation} All factors are defined on the same retained overlap
after this reindexing. As in Theorem 7.7, the normalization edge and
triple identities give
\begin{equation}\protect\phantomsection\label{eq:global-open-stored-comparison-equations}{
\begin{aligned}
k_i\varphi^0_{ij}
 &=\operatorname{Ad}(a_{ij})\varphi^1_{ij}k_j,\\
a_{ij}\varphi^1_{ij}(a_{jk})C^1_{ijk}
 &=k_i(C^0_{ijk})a_{ik},\\
\Xi_i\tau^0_{ij}
 &=a_{ij}\tau^1_{ij}\Xi_j.
\end{aligned}
}\end{equation} Both raw associators are retained. The same calculation
is valid sheafwise because all its products have been localized inside
the retained conic graph before composition.

The uniqueness argument can also be checked directly in these
coordinates. Express two comparisons in the carrier \(f(\Sigma_0)\) of
the restricted target. Every retained ray then has a tested point on
that Cauchy hypersurface lying inside \(U\). Lemmas 7.3--7.4 remove the
difference of the two native algebra and module vertices, and Lemma 7.5
removes the normalized overlap ambiguity. Ambient \(\Sigma_1\) hits
outside \(U\) are not used as evaluation points. The actual finite-rank
maps agree by their restricted initialized uniqueness, and the principal
spin label is already fixed.

If \(f:M_0\to M_1\) and \(h:M_1\to M_2\) have causally convex images,
then \(hf(M_0)\) is causally convex in \(M_2\): any causal curve between
its points first lies in \(h(M_1)\), and its pullback then lies in
\(f(M_0)\). The image is globally hyperbolic because it is isometric to
\(M_0\). Thus the composite is admissible. The relative carrier
composition law of Corollary 8.4, followed by actual half-density
composition, gives \(F_hF_f=F_{hf}\) on the ray domain of the composite.
In stored coordinates the composite has
\begin{equation}\protect\phantomsection\label{eq:global-open-stored-composition}{
k_i^{hf}=k_i^h k_i^f,
\qquad
\Xi_i^{hf}=\Xi_i^h\Xi_i^f,
\qquad
a_{ij}^{hf}=k_i^h(a_{ij}^f)a_{ij}^h,
}\end{equation} where the entries for \(h\) are restricted to the image
of \(f\). Substituting the two triple equations yields \[
a_{ij}^{hf}\varphi^2_{ij}(a_{jk}^{hf})C^2_{ijk}
 =(k_i^h k_i^f)(C^0_{ijk})a_{ik}^{hf}.
\] The intermediate associator cancels through its transition equation.
Proposition 9.2 proves independence from iterated restrictions and
carrier choices. Associativity and the identity laws also follow from
the Hom bijection, since both sides lift the same composite point and
actual spin maps. These arguments make Definition 9.3 a category and
recognition a fully faithful functor.

Corollary 7.8 already supplies essential surjectivity and inverse object
comparisons. Define the native functor on open arrows by the unique
lifts just constructed. Functoriality follows from uniqueness. The
naturality squares for the old unit and counit now commute for open
arrows because their two paths have the same recognized point and spin
maps. The old triangle identities concern isomorphisms and remain valid.
Recognition detects Cauchy arrows by their point images. Finally, an
inverse arrow would provide an inverse point map, so an isomorphism must
be surjective. If the point map is surjective, Theorem 7.7 supplies its
inverse full comparison. ∎

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:global-source-cauchy-embeddings}
\paperdisplaysection{9.3. Cauchy carriers and retained spacetime
domains}\label{cauchy-carriers-and-retained-spacetime-domains}
\pandocstatementheading{\protect\phantomsection\label{cor:global-cauchy-source-carriers}Corollary 9.5 (Cauchy comparisons and domain information).}

A Cauchy arrow induces a contact diffeomorphism of the entire ray spaces
and an invertible comparison of the entire native Cauchy carrier
algebras. For such an arrow the native operator \(F_f\) in the proof of
Theorem 9.4 can be represented by the whole-carrier operators of Theorem
5.3. The full source arrow is an isomorphism exactly when its point
embedding is surjective.

\emph{Proof.} Every maximal ray of the target meets its whole Cauchy
hypersurface contained in the image, so every target ray lies in the
retained ray domain. Causal convexity makes each intersection with the
image connected, and Proposition 3.6 therefore gives a diffeomorphism
onto the entire target ray space. Proposition 8.6 makes the image of any
source Cauchy carrier a whole target Cauchy carrier. Theorem 5.3 thus
applies to the two whole carriers in the formula. Cauchy arrows are
closed under composition: the second arrow sends the whole Cauchy
hypersurface contained in the first image to a whole Cauchy hypersurface
of the final target, again by Proposition 8.6. The full-source
isomorphism criterion is Theorem 9.4 and retains the actual point
domain. ∎

\pandocstatementheading{\protect\phantomsection\label{ex:global-cauchy-slab-domain}Example 9.6 (A Cauchy comparison with a smaller affine domain).}

Let \(M=\mathbb R^{1,3}\) with \(g=\mathrm dt^2-|\mathrm dx|^2\), its
standard orientations and a fixed spin structure, and let
\(U=(-1,1)\times\mathbb R^3\). The inclusion is a causally convex Cauchy
embedding. Choose \(\Sigma=\{t=0\}\) for both sources. Their homogeneous
ray carriers and native complete carrier algebras agree, and their
carrier comparison is the identity. Their entire point-labelled sources
differ: for the future affine normalization with \(\mathrm dt(K)=1\),
the realized interval of each ray is \((-1,1)\) in \(U\) and
\(\mathbb R\) in \(M\). The inclusion is consequently not a full-source
isomorphism.

\emph{Verification.} Monotonicity of \(t\) on future causal curves makes
the slab causally convex. The displayed hypersurface is Cauchy in both
spacetimes. The two scalar classes agree on \(U^2\) by restriction, so
their traces and complete roots on this common carrier agree. The null
lines have \(t=s\) after the stated normalization, giving the two
intervals. The point inclusion is not surjective, and Theorem 9.4 gives
the last conclusion. ∎

The full embedding correspondence now gives the comparison maps needed
for marked global developments. Ordinary-pair atlas presentations are
treated separately in §11--§12.

\protect\phantomsection\label{sec:global-maximal-source-development}

\section{10. Maximal globally hyperbolic source
developments}\label{maximal-globally-hyperbolic-source-developments}

The embedding theorem transfers the global Cauchy property of the vacuum
Einstein equation to normalized full sources. The classical existence
theorem is an external input: for smooth vacuum constraint data on a
connected three-manifold, the theorem of
\hyperref[ref-ChoquetBruhatGeroch1969]{Choquet-Bruhat and Geroch 1969}
gives a globally hyperbolic development receiving an
initial-data-preserving isometric embedding from every other such
development. We use the smooth formulation in
\hyperref[ref-Sbierski2016]{Sbierski 2016}, Theorem 2.8. No compactness
or completeness hypothesis on the initial Riemannian metric is imposed
there. We supply the actual spin extension and the source comparison
argument below.

\pandocstatementheading{\protect\phantomsection\label{def:global-marked-vacuum-data}Definition 10.1 (Marked vacuum data and source developments).}

A marked vacuum initial data set is \[
\mathfrak d=(\Sigma,h,K,P_\Sigma),
\] where \(\Sigma\) is a connected oriented smooth three-manifold, \(h\)
is a smooth Riemannian metric, \(K\) is a smooth symmetric two-tensor,
and \(P_\Sigma\) is an actual principal \(\operatorname{Spin}(3)\) lift
of the oriented \(h\)-orthonormal frame bundle. The data obey
\begin{equation}\protect\phantomsection\label{eq:global-marked-vacuum-constraints}{
R_h+(\operatorname{tr}_hK)^2-|K|_h^2=0,
\qquad
\operatorname{div}_hK-\mathrm d(\operatorname{tr}_hK)=0.
}\end{equation} Our sign convention is \(h=-\iota^*g\) and
\begin{equation}\protect\phantomsection\label{eq:global-initial-second-form-sign}{
K(X,Y)=-g(\nabla_{\iota_*X}n,\iota_*Y),
}\end{equation} where \(n\) is the future unit normal. Thus
\(K=\tfrac12\partial_t h_t\) when \(g=\mathrm dt^2-h_t\) in Gaussian
coordinates, as in Paper 3, Theorem 2.6
(\hyperref[ref-IsthmusSmooth2026]{Isthmus 2026c}). The initial
orientation and the future normal determine the spacetime orientation.

A \emph{marked source development} of \(\mathfrak d\) is a global
normalized full source \(S\) together with an embedding
\(\iota:\Sigma\to RS\) onto a whole smooth spacelike Cauchy hypersurface
and an actual principal \(\operatorname{Spin}(3)\) identification
\begin{equation}\protect\phantomsection\label{eq:global-initial-spin-marking}{
\beta:P_\Sigma\longrightarrow\iota^*P_{RS,n}.
}\end{equation} Here \(P_{RS,n}\) is the reduction of the actual Lorentz
spin bundle to frames whose future time vector is \(n\), and \(\beta\)
covers the spatial orthonormal-frame map induced by \(\iota\). The
induced metric and second fundamental form must be exactly \(h,K\). A
morphism is a full open comparison \((A,f,\widetilde f)\) satisfying
\begin{equation}\protect\phantomsection\label{eq:global-marked-development-arrow}{
f\iota_0=\iota_1,
\qquad
\widetilde f\,\beta_0=\beta_1.
}\end{equation} The latter equation is an equality of actual principal
maps on the marked initial reduction. Denote the resulting category by
\(\mathsf{Dev}_{\mathrm{src}}(\mathfrak d)\). Its geometric counterpart
\(\mathsf{Dev}_{\mathrm{geom}}(\mathfrak d)\) has the same initial
markings and physical-spin isometric embeddings as arrows. Lemma 3.5
shows that all these development arrows have causally convex image and
are Cauchy arrows.

\pandocstatementheading{\protect\phantomsection\label{lem:global-initial-spin-extension}Lemma 10.2 (Actual spin extension from a Cauchy marking).}

Let \((M,g,\iota)\) be an oriented and time-oriented globally hyperbolic
development of \((\Sigma,h,K)\). The prescribed \(P_\Sigma\) extends to
an actual Lorentz spin structure on \(M\) with an initial identification
\(\beta\). Any two such extensions have a unique frame-compatible
principal spin isomorphism that agrees with their initial
identifications.

If \(f:M_0\to M_1\) is a time-orientation-preserving isometric embedding
of two such marked developments with \(f\iota_0=\iota_1\), it has a
unique actual spin lift satisfying \(\widetilde f\beta_0=\beta_1\).

\emph{Proof.} Choose a smooth future timelike vector field on \(M\) and
multiply it by a positive smooth function so that its norm in a complete
auxiliary Riemannian metric is bounded. The resulting vector field \(X\)
is complete: bounded auxiliary speed gives a limit at any finite
flow-parameter endpoint, and the smooth local flow then extends the
orbit. Its orbits are also inextendible as unparametrized timelike
curves. If an orbit approached an endpoint in \(M\) as its flow
parameter tended to \(+\infty\) or \(-\infty\), it would eventually
remain in a flow box with \(X=\partial_r\). There \(r(s)=s+c\), which
cannot converge to an interior point of that box. Finite-parameter
endpoints have already been excluded by completeness. Every orbit
therefore meets \(\iota(\Sigma)\) once. Transversality and smooth
dependence of the flow show that
\begin{equation}\protect\phantomsection\label{eq:global-marked-cauchy-flow}{
\Phi:\mathbb R\times\Sigma\longrightarrow M,
\qquad
\Phi(s,x)=\operatorname{Fl}^X_s(\iota(x))
}\end{equation} is a diffeomorphism. It is a product identification
relative to the specifically marked hypersurface. Its other slices need
not be spacelike, and no such property is used.

On \(\iota(\Sigma)\), adjoining the future unit normal to a spatial
orthonormal frame identifies the Lorentz frame bundle with the extension
of the spatial frame bundle by \(\operatorname{SO}^+(1,3)\).
Correspondingly extend the prescribed principal bundle by its structure
group: \[
P^{\mathrm{Lor}}_\Sigma
=P_\Sigma\times_{\operatorname{Spin}(3)}
\operatorname{Spin}^+(1,3).
\] It has its actual double covering of the Lorentz frame bundle over
\(\iota(\Sigma)\). Levi-Civita parallel transport along the finite orbit
segment from \(\Phi(0,x)\) to \(\Phi(s,x)\) identifies that frame fiber
with the frame fiber over \(\Phi(s,x)\). It preserves the metric,
orientation and time orientation and depends smoothly on \((s,x)\).
Pulling \(P^{\mathrm{Lor}}_\Sigma\) to \(\mathbb R\times\Sigma\) and
using this frame identification defines the required principal spin
bundle over \(M\) and its actual initial marking.

For uniqueness, start with two extensions and their fixed identification
over the initial reduction. Equivariance extends that identification to
all Lorentz spin frames over \(\iota(\Sigma)\). Lift the same
frame-transport paths to the two spin double coverings. Unique path
lifting extends the initial comparison to a smooth frame-compatible
principal map over every orbit. Local covering charts show smoothness,
and uniqueness of path lifting makes it equivariant for the structure
group. Any two such comparisons differ by a continuous function with
values in \(\{+1,-1\}\). The function is one along the initial
hypersurface and hence on connected \(M\), so the comparison is unique.
In particular choices of the auxiliary timelike flow lead to uniquely
isomorphic marked extensions.

For the last assertion, pull the target spin structure back under the
frame map of \(f\). Its prescribed initial identification agrees with
the source marking after applying \(\beta_1\beta_0^{-1}\). The
uniqueness statement just proved supplies a unique comparison between
this pullback spin structure and the source structure. This is precisely
the required spin lift of \(f\). Its central sign is fixed by the
initial marking. ∎

\pandocstatementheading{\protect\phantomsection\label{lem:global-marked-development-uniqueness}Lemma 10.3 (Uniqueness of a marked development embedding).}

There is at most one morphism between two objects of
\(\mathsf{Dev}_{\mathrm{geom}}(\mathfrak d)\), and at most one morphism
between two objects of \(\mathsf{Dev}_{\mathrm{src}}(\mathfrak d)\).

\emph{Proof.} Suppose \(f_1,f_2:M_0\to M_1\) are two
time-orientation-preserving isometric embeddings agreeing with the
marked initial maps. Their values and differentials agree on the tangent
space to the initial hypersurface. Each differential also sends the
future unit normal to the same future unit normal. Hence their full
one-jets agree at an initial point.

Isometric immersions with the same one-jet at a point agree on a
connected domain, by Sbierski, Lemma 3.1
(\hyperref[ref-Sbierski2016]{Sbierski 2016}). The mechanism is geodesic
uniqueness: in a normal neighborhood of an agreement point, both maps
send each radial geodesic to the same target geodesic with the same
initial vector. The set where the maps and their differentials agree is
consequently open; it is closed by smoothness and is nonempty.
Connectedness gives \(f_1=f_2\) on \(M_0\).

Lemma 10.2 makes their actual spin lifts equal. The full Hom bijection
of Theorem 9.4 then makes two full source comparisons with these labels
equal. ∎

\pandocstatementheading{\protect\phantomsection\label{thm:global-maximal-source-development}Theorem 10.4 (Maximal globally hyperbolic source development).}

For every marked vacuum initial data set \(\mathfrak d\) of Definition
10.1, the category \(\mathsf{Dev}_{\mathrm{src}}(\mathfrak d)\) has a
terminal object \(S_{\max}(\mathfrak d)\). Its recognized spacetime is a
classical maximal globally hyperbolic development of \((\Sigma,h,K)\),
equipped with the actual spin extension and the initial marking of Lemma
10.2.

For every marked source development \(S\) there is a unique full source
embedding
\begin{equation}\protect\phantomsection\label{eq:global-maximal-source-universal-arrow}{
S\longrightarrow S_{\max}(\mathfrak d)
}\end{equation} preserving the initial point and spin markings. This
embedding preserves all complete fields, source and target associators,
evaluations and point connections on its image. It sends each source
incidence fiber to its actual interval inside the corresponding
maximal-development ray. Any two choices of \(S_{\max}(\mathfrak d)\)
have a unique full marked isomorphism.

\emph{Proof.} Apply the classical smooth maximal-development theorem
stated at the start of this section to obtain
\((M_{\max},g_{\max},\iota_{\max})\). Its usual signature can be changed
to \((+---)\) by multiplying the metric by \(-1\); the Levi-Civita
connection and Ricci tensor do not change, and the initial second-form
convention is the one in Definition 10.1. The initial orientation and
future normal provide the required spacetime orientation. Lemma 10.2
supplies a spin structure and actual initial marking. The native
construction of Corollary 7.8 gives a normalized full source with this
recognized geometry; transport the initial maps through its recognition
identification. Call the result \(S_{\max}(\mathfrak d)\).

Let \(S\) be any other marked source development. Its recognized
geometry is a smooth globally hyperbolic development of the same data by
Definition 10.1. The classical maximal property gives an initial-data-
and time-orientation-preserving isometric embedding
\(f:RS\to M_{\max}\). It preserves the spacetime orientation because it
preserves the marked spatial orientation and future normal. The image
contains \(\iota_{\max}(\Sigma)\), which is Cauchy in both the image and
\(M_{\max}\). Lemma 3.5 proves causal convexity of that image, so \(f\)
belongs to the embedding category of Theorem 9.4. Lemma 10.2 supplies
its unique actual spin lift matching the two initial markings. Theorem
9.4 now lifts this pair to a full source embedding
\(S\to S_{\max}(\mathfrak d)\).

Lemma 10.3 proves uniqueness of this full marked embedding. Thus
\(S_{\max}(\mathfrak d)\) is terminal. The complete-field assertion is
part of the full Hom theorem, and the assertion about ray intervals
follows from the fieldwise restriction used in its definition. Terminal
objects have unique mutually inverse marked arrows, proving independence
of all choices. ∎

\pandocstatementheading{\protect\phantomsection\label{cor:global-marked-development-correspondence}Corollary 10.5 (Correspondence of marked developments).}

Recognition and the native construction restrict to an equivalence
\begin{equation}\protect\phantomsection\label{eq:global-marked-development-equivalence}{
\mathsf{Dev}_{\mathrm{src}}(\mathfrak d)
\simeq
\mathsf{Dev}_{\mathrm{geom}}(\mathfrak d).
}\end{equation} It preserves and reflects maximal globally hyperbolic
developments. Changing the entire initial marking by an
orientation-preserving initial-data isometry with an actual
\(\operatorname{Spin}(3)\) lift gives the corresponding unique marked
comparison of maximal sources; the identity and composition laws follow
from uniqueness.

\emph{Proof.} Theorem 9.4 is fully faithful on the underlying open
comparisons. Restricting its Hom bijection to maps obeying the two
marking equations of Definition 10.1 gives full faithfulness on the
marked development categories. Every geometric marked development has a
native source, and its initial maps transport through the counit of
Corollary 7.8, giving essential surjectivity. Terminal objects are
preserved and reflected by this equivalence. For a change of initial
marking, regard the target marked development as a development of the
source data by precomposing its initial maps with that change. Theorem
10.4 gives the unique comparison; applying the inverse change gives its
inverse. Composition follows because two such composites preserve the
same actual initial marking. ∎

\pandocstatementheading{\protect\phantomsection\label{rem:global-maximal-source-scope}Remark 10.6 (Meaning of maximality).}

Theorem 10.4 transfers the classical Einstein maximal-development
theorem through the full source embedding correspondence. The terminal
property is relative to smooth globally hyperbolic developments of the
fixed marked data. It allows finite affine intervals and gives no
extension beyond a Cauchy horizon. Corollary 12.5 presents this object
by an atlas under the local coverage hypothesis.

\protect\phantomsection\label{sec:global-ordinary-pair-atlases}

\section{11. Ordinary-pair atlases and geometric
descent}\label{ordinary-pair-atlases-and-geometric-descent}

The independent full sources of §6--§10 need no ordinary-pair
presentation. To present a global source by ordinary data, we execute a
pair of classes in each chart. Each chart retains its whole input and
physical scale, while its comparisons are defined on the actual overlaps
of retained spacetime cores. The resulting global object is an atlas of
such executions; the different whole inputs are not identified outside
those cores.

Two local results from Paper 3 have different roles in this
construction. Its Theorem 7.11 gives the full comparison over a supplied
physical isometry and actual spin lift, after restricting to suitable
local representatives. This suffices for descent and for the comparison
of already supplied atlases. Its Theorem 5.7 supplies an ordinary-pair
presentation of an arbitrary smooth Ricci-flat germ and is used
separately for coverage. The latter theorem includes the protected
relative extension of Paper 3, Appendix B. Throughout this section those
results are inputs in the precise pinned revision listed in the
bibliography (\hyperref[ref-IsthmusSmooth2026]{Isthmus 2026c}).

\protect\phantomsection\label{sec:ordinary-atlas-local-comparisons}

\subsection{11.1. Executed charts and locally represented
comparisons}\label{executed-charts-and-locally-represented-comparisons}

An executed ordinary-pair chart consists of a display
\(P=(c,r,V,\mathfrak m)\) of Paper 3, Definition 8.1, together with its
retained actual domains. Here \[
c=(c_+,c_-)
\in H^1(\mathscr E_2^\bullet)
\oplus H^1(\mathscr E_{-6}^\bullet)
\] is a pair of degree-one classes in the actual coefficient complexes
of Paper 3, Proposition 3.7, on the flat initial sphere bundle
\(P_+T^*\mathbb R^3\simeq\mathbb R^3\times S^2\). The weighted
admissibility conditions are those of its §5.1. Here \(r>0\) is the
physical scale, \(V\) is its marked initial patch, and \(\mathfrak m\)
includes the actual spin marking and the retained spacetime point. The
whole pair is executed by Paper 3, Theorem 4.18, its derived initial
data are developed, and the numerical scale is restored by that paper's
Proposition 5.6. These operations supply the local metric, actual spin
structure, Cartan fields and finite-rank diagrams. Their local wave
enrichment and stored presentations are those of Paper 3, Definition
7.7.

Write \(W_P\) for a retained buffered wave parent and \(O_P\subset W_P\)
for the actual point core used as a chart. The parent and its carrier
markings satisfy Paper 3, Definition 6.12, with all null directions over
the core retained. The core may be further restricted, with buffered
parents retained for the necessary transverse transports. Such a
restriction may select a new spacetime marking inside its smaller core;
it retains the same whole input and executed fields. It is a nonempty
connected open four-manifold, and we may initially take it relatively
compact and globally hyperbolic in its executed geometry. Neither
\(O_P\) nor \(W_P\) denotes the whole \(\mathbb R^3\) domain of the
generating pair. Denote the executed complete local source, restricted
to these markings, by \(E P\).

\pandocstatementheading{\protect\phantomsection\label{lem:ordinary-atlas-local-comparison-sheaf}Lemma 11.1 (Comparisons on prescribed overlap domains).}

Let \(P,P'\) be executed charts. Suppose \(f:D\to D'\) is an actual
physical isometry between open subsets of their point cores, with a
specified actual principal spin lift. On \(D\) there is a unique locally
represented full comparison over these labels, in the following sense:
every point has a retained neighborhood on which the comparison is an
actual representative satisfying all full source equations of Paper 3,
Definition 7.7, and the representatives agree after restriction and
normalized presentation changes on common refinements. These locally
represented comparisons form a sheaf on the prescribed point domain.
They have identity, inverse, composition and restriction laws.

The representatives cover the prescribed domain of the physical and spin
maps; the retained neighborhoods may vary across it.

\emph{Proof.} At any \(p\in D\), re-mark the restricted source and
target displays at \(p\) and \(f(p)\) as in Paper 3, Definition 7.7. These spacetime marks are
auxiliary presentation labels; the whole pairs, their initial readouts
and the retained parent fields are unchanged. Restrict \(f\) and its
spin lift to sufficiently small common isometric neighborhoods and then
to the retained parents required by Paper 3, Theorem 7.11. That theorem
constructs a full lift, including the whole moving sky, all complete
coefficients, evaluation, both point connections and stored cells, on a
smaller neighborhood of that point. These neighborhoods cover \(D\).

For two representatives over the same actual point and spin maps, the
uniqueness part of that theorem identifies their germs at every point of
their common domain. Equality is therefore realized on a further cover
by smaller retained neighborhoods and compatible normalized presentation
changes. This is precisely the declared equivalence of local
representatives. A compatible collection over an open cover glues by
taking the union of its representatives; the overlap equivalence makes
the resulting collection well defined. The same local uniqueness proves
separatedness and uniqueness of this glued section. Thus the locally
represented comparisons form a sheaf. No one uniform shrinking of a
noncompact or disconnected overlap is required.

The local identity, inverse, composition and restriction laws are Paper
3, Theorem 7.11. They pass to these collections after common refinement.
Their principal spin maps compose as supplied. Every asserted identity
holds on the full point families of its local representative, not only
on evaluations at individual points. ∎

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:ordinary-atlas-records}
\paperdisplaysection{11.2. The atlas records and the quotient
tests}\label{the-atlas-records-and-the-quotient-tests}
\pandocstatementheading{\protect\phantomsection\label{def:global-ordinary-pair-atlas}Definition 11.2 (Globally admitted ordinary-pair atlas).}

An ordinary-pair atlas \(\mathcal P\) consists of executed charts and
overlap comparisons satisfying the following local and global
conditions.

\begin{enumerate}
\item
  It has a countable collection of executed charts \(P_i\) with actual
  cores \(O_i\), buffered parents \(W_i\), local metrics \(g_i\) at
  physical scale, and actual principal spin bundles
  \(P_i^{\mathrm{spin}}\). The metrics and bundles are read from those
  executions; they are not additional generating inputs.
\item
  For each ordered pair supply an open set \(O_{ij}\subset O_j\) and a
  diffeomorphism \(\theta_{ij}:O_{ij}\to O_{ji}\subset O_i\), with the
  identity, inverse and cocycle laws on their full defined domains.
  Empty overlaps are allowed. Supply actual principal spin maps
  \(\widetilde\theta_{ij}\) covering the corresponding frame maps and
  obeying the same laws as literal principal maps. On each \(O_{ij}\)
  supply a locally represented full comparison \(A_{ij}:E P_j\to E P_i\)
  of Lemma 11.1 over \((\theta_{ij},\widetilde\theta_{ij})\). Require
  \(A_{ij}A_{jk}=A_{ik}\) in that sheaf of comparisons wherever the
  compositions are defined. No component of an overlap is omitted.
\item
  Form the quotient \(X=(\bigsqcup_i O_i)/\!\sim\) generated by these
  point identifications. Test that the quotient maps
  \(\iota_i:O_i\to X\) are injective open maps and that the declared
  transition domains are exactly their overlaps:
  \begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-effective-chart-tests}{
  \iota_j^{-1}\bigl(\iota_i(O_i)\bigr)=O_{ij},
  \qquad
  \iota_i\theta_{ij}=\iota_j\quad\text{on }O_{ij}.
  }\end{equation} Require \(X\) to be connected and Hausdorff, and the
  family \(U_i=\iota_i(O_i)\) to be locally finite. The countable chart
  bases then make \(X\) second countable. These are global quotient
  tests, including exclusion of additional identifications caused by
  chains of overlaps.
\item
  The local full comparison tests identify the metric cone and physical
  density on overlaps. On the quotient charts of item 3 these agreeing
  cones define a cone field on \(X\). Require that field to be strongly
  causal and all its causal diamonds \(J^+(x)\cap J^-(y)\) to be
  compact. This is the global hyperbolicity test on \(X\).
\end{enumerate}

For the complete records in item 2, retain the source and target stored
associators. In a common local ray refinement, let \(a,b,c\) index the
stored charts within one executed source, and write its transitions as
\(\varphi^i_{ab},\tau^i_{ab},C^i_{abc}\). An overlap comparison from
chart \(j\) to chart \(i\) has algebra vertices \(k_{ij,a}\), module
vertices \(\Xi_{ij,a}\) and normalized edge units \(t_{ij,ab}\). Besides
its evaluation and all-section connection tests, it obeys
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-full-overlap-equations}{
\begin{aligned}
k_{ij,a}\varphi^j_{ab}
 &=\operatorname{Ad}(t_{ij,ab})\varphi^i_{ab}k_{ij,b},\\
t_{ij,ab}\varphi^i_{ab}(t_{ij,bc})C^i_{abc}
 &=k_{ij,a}(C^j_{abc})t_{ij,ac},\\
\Xi_{ij,a}\tau^j_{ab}
 &=t_{ij,ab}\tau^i_{ab}\Xi_{ij,b}.
\end{aligned}
}\end{equation} Thus the atlas cocycle is an equality of full
comparisons modulo their stated presentation changes. After one further
common refinement, equality of two representatives is expressed by their
actual normalized change-of-presentation units, transporting their
evaluations and connections at the same time. If \(U_{ijk}\) compares
\(A_{ij}A_{jk}\) with \(A_{ik}\), then in compatible vertex coordinates
\[
k_{ij}k_{jk}=\operatorname{Ad}(U_{ijk})k_{ik},
\qquad
\Xi_{ij}\Xi_{jk}=U_{ijk}\Xi_{ik},
\] and the edge units have the transformation law of Definition 7.2. On
quadruple overlaps the normalized changes obey
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-presentation-coherence}{
U_{ijk}U_{ikl}=k_{ij}(U_{jkl})U_{ijl}.
}\end{equation} These equations are required on their local
representatives and are preserved under refinement. Their uniqueness
follows from the normalized center calculation in Paper 3, Lemma 7.8, or
Lemma 7.3 here. The strict actual spin cocycle is separate: a sign in a
principal spin transition cannot be removed by a scalar presentation
cell.

\pandocstatementheading{\protect\phantomsection\label{prop:ordinary-atlas-geometric-descent}Proposition 11.3 (Geometric descent of a supplied atlas).}

Every atlas of Definition 11.2 determines a smooth oriented and
time-oriented globally hyperbolic Ricci-flat spacetime \(Q\mathcal P\)
at physical scale, with an actual principal spin structure. Its
underlying manifold is the tested quotient \(X\). Each \(\iota_i\) is an
actual physical-spin identification from the chart onto its image, and
the descended structure is unique with these identifications. The charts
and overlap maps supply the local inputs for descent.

\emph{Proof.} The injective open quotient maps and exact overlap tests
give an atlas on \(X\) whose coordinate changes are the supplied smooth
diffeomorphisms. The Hausdorff test and the countable union of the
images of countable chart bases make this a Hausdorff second-countable
smooth four-manifold. There is no additional local quotient by an
undisplayed transition. Connectedness is one of the global tests.

Every local representative of \(A_{ij}\) is a full source comparison.
Paper 3, Theorem 7.11, therefore recognizes its point map as a physical
isometry, including orientation, time orientation and numerical scale.
These are identities of smooth fields, so their validity on a cover of
\(O_{ij}\) proves them on the entire declared overlap. Thus the \(g_i\)
and orientations descend to unique smooth fields on \(X\). Lorentz
signature and Ricci flatness are local and are inherited from each
executed chart. Item 4 gives global hyperbolicity for the descended
cone. No assertion of global hyperbolicity follows from the quotient
topology alone.

Glue the principal bundles \(P_i^{\mathrm{spin}}\) by the actual maps
\(\widetilde\theta_{ij}\). The strict cocycle makes this equivalence
relation compatible with the principal action. On \(U_i\) the quotient
is identified with \(P_i^{\mathrm{spin}}\), so these local
trivializations make it a smooth principal
\(\operatorname{Spin}^+(1,3)\) bundle over \(X\). The frame-covering
maps agree under the derivative transitions, giving its actual double
cover of the descended oriented and time-oriented orthonormal frame
bundle. The central signs used in the gluing are retained. Standard
local bundle trivializations over the Hausdorff second-countable base
give a Hausdorff second-countable total space.

These local identifications also prove uniqueness: any descended metric
or principal bundle with the specified chart identifications agrees on
every member of the cover, and its transition maps are exactly the
supplied ones. Tensorial geometric and finite-rank diagrams glue through
the same physical-spin identifications. Carrier-dependent scales and
affine origins are compared by their specified changes. ∎

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:ordinary-atlas-arrows-descent}
\paperdisplaysection{11.3. Arrows and effective
descent}\label{arrows-and-effective-descent}
\pandocstatementheading{\protect\phantomsection\label{def:ordinary-atlas-embedding-category}Definition 11.4 (Atlas comparisons).}

Let \(\mathsf{PairAtl}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}\) have the
atlases of Definition 11.2 as objects. An arrow
\(\mathcal P\to\mathcal P'\) consists of a smooth open embedding
\(f:X\to X'\) with causally convex image, together with compatible
locally represented full comparisons between their executed charts over
\(f\). Concretely, refine the source point cover against the pullbacks
of target chart images. On a cover of each refined point domain supply a
full comparison over the map \(\iota_j'^{-1}f\iota_i\), with its actual
spin lift. Require the comparison diagrams with all source and target
transitions to commute in the sheaf of Lemma 11.1, with strict equality
of their actual point and spin maps. All stored equations are those in
Definition 11.2, on their actual local domains.

Representatives are identified by common point and ray refinements and
normalized presentation changes. Identified representatives have the
same point map and the same induced actual principal spin map. An atlas
refinement restricts its point cores and retains the whole input of the
parent chart, with its actual inclusion comparisons; refinements give
canonical isomorphisms in this category.

Composition uses the local full comparison composition after a common
refinement. The image condition is tested with the descended metric. It
is global: local isometry of individual pieces alone does not assert
injectivity or causal convexity of their assembled map. Restricting
atlas records to an arbitrary open set means restricting their point
charts and comparison sheaves; if its recognized geometry is globally
hyperbolic, each connected component gives an admitted atlas after an
appropriate locally finite refinement.

\pandocstatementheading{\protect\phantomsection\label{thm:ordinary-atlas-full-hom}Theorem 11.5 (Full Hom for supplied atlases).}

The construction \(Q\) of Proposition 11.3 extends to a fully faithful
functor
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-geometric-functor}{
Q:\mathsf{PairAtl}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}
\longrightarrow\mathsf{Vac}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}.
}\end{equation} For two supplied atlases its Hom map is a bijection onto
the physical isometric open embeddings with causally convex image and
specified actual spin lifts. It preserves restrictions and Cauchy
arrows.

\emph{Proof.} A supplied local full comparison recognizes the local
point map as a physical isometry. These equations hold on a cover of
\(X\), so the specified global embedding \(f\) is a physical isometry
onto its image. Compatibility with the atlas spin transitions makes its
local principal maps glue to one actual principal spin lift. The image
is causally convex by the arrow test and globally hyperbolic because it
is isometric to \(X\). Thus \(Q\) maps arrows to the stated geometric
arrows.

Conversely, let \((f,\widetilde f)\) be such a physical-spin embedding.
At each point select a source chart and a target chart containing its
image, and restrict to a point neighborhood on which both chart maps are
defined. Their actual geometric and spin identifications give the
prescribed local map between the executed sources. Lemma 11.1 supplies
its unique locally represented full lift. On overlaps the two
constructions differ only by the atlas transitions: after composing with
those transitions, they lie over the same actual physical and spin map.
Uniqueness in Lemma 11.1 makes the comparison diagram commute. The
normalized representative cells satisfy the stored two-associator
equations, with their usual composition formula, and their coherence is
the equation in Definition 11.2. The unique lifts on this cover
therefore glue to an atlas arrow over the given global map.

If two arrows have the same geometric and spin image, apply Lemma 11.1
on a common refinement. Their local representatives agree there in the
required quotient, hence define the same atlas arrow. This proves the
Hom bijection. Composition of geometric embeddings has causally convex
image by the argument in Theorem 9.4. The locally constructed lift of
the composite agrees with the composite of local lifts by their
uniqueness, proving functoriality and the category laws. Actual
principal maps compose before any scalar presentation quotient.
Refinement, restriction and changes of local carrier give the same
comparisons because they have the same actual labels. Cauchy arrows are
detected by the image of their point maps. ∎

\pandocstatementheading{\protect\phantomsection\label{prop:ordinary-atlas-effective-descent}Proposition 11.6 (Effective descent with the global admission tests).}

Let \(X\) be a connected Hausdorff second-countable smooth four-manifold
covered by open sets \(V_a\). On each \(V_a\) supply an ordinary-pair
atlas, with its quotient identified with \(V_a\), and compatible locally
represented full isomorphisms over the identity on overlaps. Require the
actual principal spin transitions to obey the strict cocycle and the
full comparisons to obey their normalized cell cocycle. If the descended
metric satisfies the global hyperbolicity test, these data descend to an
admitted ordinary-pair atlas on \(X\). Its restriction to each \(V_a\)
is isomorphic to the supplied atlas by comparisons compatible with the
original descent data. Compatible arrows over a fixed admissible global
point map descend uniquely.

\emph{Proof.} First apply Proposition 11.3 locally. The overlap
comparisons identify the metrics, orientations and physical densities on
the \(V_a\), so these smooth fields glue on the specified base \(X\).
Their actual spin maps glue the local principal bundles by the strict
cocycle. The resulting metric is Ricci-flat by locality and globally
hyperbolic by the stated test.

Collect the executed charts from the supplied atlases and restrict them
to smaller cores within the \(V_a\). The collected family covers \(X\).
On intersections of charts coming from different \(V_a\), compose their
local chart comparisons with the supplied descent comparison. Lemma 11.1
gives compatibility on refinements, and the given descent cocycle gives
the triple identity. Both the raw source associators and the normalized
comparison cells are transported by this composition.

We explain the countable locally finite choice of cores. A Hausdorff
second-countable manifold has countable locally finite relatively
compact refinements of open covers and shrinkings whose closures remain
in the corresponding refinement sets. Choose such a refinement of the
collected chart domains. Cover each compact closure in a shrinking by
finitely many smaller retained neighborhoods belonging to its selected
executed chart. The neighborhoods can be chosen inside the corresponding
locally finite refinement set, so their union is still locally finite
and countable and covers \(X\). All whole input pairs are retained
unchanged. The parent markings are restricted only where the common
local comparison construction requires it. If desired, strong causality
and a second local shrinking make these cores causally convex and
globally hyperbolic simultaneously in the descended metric and in their
executed parent; the two metrics agree on the local identification
domain.

The resulting quotient is the given \(X\): its chart maps are the actual
inclusions through the supplied identifications, so they are injective
and have precisely the declared overlaps. All quotient and causal tests
of Definition 11.2 hold. The local inclusion comparisons give the
isomorphisms to the original atlases, and their compatibility follows
from the same descent maps used to define the cross-chart transitions.

For arrows, the compatible local point maps already cover the stipulated
admissible global map. Their actual spin maps glue by their transition
equations. Theorem 11.5 gives the unique full atlas lift of that map and
spin lift; its restriction agrees with every supplied local arrow by
Lemma 11.1.\nobreak\kern1em∎

\protect\phantomsection\label{sec:ordinary-atlas-coverage}

\paperdisplaysection{11.4. Coverage and the geometric
equivalence}\label{coverage-and-the-geometric-equivalence}

\paperleadin{Common causal neighborhoods.} Let a physical isometry identify
open point neighborhoods in two globally hyperbolic spacetimes. Around a
chosen point, take a causally convex target neighborhood inside the
image, then a causally convex source neighborhood inside its preimage,
and finally a smaller globally hyperbolic target diamond inside the
latter image. A source causal curve joining points of the final preimage
stays in the intermediate source neighborhood. Its image therefore stays
in the final target diamond. The last diamond and its isometric preimage
are globally hyperbolic and causally convex in their respective ambient
spacetimes. The construction takes place inside the given isometry
domains.

\pandocstatementheading{\protect\phantomsection\label{thm:ordinary-atlas-geometric-equivalence}Theorem 11.7 (Coverage by ordinary-pair atlases).}

Assume Paper 3, Theorem 5.7, in addition to the execution and local full
comparison inputs above. Every object of
\(\mathsf{Vac}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}\) is the recognized
geometry of a globally admitted ordinary-pair atlas. Consequently \(Q\)
is an equivalence. Its inverse returns an atlas up to full comparison,
preserves actual principal spin maps and physical scale, and has natural
unit and counit comparisons satisfying both triangle identities.

\emph{Proof.} Let \((M,g,P_M)\) be a smooth globally hyperbolic
physical-spin spacetime. At each point choose a spacelike tangent plane
and a local actual spin marking. Paper 3, Theorem 5.7, produces a whole
ordinary pair, physical scale and an isometry germ from its execution to
the given metric germ, with the actual spin comparison. Choose an actual
representative of that germ on some open core and shrink within its
domain. This gives an executed chart and an actual physical-spin
identification with an open neighborhood in \(M\). Different points may
require different pairs, scales and widths.

Apply the common-neighborhood construction above to each of these chart
identifications. Further shrinking gives the retained buffers and
whole-sky carrier coverage of Paper 3, Definitions 6.12 and 8.1.

Choose a countable locally finite covering refinement as in the proof of
Proposition 11.6. Denote the actual chart identifications by
\(\iota_i:O_i\to U_i\subset M\), with their actual spin maps. On every
actual overlap set put
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-coverage-transitions}{
\theta_{ij}=\iota_i^{-1}\iota_j,
\qquad
\widetilde\theta_{ij}
=\widetilde\iota_i^{-1}\widetilde\iota_j.
}\end{equation} They satisfy the strict point and principal spin
cocycles on the entire defined overlaps, including disconnected ones.
Lemma 11.1 supplies the corresponding locally represented full
comparisons. Their triple law follows from uniqueness over these exact
maps, with the representative cells of Definition 11.2. The quotient is
\(M\), so its Hausdorff, second-countability and global hyperbolicity
tests hold. This constructs the required atlas with all its actual
labels.

Theorem 11.5 supplies full faithfulness, so \(Q\) is an equivalence. To
state its inverse comparisons, choose one such atlas \(K M\) and a
physical-spin identification \(b_M:QK M\to M\) for each object. For a
geometric embedding \(f:M\to N\), define \(Kf\) by the unique atlas lift
of
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-inverse-arrow}{
b_N^{-1} f b_M.
}\end{equation} The Hom bijection gives identities and composition. Its
counit is \(b\), and the unit at an atlas \(\mathcal P\) is the unique
arrow over \(b_{Q\mathcal P}^{-1}\). Applying \(Q\) to the naturality
diagrams and to both triangle identities gives the corresponding
identities of actual point and spin maps. Faithfulness proves them in
the atlas category, with all complete source fields and cells retained.
Changing the selections gives the unique natural comparison over the
corresponding \(b\) maps. ∎

\pandocstatementheading{\protect\phantomsection\label{rem:ordinary-atlas-dependency-scope}Remark 11.8 (The extension input for ordinary-pair coverage).}

The extension input used for coverage preserves the data on a smaller
initial disk and allows a decaying exterior tail; it does not prescribe
the exterior fields or asymptotic charges. Its family version uses one
selected extension whose finite weighted spatial and parameter estimates
hold on the initially fixed base neighborhood. These are the conclusions
of Paper 3, Theorem B.1, used in its Theorem 5.7 and Proposition 5.8.
Existence obtained separately at each higher Sobolev order would not
supply that same-branch family assertion.

\protect\phantomsection\label{sec:ordinary-atlas-global-completion}

\section{12. Global completion of ordinary-pair
atlases}\label{global-completion-of-ordinary-pair-atlases}

Let \(\mathfrak A\) be an admitted ordinary-pair atlas of §11. Denote
its recognized spacetime by \(M=Q\mathfrak A\), including the descended
numerical metric, orientations and actual spin bundle. Write \(P_i\) for
its ordinary-pair displays, \(O_i\) for their retained execution cores
and \(\iota_i:O_i\to M\) for the quotient charts. As in §11, the overlap
comparison \(A_{ij}\) goes from the \(j\)-display to the \(i\)-display
over \(\theta_{ij}\), with \(\iota_i\theta_{ij}=\iota_j\). The atlas
comparisons are actual local full comparisons, represented on retained
parents and taken modulo their normalized presentation changes and
refinements.

The chart squares need not cover \(M^2\), and a chart image need not be
causally convex in \(M\). We first descend the metric, then construct
its whole-product wave class by Theorem 4.4 and compare the local
kernels on common causally convex refinements.

\pandocstatementheading{\protect\phantomsection\label{def:ordinary-atlas-admitted-completion}Definition 12.1 (An admitted global completion).}

An admitted global completion of \(\mathfrak A\) consists of a global
normalized full source \(S\) of Definition 7.1, an actual physical-spin
isometry
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-completion-marking}{
b:RS\longrightarrow Q\mathfrak A,
}\end{equation} and compatible local full comparisons \(\eta_i\) from
the executed displays \(E P_i\) to the local fields of \(S\), over
\(b^{-1}\iota_i\) and its specified principal spin map. These
comparisons are invertible maps on their tested local domains, supplied
on a common refinement of the point cores. Their representatives obey
the full algebra, module, evaluation, point-connection, finite-rank and
normalized two-associator comparison equations of Paper 3, Definition
7.7 (\hyperref[ref-IsthmusSmooth2026]{Isthmus 2026c}). The target fields
are the actual restrictions of \(S\), expressed on retained conic
domains by the relative carrier comparisons of §8. On overlaps require
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-completion-overlaps}{
\eta_i A_{ij}=\eta_j
}\end{equation} in that full comparison quotient. Principal spin maps in
this identity agree as actual maps.

A morphism between two completions \((S_0,b_0,\eta^0)\) and
\((S_1,b_1,\eta^1)\) is a full source isomorphism \(A:S_0\to S_1\) such
that
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-completion-arrow}{
b_1RA=b_0,
\qquad
A\eta_i^0=\eta_i^1
}\end{equation} on their common local refinements, including the actual
spin maps. These objects and arrows form the completion groupoid over
the fixed admitted atlas.

\pandocstatementheading{\protect\phantomsection\label{thm:ordinary-atlas-admitted-completion}Theorem 12.2 (Existence and uniqueness of admitted global completion).}

Every supplied admitted ordinary-pair atlas has an admitted global
completion. Its completion groupoid is nonempty and has exactly one
arrow between every two objects. The global completion retains the
descended physical metric and actual spin bundle, both Weyl chiralities,
the whole point-labelled null incidence and realized affine domains, the
normalized finite-rank models, and the entire canonical wave packet with
its complete comparison records.

Its scalar class is the class of Theorem 4.4 on \(Q\mathfrak A\).
Uniqueness is within the independently admitted global sources: the
global wavefront or equivalent whole-Cauchy test of Definition 6.7 is
part of this assertion.

\emph{Proof.} The geometric descent result of §11 supplies a smooth
globally hyperbolic Ricci-flat spacetime \(M\) with actual spin. This
step uses the supplied geometric and principal-spin overlap equations
and the global causal tests of the atlas.

Apply the native construction of §3--§7 to \(M\). The full null phase is
formed from its metric, and its quotient by the actual maximal null
geodesics is identified with a whole Cauchy cosphere bundle by Theorem
3.2. This constructs its Hausdorff global ray space and connected
realized intervals; it does not assume that a direct quotient of local
ray charts has those properties. The finite-rank diagrams are the
tensorial canonical models of §6.3, with identity initial comparisons on
the entire Cauchy phase section. Theorem 4.4 constructs a global scalar
representative and its unique admitted class on \(M^2\). Theorems 5.3
and 5.5 construct its complete carrier algebra, point-labelled modules,
full evaluation and all-section point connections.

Choose a whole Cauchy carrier \(\Sigma_M\) for a presentation. On an
open conic cover of \(T^*\Sigma_M\setminus0\), use the restrictions of
the intrinsic native algebra and module sheaves, with identity
normalizations and identity native overlap cells. Each module chart is
defined on the entire point-labelled incidence above that ray chart, for
all \(p\in M\). Thus these are global normalization records satisfying
Definition 7.1. This supplies a global full source \(N M\) and its
physical-spin recognition map \(b:RN M\to M\). The construction of these
global records is separate from the comparison with the stored records
of the input displays.

For the local comparisons in Definition 12.1, fix a point of \(O_i\) and
a buffered wave parent \(W_i\) of its executed display. Apply the
common-neighborhood construction at the beginning of §11.4 to the chart
identification. The resulting \(V\subset\iota_i(O_i)\) is globally
hyperbolic and causally convex in \(M\), with causally convex preimage
in \(W_i\).

On this common parent, Corollary 4.6 and Paper 3, Definition 6.9 and
Theorem 6.10, identify the restriction of \([\Lambda_M]\) with the
display's canonical class. The independent enrichment tests of
Definition 6.23 of that paper impose the same kernel tests on the
retained wave parent, including the case of a displaced scalar carrier
(\hyperref[ref-IsthmusSmooth2026]{Isthmus 2026c}). Choose a level of a
smooth Cauchy time function on \(V\) through the compared central point,
giving a whole spacelike Cauchy surface \(\Sigma_V\). Choose a retained
disk \(D\) around the preimage of the compared central point in the
inverse image of \(\Sigma_V\) under \(\iota_i\). Choose a smaller point
core \(B\) about this point so that every selected null direction at a
point of \(B\) meets \(D\) in its interior with a positive buffer. This
follows from transversality at the central hit and compactness of the
full projective sky, as in Paper 3, Definition 6.12. Write \(\Sigma_i\)
for the original scalar carrier of the display. It may be displaced from
\(B\) and need not lie in the domain of \(\iota_i\).

In native carrier coordinates the scalar comparison is
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-local-completion-lift}{
F_{i,B}
=T^M_{\Sigma_M,\Sigma_V}\,
  C_{\iota_i}^{D}\,
  T^i_{D,\Sigma_i}.
}\end{equation} Here the first factor is the inverse relative carrier
comparison for \(V\subset M\), restricted to the conic directions over
\(\iota_i(D)\); the middle factor is actual half-density pushforward on
that disk; and the last factor is the display's own local carrier
comparison. All products are first formed with retained conic cutoffs.
No value of \(\iota_i\) on the displaced original carrier is required.
The relative comparison theorem and Paper 3, Theorem 6.14, give an
invertible graph-class map on the tested ray domain. Their evaluation
identities give
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-local-evaluation}{
F_{i,B}e_i(p)=e_M(\iota_i(p)),\qquad p\in B.
}\end{equation} The factors are independent of the evaluated point, so
the chain rule gives both point-connection identities on every algebra
and module section. They preserve the full homogeneous covector map,
internal adjoint, native half-density roots, phase transitions and
central-specialization diagrams. On the finite-rank part, the soldering
comparison and actual spin map identify the two canonical models. Their
selected states are compared using the actual contact and affine
normalizations of §3 and §8; no new initial value is inserted. These are
the tensorial and initialized comparisons of Paper 3, Propositions
7.4--7.5, and §6.3 above. The auxiliary disk \(D\) serves only as a
scalar carrier. The executed display retains its original maximal Cartan
data.

The comparison also retains the display's raw stored cells. In a local
stored ray chart \(\alpha\) of the \(i\)-display, write its
normalization records as \(n^i_\alpha,v^i_\alpha,u^i_{\alpha\beta}\).
The maps into the native global presentation have vertices and edge
units
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-local-stored-completion}{
\begin{aligned}
k^i_\alpha&=\operatorname{Ad}(F_{i,B})n^i_\alpha,\\
\Xi^i_\alpha&=F_{i,B}v^i_\alpha,\\
a^i_{\alpha\beta}&=F_{i,B}u^i_{\alpha\beta}F_{i,B}^{-1}.
\end{aligned}
}\end{equation} Substitution in the normalization edge equations gives
the algebra and module comparison equations. The normalization triple
identity gives
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-local-stored-triple}{
a^i_{\alpha\beta}a^i_{\beta\gamma}
=k^i_\alpha(C^i_{\alpha\beta\gamma})
  a^i_{\alpha\gamma}.
}\end{equation} The target here is native, with identity associator. The
displayed equation retains the input associator on its tested local
domain. For two stored completions the target associator also enters, as
in Theorem 7.7.

Different intermediate disks and different common causal parents yield
the same local full comparison. The carrier cocycles give this directly
in native coordinates. For each use of pointed local uniqueness, re-mark
the same executed displays at the currently compared spacetime point and
its image. This changes neither their whole ordinary pairs, physical
scales, initialized Cartan readouts nor actual spin bundles. One can
compose either comparison with the inverse of the other: the resulting
map is an automorphism of that admitted local display \(E P_i\) over
identity point and actual spin maps. Paper 3, Theorem 7.11, makes it the
identity on a smaller common core.

On a refined overlap, \(\eta_j^{-1}\eta_i A_{ij}\) is likewise an
automorphism of \(E P_j\) over the identity point and principal spin
maps. The same theorem makes it the identity, proving
\(\eta_i A_{ij}=\eta_j\) including the normalized stored cells.
Uniqueness on smaller cores glues these local maps as the sheaf of
comparisons used in §11. Thus \((N M,b,\eta)\) is an admitted
completion.

For two admitted completions, the actual physical-spin isometry
\(b_1^{-1}b_0:RS_0\to RS_1\) has one and only one full source lift \(A\)
by Theorem 7.7. On a common local refinement,
\((\eta_i^1)^{-1}A\eta_i^0\) is an automorphism of \(E P_i\) over
identity point and actual spin maps. The local full Hom uniqueness just
used makes it the identity. Hence \(A\eta_i^0=\eta_i^1\) on every such
refinement, and \(A\) is the unique completion arrow. This proves the
assertion about the completion groupoid.

Finally, the geometric identification sends both supplied scalar classes
to globally admitted classes for the same metric on \(M\). Theorem 4.4
identifies them modulo \(C^\infty(M^2)\). Compare Example 4.7. ∎

\pandocstatementheading{\protect\phantomsection\label{prop:ordinary-atlas-completion-full-hom}Proposition 12.3 (Completion of the supplied full atlas comparisons).}

Choose one admitted completion \(\mathcal C\mathfrak A\) for each
admitted atlas, with its marking \(b_{\mathfrak A}\). Every full atlas
arrow \(a:\mathfrak A\to\mathfrak B\) has a unique full source embedding
\[
\mathcal C a:\mathcal C\mathfrak A\longrightarrow\mathcal C\mathfrak B
\] whose local restrictions coincide with the supplied atlas arrow
through the completion comparisons. These assignments form a fully
faithful functor
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-completion-functor}{
\mathcal C:
\mathsf{PairAtl}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}
\longrightarrow
\mathsf{FullSrc}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}.
}\end{equation} It preserves and reflects Cauchy arrows and
isomorphisms. A different choice of completions gives a unique
compatible natural isomorphism.

\emph{Proof.} The atlas arrow consists of compatible actual local full
comparisons. Their point and principal spin maps descend by §11 to the
causal physical-spin open embedding \(Q a\). Theorem 9.4 gives the
unique full source lift with
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-completed-arrow-readout}{
R(\mathcal C a)
=b_{\mathfrak B}^{-1}(Q a)b_{\mathfrak A}.
}\end{equation} It remains to verify that this constructed arrow
realizes the supplied local data. On a common point refinement, compose
an input chart's completion map with \(\mathcal C a\), and compare this
composite with the supplied atlas arrow followed by the output chart's
completion map. The two actual point and spin maps agree by the
displayed formula. Compose with the inverse output comparison, so that
both resulting maps have the already executed input and output displays
as endpoints. Paper 3, Theorem 7.11, makes these full local maps equal.
This proves compatibility with the supplied local arrows, including
their stored comparison cells.

Conversely, let \(A:\mathcal C\mathfrak A\to\mathcal C\mathfrak B\) be a
full source embedding. Its actual point and spin maps transport through
the two \(b\) maps to a causal embedding between the atlas bases. Refine
the source chart cores so that each image is contained in a target
chart. On a further common causal refinement, compose the source
completion comparison, the restriction of \(A\), and the inverse target
completion comparison. These are actual full local source maps between
the two executed displays. The completion overlap equations and the
coherence of restriction in Proposition 9.2 make them agree on overlaps
with the atlas transition maps. Hence they define an atlas arrow \(a\).
Its completed arrow equals \(A\) by Theorem 9.4. If two atlas arrows
have the same completion, their local maps agree after these same
invertible comparisons, so the arrows are equal in the atlas refinement
category. This proves full faithfulness directly on the supplied
comparison maps.

Identity and composition follow either by this local construction or by
applying the faithful recognition functor to the displayed arrow
formula. The image property defining a Cauchy arrow, and surjectivity of
the point embedding defining an isomorphism, are preserved by the
marking isometries. Theorem 12.2 supplies the unique comparison between
two chosen completions over each atlas. The two paths in its naturality
square agree locally with the same supplied atlas arrow and therefore
agree globally by Theorem 9.4. ∎

\pandocstatementheading{\protect\phantomsection\label{thm:ordinary-atlas-full-source-equivalence}Theorem 12.4 (Ordinary-pair atlases and global full sources).}

Assume the ordinary-pair coverage theorem of Paper 3, Theorem 5.7, with
its stated execution, physical-scale and actual-spin conclusions. Then
the functor in Proposition 12.3 is an equivalence. In particular there
are equivalences
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-global-correspondence}{
\mathsf{PairAtl}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}
\simeq
\mathsf{FullSrc}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}
\simeq
\mathsf{Vac}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}.
}\end{equation} The atlas inverse uses local ordinary pairs with their
own whole exterior inputs and physical scales. The inverse comparisons
preserve the actual point and affine domains, spin maps, both Weyl
chiralities, finite-rank fields, full evaluation, point connections,
native roots and stored associators.

\emph{Proof.} Proposition 12.3 gives full faithfulness. Let \(S\) be a
global normalized full source. Apply the coverage construction of
Theorem 11.7 to its recognized spacetime \(RS\). It gives an admitted
ordinary-pair atlas \(\mathcal L S\) and an actual physical-spin
isometry
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-inverse-geometry}{
d_S:Q\mathcal L S\longrightarrow RS.
}\end{equation} This is the step that uses Paper 3, Theorem 5.7, and the
protected extension result used in its proof. The local full comparisons
are constructed by Paper 3, Theorem 7.11, and satisfy the atlas overlap
equations by its uniqueness. Theorem 7.7 now lifts
\(d_S b_{\mathcal L S}\) to a unique full isomorphism
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-inverse-counit}{
\varepsilon_S:\mathcal C\mathcal L S\longrightarrow S.
}\end{equation} Composing the atlas comparisons into
\(\mathcal C\mathcal L S\) with \(\varepsilon_S\) supplies compatible
full local comparisons into \(S\) over the maps \(d_S\iota_i\). Thus
\(S\), marked over \(Q\mathcal L S\) by \(d_S^{-1}\), is an admitted
completion of this atlas. Theorem 12.2 identifies \(\varepsilon_S\) with
its unique completion comparison. Consequently atlas completion recovers
the independently supplied global source in its complete comparison
category, including its original stored records. This proves essential
surjectivity.

For completeness, the inverse can be made functorial with actual local
arrows. For a source embedding \(A:S\to S'\), use the local completion
comparisons and \(A\) on common causal refinements to construct the
atlas maps from \(\mathcal L S\) to \(\mathcal L S'\) as in the converse
direction of Proposition 12.3. Their recognized map is \[
Q(\mathcal L A)=d_{S'}^{-1}(RA)d_S.
\] Their identity and composition laws follow from the corresponding
actual maps and full local uniqueness. The counit \(\varepsilon\) is
natural by Theorem 9.4. Define the unit
\(\zeta_{\mathfrak A}:\mathfrak A\to\mathcal L\mathcal C\mathfrak A\) by
the local full lift of
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-inverse-unit}{
Q\zeta_{\mathfrak A}
=d_{\mathcal C\mathfrak A}^{-1}b_{\mathfrak A}^{-1}.
}\end{equation} Existence and uniqueness of this atlas arrow is the full
atlas Hom theorem, Theorem 11.5. Its maps are the local comparisons
already constructed between the two presentations of the same
physical-spin source. The actual point and spin maps in
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-inverse-triangles}{
\varepsilon_{\mathcal C\mathfrak A}\,
  \mathcal C(\zeta_{\mathfrak A})=I_{\mathcal C\mathfrak A},
\qquad
\mathcal L(\varepsilon_S)\,\zeta_{\mathcal L S}=I_{\mathcal L S}
}\end{equation} cancel using the displayed formulas for \(b,d\) and the
arrow readouts. Faithfulness of \(R\) and of \(Q\), respectively, proves
both triangle identities. All maps used in the cancellation are the full
maps, so their actual principal spin labels and stored normalization
cells are retained. The second equivalence in the statement is Theorem
9.4. ∎

\pandocstatementheading{\protect\phantomsection\label{cor:ordinary-atlas-maximal-development}Corollary 12.5 (Maximal developments in ordinary-pair atlases).}

Under the coverage hypothesis of Theorem 12.4, let
\(\mathsf{Dev}_{\mathrm{atl}}(\mathfrak d)\) be the category of admitted
ordinary-pair atlases whose recognized spacetime is supplied with the
initial point and actual spin markings of Definition 10.1. Its arrows
are the full atlas embeddings preserving those markings. Then completion
induces an equivalence
\begin{equation}\protect\phantomsection\label{eq:ordinary-atlas-marked-development-equivalence}{
\mathsf{Dev}_{\mathrm{atl}}(\mathfrak d)
\simeq
\mathsf{Dev}_{\mathrm{src}}(\mathfrak d).
}\end{equation} In particular this atlas category has a terminal object
presenting the maximal globally hyperbolic source development of Theorem
10.4. Every other marked atlas development has one and only one full
atlas embedding into it, and its completed embedding is the universal
source embedding of that theorem.

\emph{Proof.} Transport the initial point and principal spin maps
through the marking \(b_{\mathfrak A}\) of each completion. The full Hom
bijection of Proposition 12.3 restricts to arrows satisfying both
marking equations of Definition 10.1. The atlas construction of Theorem
12.4 supplies a representing atlas for every marked global source, and
its counit transports the same markings. This proves the stated
equivalence. The terminal source object of Theorem 10.4 therefore has a
terminal atlas representative. Full faithfulness makes its universal
arrow unique, including its actual initial spin lift. ∎

\protect\phantomsection\label{sec:common-cauchy-wave-families}

\section{13. Wave families on a common Cauchy
manifold}\label{wave-families-on-a-common-cauchy-manifold}

Consider a smooth finite-dimensional family of metrics on one spacetime
manifold with one hypersurface that is spacelike and Cauchy for every
metric. The global estimates needed for this extension are local on
compact sets of parameters and endpoints. A compact set of endpoints has
a common compact Cauchy shadow, even when the common Cauchy hypersurface
is noncompact. We first prove this support statement and then construct
the scalar family by double Cauchy evolution of a uniformly classical
family of complete initial kernels.

\paperblockheading[0pt]{Common causal control.}

\pandocstatementheading{\protect\phantomsection\label{def:common-cauchy-metric-family}Definition 13.1 (A smooth family with a common Cauchy hypersurface).}

Let \(B\) be a finite-dimensional parameter manifold, \(M\) a fixed
smooth connected four-manifold, and \(\Sigma\subset M\) a fixed smooth
embedded hypersurface. A common-Cauchy metric family is a jointly smooth
family \(g_\lambda\), \(\lambda\in B\), of time-oriented Lorentzian
metrics of signature \((+---)\) such that every \((M,g_\lambda)\) is
globally hyperbolic and \(\Sigma\) is spacelike and Cauchy for every
member. The future coorientation of \(\Sigma\) varies continuously, and
hence is fixed on each connected parameter neighborhood. No compactness
or completeness of the induced spatial metrics is assumed. The scalar
results below do not require \(\operatorname{Ric}(g_\lambda)=0\).

Fix smooth positive background densities to identify the distribution
spaces while differentiating in \(\lambda\). Physical volume densities
and the field and future-normal half-density traces are then smooth
coefficient factors in these identifications. The wave operator is
\(P_\lambda=\Box_{g_\lambda}\). Write
\(\gamma_{0,\lambda},\gamma_{1,\lambda}\) for the physical traces on the
common \(\Sigma\).

Every estimate is on compact parameter sets
\(L\Subset\operatorname{int}L'\Subset B\) and compact spacetime, spatial
and angular sets with larger buffered parents. The family and those
parents are fixed before the requested derivative or homogeneous
coefficient orders. A constant may depend on finitely many stronger
coefficient seminorms and on positive coordinate, hyperbolicity,
noncharacteristic and phase-inverse margins. No uniform constant over
all of a noncompact spacetime is required.

\pandocstatementheading{\protect\phantomsection\label{lem:family-compact-cauchy-parents}Lemma 13.2 (Common compact Cauchy shadows and strips).}

Let \(g_\lambda\) satisfy Definition 13.1. For compact \(L\subset B\)
and compact \(K\subset M\), the union over \(\lambda\in L\) of
\begin{equation}\protect\phantomsection\label{eq:family-common-causal-strips}{
\begin{aligned}
&J^+_{g_\lambda}(K)\cap\Sigma,
\qquad J^-_{g_\lambda}(K)\cap\Sigma,\\
&J^+_{g_\lambda}(K)\cap J^-_{g_\lambda}(\Sigma),
\qquad J^-_{g_\lambda}(K)\cap J^+_{g_\lambda}(\Sigma)
\end{aligned}
}\end{equation} is contained in one compact subset of \(M\). The compact
parent can be enlarged to a compact neighborhood with a positive buffer.
Near each parameter value, a smooth time function for the base metric
with zero surface \(\Sigma\) remains temporal for the nearby metrics on
this enlarged parent. Moreover, near every \((\lambda_0,p)\) there is a
fixed open point neighborhood \(D\) that is causally convex and globally
hyperbolic for every sufficiently nearby \(g_\lambda\), with a fixed
spacelike Cauchy disk. These choices do not depend on a subsequent
differentiation order.

\emph{Proof.} First fix \(\lambda_0\). Choose an auxiliary Riemannian
norm on \(TM\). The set of \(g_{\lambda_0}\)-causal vectors of auxiliary
norm one based at \(K\) is compact. Include both time orientations and
both timelike and null vectors, with the null boundary included. The
maximal geodesic with any such initial vector meets \(\Sigma\) exactly
once. It is inextendible as an unparametrized causal curve: the endpoint
argument in Theorem 3.2 applies to every nonzero causal tangent, using
the compact closed ball of causal directions normalized by a local
temporal differential. A causal endpoint in \(M\) would give a finite
nonzero limiting affine tangent and an extension of the geodesic. The
Cauchy property therefore gives a hit at a finite affine parameter.

Every hit is transverse because \(\Sigma\) is spacelike. Smooth
dependence for the geodesic ordinary differential equation and the
implicit function theorem give a smooth hit time on a neighborhood of
each initial vector and of \(\lambda_0\). This neighborhood can include
vectors that are not causal for the base metric; transversality is an
open condition. Shrink it with compact closure so that the entire
segment from its initial point to its continued hit is defined on a
compact flow domain. Finitely many such neighborhoods cover the compact
normalized causal initial set. For all sufficiently nearby \(\lambda\),
every normalized \(g_\lambda\)-causal vector over \(K\) lies in their
union. Otherwise a convergent sequence of normalized vectors would limit
to a \(g_{\lambda_0}\)-causal vector outside that union. The segment
images from the finitely many compact flow domains lie in one compact
subset of \(M\).

These geodesic segments also control arbitrary causal strips. For
example, if \(z\in J^-_{g_\lambda}(K)\cap J^+_{g_\lambda}(\Sigma)\) and
\(z\ne p\in K\) with \(z\le_{g_\lambda}p\), global hyperbolicity gives a
maximizing causal geodesic from \(z\) to \(p\). We use the Avez--Seifert
statement in Minguzzi, Theorem 4.123
(\hyperref[ref-Minguzzi2019]{Minguzzi 2019}). Reverse this segment from
\(p\) and normalize its initial tangent in the auxiliary norm. Its
continuation meets \(\Sigma\) after it has passed \(z\): a hit before
\(z\) would put \(z\) on the past side of a Cauchy hypersurface,
contrary to \(z\in J^+(\Sigma)\). Equivalently, the two components of
\(M\setminus\Sigma\) are its chronological future and past, and a causal
curve crosses \(\Sigma\) only once. Thus \(z\) lies on one of the
controlled initial-to-hit segments. The case \(z=p\) is included by
adding \(K\). Reversing time proves the other strip assertion, and their
endpoints contain both Cauchy shadows.

A finite cover of the compact parameter set \(L\) by the neighborhoods
just obtained gives one compact union. Enlarge it slightly inside \(M\)
to obtain the stated buffer. Bär--Ginoux--Pfäffle, Theorem 1.3.13,
supplies a Cauchy temporal function \(t_0\) for \(g_{\lambda_0}\) with
\(\Sigma=t_0^{-1}(0)\) (\hyperref[ref-BarGinouxPfaeffle2007]{Bär, Ginoux
and Pfäffle 2007}). Its differential is uniformly timelike on the
enlarged compact parent. Joint smoothness preserves that positive margin
for nearby \(\lambda\). The function need not be temporal for those
metrics outside this parent.

For the final local assertion, start with a compact neighborhood \(K\)
of \(p\). Every causal curve between two points of \(K\) lies in the
union of the two strips just bounded: split it at its possible unique
crossing of \(\Sigma\). It is therefore contained in one common compact
set \(C\). On that set, after a parameter restriction there is \(c>0\)
such that \(\mathrm dt_0(v)\ge c|v|_{\mathrm{aux}}\) for every future
causal tangent. Its auxiliary length is at most \(c^{-1}\) times the
difference of the endpoint \(t_0\) values. Choose a coordinate
neighborhood \(V\) of \(p\), and then a smaller endpoint neighborhood
\(N\Subset V\cap\operatorname{int}K\) whose oscillation in \(t_0\) is
less than \(c\) times its auxiliary distance to the complement of \(V\).
Every ambient causal curve with endpoints in \(N\) consequently remains
in \(V\).

After reducing \(V\) and the parameter neighborhood, choose one constant
Lorentz cone in its coordinates strictly wider than all the
\(g_\lambda\) future cones. A sufficiently small double cone \(D\) for
this constant metric has closure in \(N\). An ambient
\(g_\lambda\)-causal curve between two points of \(D\) first stays in
\(V\), by the preceding length estimate, and is then causal for the
constant wider cone. Convexity of that cone's double cone forces it to
stay in \(D\). Thus \(D\) is causally convex in every nearby spacetime.
It is globally hyperbolic because the ambient spacetime is globally
hyperbolic and its causal diamonds between points of \(D\) remain in
\(D\).

Take the constant cone coordinates so that \(D=\{|s|+|x|/a<\delta\}\)
and the wider causal speed is \(a\). Its middle disk \(s=0\) is
spacelike for all the narrower metrics. A future causal curve in the
part \(s<0\) has \(|\mathrm dx/\mathrm ds|\le a\) and cannot reach the
expanding side boundary before the middle disk: the positive gap
\(a(\delta+s)-|x|\) cannot decrease to zero. It has an interior limit at
\(s=0\) if it has not already extended there. The reverse argument
applies in \(s>0\). Hence every inextendible causal curve in \(D\) meets
the middle disk once. This supplies the common Cauchy disk. ∎

\paperblockheading[0pt]{Evolution with parameters.}

\pandocstatementheading{\protect\phantomsection\label{lem:family-smooth-cauchy-evolution}Lemma 13.3 (Smooth Cauchy evolution with metric parameters).}

Suppose the Cauchy data \(f_{0,\lambda},f_{1,\lambda}\) on \(\Sigma\)
and the forcing \(F_\lambda\) on \(M\) are jointly smooth, without
support assumptions. Their unique smooth solutions of
\begin{equation}\protect\phantomsection\label{eq:family-inhomogeneous-cauchy-problem}{
P_\lambda u_\lambda=F_\lambda,
\qquad
\gamma_{j,\lambda}u_\lambda=f_{j,\lambda}
\quad(j=0,1)
}\end{equation} are jointly smooth on \(B\times M\). For every compact
\(L\Subset\operatorname{int}L'\) and compact output set \(K\), each
finite mixed output seminorm is bounded by finitely many input and
metric seminorms on common compact parents, and the inverses of their
retained positive margins. The statement also holds with further smooth
passive variables.

\emph{Proof.} For each fixed parameter, existence and uniqueness are
Lemma 2.5. Fix a parameter \(\lambda_0\) and enlarge the compact output
set \(K\) slightly. Lemma 13.2 gives a compact set \(C\) containing the
causal strips of this enlargement to \(\Sigma\) for the parameters in a
fixed compact neighborhood of \(\lambda_0\). Choose compactly supported
smooth cutoffs of the initial data and forcing that agree with them on
neighborhoods of the corresponding shadows and strips. Choose
\(\chi\in C_c^\infty(M)\) with \(0\le\chi\le1\), equal to one on a
neighborhood of \(C\) and of these cutoff supports. These choices are
made before any derivative order is prescribed.

Put \(g_0=g_{\lambda_0}\). Let \(t_0\) be a smooth Cauchy temporal
function for \(g_0\) with \(\Sigma=t_0^{-1}(0)\), as in Lemma 13.2.
Cauchy temporal stability gives a smooth Lorentzian metric \(\bar g\)
whose future cones strictly contain those of \(g_0\) and for which
\(t_0\) is still Cauchy temporal (\hyperref[ref-Minguzzi2019]{Minguzzi
2019}, Theorem 4.122). Define
\begin{equation}\protect\phantomsection\label{eq:family-auxiliary-metric}{
\widetilde g_\lambda
=g_0+\chi(g_\lambda-g_0).
}\end{equation} On the compact support of \(\chi\), Lorentzian signature
and strict containment of the future cones in those of \(\bar g\)
persist for all sufficiently nearby \(\lambda\). Outside this set
\(\widetilde g_\lambda=g_0\), so both properties hold globally. The
differential \(\mathrm dt_0\) is temporal for every auxiliary metric. An
inextendible auxiliary causal curve has no endpoint in \(M\) and is also
\(\bar g\)-causal; the Cauchy property for \(\bar g\) therefore makes
its \(t_0\) range all of \(\mathbb R\). Thus every \(S_t=t_0^{-1}(t)\)
is a whole Cauchy surface for every \(\widetilde g_\lambda\).

Let \(\widetilde u_\lambda\) solve the auxiliary wave equation with the
cutoff data and forcing, using their physical traces for
\(\widetilde g_\lambda\). On the region where the data cutoffs are
supported, the auxiliary and original metrics agree. For each fixed
\(\lambda\), the difference between the original solution and
\(\widetilde u_\lambda\) has zero initial data on the relevant shadow
and zero \(P_\lambda\) forcing near the entire original strip. Finite
propagation therefore identifies the two solutions on a fixed
neighborhood of \(K\). This argument uses the original strips; no
containment of the wider metric's strips in \(\operatorname{supp}\chi\)
is required.

Choose \(T>0\) so that the output set and the supports of the cutoff
data and forcing lie in \(t_0^{-1}((-T,T))\). Let \(S\) be their compact
union. Finite propagation for the auxiliary equations and cone inclusion
put all their solution supports, on this slab, in
\begin{equation}\protect\phantomsection\label{eq:family-common-propagation-set}{
Q=\bigl(J^+_{\bar g}(S)\cap t_0^{-1}([0,T])\bigr)
\cup\bigl(J^-_{\bar g}(S)\cap t_0^{-1}([-T,0])\bigr).
}\end{equation} This set is compact: apply Lemma 2.1 for \(\bar g\) with
the two Cauchy surfaces \(S_{-T}\) and \(S_T\), separating future and
past propagation. Its future part is closed under further future
propagation within the slab, and its past part has the corresponding
past property. Thus the differentiated forcing used below has the same
support control at every order. Enlarge \(Q\) to a compact neighborhood
for coefficient estimates. Integrate the wave energy over the entire
slices \(S_t\). The solutions are supported in \(Q\), so integration by
parts has no spatial boundary term. A fixed product trivialization of
the Cauchy temporal foliation and a finite coordinate cover of \(Q\)
give, for every integer \(s\ge0\),
\begin{equation}\protect\phantomsection\label{eq:family-local-energy-estimate}{
\mathcal E_s(\widetilde u;t)
\le C_s\left(
\mathcal E_s(\widetilde u;t_*)
+\int_{\min(t,t_*)}^{\max(t,t_*)}
\|\widetilde P_\lambda\widetilde u(r)\|_{H^s(S_r)}\,\mathrm dr
\right),
}\end{equation} for either time direction, where
\(\widetilde P_\lambda=\Box_{\widetilde g_\lambda}\). On these compact
supports, \(\mathcal E_s\) is uniformly equivalent to the field's
\(H^{s+1}\) norm plus the \(H^s\) norm of its coordinate-time
derivative. The scalar energy identity, commutation with spatial
derivatives and Gronwall's inequality give the estimate. Coordinate
partitions contribute lower-order commutators that are included in the
same estimate. Its constants use finitely many coefficient derivatives
and inverse hyperbolicity margins on the fixed compact set. Increasing
\(s\) does not alter the slices, supports or cutoffs. This is the linear
energy calculation of Paper 3, Lemma 2.13, now applied on full slices
with common compact support (\hyperref[ref-IsthmusSmooth2026]{Isthmus
2026c}).

Apply this estimate first to the difference of two auxiliary solutions.
It gives continuity in every finite lower Sobolev norm once the required
stronger spatial norms are retained. A first parameter difference
quotient has a candidate limit solving \[
\widetilde P_\lambda v_a
=\partial_{\lambda^a}\widetilde F_\lambda
-(\partial_{\lambda^a}\widetilde P_\lambda)
\widetilde u_\lambda,
\] with differentiated initial data. Convert the physical traces to
field and coordinate-time data before taking these differences; the
conversion coefficients are smooth in \(\lambda\) and uniformly
nondegenerate on the initial support. Subtracting the candidate equation
from the quotient equation makes its forcing and initial errors tend to
zero in each required finite norm. The same energy estimate proves
convergence of the quotient to \(v_a\).

At higher parameter orders the differentiated auxiliary equation has the
same triangular form, with operators of order at most two acting on
lower parameter derivatives. At each fixed order only finitely many
stronger spatial norms are required. The quotient argument and induction
therefore give actual parameter derivatives at every order, on the same
support set \(Q\). Time derivatives are recovered from the equation,
whose coordinate-time leading coefficient has a uniform positive lower
bound on \(Q\). Sobolev embedding yields joint smoothness and mixed
\(C^m\) estimates for \(\widetilde u\).

Equality with the original solutions near \(K\) now proves their joint
smoothness there. In the original variables their differentiated
equation is
\begin{equation}\protect\phantomsection\label{eq:family-parameter-differentiated-wave}{
P_\lambda\partial_\lambda^\beta u_\lambda
=\partial_\lambda^\beta F_\lambda
 -\sum_{0<\alpha\le\beta}
  {\beta\choose\alpha}
  (\partial_\lambda^\alpha P_\lambda)
  \partial_\lambda^{\beta-\alpha}u_\lambda.
}\end{equation} Every finite auxiliary coefficient seminorm uses
finitely many seminorms of the original metric family and \(g_0\) on the
chosen compact parents, together with the fixed cutoff derivatives. The
energy estimates consequently give the asserted finite dependence for
the original solution. Additional passive variables are included as
parameters that do not change the wave operator. Finally, a finite cover
of \(L\) by these parameter neighborhoods gives the statement on the
prescribed compact parameter set. ∎

\pandocstatementheading{\protect\phantomsection\label{lem:family-cauchy-kernels}Lemma 13.4 (Cauchy kernels, test transposes and double evolution).}

Let
\(\mathcal U_\lambda=(\mathcal U_{0,\lambda},\mathcal U_{1,\lambda})\)
denote exact Cauchy evolution from the physical half-density traces on
\(\Sigma\). Its kernels form a smooth distribution-valued family. On
every common compact parent they have uniform classical Fourier integral
representatives on the two null branches, modulo a remainder smooth
jointly in the parameter and both kernel variables. Both spatial
endpoint covectors of each branch are nonzero. Their parameter covectors
are those of the varying phases and need not vanish.

Let \(\phi_\lambda\) be a jointly smooth family of spacetime tests whose
supports lie in a common compact subset of \(M\) on each compact
parameter set. Then the transpose \(\mathcal U_\lambda^t\phi_\lambda\)
is jointly smooth and supported, on each compact parameter set, in one
compact subset of \(\Sigma\). This map has finite seminorm bounds on
those compact sets. Consequently a smooth distribution-valued initial
matrix \(A_\lambda\) has an exact double evolution
\begin{equation}\protect\phantomsection\label{eq:family-double-cauchy-evolution}{
\mathcal E_\lambda(A_\lambda)
=\sum_{i,j=0}^1
 (\mathcal U_{i,\lambda}\otimes\mathcal U_{j,\lambda})
 (A_\lambda)_{ij}.
}\end{equation} It is a smooth distribution-valued family with that
double Cauchy matrix. Double evolution takes a jointly smooth initial
matrix to a jointly smooth spacetime kernel. No support or growth
condition on that smooth matrix is required.

\emph{Proof.} Lemma 13.3 gives smooth dependence of the exact solution
on a fixed compactly supported smooth initial test and finite seminorm
bounds for its parameter derivatives. The parameter version of the
Schwartz kernel theorem, or its proof by testing on finite sums of
tensor-product functions and using those bounds, gives a smooth
distribution-valued kernel family on \(M\times\Sigma\).

We give the uniform microlocal refinement. In a short cylinder over the
initial hypersurface use the normal coordinates of the varying metric,
obtained by a smooth geodesic flow with a fixed inverse margin. Paper 3,
Theorem 6.6, constructs the selected normal operator \(Q_+\) with
physical principal symbol \(iH\) and its field parametrix \(E_+\). Its
scalar construction applies to a smooth Lorentzian collar without the
Einstein equation, as specified in that paper's §6.4. Since the scalar
wave coefficients are real, physical kernel conjugation gives the
opposite operators \(Q_-=\overline{Q_+}\) and \(E_-=\overline{E_+}\),
with principal normal symbol \(-iH\). The opposite full operator is not
defined by the formula \(Q_-=-Q_+\).

The two initialized field-normal columns form the matrix \[
\begin{pmatrix}I&I\\-Q_+&-Q_-\end{pmatrix}.
\] Its weighted principal determinant is \(2iH\), so it has an inverse
in the uniform complete matrix calculus. Composing the two field
parametrices with this inverse produces the two columns of a full Cauchy
parametrix, initialized by the identity modulo joint smoothing. The
eikonal equations and initialized transport equations have coefficients
smooth in the parameter. On compact unit-frequency patches, ordinary
differential equations and the implicit function theorem give their
phases on one common smaller time interval. The leading amplitude is
initialized and nonzero. Every next amplitude solves a linear transport
equation with forcing from finitely many earlier amplitudes and
coefficient derivatives. Parameter-dependent asymptotic summation gives
actual uniform classical kernels with jointly smoothing equation and
initial errors. This uses the proof of Paper 3, Proposition 6.11, and
its finite-calculus Lemma 6.4: their phase, transport and summation
steps use smooth coefficients and the retained margins, which are
supplied here by Lemma 13.2 and the local Gaussian flow. The
source-collar hypothesis of that proposition is thus replaced here by
these explicitly verified scalar hypotheses
(\hyperref[ref-IsthmusSmooth2026]{Isthmus 2026c}).

The difference between this parametrix and exact evolution is jointly
smooth on the retained local Cauchy domain. Construct the correction
there from its smooth kernel-valued forcing and initial errors using the
localized energy construction of Lemma 13.3, retaining the
initial-coordinate variable as passive. Every coordinate cutoff is one
on the required domain of dependence. Its commutator may be singular
outside that domain, but does not enter this correction or its retained
output; it is not treated as a globally smooth forcing. At each fixed
parameter, local distributional Cauchy uniqueness from Lemma 2.2
identifies the correction with the difference of the two kernels on the
smaller domain. Testing on initial and spacetime variables verifies
equality of the smooth distribution-valued families. This proves joint
smoothness of the local remainder rather than inferring it from separate
smoothness at each parameter.

For a compact output set, use the auxiliary common-Cauchy family of
Lemma 13.3 on a parameter neighborhood. It agrees with \(g_\lambda\) on
a neighborhood of the original common causal strips and is dominated by
one fixed globally hyperbolic metric \(\bar g\) with Cauchy temporal
function \(t_0\). Multiply the initial variable by a compactly supported
cutoff equal to one near the initial shadows of a slightly larger output
set. Domain of dependence identifies the resulting exact kernels with
the original kernels near the retained outputs. On a finite \(t_0\)
interval, the supports of all these compact-data solutions are contained
in one compact \(\bar g\)-causal propagation set. Every whole level
\(\Sigma_t=t_0^{-1}(t)\) is a Cauchy hypersurface for the auxiliary
family.

Subdivide the interval into finitely many short slabs, constructing each
local parametrix on a slightly larger time interval. On each initial
level, cover the relevant compact initial support by finitely many
smaller coordinate disks inside larger disks and choose a partition of
unity. Choose the time step so that the entire \(\bar g\)-causal
propagation of each smaller support during that slab lies inside its
larger coordinate cylinder. Construct the full two-branch Cauchy
parametrix there, using the invertible field-normal matrix above.
Multiply its output by a cutoff equal to one near that entire causal
propagation and supported inside the cylinder. The cutoff commutator is
jointly smoothing: the known canonical relations of the constructed
short parametrix, with its initial partition factor, do not meet the
derivative support of that cutoff. Its equation and initial errors are
therefore jointly smooth on the whole short-slab product. Summing the
finite partition gives the full short Cauchy parametrix for the retained
compact initial support.

Extend these smooth error kernels from the larger time interval using a
temporal cutoff equal to one on the retained closed slab. Apply Lemma
13.3 to the auxiliary family with that slab's initial whole slice as
Cauchy surface and the initial kernel coordinate passive. Exact Cauchy
uniqueness identifies this jointly smooth correction with the short
exact-minus-parametrix difference. At each intermediate whole level
insert a spatial cutoff equal to one near the common compact support of
the propagated exact data. The exact Cauchy evolution factors through
these whole levels, and replacing every short exact factor by its full
parametrix plus the jointly smooth correction produces a finite product.
Every term containing a correction is jointly smooth: all spatial
supports in the compositions are compact, both spatial endpoint
covectors of the short phase kernels are nonzero, and integration by
parts retains that conclusion after every finite parameter derivative.
The same construction with a variable last time gives the
spacetime--initial kernel, rather than only its traces at the
subdivision times.

The remaining finite product is decomposed conically, retaining both the
field and normal rows of each Cauchy matrix. To identify its relations,
let \(Q_{k,+,\lambda}\) and \(Q_{k,-,\lambda}\) be the complete normal
operators in Gaussian collars of an intermediate whole slice. The
Riccati factorization makes the two traces of an incoming branch equal,
modulo joint smoothing, to the column
\((I,-Q_{k,\pm,\lambda})^{\mathrm T}\) applied to its field kernel. With
\begin{equation}\protect\phantomsection\label{eq:family-intermediate-branch-splitting}{\begin{gathered}
\mathsf B_{k,\lambda}
=\begin{pmatrix}I&I\\-Q_{k,+,\lambda}&-Q_{k,-,\lambda}\end{pmatrix}, \\
\mathsf B_{k,\lambda}^{-1}
 \begin{pmatrix}I\\-Q_{k,\pm,\lambda}\end{pmatrix}
=\iota_\pm, \\
\iota_+=\begin{pmatrix}I\\0\end{pmatrix},\quad
\iota_-=\begin{pmatrix}0\\I\end{pmatrix},
\end{gathered}}\end{equation} the full normal splitting annihilates the other
component to every order. These are identities of smooth coefficient
families, so the uniform classical remainder estimates remove all
sign-switching terms jointly. The surviving compositions continue one of
the two spacetime characteristic branches through every intermediate
level. They therefore give the two full null-flow relations, with no
additional broken-path relations. Uniform graph composition supplies
their classical phase descriptions, and the compactly supported
smoothing terms already treated give a jointly smooth remainder on the
entire retained product. Caustics and multiple rays between base points
require several conic phase charts; all their cotangent contributions
are included. The auxiliary parent, spatial partitions, subdivision and
cutoffs are fixed before the coefficient and derivative orders. A finite
cover of the compact parameter set completes the construction.

Pair a local oscillatory kernel with a smooth compact spacetime test.
Its nonzero spacetime covector makes the phase nonstationary in that
test variable. Integration by parts gives arbitrary inverse powers of
the frequency, uniformly on each compact parameter and
initial-coordinate set. Any specified parameter derivative costs
finitely many frequency powers, which are absorbed by further
integrations. The paired kernel is consequently jointly smooth in the
initial and parameter variables. Its exact support lies in
\(J_{g_\lambda}(\operatorname{supp}\phi_\lambda)\cap\Sigma\) by finite
propagation. On a compact parameter set, apply Lemma 13.2 to the common
compact spacetime support of the tests. This gives one compact initial
support for all their transposes. The localized oscillatory estimates,
together with the joint smooth remainder estimates, give the stated
continuity in test-function seminorms.

To define the double evolution, apply the two transpose Cauchy operators
to a spacetime test kernel. Their common compact support and smoothness
put the result in the test-function space of \(\Sigma\times\Sigma\),
with smooth parameter dependence and finite seminorm bounds. Pair it
with \(A_\lambda\). This defines the displayed smooth
distribution-valued family. The exact equations and the four trace
identities hold for each parameter and hence as family identities. If
the initial matrix is jointly smooth, Lemma 13.3 first evolves one
variable with the other spatial variable passive, then the second
variable with the first spacetime variable passive. Its common compact
support control localizes each output product before either step. The
resulting function is jointly smooth in all variables. ∎

A related formula is available under stronger support hypotheses. For
metric variations supported in a fixed compact set between two Cauchy
surfaces of a spatially compact spacetime, Strohmaier identifies the
parameter covector of the Cauchy evolution kernel by integrating the
metric variation along each null geodesic
(\hyperref[ref-Strohmaier2026]{Strohmaier 2026}, §3.1).

\paperblockheading[0pt]{The joint Cauchy and wave classes.}

\pandocstatementheading{\protect\phantomsection\label{prop:family-global-cauchy-class}Proposition 13.5 (A uniform global complete Cauchy class).}

There is a canonical family of complete Cauchy matrix classes on
\(\Sigma\), with orders \[
\begin{pmatrix}-1&0\\0&1\end{pmatrix},
\] and a jointly classical Hermitian representative \(A_\lambda\) whose
kernel support is proper in both spatial factors, uniformly on compact
parameter sets. Its local complete class is the physical matrix of Paper
3, Theorem 6.10. Every two such constructions differ by a matrix smooth
on all of \(B\times\Sigma\times\Sigma\). Each prescribed finite list of
homogeneous coefficients and its mixed derivatives is bounded by
finitely many metric and coordinate seminorms on fixed larger compact
parents and their positive margins.

\emph{Proof.} Around a point of \(B\times\Sigma\), choose fixed spatial
coordinates on the common initial surface and the Gaussian normal
coordinates of the metric family on a common short collar. Smooth
geodesic dependence and a positive inverse margin give these coordinates
on a retained parent. In those coordinates the Riccati and charge
recursions of Paper 3, Theorem 6.6 and Proposition 6.7, produce smooth
classical coefficient families \(Q_\lambda,R_\lambda\) and the complete
matrix
\begin{equation}\protect\phantomsection\label{eq:family-local-cauchy-factorization}{
A^{\mathrm{can}}_\lambda
=J_\lambda R_\lambda^{-1}J_\lambda^{\dagger},
\qquad J_\lambda=\begin{pmatrix}I\\-Q_\lambda\end{pmatrix}.
}\end{equation} At each homogeneous degree the new coefficient is
obtained by finitely many differentiations and division by the positive
nonzero leading symbol. The Gaussian coordinate changes and the physical
trace factors have finite differentiated ordinary differential equation
bounds. Thus every finite coefficient list has the asserted finite
dependence. The uniform symbol summation and finite-calculus statements
are Paper 3, Lemma 6.4 and Proposition 6.11
(\hyperref[ref-IsthmusSmooth2026]{Isthmus 2026c}). The common causal
parents in Lemma 13.2 permit the local joint-kernel uniqueness argument
on overlaps, or one may use the coordinate covariance of these complete
Cauchy recursions. It identifies the local classes modulo joint
smoothing, not merely pointwise smoothing.

Use a locally finite smooth partition on \(B\times\Sigma\) subordinate
to the resulting coordinate parents and apply the construction of Lemma
4.2 with these parameter-dependent coefficients. All spatial cutoffs can
be multiplied by one fixed smooth cutoff equal to one near the diagonal
and supported in a closed relation proper over both factors of
\(\Sigma\times\Sigma\). Such a relation can be chosen using bounded
distance in a complete auxiliary Riemannian metric. Locally finite
quantization then gives a global kernel family with that common support
property. Near every diagonal point its full symbol is the canonical
symbol, because the local class differences are jointly smoothing and
the partition sums to one. Away from the diagonal every term is jointly
smooth, and local finiteness preserves this property. The two
conclusions show that any two resulting matrix families differ by a
globally jointly smooth matrix. Hermitian symmetrization preserves the
support and complete class.

The recursive formulas bound any fixed finite coefficient list and its
derivatives in terms of finitely many input seminorms. The cutoff
sequence realizing the entire symbol can depend on all its coefficients,
so this bound concerns the complete class. ∎

\pandocstatementheading{\protect\phantomsection\label{thm:family-global-canonical-wave}Theorem 13.6 (Canonical wave class modulo joint smoothing).}

For a common-Cauchy family there is a unique class
\begin{equation}\protect\phantomsection\label{eq:family-global-wave-class}{
[\Lambda]\in
\mathcal D'(B\times M\times M)\big/
C^\infty(B\times M\times M)
}\end{equation} with the following admission properties. It has uniform
classical oscillatory representatives on retained compact phase charts,
its wave equations and commutator hold modulo jointly smooth kernels,
and its joint wavefront set satisfies
\begin{equation}\protect\phantomsection\label{eq:family-global-joint-positive-relation}{
\operatorname{WF}(\Lambda)\subset
\left\{(\lambda,p,q;\sigma,\xi,-\eta):
(p,\xi;q,\eta)\in\mathcal C_{g_\lambda}^+\right\}.
}\end{equation} Both spacetime endpoint covectors in this condition are
nonzero. The parameter covector \(\sigma\) is allowed to be nonzero;
pure parameter singularities are excluded. The kernel equations are
\begin{equation}\protect\phantomsection\label{eq:family-global-wave-admission}{
P_{\lambda,p}\Lambda,\ P_{\lambda,q}\Lambda
\in C^\infty(B\times M^2),
\qquad
\Lambda-\Lambda^T+iE_\lambda
\in C^\infty(B\times M^2),
}\end{equation} where \(E_\lambda\) is the physical
retarded-minus-advanced scalar kernel of the fiber metric. It is itself
a smooth distribution-valued family. A representative of the admitted
class is
\begin{equation}\protect\phantomsection\label{eq:family-global-wave-construction}{
\Lambda_\lambda=\mathcal E_\lambda(A_\lambda),
}\end{equation} with \(A_\lambda\) from Proposition 13.5. This
representative is an exact Hermitian bisolution and depends smoothly on
\(\lambda\) as a distribution. The class is independent of the
coordinate parents, partitions, symbol realizations and common Cauchy
presentation used in its construction.

For the four-trace characterization, take a family \(K_\lambda\) in the
parameter-dependent oscillatory calculus used in Lemma 13.4, with the
following local requirements. On retained compact phase charts its
representatives, modulo a kernel smooth jointly in \((\lambda,p,q)\),
are finite sums of oscillatory integrals with smoothly parameterized
nondegenerate homogeneous phases and classical amplitudes. Smooth
dependence of an amplitude is measured in the local classical symbol
topology: the differentiated homogeneous coefficients and the remainder
after each finite truncation satisfy their symbol estimates uniformly on
compact parameter and coordinate sets, after every prescribed finite
number of parameter derivatives. Differentiating the phase incurs the
corresponding finite order loss. On the critical sets, the two spacetime
endpoint covectors are nonzero and null for \(g_\lambda\); no frequency
sign or common bicharacteristic is prescribed for the two endpoints.
Require both \(P_{\lambda,p}K\) and \(P_{\lambda,q}K\) to be smooth
jointly in the parameters and endpoints. Then \(K_\lambda\) has the
admitted joint class if and only if its four traces on the entire common
\(\Sigma\times\Sigma\) have the canonical family class of Proposition
13.5 modulo joint smoothing.

The joint wavefront condition gives well-defined parameter fibers and
smooth dependence into distributions: after multiplying by a compact
point test and pushing forward the point variables, a nonsmooth
parameter covector would require a joint wavefront covector with both
spacetime components zero. Thus the family formulation and
joint-distribution formulation agree for these admitted kernels. It is
natural under supplied smooth families of physical isometric open
embeddings with causally convex image between common-Cauchy families.
Naturality is an equality modulo kernels smooth jointly in the
parameters and both point variables.

\emph{Proof.} Lemma 13.4 defines the double evolution on the whole
product and makes it a smooth distribution-valued family. It has zero
wave residuals and the initial matrix \(A_\lambda\). Hermitian symmetry
follows from the Hermitian initial matrix and real scalar Cauchy
evolution. The physical volume and trace-density factors depend smoothly
on the parameter and are retained in this statement.

First identify the commutator family without making a
parameter-dependent choice of states. Its universal double Cauchy matrix
is \[
J_{\mathrm{KG}}=
\begin{pmatrix}0&-I\\I&0\end{pmatrix}.
\] For each fixed metric, the causal propagator has this matrix and is
an exact bisolution, by the Green normalization used in §4 and Paper 3,
Lemma 6.8. Distributional Cauchy uniqueness therefore identifies
\begin{equation}\protect\phantomsection\label{eq:family-causal-kernel-construction}{
E_\lambda=\mathcal E_\lambda(J_{\mathrm{KG}}).
}\end{equation} The right-hand side is a smooth distribution-valued
family by Lemma 13.4. This proves the asserted family regularity of the
actual causal kernels. In the initial matrix calculus, the local charge
identities give \[
A_\lambda-A_\lambda^{\mathrm T}+iJ_{\mathrm{KG}}
\in C^\infty(B\times\Sigma^2),
\] where matrix transposition also exchanges its two spatial variables.
The identity holds jointly near the diagonal by the uniform local
construction and off the diagonal by the joint smoothness of the Cauchy
kernels there. Double evolution of this matrix is jointly smooth by
Lemma 13.4. This gives the global commutator equation.

We next prove the joint frequency condition on the entire spacetime
product. Fix compact parameter and endpoint sets. Lemma 13.2 supplies
the common original causal strips and initial shadows, and Lemmas
13.3--13.4 compare the exact evolutions with finite compositions of full
two-branch short Cauchy parametrices on whole common Cauchy levels.
Their remainder is smooth jointly on the entire retained products. The
auxiliary and original metrics and physical traces agree on a
neighborhood of the retained initial shadows. Their complete normal-root
recursions therefore agree there; the inserted initial cutoffs are one
on a larger neighborhood, so their commutators with those roots are
smoothing on the retained initial conic sets. In the initial
factorization of Proposition 13.5, the column \(J_\lambda\) initializes
only the selected spacetime branch. At each short step the two
field-normal columns have separated elliptic normal roots. Expressing
the incoming selected solution in this full Cauchy splitting gives zero
opposite-branch coefficient at every homogeneous order. Equivalently,
its opposite symbol solves the homogeneous transport recursion with zero
initial values, as in Lemma 5.2. These equalities hold for the smooth
coefficient families on the retained parameter neighborhood. Uniform
classical asymptotic estimates therefore make the opposite remainder
jointly smoothing. This branch argument is applied before an endpoint
trace can make two projected carrier graphs intersect. The full-product
remainder statement of Lemma 13.4 ensures that no additional wavefront
points lie outside the composed relations.

For the paired kernel, stationary matching at the common initial carrier
requires the same point and the same tangential covector in the two
factors, since the intervening initial complete operator has the
diagonal canonical relation. The selected lifts therefore give two
nonzero spacetime covectors on one selected null bicharacteristic. On a
retained phase patch their frequency is comparable to each nonzero
endpoint covector. Parameter derivatives of the phases are homogeneous
of degree one with bounded coefficients on the compact unit-frequency
charts, so
\begin{equation}\protect\phantomsection\label{eq:family-parameter-frequency-control}{
|\sigma|\le C(|\xi|+|\eta|)
}\end{equation} there, with a constant for that retained chart. In
particular these phases produce no pure parameter covector.

The unmatched terms are jointly smoothing. Insert conic cutoffs on the
initial and intermediate carriers before composition. On compact
supports away from the matching equations, a rescaled phase gradient has
a fixed nonzero lower bound. For comparable dyadic frequencies,
integration by parts gives arbitrary inverse powers of their scale. For
noncomparable neighboring frequencies, differentiation in their common
spatial variable separates the two covectors, and one integrates first
at the largest unmatched scale. Every prescribed endpoint or parameter
derivative costs finitely many powers of frequency. More integrations
absorb that loss, after which the dyadic sums converge with the required
derivatives. These are the uniform composition and remainder arguments
of Paper 3, Lemma 6.4 and the retained mixed-kernel construction
following Proposition 6.11 (\hyperref[ref-IsthmusSmooth2026]{Isthmus
2026c}). The finite compact cover proves the condition at all endpoint
pairs, including pairs outside every single original local wave parent.
Jointly smooth corrections from the exact Cauchy construction do not
alter it.

For uniqueness, subtract two admitted joint kernels and call the
difference \(D\). The commutator equation makes \(D-D^T\) jointly
smooth. Hence \(D\) and \(D^T\) have the same joint wavefront set. The
first lies in the selected relation displayed above; transposition
carries that relation into the opposite spacetime frequency component.
Both endpoint covectors are nonzero, so the two sets are disjoint
regardless of the parameter covector. Thus \(D\) is jointly smooth. This
argument would not exclude a pure parameter singularity if the
nonzero-spacetime-covector condition were omitted.

For the Cauchy characterization, the uniform characteristic phase
calculus permits successive physical field and normal traces on the
fixed spacelike \(\Sigma\). A nonzero null endpoint covector cannot be
its timelike conormal, and its tangential restriction is nonzero.
Restricting the smooth phase families therefore gives smooth
distribution-valued families of the one-sided and double traces, with
uniform classical remainders. Suppose first that the four traces of
\(K_\lambda\) have the canonical family class, and subtract the
constructed \(\Lambda_\lambda\). The difference \(D_\lambda\) has
jointly smooth residuals \(F_p=P_{\lambda,p}D_\lambda\) and
\(F_q=P_{\lambda,q}D_\lambda\), and jointly smooth four-trace matrix.
Put \(d_i=(\gamma_{i,\lambda}\otimes I)D_\lambda\). Its second-variable
forcing is \((\gamma_{i,\lambda}\otimes I)F_q\), which is jointly
smooth, and its two second-variable Cauchy data are the given smooth
double traces.

Apply Lemma 13.3 with the first spatial variable passive to construct a
jointly smooth kernel \(w_i(\lambda,x,q)\) with those forcing and data.
For each fixed \(\lambda\), the fixed-metric distributional Cauchy
uniqueness of Lemma 2.6, with \(x\) passive, gives
\(d_{i,\lambda}=w_{i,\lambda}\). Both sides are smooth
distribution-valued parameter families, so the equality holds jointly.
Next use Lemma 13.3 in the first spacetime variable, with \(q\) passive,
to construct a jointly smooth \(w(\lambda,p,q)\) from forcing \(F_p\)
and first-variable Cauchy data \(w_0,w_1\). Fixed-parameter uniqueness
again identifies \(D_\lambda=w_\lambda\). Thus \(D\) is jointly smooth,
proving the forward implication. Conversely, an admitted family differs
jointly smoothly from the constructed one by the preceding uniqueness
proof, and taking its four traces gives the canonical family class. At
no step is the parameter-dependent wave operator commuted through an
integration in its metric parameter.

A different construction on the same Cauchy surface has initial
difference jointly smooth by Proposition 13.5, and hence final
difference jointly smooth by Lemma 13.4. A construction using another
common Cauchy presentation satisfies the same global admission
properties, so uniqueness identifies its class modulo joint smoothing
with the one constructed above.

Finally, a supplied smooth family of causal isometric embeddings gives
an open embedding of the total point manifolds over the parameter base.
Pullback of the joint distribution is therefore defined. The
differential may mix a parameter covector with the derivatives of the
point embedding, which is permitted by the joint wavefront condition;
its spacetime covectors remain the nonzero selected null covectors.
Causal convexity identifies the intrinsic null relations and the
physical causal kernels in each fiber. The latter identity holds as a
smooth distribution-valued family by the causal-kernel construction
above. Pullback consequently satisfies all the joint admission tests,
and uniqueness proves naturality. ∎

\paperblockheading[0pt]{Estimates at finite orders.}

\pandocstatementheading{\protect\phantomsection\label{prop:family-wave-finite-estimates}Proposition 13.7 (Finite coefficients on fixed common parents).}

Fix compact parameter and endpoint sets, a finite retained coordinate
and phase cover of their null relations, and the common compact causal
and initial parents of Lemma 13.2. These domains can be chosen before
the homogeneous depth \(J\), coordinate and angular derivative order
\(m\), and parameter derivative order \(q\). For a prescribed finite
list \(\mathcal Y\) of canonical Cauchy coefficients, phase functions
and wave-transport amplitude coefficients, there are a finite input
order \(N\) and a finite locally bounded function \(F_{J,m,q}\) such
that
\begin{equation}\protect\phantomsection\label{eq:family-global-wave-finite-estimates}{
\|\mathcal Y\|_{J,m,q;L}
\le F_{J,m,q}\left(
\mathcal N_N(g;L'\times\text{larger parents}),
\mathfrak m^{-1}\right).
}\end{equation} The margins \(\mathfrak m\) include the selected
coordinate, hyperbolicity, spacelike, inverse, phase and domain-buffer
margins. Fixed auxiliary partitions and coordinate maps are included
among the chosen parent data. Increasing the requested orders changes
the finite norms and bound, not the selected spacetime or parameter
neighborhood.

\emph{Proof.} On a retained Gaussian parent the complete Cauchy
coefficients are finite recursive expressions from Proposition 13.5.
Their prescribed derivatives therefore have finite bounds from the
metric family and its inverse margins. The normalized null flows and
transverse hits solve smooth ordinary differential equations on the
compact segment domains of Lemma 13.2. Each finite variation obeys a
linear variational equation with forcing from finitely many lower
variations and metric derivatives. Gronwall's inequality and the
retained transverse inverse give the finite phase bounds.

At each homogeneous depth the amplitude solves a linear transport
equation along these same fixed rays. Its forcing uses finitely many
previous coefficients and finite derivatives; differentiating the
equation in the parameter and coordinate variables preserves this finite
triangular structure. The finite sequence of short propagators uses
finite-depth stationary phase and composition formulas, so each output
coefficient still involves only finitely many input coefficients and
derivatives. The coordinate and angular covers are already finite and
buffered. Combining these bounds proves the estimate.

Parameter differentiation of an actual oscillatory kernel may raise its
distributional order: differentiating \(e^{i\phi_\lambda}a_\lambda\)
contributes \(i(\partial_\lambda\phi_\lambda)a_\lambda\), which has one
higher frequency order. Thus the theorem estimates smooth phase and
complete amplitude coefficients, with the finite derivative losses in
the energy argument retained. It does not assert smooth dependence as
bounded operators on one unchanging Sobolev space without those losses.
Actual uniform asymptotic realizations exist by the parameter symbol
calculus, but their noncanonical smoothing tails are outside this
finite-coefficient estimate. ∎

\pandocstatementheading{\protect\phantomsection\label{ex:weak-smooth-kernel-family}Example 13.8 (Fiberwise smooth remainders need not be jointly smooth).}

On fixed Minkowski space put \(u=t-x^1\). For \(s\in(-1,1)\) define
\begin{equation}\protect\phantomsection\label{eq:family-fiberwise-smooth-counterexample}{
D_s(p,q)=
\begin{cases}
\cos\bigl((u(p)-u(q))/s\bigr),&s>0,\\
0,&s\le0.
\end{cases}
}\end{equation} This is a smooth distribution-valued family, flat at
\(s=0\) in that topology. Every fiber is a smooth symmetric exact
bisolution. It is not a jointly smooth kernel in \((s,p,q)\). Therefore
adding it to a constant canonical wave family preserves every fiber's
kernel class and admission tests, and preserves smooth dependence into
distributions, but does not preserve the joint class of Theorem 13.6.

\emph{Verification.} Both endpoint gradients of \(u\) are null and
constant, so the two wave equations vanish. The cosine makes the kernel
symmetric. For a compactly supported test in \((p,q)\), the phase
\(u(p)-u(q)\) is a submersion with a fixed nonzero derivative. Repeated
integration by parts makes its pairing \(O(s^N)\) for every \(N\),
uniformly on bounded sets of tests with fixed compact support. Every
finite \(s\) derivative introduces only finitely many negative powers of
\(s\) and polynomial phase factors. Further integrations give the same
arbitrary decay, proving smooth distribution-valued dependence and
flatness at zero. On the spacetime diagonal, however, \(D_s(p,p)=1\) for
\(s>0\), whereas it is zero for \(s\le0\). The joint distribution cannot
have a smooth representative: in the open region \(s>0\) that
representative would equal the displayed smooth function, which has
incompatible limits along nearby paths to \((0,p,p)\). Thus joint
admission, rather than merely fiberwise admission and weak smoothness,
is essential. ∎

\Needspace{5\baselineskip}
\protect\phantomsection\label{sec:parameter-family-correspondence}

\section{14. Families of full comparisons and ordinary-pair
atlases}\label{families-of-full-comparisons-and-ordinary-pair-atlases}

We apply the joint scalar construction to Ricci-flat physical-spin
families satisfying
\hyperref[def:common-cauchy-metric-family]{Definition 13.1} on a fixed
smooth spacetime manifold, with a common smooth spacelike Cauchy
hypersurface. The parameter base \(B\) is a finite-dimensional smooth
manifold; estimates are stated in its coordinate neighborhoods. An
actual family of principal spin bundles means a smooth principal bundle
over \(B\times M\) covering the oriented and time-oriented vertical
orthonormal frame bundle. A supplied comparison family includes a smooth
actual principal map over its smooth point map. Pointwise existence of
isometries between two families does not supply such a comparison
family.

All parameter assertions are local on compact parameter, point and
homogeneous direction sets. The global kernel is admitted in the joint
quotient of §13. The finite estimates below concern its complete
coefficient data and the corresponding full source comparisons; they do
not bound an arbitrarily chosen exact smoothing remainder.

\paperblockheading[0pt]{Families on a fixed manifold.}

\pandocstatementheading{\protect\phantomsection\label{def:common-parent-source-families}Definition 14.1 (Smooth full source families and finite seminorms).}

A smooth full source family over \(B\) consists of full sources
\(S_\lambda\) of Definition 7.1 on a common smooth point manifold \(M\),
with the following joint data. The Cartan fields, physical density,
actual principal spin bundle, finite-rank bundles, tensor fields and
initial normalization maps are smooth on their parameterized domains.
Their recognized metrics form a family admitted in §13, with a common
Cauchy presentation \(\Sigma\). The scalar kernel satisfies that
section's joint admission conditions on \(B\times M^2\). In fixed
carrier coordinates the complete algebra coefficients, the phase
functions and amplitude coefficients of the moving whole-sky modules,
and all stored normalization maps and their inverses are smooth families
in the complete calculus. Remainders in the point and kernel formulas
are jointly smooth in the parameter, point and carrier variables on the
stated domains.

The normalization, adjoint, evaluation, connection, root and stored-cell
equations hold as joint complete-family identities. In particular,
equality of scalar kernel representatives is taken modulo
\(C^\infty(B\times M^2)\), rather than by separately discarding a
possibly nonsmooth family of fiberwise smoothing terms. Upper orders of
general algebra and module sections are locally bounded on the retained
parameter and conic charts.

Fix compact parameter sets \(L\subset\operatorname{int}L'\subset B\),
compact observation sets in the point and carrier variables, and
finitely many compact unit-covector charts. A \emph{retained parent} is
a fixed larger coordinate and ray-tube neighborhood, with these compact
sets in its interior, on which the relevant metrics, carrier maps,
comparison maps and inverses are defined. Its positive margins include
Lorentz nondegeneracy, spacelikeness, transverse intersections, phase
inverses, nonzero principal roots, chart inverses and point or
ray-domain buffers. The compact causal control and common causal cores
of \hyperref[lem:family-compact-cauchy-parents]{Lemma 13.2}, together
with Proposition 14.2 below, select these parents before any prescribed
coefficient depth or derivative order.

For a finite list \(\mathcal Y_J\) of coefficients through homogeneous
depth \(J\), write \(\|\mathcal Y_J\|_{m,q}\) for the indicated
coefficient seminorms through point and angular order \(m\) and
parameter order \(q\), measured on these compact sets in the chosen
smooth phase charts. The phases and their derivatives are included
whenever the list involves a graph or a moving module. The general
finite estimate has the form
\begin{equation}\protect\phantomsection\label{eq:family-full-comparison-estimate}{
\|\mathcal Y_J\|_{m,q}
\le
F_{J,m,q}\bigl(
\mathcal N_N(\text{input fields and markings};L'\times\text{larger parents}),
\mathfrak m^{-1}\bigr),
}\end{equation} where \(N\) is finite, \(F_{J,m,q}\) is finite and
locally bounded, and \(\mathfrak m\) is the finite list of retained
positive margins. Constants can depend on the fixed finite cover and
compact sets. For stored comparisons the input list includes the
supplied normalization maps and inverse maps; for a supplied physical
comparison it includes that comparison, its inverse on the image and its
actual spin map. Whole ordinary inputs, when present, are measured in
the finite weighted seminorms of Paper 3, Proposition 5.8. Increasing
\(J,m,q\) may change \(N\) and \(F_{J,m,q}\), but not the selected
parents, ordinary extension branch or geometric trajectories.

These are coefficient seminorms in smooth phase presentations.
Differentiating an oscillatory representative in a moving external
parameter can introduce additional powers of its frequency. No assertion
that such differentiation preserves its fixed operator order is implicit
in this notation.

\pandocstatementheading{\protect\phantomsection\label{prop:family-geometric-ray-comparisons}Proposition 14.2 (Geometry and actual transport on common parents).}

For a Ricci-flat physical-spin family satisfying Definition 13.1, the
null incidence, homogeneous ray maps between retained spacelike
carriers, contact multipliers, affine changes of origin and finite-rank
canonical diagrams are smooth families on every retained compact
interior domain. The initialized comparison of Lemma 6.5 is a smooth
family when its initial map and source fields are supplied smoothly. All
these fields, their stipulated inverses and their finite variations
satisfy estimates of the form in Definition 14.1, without an index \(J\)
for a finite-rank field.

The parents are chosen before the derivative orders. The assertion
concerns interior ray segments and realized domains; it does not assert
smooth dependence of omitted affine endpoints or a common domain for an
entire family of maximal developments.

\emph{Proof.} Fix a compact set of points and normalized null directions
at a chosen parameter value. The common Cauchy property gives the
transverse carrier hits used in §3 and §8. Lemma 13.2 and a finite cover
of these hits give compact ray tubes and buffers, as well as common
causally convex local parents when needed. The null Hamilton equations
are finite smooth ordinary differential equations whose coefficients use
the metric and its first derivatives. On a compact unit-direction
section, positive spacelike and time-orientation margins keep the
normalizations and transverse derivatives away from zero. Continuous
dependence and the implicit function theorem therefore preserve the
selected hits, their uniqueness on the retained domains and their
positive margins after one parameter restriction. This restriction
depends on low-order bounds and the domain buffers, not on later
derivative orders.

Repeated differentiation of the Hamilton equations gives linear
variational equations with forcing involving finitely many lower
variations and finite metric jets. Their integral equations and Gronwall
estimates give every prescribed mixed point and parameter bound on the
same tubes. Differentiate the transverse-hit identity to obtain the
corresponding inverse-function bounds, dividing by its retained nonzero
derivative. The contact multipliers and affine origin changes are the
actual formulas of Proposition 3.4; their variations use only these hit
maps, finite metric jets and positive normalization factors. Compactness
gives a finite angular cover even if one phase projection develops a
caustic. The argument uses the nondegenerate phase chart on each member
of that cover, not a globally regular sky projection. A compact
parameter set is covered by finitely many of the selected parameter
neighborhoods; their finite lists of buffered parents are fixed before
the higher orders are specified.

The soldering, Levi-Civita connection and curvature are finite
differential expressions in the admitted geometric fields. Their
canonical tensor and spin constructions consequently have the stated
regularity. Principal spin parallel transport is lifted from the actual
frame transport with its specified initial map. In local principal
charts its equation is a finite smooth system; its variations obey the
same type of linear estimates. The initial central sign is preserved by
path lifting and is not a scalar normalization freedom.

For an independently initialized finite-rank comparison, the formula of
Lemma 6.5 is
\begin{equation}\protect\phantomsection\label{eq:family-initialized-finite-rank-comparison}{
J_\lambda(z,s)
=P^{\mathrm s}_{\lambda,s,0}
 J_{0,\lambda}(z)
 \bigl(P^{\mathrm{can}}_{\lambda,s,0}\bigr)^{-1}.
}\end{equation} On each of the selected compact ray segments the
transports and their inverses satisfy the preceding finite ODE
estimates. The initial tangential and mixed-curvature tests imply the
full connection identity fiberwise by Lemma 6.5. Both sides are now
jointly smooth, so this is also a joint identity and may be
differentiated in the parameters. Point-bundle descent uses the same
constancy on each connected sky fiber. Compositions and inverses have
their joint identities by initialized uniqueness. ∎

\pandocstatementheading{\protect\phantomsection\label{thm:family-relative-carrier-comparison}Theorem 14.3 (Relative carriers in a varying metric family).}

Let \(U_\lambda\subset M\) be a smooth family of causally convex
globally hyperbolic open subspacetimes, presented by smooth embeddings
\(f_\lambda:N\to M\) from a fixed manifold \(N\) with image
\(U_\lambda\), and suppose the ambient and pulled-back Ricci-flat
metrics satisfy Definition 13.1. Choose common Cauchy presentations in
these manifolds. On every compact interior subset of the parameterized
relative ray domain, the relative comparisons of Theorem 8.3 form smooth
complete graph families. They preserve all the structures in that
theorem, including the full evaluation, internal adjoint, native roots,
and both point connections on every section. Their inverse, nested
restriction and change-of-carrier identities hold in the joint quotient.

Every stipulated finite list of their phase, amplitude and complete
coefficient data has the estimate of Definition 14.1. The same assertion
holds for any finite number \(k\) of iterated point derivatives of the
evaluation and comparison formulas, with \(k\) included in the finite
indices and the evaluation's filtration origin taken at degree \(1+k\)
before external parameter differentiation.

\emph{Proof.} The parameterized embedding
\((\lambda,x)\mapsto(\lambda,f_\lambda(x))\) has an invertible
differential and is injective, hence identifies the source product with
an open subset of the ambient product. The relative ray domain is open
there: a retained ray has a hit in the image interior, and its hit and
the image chart persist under small changes in the parameters.
Proposition 14.2 gives the smooth homogeneous graph and its retained
inverse charts.

Pullback and causal restriction carry the jointly admitted scalar class
to the intrinsic class on the source family. To justify the joint
assertion, pull back the wave equations and the causal commutator
identity. The causal Green restriction is valid in every fiber, and the
parameterized evolution of §13 supplies the joint kernel identities. On
the compact phase charts, the derivatives of the supplied
diffeomorphisms are bounded, and the nonzero endpoint covectors control
any new parameter covectors contributed by pullback. Thus the joint
wavefront admission is retained. Joint kernel uniqueness in
\hyperref[thm:family-global-canonical-wave]{Theorem 13.6} gives equality
modulo jointly smooth kernels; fiberwise uniqueness alone would not give
this conclusion.

The mixed traces have the uniform noncharacteristic margins of
Proposition 14.2. In the following carrier subscripts \(U\) denotes the
image \(U_\lambda=f_\lambda(N)\) at the indicated parameter. The
positive-principal roots and normalized mixed traces give the formula of
§8,
\begin{equation}\protect\phantomsection\label{eq:family-relative-carrier-formula}{
T_{U,M,\lambda}
=W_{U,\lambda}C_{U,M,\lambda}W_{M,\lambda},
}\end{equation} now in smooth phase and coefficient families. On each
retained compact graph choose inner and outer conic sets and proper
cutoffs that work on one parameter neighborhood. Insert these cutoffs
before composing. The local cancellation proof of Lemma 8.2 gives the
inverse identities with jointly smoothing errors: the finite-depth
composition has smooth coefficients, while the separated graph terms are
jointly smoothing by the parameter-dependent phase and joint-smoothing
argument of §13. All products are taken in the retained interiors. No
global properness across the boundary of the relative ray domain is
asserted.

The phase equations, transverse hit maps and leading amplitudes have the
estimates of \hyperref[prop:family-wave-finite-estimates]{Proposition
13.7} and Proposition 14.2. At depth \(J\), the inverse and positive
square-root recursions divide by the retained nonzero leading terms and
use finitely many preceding coefficients and derivatives. The amplitude
transport recursion is linear on the already selected trajectories.
Differentiating a finite number of its equations in points and
parameters gives finite Gronwall bounds. Finite-depth stationary phase
uses finitely many additional jets and the fixed inverse-phase margins.
These are the operations estimated in Paper 3, Propositions 6.11 and
6.17, now applied to the finite compact ray-tube cover
(\hyperref[ref-IsthmusSmooth2026]{Isthmus 2026c}). They give the stated
estimate and do not change its geometric parents when the output orders
increase.

The local carrier-factorization proof of Theorem 8.3 preserves the
internal adjoint and native half-density and root diagrams with the same
smooth short-carrier generators. Its point-column factorization gives
the full evaluation identity in the joint quotient. Every compact
parameter and point set has its entire sky covered by finitely many of
these retained charts. Uniform classical symbol-family estimates on them
show that the graph action preserves the whole module families and their
jointly smooth remainders. The fixed-background graph at each
\(\lambda\) is independent of the evaluated point, so it commutes with
the actual point connection on every section. Its dependence on
\(\lambda\) is permitted. The iterated point-derivative estimates are
the coefficient rule of Paper 3, Proposition 6.22, on these same charts.

Finally, the localized cancellation giving Corollary 8.4 is an identity
of these joint complete families. It proves nested restriction, inverse
and carrier-change coherence. Formal coefficient identities hold at
every parameter and every degree, and the smooth family calculus and
joint kernel uniqueness identify their jointly smoothing remainders. ∎

\pandocstatementheading{\protect\phantomsection\label{thm:family-full-source-hom}Theorem 14.4 (Full Hom and recognition for source families).}

Let \(\mathsf{Vac}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B)\) consist of
the Ricci-flat physical-spin metric families satisfying Definition 13.1.
Its arrows are supplied smooth parameter-preserving families of physical
isometric open embeddings with causally convex images and actual
principal spin lifts. Let
\(\mathsf{FullSrc}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B)\) have the
source families of Definition 14.1 and the joint versions of the full
open comparisons of Definition 9.3. Then recognition and the native
construction give an equivalence
\begin{equation}\protect\phantomsection\label{eq:family-full-source-equivalence}{
R_B:\mathsf{FullSrc}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B)
\simeq
\mathsf{Vac}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B).
}\end{equation} Every supplied smooth physical-spin embedding family has
a unique joint full lift. Its native vertices, stored vertices, overlap
units, evaluations and all-section point comparisons satisfy the finite
estimates of Definition 14.1 on retained compact sets. The equivalence
commutes with parameter restriction and physical restriction on the
admitted domains. Its natural unit and counit retain the full stored
cells and both triangle identities.

\emph{Proof.} Recognition is by the actual algebraic and differential
readouts of §6, so it is smooth on the supplied families. Its image is
Ricci-flat by Proposition 6.2 and satisfies the family geometric
hypotheses by Definition 14.1. Conversely the scalar construction of
§13, the geometric and finite-rank construction of Proposition 14.2, and
identity native normalizations produce an admitted source family for
every object on the right.

For a supplied embedding family \(f_\lambda\), use Theorem 14.3 and
actual physical half-density pushforward to form, on the relative image
domain,
\begin{equation}\protect\phantomsection\label{eq:family-native-embedding-comparison}{
F_{f,\lambda}
=T^{1,\lambda}_{\Sigma_1,f_\lambda(\Sigma_0)}C_{f_\lambda},
\qquad
J_{f,\lambda}=\operatorname{Ad}(F_{f,\lambda}).
}\end{equation} The maps and their inverses are smooth on every retained
compact domain. For such a domain, source compact causal control bounds
the segments to \(\Sigma_0\), and the smooth image of those compact
tubes is compact in the target family. Target compact causal control
bounds the remaining segments to \(\Sigma_1\). Thus the parents required
by the relative comparison can be chosen before any output
differentiation. This argument gives local finite control and uses no
uniform bound over the entire noncompact spacetime.

The full stored formulas remain
\begin{equation}\protect\phantomsection\label{eq:family-stored-full-comparison}{
\begin{aligned}
k_{i,\lambda}
 &=(n_{i,\lambda}^1)^{-1}J_{f,\lambda}n_{i,\lambda}^0,\\
\Xi_{i,\lambda}
 &=(v_{i,\lambda}^1)^{-1}F_{f,\lambda}v_{i,\lambda}^0,\\
a_{ij,\lambda}
 &=(n_{i,\lambda}^1)^{-1}
 \left(J_{f,\lambda}(u_{ij,\lambda}^0)
       (u_{ij,\lambda}^1)^{-1}\right).
\end{aligned}
}\end{equation} They are smooth coefficient families because their
supplied normalizations and inverse maps are smooth and their products
are taken on the common retained conic charts. The proofs of Theorems
7.7 and 9.4 apply to these formulas in the joint quotient: both raw
associators occur, and all evaluations and connections are transported
with the same normalized changes. The finite-rank maps are the actual
smooth tensor and initialized spin comparisons of Proposition 14.2. Each
operation at a fixed degree and derivative order has finite input order,
giving the estimate.

For uniqueness, normalize two joint lifts on the restricted source
Cauchy carrier and compare them there. The Euler recursion in Lemma 7.3
is smooth in the parameters at every finite depth and divides only by
its nonzero integer weights and the retained symbol normalizations. The
evaluation argument of Lemma 7.4 makes the residual local scalar and
normalized inner unit identities on the entire retained incidence. Since
their coefficients are jointly smooth, these are joint complete-family
identities. The normalized center gives the same conclusion for the
remaining presentation cells. Joint scalar kernel uniqueness is supplied
by Theorem 13.6.

The Hom bijection follows. Identity, composition and restriction hold in
the joint quotient by Theorem 14.3 and the same stored-cell equations as
in Theorem 9.4. The units and counits are their unique joint lifts over
the corresponding geometric and actual spin maps. Their naturality and
triangle identities follow by faithfulness, as in Corollary 7.8.
Choosing another common Cauchy presentation gives the smooth canonical
whole-carrier comparison and hence the same equivalence up to that
natural comparison. ∎

\pandocstatementheading{\protect\phantomsection\label{def:ordinary-pair-atlas-families}Definition 14.5 (Ordinary-pair atlas families).}

A family of ordinary-pair atlases over \(B\) is a parameter-preserving
version of Definition 11.2 with the following additional data. For
smooth supplied ordinary inputs, Paper 3, Theorem 4.18, gives the
initial source family, Theorem 2.14 supplies its common local Cartan
development, and Propositions 6.11, 6.17 and 6.22 give its local joint
wave enrichment and finite estimates. These are the execution inputs for
the fields used here. Its effective smooth quotient is supplied on
\(B\times M\). Each executed chart is defined over some open parameter
set \(B_i\subset B\), with a smooth family of whole ordinary pairs,
scales, markings and actual executed fields on common local
representatives. Each chart has its own retained parents and positive
margins, chosen before the requested finite orders. The chart maps and
actual overlap maps are smooth in the parameter, the principal spin
cocycle is strict, and the complete overlap comparisons and normalized
cells are joint complete-family identities.

The chart images form a countable locally finite cover of the total
parameter-point manifold \(B\times M\). The quotient and causal
admission tests are imposed fiberwise, and the descended metric family
must satisfy §13, including its supplied common Cauchy presentation. The
whole input on chart \(i\) is defined on \(B_i\); it need not be
extended to all of \(B\). The parameter sets \(B_i\) and the geometric
widths may vary from chart to chart.

Arrows are smooth parameter-preserving versions of Definition 11.4, over
supplied smooth physical embedding candidates, with locally represented
full family comparisons on their actual common domains. Refinements
restrict parameter domains and point cores and retain the same whole
pair on each parent chart. Denote this category by
\(\mathsf{PairAtl}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B)\). For
estimates on a compact parameter-point set, local finiteness reduces the
argument to finitely many chart parents; no common radius on a whole
noncompact fiber is required.

\pandocstatementheading{\protect\phantomsection\label{thm:family-atlas-completion-correspondence}Theorem 14.6 (Family atlas descent, completion and coverage).}

Let an atlas family satisfy Definition 14.5, including the requirement
that its descended metric family admit the supplied common spacelike
Cauchy hypersurface of Definition 13.1. Its charts descend to a smooth
Ricci-flat physical-spin family with a joint full source completion.
Between any two such completions there is a unique full family
comparison preserving the atlas marking and local comparisons.
Completion is fully faithful. These conclusions use execution, local
family comparisons, §13, Proposition 14.2 and Theorems 14.3--14.4.

If Paper 3, Proposition 5.8 and Proposition 8.4, are also assumed, every
object of \(\mathsf{Vac}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B)\) has
an ordinary-pair atlas family. There are then equivalences
\begin{equation}\protect\phantomsection\label{eq:family-three-correspondences}{
\mathsf{PairAtl}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B)
\simeq
\mathsf{FullSrc}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B)
\simeq
\mathsf{Vac}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B).
}\end{equation} The comparisons, units and counits are smooth on their
local parameter-point representatives and have every prescribed finite
coefficient and derivative estimate on the same chosen compact parents.

\emph{Proof.} For a supplied atlas family, the metric and principal spin
gluing proof of Proposition 11.3 is parameter-preserving. All transition
maps are jointly smooth, and the strict principal cocycle gives an
actual smooth bundle over \(B\times M\). The descended metric is
Ricci-flat because the executed chart metrics are Ricci-flat and their
transitions are physical isometries. The common Cauchy and geometric
family conditions are explicit admission tests. The native construction
of Theorem 14.4 therefore gives a full source family over this descended
geometry.

Construct the local comparison from an executed chart exactly as in
Theorem 12.2. Use the common causally convex cores of Lemma 13.2 and the
uniform image and inverse margins to choose a causal refinement inside
both actual comparison domains. Apply the successive source and target
restrictions of §11.4 on these common cores. Choose a small auxiliary
spacelike disk and its image there. Proposition 14.2 keeps their
full-sky intersections, their inverse margins and all necessary ray
segments on common parents near the chosen parameter. The full scalar
comparison has the three factors in the proof of Theorem 12.2: a
relative transport from the local image carrier to the global common
Cauchy carrier, actual half-density pushforward on the auxiliary disk,
and the executed chart's original carrier transport. The first factor
has the family estimates of Theorem 14.3, the middle factor has ordinary
finite pullback and positive-root estimates, and the last factor has
Paper 3, Proposition 6.17, on its retained parent. Joint kernel
uniqueness identifies the global and local classes on this common causal
parent. The resulting maps preserve the full evaluation and all point
directions of both connections, with the estimates of Paper 3,
Proposition 6.22. The Cartan and finite-rank maps are the actual tensor
and initialized spin comparisons.

Conjugate by the supplied smooth stored normalizations. The formulas of
Theorem 12.2 retain the raw source associators, and their finite
coefficient estimates follow from the preceding factors. On overlaps,
compose two such local comparisons inversely to obtain a comparison
between the two already executed charts. Paper 3, Theorem 7.11 and
Proposition 7.12, identify it with the supplied family overlap
comparison; the pointwise uniqueness acts on jointly smooth complete
coefficients and hence gives the joint identity. The actual spin maps
agree literally. Thus the comparisons satisfy the atlas compatibility,
with their normalized cells and strict spin cocycle. Theorem 14.4 proves
uniqueness of any two global completions, naturality on supplied atlas
arrows, and full faithfulness.

For coverage, fix a point \((\lambda_0,p_0)\) in the total geometric
family. Choose smooth local tangent-plane and spin markings near it.
Paper 3, Propositions 5.8 and 8.4, provide a smooth selected
ordinary-pair family, one positive radius and extension branch, and
actual physical-spin identifications on one parameter neighborhood and
buffered point parent. Their domain is chosen before any requested
finite orders. This is a parameter-dependent selection theorem, not a
consequence of making unrelated pointwise choices. Restrict its actual
representatives to the common causally convex cores supplied by Lemma
13.2, using the common-neighborhood construction of §11.4 with uniform
image and inverse margins. A fixed null-boundary diamond for one metric
is not assumed to remain causally convex when the metric varies; the
common cores use the wider-cone and trapping construction of Lemma 13.2.

These local family charts cover \(B\times M\). Choose a countable
locally finite refinement in the total manifold, with compact-closure
shrinkings as in Proposition 11.6, and take smaller product
representatives inside the original family charts. The selected whole
pairs are restricted only in their parameter domains. On any compact
parameter-point set only finitely many of these choices are used, so the
common smaller neighborhoods and the finite list of buffered parents can
be fixed before \(J,m,q\). On noncompact fibers the charts retain their
individual parameter neighborhoods; an infinite intersection of those
neighborhoods is never taken.

The actual physical and spin identifications give smooth overlap maps.
Their full local family lifts are Paper 3, Proposition 7.12, and their
coherences follow from uniqueness in the same way as in Lemma 11.1. This
supplies every datum of Definition 14.5. In particular the strict spin
cocycle comes from actual compositions, and the effective quotient is
the original \(B\times M\).

Thus the family geometric recognition is essentially surjective. Its
full faithfulness is the family argument just used: the input is a
supplied smooth physical-spin map, its local full lifts exist on common
parents, and uniqueness glues them. Combining with Theorem 14.4 proves
the three equivalences. Choose the inverse atlas family through the
local selections just constructed. Its identifications with a supplied
independent full source are obtained by composing the completion
comparisons with the unique full family lift of the geometric
identification. Their naturality and both triangle identities follow
from the family Hom bijections, as in Theorem 12.4. The finite estimates
use only the local selection estimates, the actual geometric maps and
inverses, and the complete comparison formulas on the already fixed
finite parent cover. ∎

\pandocstatementheading{\protect\phantomsection\label{cor:family-controlled-compact-selections}Corollary 14.7 (One finite selection near a compact observation set).}

Assume the ordinary family coverage inputs of Theorem 14.6, namely Paper
3, Propositions 5.8 and 8.4. Fix a parameter value and a compact point
set in a physical-spin family of Theorem 14.4. After one parameter
restriction there are finitely many selected ordinary display families,
extension branches, positive radii and buffered parents covering that
point set and carrying the inverse and completion comparisons. Every
specified finite coefficient depth, point derivative order and parameter
derivative order is estimated on these same selections. Raising those
orders changes only the required finite input seminorms and the
order-dependent estimate functions.

\emph{Proof.} At the fixed parameter the local family charts constructed
in Theorem 14.6 cover the compact set, so choose a finite subcover.
Intersect their finitely many parameter neighborhoods and retain
compactly contained parameter sets. Positive image and inverse margins
preserve the cover on a smaller common neighborhood. The selected
branches and radii in Paper 3, Proposition 5.8, and all geometric and
carrier parents above were chosen before the output orders. The finitely
many estimates combine by taking their maximum and their finite union of
input seminorms. ∎

\pandocstatementheading{\protect\phantomsection\label{ex:family-affine-endpoint-jump}Example 14.8 (A flat family with discontinuous affine endpoints).}

Choose a nonzero nonnegative smooth function \(\chi\) of compact support
on \(\mathbb R\), and take \(\lambda\) in a sufficiently small interval
about zero. On \(M=\mathbb R\times\mathbb R^3\) put
\begin{equation}\protect\phantomsection\label{eq:family-escaping-lapse-bump}{
a_\lambda(t)=
\begin{cases}
 e^{-t^2}+\chi(t-\lambda^{-2}),&\lambda\ne0,\\
 e^{-t^2},&\lambda=0,
\end{cases}
\qquad
g_\lambda=a_\lambda(t)^2\,\mathrm dt^2-|\mathrm dx|^2.
}\end{equation} This is a jointly smooth flat globally hyperbolic family
with the common spacelike Cauchy hypersurface \(\Sigma=\{t=0\}\).
Normalize a future null tangent at \(\Sigma\) by
\(g_\lambda(K,n_\lambda)=1\). Its future affine endpoint, measured from
that hypersurface, is
\begin{equation}\protect\phantomsection\label{eq:family-discontinuous-affine-endpoint}{
b_\lambda=
\begin{cases}
 \sqrt\pi/2+\displaystyle\int_{\mathbb R}\chi(u)\,\mathrm du,
   &\lambda\ne0,\\
 \sqrt\pi/2,&\lambda=0.
\end{cases}
}\end{equation} Thus the endpoint function is discontinuous even in this
Ricci-flat common-Cauchy family. The total realized flow domain is still
open and the flow is smooth on it, as required by Proposition 14.2.

\emph{Proof.} On any bounded \(t\) interval the translated bump vanishes
identically for all sufficiently small \(|\lambda|\). Hence the
displayed lapse is smooth jointly at every finite point with
\(\lambda=0\); elsewhere it is manifestly smooth and positive. Choose
the parameter interval so that the bump vanishes at and below \(t=0\).
Then \(a_\lambda(0)=1\) for all parameters. The coordinate \[
T_\lambda(t)=\int_0^t a_\lambda(u)\,\mathrm du
\] identifies each metric with a Minkowski slab, so it is flat and each
constant-\(t\) slice is Cauchy. In the normalized null direction,
\(T_\lambda\) is the affine parameter with zero at \(\Sigma\). Taking
its future endpoint gives the displayed formula. On every retained
interior flow segment the smooth dependence statement is the ordinary
differential equation argument of Proposition 14.2. ∎

\pandocstatementheading{\protect\phantomsection\label{rem:parameter-family-scope}Remark 14.9 (Parameter derivatives and maximal developments).}

The connections in these statements are the point connections already
defined on each source. External parameter differentiation is
differentiation of the supplied family in chosen representatives. In
particular \[
\partial_\lambda(T_\lambda m_\lambda)
=(\partial_\lambda T_\lambda)m_\lambda
 +T_\lambda\partial_\lambda m_\lambda;
\] the first term is generally present, and no canonical connection in
parameter space has been introduced. A positive physical scale may
depend smoothly on the parameter, with its derivatives and a positive
lower bound included in the input estimates; it remains constant on each
spacetime member.

The compact estimates apply inside the supplied common-Cauchy family.
Applying Theorem 10.4 separately at each parameter gives neither a
common domain for the entire maximal developments nor regularity of a
moving singular boundary. Example 14.8 exhibits the endpoint issue
within a smooth family.

\protect\phantomsection\label{sec:intrinsic-spacetime-families}

\subsection{14.1. Families on spacetime
bundles}\label{families-on-spacetime-bundles}

The local family constructions also apply when the point manifolds form
a smooth bundle over the parameter space. Different parameter
neighborhoods may use different Cauchy hypersurfaces and carrier
presentations. We first specify this admission, then descend the joint
wave class and the full comparison records. Compact Cauchy fibers make
the local admission automatic.

\pandocstatementheading{\protect\phantomsection\label{def:locally-common-cauchy-bundles}Definition 14.10 (Locally common-Cauchy spacetime bundles).}

Let \(B\) be a finite-dimensional Hausdorff second-countable smooth
manifold. A locally common-Cauchy spacetime bundle is a smooth locally
trivial bundle \(\pi:\mathfrak M\to B\) of connected four-manifolds
without boundary, equipped with a smooth Lorentzian metric \(g\) on the
vertical tangent bundle \(T_\pi\mathfrak M=\ker\mathrm d\pi\) and smooth
vertical orientation and time orientation. Every fiber \((M_b,g_b)\) is
globally hyperbolic. Require an open cover \(\{U_i\}\) of \(B\) and
bundle trivializations
\begin{equation}\protect\phantomsection\label{eq:intrinsic-family-local-trivializations}{
\Phi_i:U_i\times M_i\longrightarrow\mathfrak M|_{U_i}
}\end{equation} such that the pulled-back metric family has one fixed
smooth spacelike Cauchy hypersurface \(\Sigma_i\subset M_i\) throughout
\(U_i\). These are called adapted trivializations. The scalar
conclusions require no Einstein equation.

A physical-spin vacuum bundle additionally has
\(\operatorname{Ric}(g_b)=0\) in every fiber, the specified physical
metric scale, and an actual smooth principal
\(\operatorname{Spin}^+(1,3)\) bundle covering the oriented and
time-oriented orthonormal frame bundle of \(T_\pi\mathfrak M\). Denote
its category by
\(\mathsf{VacBun}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B)\). An arrow is
a supplied smooth bundle map over \(B\) whose fiber maps are physical
isometric open embeddings with causally convex images, together with a
smooth actual principal spin lift.

The adapted cover and its Cauchy hypersurfaces are presentation choices.
On an overlap write \(f_{ij,b}:M_j\to M_i\) for the point transition. It
is an isometry between the two pulled-back metrics. Pulling back the
actual vertical spin bundle gives smooth bundles over \(U_i\times M_i\),
exactly of the kind used in Definition 14.1. Their actual transition
maps \(\widetilde f_{ij}\) satisfy the strict principal cocycle. No
product trivialization of a spin bundle in the parameter variable is
required.

Write \(\mathfrak M^{[2]}=\mathfrak M\times_B\mathfrak M\) and
\(\pi^{[2]}(p,q)=\pi(p)=\pi(q)\). Kernels are scalar distributions on
this fiber product, with the physical vertical volume densities
implementing the scalar pairing convention of §2. A positive density on
a parameter chart may be used to identify a smooth distribution-valued
family with a joint distribution; changing it changes only this
test-density identification. Let \(P_1\) and \(P_2\) be the vertical
wave operators in its two point variables.

\pandocstatementheading{\protect\phantomsection\label{lem:compact-spacelike-is-cauchy}Lemma 14.11 (Compact spacelike hypersurfaces).}

In a connected globally hyperbolic spacetime, every nonempty compact
connected smooth embedded spacelike hypersurface without boundary is a
Cauchy hypersurface.

\emph{Proof.} This is the smooth embedded case of
Budic--Isenberg--Lindblom--Yasskin, Theorem 1
(\hyperref[ref-BudicIsenbergLindblomYasskin1978]{Budic, Isenberg,
Lindblom and Yasskin 1978}). We give a proof using the smooth Cauchy
splitting of Bernal--Sánchez (\hyperref[ref-BernalSanchez2005]{Bernal
and Sánchez 2005}, Theorem 1.1). Write the spacetime as
\(\mathbb R\times N\), with Cauchy temporal coordinate \(t\) and future
timelike vertical curves, and let \(S\) be the stated hypersurface.

The projection \(r:S\to N\) is a local diffeomorphism. Indeed, the
kernel of the ambient projection is a timelike line and therefore has
zero intersection with the spacelike tangent space of \(S\). The map
\(r\) is proper because \(S\) is compact. Its image is open by local
invertibility and closed by compactness, hence equals the connected
manifold \(N\). Thus \(r\) is a finite covering.

For each \(x\in N\), order the finitely many points of \(r^{-1}(x)\) by
their distinct \(t\) coordinates. On an evenly covered neighborhood
these ordered heights are smooth, and their order cannot change without
two points of the embedded hypersurface coinciding. The ordered sheets
consequently define disjoint global graphs. Since \(S\) is connected,
there is one sheet, and \(S=\{(s(x),x):x\in N\}\) for a smooth bounded
function \(s\).

Along an inextendible future causal curve the Cauchy coordinate takes
every real value. Hence \(t-s(x)\) changes sign and the curve meets
\(S\). On \(S\) the covector \(\mathrm d(t-s(x))\) is timelike and
evaluates to \(1\) on the future vertical vector \(\partial_t\). It is
therefore positive on every nonzero future causal vector, and remains
future-positive timelike in a neighborhood of each intersection. Every
crossing changes \(t-s(x)\) from negative to positive. Two crossings
would require a crossing from positive to negative between them, which
is impossible. This argument also applies to locally Lipschitz causal
curves, since a temporal function is strictly increasing along them in
that neighborhood. Every inextendible causal curve therefore meets \(S\)
exactly once. ∎

\pandocstatementheading{\protect\phantomsection\label{prop:compact-fibers-local-cauchy-admission}Proposition 14.12 (Automatic local admission for compact Cauchy fibers).}

Let \(\pi:\mathfrak M\to B\) be a supplied smooth locally trivial bundle
with smooth vertical Lorentzian metric and orientation data, whose
connected fibers are globally hyperbolic. If every fiber has a compact
Cauchy hypersurface, the bundle is locally common-Cauchy in the sense of
Definition 14.10.

\emph{Proof.} Fix \(b_0\) and any bundle trivialization near it. Choose
a compact smooth spacelike Cauchy hypersurface \(\Sigma_0\) for the
pulled-back metric \(g_{b_0}\). On the compact unit sphere bundle of
\(T\Sigma_0\), measured in a fixed auxiliary Riemannian norm,
\(-g_{b_0}(v,v)\) has a positive minimum. Joint smoothness preserves a
positive lower bound after one restriction of the parameter
neighborhood. Thus the same embedded \(\Sigma_0\) is spacelike for all
metrics there. It remains compact, connected and without boundary. Each
nearby metric is globally hyperbolic by hypothesis, so Lemma 14.11 makes
\(\Sigma_0\) Cauchy for each of them. The supplied time orientation
gives its smoothly varying future unit normal. Repeating the argument
near every parameter gives an adapted cover. ∎

\pandocstatementheading{\protect\phantomsection\label{thm:intrinsic-family-canonical-wave}Theorem 14.13 (The joint wave class on a spacetime bundle).}

A locally common-Cauchy spacetime bundle has a unique class
\begin{equation}\protect\phantomsection\label{eq:intrinsic-joint-wave-class}{
[\Lambda]\in\mathcal D'(\mathfrak M^{[2]})/C^\infty(\mathfrak M^{[2]})
}\end{equation} whose expression in every adapted trivialization
satisfies the uniform classical admission of Theorem 13.6. It has an
exact Hermitian bisolution representative. The class is independent of
the adapted cover and Cauchy presentations, and is natural under
supplied smooth fiberwise isometric open embeddings preserving the
stipulated orientations and having causally convex images.

It is also natural under every smooth map \(\beta:B'\to B\) between
finite-dimensional parameter manifolds. If
\(\mathfrak M'=\beta^*\mathfrak M\) and
\(\widehat\beta:\mathfrak M'^{[2]}\to\mathfrak M^{[2]}\) is the induced
map, then distributional pullback is defined and
\begin{equation}\protect\phantomsection\label{eq:intrinsic-wave-base-change}{
[\Lambda_{\mathfrak M'}]=\widehat\beta^{*}[\Lambda_{\mathfrak M}].
}\end{equation} No rank condition on \(\beta\) is required.

\emph{Proof.} At \((p,q)\in\mathfrak M^{[2]}\) over \(b\), the vertical
tangent space is \(T_pM_b\oplus T_qM_b\). Define the intrinsic joint
positive relation by
\begin{equation}\protect\phantomsection\label{eq:intrinsic-family-positive-relation}{
\mathfrak C^+
=\left\{(p,q;\zeta):
\zeta|_{T_pM_b\oplus T_qM_b}=(\xi,-\eta),\quad
(p,\xi;q,\eta)\in\mathcal C_{g_b}^+\right\}.
}\end{equation} Both \(\xi\) and \(\eta\) are nonzero. In a product
chart this is the relation in Theorem 13.6, with unrestricted parameter
component. A parameter-dependent change of bundle coordinates changes
that component and carries the two vertical components by the fiber
isometry. Thus the condition
\(\operatorname{WF}(\Lambda)\subset\mathfrak C^+\) is intrinsic.

In each adapted chart choose an exact Hermitian representative
\(\Lambda_i\) from Theorem 13.6 and transport it to
\(\mathfrak M^{[2]}|_{U_i}\). Its class is independent of the local
Cauchy presentation. On \(U_i\cap U_j\), joint naturality in that
theorem gives
\begin{equation}\protect\phantomsection\label{eq:intrinsic-local-wave-comparison}{
\Lambda_i-\Lambda_j\in
C^\infty\bigl(\mathfrak M^{[2]}|_{U_i\cap U_j}\bigr).
}\end{equation} The local causal propagator kernels agree exactly under
these isometries: retarded and advanced Green uniqueness preserves their
support and equation normalization. Lemma 13.4 gives their smooth
distribution-valued dependence. They therefore define one joint kernel
\(E_\pi\) on the fiber product, with the actual retarded-minus-advanced
kernel in every fiber.

Choose a locally finite smooth partition of unity \(\{\psi_i\}\) on
\(B\) subordinate to an adapted refinement, with
\(\operatorname{supp}\psi_i\subset U_i\). Define
\begin{equation}\protect\phantomsection\label{eq:intrinsic-wave-partition}{
\Lambda=\sum_i(\psi_i\circ\pi^{[2]})\Lambda_i.
}\end{equation} Each weighted distribution extends by zero outside its
parameter chart, because its multiplier vanishes on a neighborhood of
every point outside \(U_i\); the sum is locally finite. The operators
\(P_1\) and \(P_2\) are vertical and differentiate none of the weights.
Hence \(P_1\Lambda=P_2\Lambda=0\). Taking the weights real preserves
Hermitian symmetry. Moreover
\begin{equation}\protect\phantomsection\label{eq:intrinsic-wave-commutator}{
\Lambda-\Lambda^{\mathrm T}+iE_\pi
=\sum_i(\psi_i\circ\pi^{[2]})
\bigl(\Lambda_i-\Lambda_i^{\mathrm T}+iE_\pi\bigr)
\in C^\infty(\mathfrak M^{[2]}).
}\end{equation} Multiplication by a smooth weight and a locally finite
sum preserve the stated wavefront containment. On any adapted chart,
subtract its \(\Lambda_j\) from the sum. Each difference
\(\Lambda_i-\Lambda_j\) is
\hyperref[eq:intrinsic-local-wave-comparison]{jointly smooth on the
overlap~(\ref*{eq:intrinsic-local-wave-comparison})}, so the weighted sum differs from \(\Lambda_j\) by a jointly
smooth kernel there. Thus the global class has the local uniform
classical admission and is independent of the partition. Two globally
admitted classes agree on every adapted chart by Theorem 13.6, so their
difference is globally smooth. The same uniqueness identifies
constructions from different adapted covers on a common refinement. A
supplied fiberwise isometric open embedding over \(B\) is an open
embedding of total spaces; its pullback preserves the local admission by
Theorem 13.6 and therefore identifies the intrinsic classes.

For base change, the pullback bundle is smooth because \(\pi\) is a
submersion. Pulling back an adapted chart gives
\(\beta^{-1}(U_i)\times M_i\) with the same \(\Sigma_i\). In these
coordinates the induced map is \[
(b',p,q)\longmapsto(\beta(b'),p,q).
\] Its transpose differential sends \((\sigma,\xi,-\eta)\) to
\(((\mathrm d\beta)^t\sigma,\xi,-\eta)\). A conormal covector to this
map must therefore have \(\xi=\eta=0\). The joint admission excludes all
such wavefront covectors. The distributional pullback criterion
consequently applies and gives
\(\operatorname{WF}(\widehat\beta^{*}\Lambda)\subset\mathfrak C^+_{\mathfrak M'}\).
The \hyperref[eq:intrinsic-wave-commutator]{commutator equation~(\ref*{eq:intrinsic-wave-commutator})} also
gives
\(\operatorname{WF}(E_\pi)\subset\operatorname{WF}(\Lambda)\cup\operatorname{WF}(\Lambda^{\mathrm T})\).
Its covectors again have both vertical endpoint components nonzero, so
the same criterion defines \(\widehat\beta^{*}E_\pi\).

The vertical equations commute with this pullback. The local causal
kernels pull back to the actual causal kernels of the pulled-back
fibers, and a jointly smooth remainder remains jointly smooth. In a
local oscillatory representative, substitution \(b=\beta(b')\) preserves
the nondegeneracy of the phase in its fiber and frequency variables. On
compact parameter sets the chain rule bounds every finite derivative by
finitely many derivatives of the original coefficients and of \(\beta\).
Thus the uniform classical admission, not just the wavefront
containment, is preserved. Theorem 13.6 now identifies the pulled-back
class with the canonical class of \(\mathfrak M'\). Composition and
identity of base changes follow either from this uniqueness or from the
same coefficient substitution. ∎

\pandocstatementheading{\protect\phantomsection\label{def:intrinsic-full-source-families}Definition 14.14 (Intrinsic full sources and atlas families).}

An intrinsic full source family over \(B\) consists of the following
descent data. Its point charts give a supplied effective smooth locally
trivial bundle \(\mathfrak M\to B\). On an adapted parameter cover
\(\{U_i\}\) supply source families \(S_i\) of Definition 14.1. Their
actual point and principal spin transitions give the point bundle and an
actual vertical spin bundle, with strict principal cocycle. On overlaps
supply joint full comparison isomorphisms
\begin{equation}\protect\phantomsection\label{eq:intrinsic-full-source-cocycle}{
L_{ij}:S_j|_{U_i\cap U_j}\longrightarrow S_i|_{U_i\cap U_j},
\qquad
L_{ii}=I,\qquad L_{ij}L_{jk}=L_{ik},
}\end{equation} over those actual transitions. The full comparisons and
their equalities use the complete-family quotient and normalized
presentation equivalences of Definitions 7.2 and 9.3. In particular they
retain the native root maps, central specializations, whole modules,
all-section point connections, initialized finite-rank maps and both
stored associators. Each local source has the evaluation- and
connection-compatible normalization records of Definition 7.1.

Two descriptions are identified by common parameter refinement and
compatible full changes of local presentation over the identity of the
same actual point and spin bundles. An arrow is locally a joint full
open comparison over one supplied smooth point and actual spin bundle
map, compatible with the displayed overlap comparisons. Its geometric
fiber maps have causally convex images. Arrow representatives are
identified only by common refinement and normalized presentation changes
with these actual maps fixed. Denote the resulting category by
\(\mathsf{FullSrcBun}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B)\). Cauchy
carriers are local presentation data over \(B\).

An intrinsic ordinary-pair atlas family has the executed local objects,
full overlap comparisons and effective admission of Definition 14.5,
with effective point quotient the supplied bundle \(\mathfrak M\) in
place of a global product. In each adapted trivialization its parameter
and point charts are those of that definition; the total chart images
form a countable locally finite cover of \(\mathfrak M\). Its arrows are
the compatible local atlas arrows. Write
\(\mathsf{PairAtlBun}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B)\) for this
category. Refinements restrict parameter neighborhoods and point cores
while retaining each selected whole ordinary pair on its parent.

\pandocstatementheading{\protect\phantomsection\label{thm:intrinsic-full-family-correspondence}Theorem 14.15 (Intrinsic family recognition and completion).}

On spacetime bundles with the local common-Cauchy presentations of
Definition 14.10, recognition and the native construction give an
equivalence
\begin{equation}\protect\phantomsection\label{eq:intrinsic-full-family-equivalence}{
\mathsf{FullSrcBun}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B)
\simeq
\mathsf{VacBun}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B).
}\end{equation} Every supplied smooth physical-spin bundle embedding
with causally convex fiber images has a unique full lift. The lift
intertwines the complete algebras and whole-sky modules to every order,
their evaluations and point connections, native root diagrams and
normalized finite-rank fields. It retains the specified actual spin map
and carries the stored normalization and overlap records through the
comparison equations, including both source and target associators. The
units and counits retain these data and satisfy both triangle
identities.

Supplied admitted intrinsic ordinary-pair atlas families have full
completions unique up to the unique full comparison preserving the given
marking and local comparisons, and completion is fully faithful. If the
ordinary family coverage inputs of Theorem 14.6, namely Paper 3,
Propositions 5.8 and 8.4, are also assumed, there are equivalences
\begin{equation}\protect\phantomsection\label{eq:intrinsic-family-three-correspondences}{
\mathsf{PairAtlBun}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B)
\simeq
\mathsf{FullSrcBun}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B)
\simeq
\mathsf{VacBun}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}(B).
}\end{equation} The constructions are independent of adapted covers and
carriers up to their unique full comparisons. They commute with
refinement, admitted physical restriction and arbitrary smooth base
change. The finite estimates of Definition 14.1 hold on retained compact
sets in finitely many adapted charts, with their actual transition maps,
inverse maps, spin maps and any base-change map included among the input
seminorms.

\emph{Proof.} Recognition on each \(U_i\) is Theorem 14.4. A full
overlap comparison reads out the supplied physical isometry \(f_{ij}\)
and actual spin map \(\widetilde f_{ij}\). Thus the local metrics,
physical densities, time orientations and spin bundles descend to the
given point bundle. Ricci flatness is a local vertical equation. The
common Cauchy hypersurface on each \(U_i\) supplies precisely the
admission in Definition 14.10. The Cartan and initialized finite-rank
readouts also agree under these actual overlap maps. Theorem 14.13
identifies the local scalar classes with one intrinsic joint class.

Conversely, start with a physical-spin vacuum bundle and an adapted
cover. Apply Theorem 14.4 in each chart to construct a native family
\(N_i\). Apply its full Hom theorem to \((f_{ij},\widetilde f_{ij})\) to
obtain \(L_{ij}:N_j\to N_i\). Since the actual point and spin maps obey
the cocycle, \(L_{ij}L_{jk}\) and \(L_{ik}\) cover the same actual maps.
Uniqueness in Theorem 14.4 proves
\hyperref[eq:intrinsic-full-source-cocycle]{the full cocycle~(\ref*{eq:intrinsic-full-source-cocycle})}.

The carrier and record descent can be seen directly. Each local
homogeneous ray bundle is identified with
\(U_i\times(T^*\Sigma_i\setminus0)\). Proposition 14.2 gives smooth full
homogeneous return maps on overlaps; their cocycle follows from the
actual null geodesic and point transitions. They glue the homogeneous
ray bundles, their positive quotients and the full labelled incidences.
No missing affine endpoint is added: each transition maps the actual
realized null interval by the affine change of Proposition 3.4.

Let \(F_{ij}\) and \(J_{ij}=\operatorname{Ad}(F_{ij})\) be the native
whole-module and algebra comparisons supplied by Theorem 14.4. They have
the joint identities \(F_{ij}F_{jk}=F_{ik}\) and
\(J_{ij}J_{jk}=J_{ik}\). On a common ray refinement, compatible families
of local algebra sections, respectively module sections, therefore
define the descended sheaves. Their complete products, actions and
filtrations are well-defined because the transition maps preserve them.
The maps \(F_{ij}\) preserve the entire evaluation family and intertwine
every vertical point direction on every module section; \(J_{ij}\) does
the same for algebra sections. Hence the evaluations and point
connections descend, including their Leibniz and commutator identities.
The native half-density squares and their phase-transition factors are
retained through those same actual graph comparisons. The Cartan,
tractor, local-twistor, infinity, optical and screen records descend
through their actual tensor and initialized spin maps. Their defining
equations hold in each chart and hence globally.

For clarity, the stored records need not have identity raw associators.
Use \(\alpha,\beta,\gamma\) for internal ray-chart indices and \(i,j,k\)
for parameter charts. On a common ray refinement let
\((n^i_\alpha,v^i_\alpha,u^i_{\alpha\beta})\) be the stored
normalization records. Suppress the geometric pullbacks. The comparison
from chart \(j\) to chart \(i\) is
\begin{equation}\protect\phantomsection\label{eq:intrinsic-family-stored-transition}{
\begin{aligned}
k^{ij}_\alpha&=(n^i_\alpha)^{-1}J_{ij}n^j_\alpha,\\
\Xi^{ij}_\alpha&=(v^i_\alpha)^{-1}F_{ij}v^j_\alpha,\\
a^{ij}_{\alpha\beta}
&=(n^i_\alpha)^{-1}
\left(J_{ij}(u^j_{\alpha\beta})(u^i_{\alpha\beta})^{-1}\right).
\end{aligned}
}\end{equation} The normalization edge equations and the normalized
triple equation of Lemma 7.5 give
\begin{equation}\protect\phantomsection\label{eq:intrinsic-family-both-associators}{
\begin{aligned}
k^{ij}_\alpha\varphi^j_{\alpha\beta}
&=\operatorname{Ad}(a^{ij}_{\alpha\beta})
\varphi^i_{\alpha\beta}k^{ij}_\beta,\\
a^{ij}_{\alpha\beta}
\varphi^i_{\alpha\beta}(a^{ij}_{\beta\gamma})
C^i_{\alpha\beta\gamma}
&=k^{ij}_\alpha(C^j_{\alpha\beta\gamma})
a^{ij}_{\alpha\gamma},\\
\Xi^{ij}_\alpha\tau^j_{\alpha\beta}
&=a^{ij}_{\alpha\beta}\tau^i_{\alpha\beta}\Xi^{ij}_\beta.
\end{aligned}
}\end{equation} These are the equations checked in Theorem 7.7, now with
jointly smooth coefficients as in Theorem 14.4. To check their parameter
cocycle without suppressing its overlap units, use
\(J_{ij}J_{jk}=J_{ik}\). Applying \(n^i_\alpha\) to the product
\(k^{ij}_\alpha(a^{jk}_{\alpha\beta})a^{ij}_{\alpha\beta}\) gives \[
J_{ik}(u^k_{\alpha\beta})
J_{ij}(u^j_{\alpha\beta})^{-1}
J_{ij}(u^j_{\alpha\beta})
(u^i_{\alpha\beta})^{-1}
=n^i_\alpha(a^{ik}_{\alpha\beta}).
\] Consequently the stored composition is exactly
\begin{equation}\protect\phantomsection\label{eq:intrinsic-stored-parameter-cocycle}{
k^{ij}_\alpha k^{jk}_\alpha=k^{ik}_\alpha,
\qquad
\Xi^{ij}_\alpha\Xi^{jk}_\alpha=\Xi^{ik}_\alpha,
\qquad
k^{ij}_\alpha(a^{jk}_{\alpha\beta})a^{ij}_{\alpha\beta}
=a^{ik}_{\alpha\beta}.
}\end{equation} Associativity gives the fourfold compatibility.
Point-dependent stored coordinates transport their connections with the
derivative term of Definition 7.1, so the preceding all-section
connection statement holds in those coordinates as well. Both raw
associators remain in
\hyperref[eq:intrinsic-family-both-associators]{the stored comparison
equation~(\ref*{eq:intrinsic-family-both-associators})}, and the strict principal spin cocycle remains separate from
the scalar operator equations. This constructs all the descent data of
Definition 14.14.

Now let a smooth physical-spin bundle embedding be supplied. Choose
adapted source and target charts over a common parameter refinement.
Theorem 14.4 gives its unique local full lift. On overlapping parameter
charts, conjugating either local lift by the source and target
transitions gives lifts of the same point and actual spin maps. Local
full Hom uniqueness makes them equal. They therefore define a global
full arrow. Conversely, a global full arrow is determined on the
parameter cover, and the same local uniqueness proves faithfulness. This
proves the Hom bijection, including the distinct central spin lifts.
Identities and compositions agree locally and therefore globally.

The local recognition counits are the actual physical-spin
identifications and descend under these comparisons. The global full Hom
bijection gives the unit as the unique lift of the corresponding inverse
geometric identification. Naturality follows by comparing arrows with
the same geometric and spin labels. Applying recognition to either
triangle gives its geometric identity, and faithfulness proves the full
triangle identities. For two choices of adapted cover, intersect their
parameter charts and use the same unique lift of the identity geometry
and actual spin bundle. The resulting comparisons agree on further
intersections, proving independence of covers and compatibility with
refinement. The construction for different local Cauchy hypersurfaces is
included in Theorem 14.4.

For a supplied ordinary-pair atlas family, apply Theorem 14.6 in each
adapted trivialization. Its local completions recognize the same metric
and actual spin bundle on overlaps. Their unique full comparisons give
the cocycle just proved, so they form an intrinsic full completion. The
local completion maps from the executed atlas charts agree after that
comparison: their difference is a comparison of already executed local
models over the identity geometry and spin map, and the local family
full Hom input used in Theorem 14.6 makes it the identity. Thus the
completion retains the original atlas transitions and cells. The same
reasoning for arrows proves uniqueness and full faithfulness without
using coverage.

With the additional Paper 3 coverage inputs, apply Theorem 14.6 near
each point of the total bundle in an adapted parameter chart. The
selected ordinary families, branches and positive radii are fixed before
the output orders. Their point images cover \(\mathfrak M\). A countable
locally finite refinement in the Hausdorff second-countable total
manifold, with smaller product representatives in the adapted charts as
in Proposition 11.6, gives the required atlas family. Whole ordinary
inputs are restricted only in their parameter domains. The actual
identifications with the bundle give the point and strict principal spin
transitions; their unique local full comparisons give the stored overlap
coherence. Hence the effective quotient is the supplied \(\mathfrak M\),
and every physical-spin vacuum bundle has an ordinary-pair presentation.
The equivalences follow from this essential surjectivity and the full
faithfulness already proved.

For base change, pull back the actual point and principal bundles and
the adapted local descriptions. The scalar assertion is Theorem 14.13.
In each carrier chart, pullback of the complete algebra coefficients and
the phases and amplitudes of the module and graph comparisons is
substitution of \(\beta\) in their smooth parameter dependence. Their
uniform parametric classical representations have a nonzero carrier
covector comparable to the retained frequency, so they exclude pure
parameter wavefront covectors, just as in that theorem. Fiberwise phase
nondegeneracy, uniform classical estimates and joint smoothing are
preserved. Products, complete inverses, positive-root recursions and the
displayed stored equations commute with this substitution. Physical
finite-rank maps and native density-square diagrams commute with actual
bundle pullback. Point derivatives commute with parameter substitution,
so all vertical point-connection identities hold after pullback; central
specialization is ordinary coefficient restriction and commutes as well.
For an ordinary atlas, pull back its whole input families, executed
representatives and supplied comparisons. The inverse images of a
locally finite cover are locally finite, and all its effective and
stored equations pull back. Thus supplied atlases require no new
coverage choice for this operation. These pullbacks give the native
construction and the unique full lifts of the pulled-back geometric
maps, by full Hom uniqueness. Identity and composition of base changes
hold under the canonical identifications of iterated pullback bundles.
Local finite-dimensional parameter maps need neither be submersions nor
be proper.

Finally, fix retained compact parameter, point and unit-covector sets. A
finite collection of adapted charts and their larger buffered parents
covers them. The estimates of Theorems 14.3--14.6 apply there. Their
finitely many transitions, inverse maps, normalization maps and spin
maps are supplied smooth inputs. Under base change, the chain rule adds
finitely many derivatives of \(\beta\) on a compact parent. Taking
finite unions of required input seminorms and finite maxima of bounds
gives Definition 14.1's estimates. Increasing coefficient depth or
derivative orders does not change the selected cover, parents or
ordinary extension branches. ∎

\pandocstatementheading{\protect\phantomsection\label{cor:compact-cauchy-bundle-correspondence}Corollary 14.16 (Families with compact Cauchy fibers).}

Theorems 14.13 and 14.15 apply to every supplied smooth locally trivial
physical-spin vacuum bundle over a finite-dimensional base whose
connected globally hyperbolic fibers have compact Cauchy hypersurfaces.
No common Cauchy presentation is an additional admission condition.
Every supplied smooth fiberwise physical-spin isometric open embedding
between such bundles is admitted; its fiber maps are Cauchy embeddings
and have causally convex images.

\emph{Proof.} Proposition 14.12 supplies an adapted cover. Let
\(f_b:M_b^0\to M_b^1\) be a fiber isometric open embedding and choose a
compact smooth spacelike Cauchy hypersurface \(\Sigma_b\subset M_b^0\).
Its image is compact, connected, embedded and spacelike in the connected
globally hyperbolic target. Lemma 14.11 makes \(f_b(\Sigma_b)\) a Cauchy
hypersurface of the target. It is also Cauchy in the open image
\(f_b(M_b^0)\), which is isometric to the source. Lemma 3.5 therefore
makes that image causally convex. The smooth bundle and actual spin maps
are already supplied, so Theorem 14.15 applies to the family. ∎

\pandocstatementheading{\protect\phantomsection\label{ex:torus-monodromy-family}Example 14.17 (A flat family with nontrivial parameter monodromy).}

Let \[
A=\begin{pmatrix}1&1&0\\0&1&0\\0&0&1\end{pmatrix}
\in\operatorname{SL}(3,\mathbb Z).
\] Choose \(\rho\in C^\infty([0,1])\) with values in \([0,1]\), equal to
zero near \(0\) and one near \(1\), and set
\begin{equation}\protect\phantomsection\label{eq:torus-monodromy-metric}{
h_s=(1-\rho(s))I+\rho(s)A^{\mathrm T}A,
\qquad
g_s=\mathrm dt^2-h_s
\quad\text{on }\mathbb R\times T^3.
}\end{equation} Each \(h_s\) is a positive definite constant spatial
metric. Each \(g_s\) is therefore flat and globally hyperbolic, with
compact Cauchy hypersurface \(t=0\). Form the bundle over \(S^1\) by
\begin{equation}\protect\phantomsection\label{eq:torus-monodromy-clutching}{
(1,t,x)\sim(0,t,Ax).
}\end{equation} Since \(h_1=A^*h_0\) and the path is constant near its
endpoints, the fiber metrics glue smoothly with their orientation and
time orientation. To supply the actual spin bundle, use the global
oriented orthonormal frames whose spatial matrices are \(h_s^{-1/2}\).
At the clutching, the frame rotation is \[
R=A(A^{\mathrm T}A)^{-1/2}\in\operatorname{SO}(3).
\] Choose one of its two lifts \(\widetilde R\in\operatorname{Spin}(3)\)
and glue the product spin bundles by
\((1,t,x,a)\sim(0,t,Ax,\widetilde R a)\). This is an actual smooth
principal lift of the vertical frame identification. The sign of this
chosen lift is retained.

The first-homology local system of the spacetime fibers has monodromy
\(A\ne I\). A product bundle over \(S^1\) has identity monodromy, and a
change of fiber identification only conjugates it. Thus this spacetime
bundle has no global product trivialization over \(S^1\). Corollary
14.16 nevertheless supplies its joint wave class, full source family and
unique full lift of the clutching data. With the ordinary family
coverage inputs, it also has an intrinsic ordinary-pair atlas family. ∎

Descent retains the geometric and spin monodromy of the supplied
spacetime bundle. The point connections act in the spacetime directions.

\protect\phantomsection\label{sec:global-analytic-real-germs}

\section{15. Analytic sources along an entire real
spacetime}\label{analytic-sources-along-an-entire-real-spacetime}

The analytic comparison uses the fixed-domain global correspondence of
Paper 2, rather than only its marked Cauchy category. The latter is
stated for compact analytic initial hypersurfaces. The fixed-domain
constructions and the complexification and embedding lemmas have a
larger scope: they apply to an entire Hausdorff second-countable
analytic point manifold, with complex neighborhoods whose widths may
vary from point to point (\hyperref[ref-IsthmusGlobal2026]{Isthmus
2026b}, Proposition 3.1, Theorems 3.11, 4.6 and 5.6, and Lemma 7.3). We
use these results to describe the unmarked real objects, their arrows
and their restrictions.

Throughout this section the Einstein coefficient is zero. A physical
metric has signature \((+---)\), specified orientation and time
orientation, its actual scale, and an actual principal
\(\operatorname{Spin}^{+}(1,3)\) bundle. No quotient by a constant
conformal rescaling or by the central spin sign is taken. Write
\(\mathsf{Vac}^{\omega,\mathrm{cc}}_{\mathrm{GH},0}\) for connected real
analytic objects with these data and with globally hyperbolic underlying
spacetime. Its arrows are analytic spin isometric open embeddings with
causally convex images. An analytic or compact Cauchy hypersurface is
not part of an object of this category.

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:unmarked-analytic-source-category}
\paperdisplaysection{15.1. Extension objects and whole-real
germs}\label{extension-objects-and-whole-real-germs}
\pandocstatementheading{\protect\phantomsection\label{def:unmarked-analytic-source-germs}Definition 15.1 (Unmarked analytic source germs).}

An analytic extension source is one of the independently admitted
holomorphic source atlases, operator monodromy sources or geometric
monodromy sources of Paper 2, at coefficient zero, with the following
additional structure and tests.

\begin{enumerate}
\tightlist
\item
  Its connected Hausdorff second-countable complex point manifold \(B\)
  has a compatible antiholomorphic involution \(\sigma\). Its fixed
  locus is exactly a connected real four-manifold \(M\). Every point
  restriction retains the whole compact complex quadric over each
  retained complex point.
\item
  The source has the compatible Lorentz reality and actual real spin
  identifications of Paper 2, §6. On its local whole-sky models the
  retained spin and tangent calibration has real form
  \(\operatorname{diag}(1,-1,-1,-1)\). Supply orientation and time
  orientation on \(M\). The real cone field determined by
  \(\mathrm dp(K_{\mathbb R})\) is required to be globally hyperbolic.
  These conditions are tested on the supplied incidence and local
  recognition data, before the global metric is decoded.
\item
  All physical comparison germs carry the selected Einstein scale and
  actual spin lift. Their analytic symbol and comparison admission is
  the one restated in Paper 2, Propositions 2.1--2.3, with the local
  conditioned conventions of its §2. Operator presentations retain both
  associators, their root square identifications, any retained root base
  factors, whole-family module frames, and the weak Lorentz square
  equations. The classical incidence and principal spin cocycles are
  strict. The operator comparison equations remain those of Paper 2,
  Definition 4.4; they are not replaced by strict equations on arbitrary
  algebra representatives.
\item
  The designated real-path groupoid is
  \(\operatorname{Mon}(K_{\mathbb R})\), formed from paths lying in the
  real phase. Its functor into the complex monodromy groupoid is
  retained. It is not defined as the full restriction of the complex
  groupoid to real objects.
\end{enumerate}

For a source atlas the phase and its real structure are obtained by its
source operations and physical overlap comparisons, as in Paper 2, Lemma
5.5. The quotient point topology must pass the atlas tests in its
Definition 5.1. For an operator or geometric source the point manifold
and full incidence are supplied in its independent admission. No initial
hypersurface, initial data or initial marking is included here.

\emph{Representative restrictions.} An allowed representative
restriction is a connected conjugation-invariant open neighborhood
\(B_0\subset B\) of all of \(M\). Restriction recomputes
\begin{equation}\protect\phantomsection\label{eq:analytic-real-germ-recomputed-groupoid}{
\mathcal G_{B_0}
=\operatorname{Mon}\bigl(K|_{p^{-1}(B_0)}\bigr)
}\end{equation} and pulls the supplied actions back by the integrated
inclusion into \(\mathcal G_B\). Symbols, torsors, incidence modules,
actual roots, frames, associators and their comparisons restrict
simultaneously. A full subgroupoid on the old endpoints is not
substituted for this recomputed groupoid.

\emph{Morphisms.} A morphism is represented by a physical source
embedding on such a source neighborhood,
\begin{equation}\protect\phantomsection\label{eq:analytic-real-germ-roof}{
\mathcal A
\xleftarrow{\ r_{B_0}\ }
\mathcal A|^{\mathrm{mon}}_{B_0}
\xrightarrow{\ F\ }
\mathcal A',
}\end{equation} compatible with the Lorentz structures and their
specified coherences. Its real point map \(f:M\to M'\) preserves
orientation and time orientation and has causally convex image. Equality
is equality after a common allowed restriction, with the same actual
spin lift. On operator presentations it also uses the normalized
comparison isomorphisms of Paper 2, Definition 4.4. Denote the three
resulting categories by
\begin{equation}\protect\phantomsection\label{eq:unmarked-analytic-source-categories}{
\mathsf{AnAtl}^{\mathrm{germ},\mathrm{cc}}_{\mathrm{GH},0},
\qquad
\mathsf{AnOp}^{\mathrm{germ},\mathrm{cc}}_{\mathrm{GH},0},
\qquad
\mathsf{AnRay}^{\mathrm{germ},\mathrm{cc}}_{\mathrm{GH},0}.
}\end{equation} These definitions use the original two analytic classes
of weights \(2\) and \(-6\) and their physical source law, or the
independent operator and geometric admission tests. They do not define
admission by membership in the image of a metric constructor. In the
next section
\(\mathsf{AnOp}^{\mathrm{germ},\mathrm{cc}}_{\mathrm{GH},0}\) is the
convenient realization for retaining the scalar module comparison; the
other two source realizations have the same physical Hom classes through
the equivalences below.

Recognition uses the whole-sky data above. Section 16 also uses
calibrated local counits and their compatibility with the physical
comparisons on restrictions and overlaps. Its version, admission and
family requirements are collected in the
\hyperref[sec:analytic-interface-input-contract]{inputs for the analytic
comparison}.

\emph{Roof composition.} The roof composition is well defined. If a
second representative is defined on \(B'_0\), replace the first domain
by the component containing \(M\) of \(B_0\cap F^{-1}(B'_0)\), recompute
monodromy there, and compose. This component exists and contains all of
\(M\) because \(M\) is connected. It is invariant under conjugation. Two
such choices have a common allowed restriction. The nested integrated
inclusions send each path to the same path, so composition is
associative on germs. Causal convexity is closed under composition: a
causal segment between two points of the composite image first lies in
the second image and then, on pullback, in the first image. Identity
roofs give identities. These are the neighborhood localizations of Paper
2, Definition 7.2, with the initial-data markings omitted and the stated
real image condition imposed.

\pandocstatementheading{\protect\phantomsection\label{thm:unmarked-global-analytic-recognition}Theorem 15.2 (Unmarked analytic recognition and full Hom).}

Under the analytic local inputs and fixed-domain global correspondence
of Paper 2, real recognition induces equivalences
\begin{equation}\protect\phantomsection\label{eq:unmarked-global-analytic-recognition}{
\mathsf{AnAtl}^{\mathrm{germ},\mathrm{cc}}_{\mathrm{GH},0}
\simeq
\mathsf{AnOp}^{\mathrm{germ},\mathrm{cc}}_{\mathrm{GH},0}
\simeq
\mathsf{AnRay}^{\mathrm{germ},\mathrm{cc}}_{\mathrm{GH},0}
\simeq
\mathsf{Vac}^{\omega,\mathrm{cc}}_{\mathrm{GH},0}.
}\end{equation} In particular, every object of
\(\mathsf{Vac}^{\omega,\mathrm{cc}}_{\mathrm{GH},0}\) has an analytic
source germ along its entire real point manifold. No compactness of a
Cauchy hypersurface, uniform complexification radius, separated complex
ray quotient, null completeness or trivial complex leafwise holonomy is
required.

For each of the three source realizations \(\mathsf{An}\) and for two
admitted objects, recognition gives a bijection
\begin{equation}\protect\phantomsection\label{eq:unmarked-global-analytic-full-hom}{
\operatorname{Hom}_{\mathsf{An}}(\mathcal A,\mathcal A')
\xrightarrow{\ \sim\ }
\operatorname{Emb}^{\omega,\mathrm{cc}}_{\mathrm{spin}}
\bigl(\mathcal R_\omega\mathcal A,
      \mathcal R_\omega\mathcal A'\bigr).
}\end{equation} Both inverse comparisons retain the entire real point
manifold and its actual scale and spin. On common extension
representatives they retain the full complex skies, prescribed local
source operations, recomputed complete complex null-path actions, and
actual calibrated roots and module comparisons. The weak operator and
Lorentz coherences are carried through the same comparisons.

\emph{Proof.} Consider first a geometric monodromy source. Paper 2,
Theorem 3.11 reconstructs a holomorphic Einstein metric \(g_B\) on its
supplied point manifold, with the complete incidence and specified spin
structure. Its Lemma 2.4 makes reconstruction natural for the supplied
conjugation. Hence \(\sigma^*\overline{g_B}=g_B\), and the metric
\(g=g_B|_M\) is real analytic. The tangent calibration gives signature
\((+---)\). Local recognition identifies its real null directions with
the supplied \(\mathrm dp(K_{\mathbb R})\). Therefore the orientation,
time orientation and global hyperbolicity tests in Definition 15.1 are
exactly those of \((M,g)\). The coefficient zero and the selected scale
are preserved by recognition. The resulting principal spin structure is
the actual supplied one, including its central action.

An allowed complex restriction retains all real points and all these
real data. Source embeddings restrict to the stated real spin isometric
embeddings. Recognition therefore defines a functor
\(\mathcal R_\omega\) on the roof category.

For essential surjectivity, let \((M,g,P)\) be any object of
\(\mathsf{Vac}^{\omega,\mathrm{cc}}_{\mathrm{GH},0}\). Paper 2,
Proposition 3.1 supplies a Hausdorff second-countable complexification
with fixed locus exactly \(M\), a nondegenerate holomorphic vacuum
metric, and extensions of the orientation, actual spin and selected
scale. The underlying complexification input is existence and
neighborhood uniqueness along the entire paracompact analytic manifold
(\hyperref[ref-WhitneyBruhat1959]{Whitney and Bruhat 1959}, §1,
Proposition 1); second countability supplies paracompactness here.
Neither this input nor Paper 2's extension proposition requires a
compact Cauchy surface. Shrink only to a connected conjugation-invariant
neighborhood of all of \(M\). The canonical source of its Theorem 3.11
is independently admitted on that complex neighborhood. Theorems 4.6 and
5.6 give its operator and original-source realizations. The compatible
Lorentz structures pass through the same local inverse comparisons by
Propositions 6.4--6.5 and the original-source reality operation. The
prescribed real metric supplies precisely the causal tests of Definition
15.1. All real points remain present, so this constructs an object over
the entire \(M\) in each source category.

For fullness, fix an analytic spin isometric embedding \(f:M\to M'\)
with causally convex image. Paper 2, Lemma 7.3 extends it to a
compatible holomorphic spin isometric embedding \(F:B_0\to B'\) on a
neighborhood of all of \(M\). That lemma allows noncompact \(M\) and
nonproper \(f\). It retains the specified spin lift and permits a
conjugation-invariant connected source neighborhood. Fixed-domain full
faithfulness, first in Theorem 3.11 and then in Theorems 4.6 and 5.6,
supplies the corresponding physical source morphism on the recomputed
source over \(B_0\). The comparisons with its Lorentz conjugate cover
the same physical map and actual spin lift. The normalized uniqueness in
the fixed-domain operator theorem gives their required coherence,
including the framed module square; it does not require a strict reality
action on the chosen algebra sheaves. Its roof recognizes to \(f\).

For faithfulness, suppose two roofs recognize to the same real point
embedding with the same actual spin lift. Paper 2, Lemma 7.3, makes
their holomorphic point and spin germs equal on a common neighborhood of
all of \(M\). On the recomputed groupoid there, the fixed-domain full
Hom theorem identifies their source morphisms. This includes the action
on every path class: the phase and infinitesimal maps are fixed, and
source-connected, source-simply-connected integration fixes the
integrated functor. The functor is not required to be faithful on
complex path classes. On operator sources the comparison also retains
both associators and the framed module maps, as specified in Paper 2,
Definition 4.4 and Theorem 4.6. Thus the roofs are equal in the stated
physical Hom set. Distinct principal spin lifts remain distinct.

The fixed-domain source-atlas and operator equivalences commute with
recomputed restriction by Paper 2, Proposition 7.1 and the restriction
statements in its §3--§5. Their unit and counit therefore descend to the
roof categories. The original-source unit returns the original two
classes and overlap instructions; the operator counit uses the actual
local counits and their normalized comparison equations, with both
associators. The global phase and transport comparisons are fixed by
complete-sky evaluation and integration. Paper 2, Theorem 4.8,
Proposition 5.7 and Theorem 6.3 identify the retained module family,
source-operation diagram, spin and optical data. These are the same
comparisons used above, so they remain natural after real restriction
and neighborhood localization.

Finally, choose two complex extensions of one analytic real spacetime
with a specified identity of the real point and spin data. Fullness
lifts that identity to a source-germ isomorphism, and faithfulness makes
both composites the identities. This proves independence of the chosen
extension and completes the equivalences. The proof repeats the
recognition and localization argument with unmarked globally hyperbolic
real loci; it does not apply the compact initial-data statement of Paper
2, Theorem 7.4 outside its hypotheses. ∎

\pandocstatementheading{\protect\phantomsection\label{lem:analytic-geometric-locus-fullness}Lemma 15.3 (The analytic geometric locus is full).}

Forgetting analyticity gives a fully faithful functor
\begin{equation}\protect\phantomsection\label{eq:analytic-geometric-locus-inclusion}{
\mathsf{Vac}^{\omega,\mathrm{cc}}_{\mathrm{GH},0}
\longrightarrow
\mathsf{Vac}^{\infty,\mathrm{cc}}_{\mathrm{GH},0}.
}\end{equation} Its essential image consists of smooth physical spin
metrics admitting a compatible real analytic structure in which the
metric is analytic. When such a structure exists, its maximal analytic
atlas is unique. The actual principal spin covering then has a unique
compatible analytic covering structure.

\emph{Proof.} A smooth local isometry \(f\) between analytic metrics
preserves the Levi--Civita connection. On a sufficiently small normal
neighborhood of each point,
\begin{equation}\protect\phantomsection\label{eq:analytic-embedding-normal-coordinate-proof}{
f\circ\exp_p^{g}
=\exp_{f(p)}^{g'}\circ\mathrm df_p.
}\end{equation} Both exponential maps and their local inverses are
analytic, so \(f\) is analytic. This is Paper 3, Lemma 9.1, or Paper 2,
Lemma A.4. It applies to every open isometric embedding, without
surjectivity onto the target spacetime. An actual smooth spin lift of
this analytic frame map is analytic because the spin projections are
locally analytic covering isomorphisms. Thus the morphism sets, with
their spin labels and causal image condition, are unchanged.

Apply the same exponential-map identity to the identity of a smooth
metric written in two proposed analytic atlases. The atlases are
analytically compatible in both directions and have the same maximal
completion. For the spin assertion, the oriented orthonormal frame
bundle is analytic. Lift its analytic charts through the given double
covering to obtain the unique analytic structure making that covering
locally analytic; the group action and its frame compatibility are
analytic by local lifting. This retains the given smooth principal
bundle and its central action. ∎

Write \(\mathsf{Vac}^{\infty,\mathrm{cc}}_{\mathrm{GH},0;\omega}\) for
this full analytic locus. The condition concerns the regularity of the
actual metric. It neither requires an analytic choice of a Cauchy
hypersurface nor modifies the independent admission of smooth full
sources in §6--§7.

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:analytic-source-real-restriction}
\paperdisplaysection{15.2. Real restriction and intrinsic real
rays}\label{real-restriction-and-intrinsic-real-rays}
\pandocstatementheading{\protect\phantomsection\label{prop:analytic-source-real-point-restriction}Proposition 15.4 (Restriction of the real point domain).}

Let \(\mathcal A\) be an analytic source germ over \(M\), and let
\(U\subset M\) be a connected causally convex globally hyperbolic open
subset. There is a canonically determined analytic source germ
\(\mathcal A|_U\) whose recognized spacetime is \((U,g|_U)\), with the
restricted physical and actual spin data. It has an inclusion morphism
into \(\mathcal A\). Iterated restriction is related to direct
restriction by the unique comparison over the specified real identity
and spin identification. These comparisons respect composition and are
natural for the embedding arrows of Definition 15.1.

This operation changes the retained real point domain. It is distinct
from an allowed representative restriction around all of \(M\).

\emph{Proof.} Represent \(\mathcal A\) on \(B\). Since \(M\) is its
closed fixed locus, \(M\setminus U\) is closed in \(B\). The invariant
open set \(B\setminus(M\setminus U)\) has fixed locus exactly \(U\).
Take its connected component containing \(U\), and, if needed, a smaller
connected invariant neighborhood of all of \(U\) there. Call this
complex point domain \(B_U\).

Restrict the original atlas and all of its physical comparison germs, or
restrict the independent geometric and operator local data. Recompute
the complex monodromy as
\begin{equation}\protect\phantomsection\label{eq:analytic-source-real-domain-monodromy}{
\operatorname{Mon}\bigl(K|_{p^{-1}(B_U)}\bigr)
}\end{equation} and pull the old actions back by its integrated
inclusion. The fixed-domain restriction constructions of Paper 2,
§3--§5, retain all the local equations, full quadrics, roots, frames and
comparison cells. The same path argument as its Proposition 7.1 proves
compatibility of the actions. This argument concerns point restriction
itself; the requirement in that proposition to retain the old entire
real locus is replaced here by retaining the new entire real locus
\(U\).

The restricted phase has the real cone of \(g|_U\), with its original
orientations and spin, so it satisfies Definition 15.1 for \(U\). Two
choices of \(B_U\) have a common neighborhood of all of \(U\) in their
intersection. If a different representative of the original germ is
used, first restrict the given germ comparison to such a common
neighborhood of \(U\). The resulting restricted objects are therefore
canonically isomorphic with the fixed real identity and spin
identification. Theorem 15.2 makes this comparison unique as a physical
Hom class.

For \(V\subset U\subset M\), the nested groupoid functors send each path
to the same path in the original representative. Their action maps and
restricted physical cells agree, and common restriction gives
\((\mathcal A|_U)|_V\simeq\mathcal A|_V\). For an embedding represented
by \(F:B_0\to B'\) and real opens with \(f(U)\subset U'\), intersect the
source representative with \(F^{-1}(B'_{U'})\). This contains all of
\(U\) and yields the required restricted morphism after recomputing
monodromy. Its identity and composition laws follow from the same path
and cell equations. ∎

\pandocstatementheading{\protect\phantomsection\label{prop:analytic-intrinsic-real-path-comparison}Proposition 15.5 (Intrinsic real-path and affine comparison).}

Let \(\mathcal A\) be an admitted analytic source germ, with recognized
real metric \(g\) on \(M\). Its designated real phase and path groupoid
identify canonically with
\begin{equation}\protect\phantomsection\label{eq:analytic-real-intrinsic-path-comparison}{
F_{\mathbb R}
\simeq \mathbb P_+\mathcal N^*_{\mathrm{past}}M,
\qquad
\operatorname{Mon}(K_{\mathbb R})
\simeq F_{\mathbb R}\times_{\mathcal N(M)}F_{\mathbb R}.
}\end{equation} The quotient is the full smooth cooriented ray space of
Theorem 3.2, with all point-labelled skies. The quadratic-affine
representation descends by real-path transport to the canonical real ray
bundle. With any smooth spacelike Cauchy hypersurface \(\Sigma\), its
position retains exactly the realized domain \(D_{M,\Sigma}\) of Theorem
3.2. Actual principal spin and finite-rank point comparisons are
retained throughout. These identifications are natural for the causal
open embeddings and real restrictions above.

\emph{Proof.} Whole-sky recognition identifies the real fixed quadric
with the real projective null sphere at every point and identifies
\(K_{\mathbb R}\) with its geodesic line. Time orientation selects the
future tangent on each projective line; metric duality with the sign in
Definition 3.1 identifies it with the positive past-covector phase. This
proves the first map globally and preserves the full point family.

Choose a smooth spacelike Cauchy hypersurface of \(M\). Theorem 3.2
identifies the entire real phase with \(D_{M,\Sigma}\), whose fibers
over \(\mathcal N(M)\) are open intervals. Each real null leaf is
therefore simply connected and has a unique endpoint-fixed real path
class between any two of its points. The endpoint map of the real
monodromy groupoid gives the second isomorphism in the statement.
Locally it is the endpoint map of a flow box; globally these maps agree
by the uniqueness of the real path class. This uses a smooth Cauchy
surface, with no appeal to the compact analytic Cauchy surface in Paper
2, Proposition 3.2.

The full complex groupoid may have further arrows between real phase
points, represented by paths leaving the real phase. None of them is
inserted into the displayed real pair groupoid. This is precisely the
designated real-path convention of Paper 2, Proposition 3.9 and
Propositions 6.4--6.5. Changing the complex representative recomputes
complex paths but leaves every real path in \(M\) available, so it
leaves this real groupoid unchanged.

For the quadratic-affine representation, Paper 2, Theorem 3.11
identifies the supplied complete-sky evaluation bundle and its
connection with the canonical tractor data. At coefficient zero their
real Einstein-scale form is
\begin{equation}\protect\phantomsection\label{eq:analytic-real-zero-scalar-tractor}{
\begin{aligned}
\mathcal T&=\mathbb R\oplus TM\oplus\mathbb R,\\
D_v(\sigma,\mu,\rho)
&=\bigl(v\sigma-g(v,\mu),\,
        \nabla_v\mu+\rho v,\,v\rho\bigr),\\
\mathsf I&=(1,0,0),\qquad \mathsf X=(0,0,1).
\end{aligned}
}\end{equation} Their quadratic pairing is
\begin{equation}\protect\phantomsection\label{eq:analytic-real-zero-scalar-pairing}{
H\bigl((\sigma,\mu,\rho),(\sigma',\mu',\rho')\bigr)
=\sigma\rho'+\rho\sigma'+g(\mu,\mu').
}\end{equation} In particular \(H(\mathsf I,\mathsf X)=1\), so the
comparison carries the selected physical scale. Let \(P_z(s)\) be
tractor transport along the \(\Sigma\)-normalized geodesic \(\gamma_z\).
The canonical identities \(D_k\mathsf X=\Theta(k)\) and
\(D_k\Theta(k)=0\) give
\begin{equation}\protect\phantomsection\label{eq:analytic-real-affine-interval-comparison}{
P_z(s)^{-1}\mathsf X(\gamma_z(s))
=\mathsf X(\gamma_z(0))+s\,\Theta(\dot\gamma_z(0)).
}\end{equation} Thus real-path descent is the bundle obtained by pulling
\(\mathcal T|_\Sigma\) to its Cauchy ray coordinates, with affine line
generated by the two terms on the right. The position image consists
exactly of the parameters \(s\in I_z\). The complete affine line is an
ambient fiber; no point is added at a missing affine endpoint or outside
the realized interval.

The rank-four spin connection, its exterior-square identification, flag,
infinity and optical data are built from this same point metric and
actual spin structure in Paper 2, Propositions 6.1--6.2 and Theorem 6.3.
Their restriction to real paths is their actual parallel transport. It
agrees with the corresponding real canonical point data, with selected
states compared in the same initialization and generator convention.
Explicitly, for the future Cauchy-normalized generator \(K_\Sigma\), the
contact-normal covector is \(\ell=-g(\mathrm dp(K_\Sigma),\cdot)\). The
optical generator is therefore \(-K_\Sigma\), or \(-cK_\Sigma\) after
multiplication of the contact form by a positive ray function \(c\),
exactly as in §6.3. Optical value-and-slope and companion states are
compared after this conversion; the selected value stays one, and the
companion parameter has derivative \(-c^{-1}\) with respect to the
future affine parameter. This assertion retains the specified principal
spin map; agreement on projective skies alone does not determine that
map. The separate scalar module calibration is treated in §16.

Changing the smooth Cauchy section gives exactly the affine and contact
changes of Proposition 3.4. For a causal open embedding identify its
image with \(U\subset M'\). Proposition 3.6 identifies its rays with the
ambient rays meeting \(U\) and identifies its incidence with the point
restriction. In ambient affine coordinates its realized interval is
\begin{equation}\protect\phantomsection\label{eq:analytic-real-restricted-affine-interval}{
\{s\in I_z^{M'}:\gamma_z(s)\in U\}.
}\end{equation} This interval is connected by causal convexity.
Isometric pullback preserves the displayed connections and initialized
transport, so the quadratic-affine and spin comparisons commute with
restriction and composition. A Cauchy embedding can identify all ray
labels while retaining a proper point and affine-interval domain, as in
Corollary 9.5. ∎

The independent analytic source conditions require a Hausdorff point
manifold, the full proper quadric family and the effective actual spin
cocycle. They do not require a Hausdorff coarse complex ray space. The
extra closedness, embeddedness and loop-transport tests in Paper 2,
Lemma 3.12 concern an optional ordinary complex quotient. They play no
role in Theorem 15.2. The real quotient in Proposition 15.5 is Hausdorff
because of global hyperbolicity and its Cauchy description, without
imposing those complex quotient tests.

\protect\phantomsection\label{sec:global-analytic-wave-bridge}

\section{16. The structured analytic comparison and global wave
completion}\label{the-structured-analytic-comparison-and-global-wave-completion}

The analytic source retains its complex extension germ, complex
monodromy and calibrated local operator records. Its smooth completion
is the independently admitted global wave source on the recognized real
spacetime. To compare the two sources, we construct maps on the complete
real sectors and on the incidence over each labelled point. The global
scalar class is constructed on the entire real spacetime product; it is
not obtained by extending a locally defined analytic two-point kernel.

\paperblockheading{\protect\phantomsection\label{sec:analytic-interface-input-contract}Inputs for the analytic comparison.}

The structured comparison uses the following local inputs on the
retained records of Definition 15.1
(\hyperref[ref-IsthmusSmooth2026]{Isthmus 2026c};
\hyperref[ref-IsthmusProjective2026]{Isthmus 2026a}). Theorem 15.2 uses
the analytic inputs restated in Paper 2; the calibrated comparison below
additionally uses Paper 3, §9. The hypotheses apply on each whole-sky
chart of every source under comparison and on common refinements for its
overlap, restriction and physical arrow diagrams. For the inverse on the
analytic metric locus they apply also to the models of the source
furnished by Theorem 15.2. Bounds uniform in a varying family enter only
in the conditioned assertion.

\begin{enumerate}
\tightlist
\item
  \textbf{Models, versions and actual counits.} Paper 3, §9, uses Paper
  1, manuscript version 1.1 (Hexagon v2), Definition H.1 and the actual
  counit of Theorem 9.10. The independent local source and its counit
  use Lemma H.2, Proposition H.3 and Theorem H.4. Paper 2 restates its
  analytic inputs while citing an earlier local revision. Its restated
  inputs are retained for recognition; no identification of all
  statements in the two local versions is inferred. The structured
  comparison is used on the retained records with the actual calibrated
  counits, root maps and frame maps satisfying the cited hypotheses.
\item
  \textbf{Algebra and module comparisons.} Analytic quantization and
  normalized comparison use Paper 1, Theorem F.4 and Lemma F.8; the
  actual simple modules and physical-spin comparisons use Lemma G.2 and
  Theorem G.5. Paper 2, Proposition 2.3 and Definition 4.4, retain the
  corresponding whole-sky operator data, root squares, and specified
  nonzero frames of the rank-one local-system factors, together with
  their comparison maps, which its Theorems 4.8 and 5.6 carry through
  descent and the counit. Their real root and frame calibration and
  coupled Lorentz comparison are those of Paper 3, Propositions 9.3--9.6
  and Theorem 9.7.
\item
  \textbf{Admitted parents and individual comparisons.} All local
  comparisons are used on their admitted parents and common finite
  refinements. A supplied bounded diagram retains coordinate and conic
  buffers, maps and inverse maps, nonzero root and frame margins, and
  factorial bounds on the actual operator coordinate images and inverse
  comparisons. On a strict conic compact, an image of order \(m\) has
  terms bounded by \(M A^j j!\) at degree \(m-j\), uniformly on the
  specified retained parameter set. These are the analytic-symbol bounds
  of Paper 3, Proposition 9.2, in the actual admitted operator algebra.
  For an individual admitted comparison, its finitely many
  coordinate-image symbols have these local bounds after restriction to
  smaller retained sectors. That proposition constructs a controlled
  reference comparison and its inverse and uses the actual
  coordinate-image bounds to compare a supplied representative. A finite
  diagram admits a common refinement. Coefficientwise holomorphy of an
  arbitrary formal series does not supply these bounds.
\item
  \textbf{Conditioned families.} A family assertion additionally
  requires uniform bounds on the coordinate images and inverse
  comparisons, with the retained parent, root and frame margins, over
  its supplied parameter set. These are conditioned hypotheses, as in
  Proposition 16.6; they are not inferred from fiberwise analytic
  admission. The real common-Cauchy hypotheses of that proposition
  remain separate from this analytic input contract.
\end{enumerate}

Write \[
\mathsf{FullSrc}^{\infty,\mathrm{cc}}_{\mathrm{GH},0;\omega}
\] for the full subcategory of the smooth source category whose
recognized physical metric belongs to the analytic locus of Lemma 15.3.
The stored wave coefficients and the presentation Cauchy hypersurface
need not be analytic. The condition is imposed on the recognized metric,
with its actual scale and spin structure.

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:analytic-wave-completion-data}
\paperdisplaysection{16.1. Local interfaces with a global
target}\label{local-interfaces-with-a-global-target}
\pandocstatementheading{\protect\phantomsection\label{def:analytic-admitted-wave-completion}Definition 16.1 (An admitted analytic wave completion).}

Let \(\mathcal A\) belong to
\(\mathsf{AnOp}^{\mathrm{germ},\mathrm{cc}}_{\mathrm{GH},0}\), and put
\(M=\mathcal R_\omega\mathcal A\). An admitted wave completion consists
of an independently admitted smooth global full source \(S\), an actual
physical-spin isometry
\begin{equation}\protect\phantomsection\label{eq:analytic-wave-completion-marking}{
b:RS\longrightarrow M,
}\end{equation} and a compatible system of calibrated local interfaces
from the whole-sky operator models of \(\mathcal A\) to the restricted
fields of \(S\). The interfaces are taken after sectorwise real
restriction and complete formal enrichment as in Paper 3, Proposition
9.2. They have invertible algebra and semilinear module vertices on the
tested real ray domains. They preserve the full homogeneous map,
filtration, product, complex-linear internal adjoint, the original root
and its square maps, central specialization and framed factors. They
also carry the finite-rank, optical and actual principal-spin diagrams
over \(b^{-1}\).

The full evaluation and the connections in every point direction on the
enriched analytic presentation are the pullbacks of the smooth target
fields by the module and algebra vertices. They act on every complete
section in the respective presentation. Compatibility means the three
stored comparison equations, with both original associators, and their
identity, inverse and composition cells. Comparisons are understood
modulo simultaneous normalized changes of presentation and common
refinement, including the transformed evaluation and connection records.
In Definition 7.1 it is the corrected transitions that carry the
transferred evaluation.

The interfaces are defined on a real point cover and cover the whole
real sky over every retained point. On overlaps they use the actual
physical and principal-spin maps of the analytic source. On a causal
point restriction they use the relative carrier comparison of §8. Their
module domains remain point-labelled incidence domains. The definition
neither replaces the analytic source by a module on an unlabelled real
ray quotient nor identifies the complex monodromy groupoid with the
designated real-path groupoid.

A morphism between two such completions is a full smooth source
isomorphism over the corresponding marking, together with its compatible
normalized local comparison cells. In the physical comparison quotient,
the requirement is that it carry one calibrated interface system to the
other. A single raw analytic chart is not required to extend to all
points on all rays meeting that chart. The global target \(S\) itself
has the whole-incidence normalization records required by Definition
7.1.

\pandocstatementheading{\protect\phantomsection\label{lem:analytic-local-global-carrier-interface}Lemma 16.2 (A calibrated interface on a global Cauchy carrier).}

Let \(X\) be an admitted local analytic Lorentz operator model at
coefficient zero, with its actual physical-spin identification with a
real open neighborhood in \(M\). Choose a whole smooth spacelike Cauchy
hypersurface \(\Sigma_M\) of \(M\). After restricting the local point
core, there are complete algebra and semilinear module interface
vertices, with their finite sector indices suppressed,
\begin{equation}\protect\phantomsection\label{eq:analytic-local-global-interface-vertices}{
K_X^\Sigma:\mathscr E_X^{\mathbb R,\wedge}
 \longrightarrow\mathcal A_{\Sigma_M},
\qquad
F_X^\Sigma:\mathscr M_X^{\mathbb R,\wedge}
 \longrightarrow\mathcal M_{\Sigma_M}
}\end{equation} on the corresponding conic and point-labelled incidence
domains. They have inverses on those domains and satisfy the calibration
of Paper 3, Proposition 9.5. The enriched analytic presentation receives
the full evaluation and both point connections by pullback from the
smooth target along the corresponding vertices. With these fields, the
vertices intertwine evaluation and covariant differentiation on every
complete section. Changes of the local scalar disk, global Cauchy
carrier and admitted analytic presentation have the coherent comparison
maps of Paper 3, Theorem 9.7, and Corollary 8.4 above.

\emph{Proof.} The analytic physical-spin identification is part of the
source model. Its real restriction identifies the local metric with
\(g|_M\). Let \(D_a\) be an analytic spacelike disk through the compared
point, as in Paper 3, Lemma 9.1. That lemma permits a maximal disk, but
the use here is its role as a scalar carrier. Paper 3, Proposition 9.2,
gives actual analytic sector comparisons and their finite-jet extensions
\[
k_X^{D_a}:\mathscr E_X^{\mathbb R,\wedge}
 \longrightarrow\mathcal A_{D_a},
\qquad
F_X^{D_a}:\mathscr M_X^{\mathbb R,\wedge}
 \longrightarrow\mathcal M_{D_a}.
\] At each homogeneous degree these maps use only finite jets of the
input at the real endpoint of the homogeneous ray map. The intermediate
analytic transport paths enter their coefficients, not the values of a
general smooth input away from that real endpoint. This is the
finite-jet extension established in that proposition; it is the reason
the maps act on smooth complete symbols rather than only on holomorphic
symbols.

Keep the actual relative module root. In the notation of Paper 3,
Proposition 9.3, with \(\pi\) the full complex sky projection,
\begin{equation}\protect\phantomsection\label{eq:analytic-bridge-relative-root}{
R_X=R_{g_X}\otimes\pi^*A_X,
\qquad R_{g_X}=\mathcal L_X^{-1},
\qquad q_{A_X}:A_X^{\otimes2}\longrightarrow\mathcal O.
}\end{equation} The square on \(R_{g_X}\) is the metric null-residue
square, and the product square is the supplied square on \(R_X\). Thus
the original square and every retained base factor are present in this
formula. Proposition 9.4 of that paper gives the initialized section
\(a_X\) with \(q_{A_X}(a_X^2)=\varepsilon_0\), where \(\varepsilon_0\)
is the actual calibrated Lorentz sign. If \(\nu_X\) is the original
frame of the rank-one local-system factor, choose the unique module
interface over \(k_X^{D_a}\) satisfying
\begin{equation}\protect\phantomsection\label{eq:analytic-global-interface-framing}{
\nu_X\longmapsto a_X^{-1}\otimes n_{\mathrm W,X}.
}\end{equation} Here \(a_X^{-1}\) pairs to one with \(a_X\). The native
frame is fixed by the complete wave evaluation through
\begin{equation}\protect\phantomsection\label{eq:analytic-bridge-native-leading-frame}{
\sigma^{\mathrm{for}}_1(e)
 =-i(2\pi)^{-3/2}w_g\otimes n_{\mathrm W},
\qquad w_g=1\text{ in }\mathcal L\otimes R_g.
}\end{equation} These formulas fix the module scalar, including its
phase. They do not impose principal scalar one on an arbitrary framed
module map. For example, replacing the framed input by \(\nu'_X=u\nu_X\)
changes its calibrated interface to \(u^{-1}F_X^{D_a}\). The induced
connection coefficient changes by the scalar one-form
\(-u^{-1}\mathrm du\) in that reframed presentation. This is the scalar
distinction in Paper 3, Proposition 9.5.

We place this interface in the global Cauchy presentation. Let \(\iota\)
denote the given real physical-spin identification. Choose a smaller
common wave parent whose image \(V\) is causally convex and globally
hyperbolic in \(M\), and whose inverse image is causally convex in the
retained local wave parent. Such parents are obtained by the two
successive causal restrictions used in the proof of Theorem 12.2. Choose
a whole Cauchy hypersurface \(\Sigma_V\) of \(V\) through the compared
central point, and a disk \(D_s\) around its preimage in the
inverse-image hypersurface. Decrease the compared point core so that its
whole sky meets the interiors of \(D_a\) and \(D_s\), with the
intervening segments retained in the local wave neighborhood.
Transversality at the common central point and compactness of the
projective real sky provide these buffers.

In the local graph calculus put
\begin{equation}\protect\phantomsection\label{eq:analytic-global-carrier-factorization}{
\begin{aligned}
L_X^\Sigma
 &=T^M_{\Sigma_M,\Sigma_V}\,
       C_\iota^{D_s}\,
       T^X_{D_s,D_a},\\
K_X^\Sigma
 &=\operatorname{Ad}(L_X^\Sigma)k_X^{D_a},
&F_X^\Sigma&=L_X^\Sigma F_X^{D_a}.
\end{aligned}
}\end{equation} The first factor is the inverse relative comparison for
\(V\subset M\), the second is the actual half-density pushforward on
\(D_s\), and the third is the local carrier comparison. Insert proper
cutoffs on nested compact conic interiors before composing.

Corollary 4.6 identifies the restricted global scalar class on \(V^2\)
with its native local class. Paper 3, Definition 6.9 and Theorem 6.10,
give the same local class used by the analytic-sector wave realization;
its displaced-carrier formulas are those of Definition 6.23 and Theorem
6.14 of that paper. Theorem 8.3 consequently identifies all three
factors with the corresponding native packet comparisons. They preserve
the internal adjoint, homogeneous covector normalization, native
half-density roots, central specializations and full evaluation. In
particular,
\begin{equation}\protect\phantomsection\label{eq:analytic-bridge-full-evaluation-transfer}{
L_X^\Sigma e_{D_a}(x)=e_{\Sigma_M}(\iota(x)).
}\end{equation} The carrier factors are independent of the evaluated
point on the retained point core. Their action therefore commutes with
point differentiation on every algebra and module section, using the
same fixed retained cutoffs. The analytic interface itself may use
point-dependent presentation coordinates. Define its full fields by
\begin{equation}\protect\phantomsection\label{eq:analytic-bridge-transferred-full-fields}{
\begin{aligned}
e_X^F
 &=(F_X^\Sigma)^{-1}(e_{\Sigma_M}\circ\iota),\\
\nabla_X^{F,\mathrm{mod}}
 &=(F_X^\Sigma)^{-1}\iota^*\nabla^{\mathrm{amb},M}F_X^\Sigma,\\
\nabla_X^{F,\mathrm{alg}}
 &=(K_X^\Sigma)^{-1}\iota^*\nabla^{\mathrm{alg},M}K_X^\Sigma.
\end{aligned}
}\end{equation} These identities define the transported fields on every
complete section of the enriched real presentation. In a changing gauge
\(G\), the connection coefficient has the full transformation
\(B_Y\mapsto GB_YG^{-1}-(YG)G^{-1}\).

The residue-root comparison and the native leading evaluation are
natural under the same physical and carrier maps, so the calibration is
unchanged by \(L_X^\Sigma\). The actual positive pseudodifferential
roots used to normalize mixed Cauchy kernels are constructed at their
respective endpoints. This argument does not identify those roots by
literal conjugation; the root comparison just retained is the native
half-density and calibrated relative-root comparison.

The finite-rank diagrams are compared by their canonical metric and
actual spin identifications from Proposition 15.5 and §6.3. The
initialized finite-rank transports agree because their initial maps and
equations agree.

Carrier inverses and changes follow from the localized inverse and
cocycle formulas of §8 and Paper 3, Theorem 6.14. A different analytic
algebra interface with the same graded map is related by the unique
normalized unit of Paper 3, Lemma 7.8; its framed module map is changed
by the action of that unit, by Proposition 9.5. These are simultaneous
changes of the full fields. Thus the local comparison class is
independent of the auxiliary choices. ∎

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:analytic-interface-descent}
\paperdisplaysection{16.2. Root calibration, stored descent and
reality}\label{root-calibration-stored-descent-and-reality}
\pandocstatementheading{\protect\phantomsection\label{prop:analytic-calibrated-interface-descent}Proposition 16.3 (Descent of calibrated interfaces and stored cells).}

Apply Lemma 16.2 on a real point refinement of the actual whole-sky
models of \(\mathcal A\). Their interfaces form a compatible system over
the entire real point manifold and its full point-labelled incidence.
This assertion includes the actual quadratic root factors, whole-family
frames, both stored associators, corrected full evaluations and
all-section point connections. The system is natural for the actual
physical-spin comparisons and their finite diagrams, and retains the
original coupled Lorentz operation with its given square cell.

For a fixed global target and physical identification, any two such
systems are related by the unique compatible normalized presentation
comparison. This uniqueness follows from the calibrated overlap
equations.

\emph{Proof.} Write \(X_i\) for the local analytic models and
\(f_{ij}:X_j\to X_i\) for the actual physical comparison on an overlap.
Its point map is the identity after the two chart images have been
identified with their open subsets of \(M\). Its principal spin maps
satisfy the strict cocycle in Paper 2, Definition 4.4. The operator
representatives have their supplied normalized composition cells. All
statements below are made after a common whole-sky sector refinement
near the compared point.

First consider the relative root. Let \(I_R(f)\) be the actual
calibrated original root comparison and \(I_g(f)\) the native
residue-root comparison. For a local section \(b\) of the relative
quadratic line, Paper 3, Proposition 9.3, gives
\begin{equation}\protect\phantomsection\label{eq:analytic-bridge-quadratic-line-map}{
I_A(f)b=I_R(f)\circ b\circ I_g(f)^{-1}.
}\end{equation} It preserves the quadratic form. The calibrated root
comparisons compose with their actual squares, and a normalized
comparison cell acts as one on degree zero while carrying the separate
framed factor. Therefore \(I_A(gf)=I_A(g)I_A(f)\), as proved immediately
after that proposition. Proposition 9.4 of the same paper gives
\begin{equation}\protect\phantomsection\label{eq:analytic-bridge-initialized-root-cocycle}{
I_A(f_{ij})a_j=a_i.
}\end{equation} The local \(a_i\) consequently descend to a nowhere-zero
section of the descended real relative quadratic line. The proof uses
the actual initialized counits and calibrated root maps. It does not
select a sign independently on each chart or infer triviality of a
quadratic line from its local square roots. The original complex line,
square and comparison maps remain on the analytic side; the assertion
concerns their calibrated real descent.

The analytic module comparison carries \(\nu_j\) to \(\nu_i\) as a
factor frame. The native residue and leading evaluation carry
\(n_{\mathrm W,j}\) to \(n_{\mathrm W,i}\). Together with the preceding
equation, this makes the two framing prescriptions in
\hyperref[eq:analytic-global-interface-framing]{the framing condition~(\ref*{eq:analytic-global-interface-framing})}
identical on every overlap. Over a fixed algebra comparison, two module
comparisons differ by a nonzero point-parameter scalar: the complete Hom
calculation in Paper 3, Lemma 7.9 and Proposition 9.2, gives precisely
that residual line. Evaluation on the identical nonzero framed factor
makes this scalar exactly one. This is the global overlap mechanism that
removes a possible residual Hom-line ambiguity. It applies to the
admitted calibrated cocycle; it is not a statement about arbitrary
unframed local systems or additional freely chosen two-torsion twists.

Express the target in the native global carrier for the moment. For an
original analytic physical representative \((\alpha_{ij},\Xi_{ij})\),
the local interfaces satisfy
\begin{equation}\protect\phantomsection\label{eq:analytic-global-physical-overlap}{
K_i\alpha_{ij}=\operatorname{Ad}(U_{ij})K_j,
\qquad
F_i\Xi_{ij}=U_{ij}F_j,
}\end{equation} where \(U_{ij}\) is the unique normalized
internal-adjoint-unitary implementer. The algebra equality follows from
the common full homogeneous map and normalized inner rigidity. The
module equality is the framed scalar calculation just made. Paper 3,
Proposition 9.5, supplies this calculation before the carrier changes,
and the coherent carrier factors of Lemma 16.2 preserve it.

If the original composition cell is \(D_{ijk}\), so that
\(\Xi_{ij}\Xi_{jk}=D_{ijk}\Xi_{ik}\), composition of these identities
gives
\begin{equation}\protect\phantomsection\label{eq:analytic-global-physical-overlap-cell}{
U_{ij}U_{jk}=K_i(D_{ijk})U_{ik}.
}\end{equation} Both sides have the same inner action; normalization
makes the implementers equal, and the same unit acts in the module
equality. Set \(P_{ij}=K_i^{-1}(U_{ij})\) and use the simultaneous
corrected representative
\begin{equation}\protect\phantomsection\label{eq:analytic-global-corrected-physical-overlaps}{
\alpha^{\mathrm W}_{ij}
 =\operatorname{Ad}(P_{ij}^{-1})\alpha_{ij},
\qquad
\Xi^{\mathrm W}_{ij}=P_{ij}^{-1}\Xi_{ij}.
}\end{equation} Then \(K_i\alpha^{\mathrm W}_{ij}=K_j\) and
\(F_i\Xi^{\mathrm W}_{ij}=F_j\). The original cell equation gives exact
composition for these corrected representatives. They carry the
transferred full evaluation and intertwine the transported algebra and
module connections on every section. The raw representatives and
\(D_{ijk}\) are retained as the comparison data relating them to this
presentation.

There is also an independent operator-chart descent inside and between
these whole-sky models. Use a common multi-index for all source and
target chart refinements. Write
\((\varphi^A_{ij},C^A_{ijk},\tau^A_{ij})\) and
\((\varphi^S_{ij},C^S_{ijk},\tau^S_{ij})\) for their raw records. The
actual vertices \((k_i,F_i)\) and normalized edge units \(b_{ij}\) obey
\begin{equation}\protect\phantomsection\label{eq:analytic-global-three-stored-comparisons}{
\begin{aligned}
k_i\varphi^A_{ij}
 &=\operatorname{Ad}(b_{ij})\varphi^S_{ij}k_j,\\
b_{ij}\varphi^S_{ij}(b_{jk})C^S_{ijk}
 &=k_i(C^A_{ijk})b_{ik},\\
F_i\tau^A_{ij}
 &=b_{ij}\tau^S_{ij}F_j.
\end{aligned}
}\end{equation} These are the equations of Paper 2, Definition 4.4, and
Paper 3, Proposition 9.2 and Theorem 9.7, transported by the carrier
factors. For completeness, in native target coordinates write their edge
units as \(U^{\Sigma}_{ij}\). If \(n_i^S,v_i^S,u_{ij}^S\) are any stored
normalization records of the smooth target, the actual representatives
are
\begin{equation}\protect\phantomsection\label{eq:analytic-global-stored-target-formula}{
\begin{aligned}
k_i&=(n_i^S)^{-1}K_i^\Sigma,
&F_i&=(v_i^S)^{-1}F_i^\Sigma,\\
b_{ij}
 &=(n_i^S)^{-1}
       \bigl(U^{\Sigma}_{ij}(u_{ij}^S)^{-1}\bigr).
\end{aligned}
}\end{equation} Substitution into the two normalization edge identities
of Definition 7.1 gives the first and third equations. Expanding a
triple and using the source and target descent equations gives the
middle equation; normalized-inner uniqueness identifies the resulting
implementers. In particular, identity native target cells do not set
\(C^A_{ijk}\) to one. A changed target presentation \(V_i\) transforms
these representatives by
\begin{equation}\protect\phantomsection\label{eq:analytic-global-interface-presentation-change}{
k'_i=\operatorname{Ad}(V_i)k_i,
\qquad F'_i=V_iF_i,
\qquad b'_{ij}=V_i b_{ij}\varphi^S_{ij}(V_j^{-1}),
}\end{equation} with the full fields transformed at the same time. Both
raw associators still occur in the triple identity. The algebra units
are determined uniquely, and the factor framing fixes the module scalar.
These facts prove the quadruple, inverse, identity and refinement
compatibilities. The sheaf comparison equations therefore give one
compatible local interface system over all the real point charts. There
is no assertion that any particular raw vertex extends outside its
original point domain.

The supplied short-ray algebroid comparisons in clause 5 of Paper 2,
Definition 4.4, are retained in this system. On a common short-ray
presentation the classical comparison is the same homogeneous real null
map used in Lemma 16.2; changing its quantization is the normalized
comparison just described. A compact real null segment is covered by
finitely many such presentations. Their composition and refinement cells
compare the corresponding finite chains. Proposition 15.5 identifies the
designated real paths with interval-leaf paths, so subdivisions
introduce no additional real path class. This verifies compatibility
with the supplied real-path descent.

We finally record the coupled operation. Write \(J_X,j_X\) for the
algebra and module representatives of Lorentz conjugation and \(Z_X\)
for their normalized square cell. Transport them by the interfaces,
using the vertices of the conjugate object \(\mathfrak cX\) for the
target and the conjugates of the vertices of \(X\) for the source:
\begin{equation}\protect\phantomsection\label{eq:analytic-global-coupled-interface}{
\widehat J_X=K_{\mathfrak cX}J_X\overline{K_X}^{-1},
\qquad
\widehat j_X=F_{\mathfrak cX}j_X\overline{F_X}^{-1}.
}\end{equation} Let \(\kappa_X,j_X^0\) be the coefficient-conjugation
maps in compatible native real formal presentations. Here \(e_X\)
denotes the native target evaluation. Paper 3, Proposition 9.6 and
Theorem 9.7, give a unique normalized unit \(V_X\) such that
\begin{equation}\protect\phantomsection\label{eq:analytic-global-coupled-square-and-vector}{
\begin{aligned}
\widehat J_X&=\operatorname{Ad}(V_X)\kappa_X,
&\widehat j_X&=V_Xj_X^0,\\
V_{\mathfrak cX}\kappa_{\mathfrak cX}(\overline{V_X})
 &=K_X(Z_X),
&\widehat j_X(\overline e_X)&=-V_Xe_{\mathfrak cX}.
\end{aligned}
}\end{equation} The minus sign holds at every complete homogeneous
degree. The strict native coefficient conjugation is not a
strictification of the original stored weak square: the original \(Z_X\)
is the right side of the square equation. For a real point vector field
\(Y\), in fixed native carrier coordinates,
\begin{equation}\protect\phantomsection\label{eq:analytic-global-coupled-connection-defect}{
\nabla_Y^{\mathfrak cX}\widehat j_X
 -\widehat j_X\overline{\nabla_Y^X}
 =(YV_X)V_X^{-1}\widehat j_X.
}\end{equation} In other charts \(YV_X\) is the corresponding
transported covariant derivative. Thus one either retains this defect or
transports the target connection by \(V_X\) along with the target
vector. The odd conjugate marking is \(-\overline e\); equivalently
\(ie\) is a Real full vector for the strict native coefficient
conjugation. The original transported weak operation still carries
\(V_X\) and its square cell. Two applications recover that original
square on the original representatives. Formal coefficient conjugation
is over the same real ray; physical distributional conjugation reverses
frequency and is a different operation.

Every equation restricts on a common point and sector refinement.
Uniqueness of its normalized algebra unit and framed module comparison
makes the local equations agree there, proving the stated global
compatibility and uniqueness of the interface system. Both chiral
operations and their original operator coefficients are carried through
these simultaneous presentations, as in Paper 3, Theorem 9.7 and Paper
2, Proposition 5.7. ∎

\Needspace{5.5\baselineskip}
\protect\phantomsection\label{sec:analytic-wave-global-equivalence}
\paperdisplaysection{16.3. Global completion, restrictions and
families}\label{global-completion-restrictions-and-families}
\pandocstatementheading{\protect\phantomsection\label{thm:global-analytic-wave-comparison}Theorem 16.4 (Global comparison on the analytic locus).}

Under the \hyperref[sec:analytic-interface-input-contract]{inputs for
the analytic comparison}, with the calibrated local counits and physical
comparisons on every admitted model, arrow and causal restriction, every
object of \(\mathsf{AnOp}^{\mathrm{germ},\mathrm{cc}}_{\mathrm{GH},0}\)
has an admitted wave completion. Its completion groupoid is nonempty and
has exactly one arrow between any two objects. Choosing these
completions gives an equivalence
\begin{equation}\protect\phantomsection\label{eq:global-analytic-wave-equivalence}{
\mathcal W_\omega:
\mathsf{AnOp}^{\mathrm{germ},\mathrm{cc}}_{\mathrm{GH},0}
\simeq
\mathsf{FullSrc}^{\infty,\mathrm{cc}}_{\mathrm{GH},0;\omega}.
}\end{equation} The equivalence has both inverse comparisons and their
unit and counit triangles. The local interfaces preserve the analytic
root and its square, framed base factors, physical and optical scale,
both original chiral records, finite-rank diagrams and spin labels.
Their comparison cells relate the source and target associators. The
smooth target supplies the full evaluation and point connections. Their
pullbacks to the enriched analytic presentation intertwine under changes
of presentation, on overlaps and along arrows, on every complete
section. The interface system carries the coupled operation with the
square and derivative law of Proposition 16.3. Original-source atlases
and geometric monodromy sources give the same equivalence through
Theorem 15.2 and their actual operator comparisons.

\emph{Proof.} Let \(M=\mathcal R_\omega\mathcal A\) and take \(S=N M\).
Sections 3--7 construct its actual global rays and realized affine
domains, normalized finite-rank fields and native complete packet. In
particular, Theorem 4.4 supplies its unique globally admitted scalar
class on \(M^2\), and the native source has normalization records over
the entire incidence above every one of its global carrier charts. Lemma
16.2 constructs the local calibrated comparisons with the given analytic
models, and Proposition 16.3 proves their compatibility with the actual
overlap data. Together these give an admitted completion.

Let \((S_0,b_0,\eta^0)\) and \((S_1,b_1,\eta^1)\) be two completions.
The global physical-spin map \(b_1^{-1}b_0\) has a unique full source
lift by Theorem 7.7. On a common real point refinement, compare its
composite with \(\eta^0\) to \(\eta^1\). The two local algebra maps have
the same full homogeneous map, hence their quotient has the unique
normalized implementer. Their module maps have the same relative root
calibration and factor frame, hence the residual scalar is exactly one.
These are precisely the compatible comparison cells of Proposition 16.3.
Thus the full source lift is the unique arrow of completion groupoids.

For an analytic source embedding \(f:\mathcal A\to\mathcal B\), let
\(f_{\mathbb R}:M\to M'\) be its recognized causal physical-spin
embedding. Theorem 9.4 gives its unique full smooth lift between native
completions; denote its native scalar graph vertex by
\(F_f^{\mathrm W}\). We verify that this lift realizes the actual
analytic records. On a common source and target point refinement, write
\((\alpha_f,\Xi_f)\) for an original analytic representative and
\(\mathcal J_f=\operatorname{Ad}(F_f^{\mathrm W})\) in native
coordinates. The local scalar calculation gives
\begin{equation}\protect\phantomsection\label{eq:analytic-global-arrow-interface}{
K_Y\alpha_f=\operatorname{Ad}(U_f)\mathcal J_fK_X,
\qquad
F_Y\Xi_f=U_fF_f^{\mathrm W}F_X.
}\end{equation} The unit \(U_f\) is normalized; equality of module
scalars follows from the actual root and whole-factor-frame maps.
Correcting the analytic representative by \(P_f=K_Y^{-1}(U_f)\) gives
exact intertwining with \(F_f^{\mathrm W}\) and the transported full
fields. For composable representatives, with original normalized cell
\(D_{g,f}\) and final target \(Z\), the actual equation is
\begin{equation}\protect\phantomsection\label{eq:analytic-global-arrow-composition-cell}{
U_g\mathcal J_g(U_f)=K_Z(D_{g,f})U_{gf}.
}\end{equation} It follows by expanding
\hyperref[eq:analytic-global-arrow-interface]{the arrow interface
identities~(\ref*{eq:analytic-global-arrow-interface})} and normalized-inner uniqueness. The module comparison uses
the same unit by framing. The identity, inverse and finite coherence
diagrams follow by the same calculation. Hence the native lift defines a
functor realizing the supplied analytic comparison class through its
calibrated interfaces, not merely a map on the recognized metrics.

Full faithfulness now follows with its record-level meaning. By Theorem
15.2, an analytic source Hom class is determined by, and realizes,
exactly its analytic causal physical-spin embedding. By Lemma 15.3 every
smooth such embedding between the recognized analytic metrics is
analytic, with the specified principal spin lift. Theorem 9.4 identifies
the corresponding smooth full Hom set. The local formula just proved
shows that this bijection is the one carried by the actual analytic
algebra, module and stored comparison vertices.

For essential surjectivity, take an admitted smooth full source \(S\)
whose recognized metric has a compatible analytic atlas. Lemma 15.3
makes this atlas unique and gives the compatible analytic structure on
its actual spin bundle. The existence direction of Theorem 15.2 supplies
an analytic source germ \(\mathcal A\) along all of \(RS\). On the
independently admitted models of this source, the pinned local counits
and physical comparisons of the interface hypotheses allow Lemma 16.2
and Proposition 16.3 to construct compatible local interfaces. The
unique full comparison \(NRS\to S\) of §7 gives an admitted completion
with the original stored target records. This constructs an inverse
object without requiring analytic coefficients in the supplied smooth
wave charts.

Choose these inverses and the unique corresponding Hom lifts. The
smooth-side counit is the full comparison just constructed, with its
actual stored-cell formulas. On the analytic side use the source-germ
comparison of Theorem 15.2. On each whole-sky model choose the actual
local counit of the pinned bridge input, Paper 1, Theorem 9.10, with its
root and frame components. It is this counit that defines \(a_X\) in
Paper 3, Proposition 9.4. The retained descent equations of Paper 2,
Theorem 5.6, compare and glue these local counits to the supplied
analytic records, with their specified root maps and framed module
components. Applying \hyperref[eq:analytic-global-arrow-interface]{the
arrow interface identities~(\ref*{eq:analytic-global-arrow-interface})} to these very arrows compares the original
operator records and the transferred full fields.

Naturality and both triangles hold on physical maps by the two full Hom
statements. At the representative level,
\hyperref[eq:analytic-global-arrow-composition-cell]{the
composition-cell identity~(\ref*{eq:analytic-global-arrow-composition-cell})} and the three stored comparison equations
give their normalized cells; calibrated module uniqueness gives their
module components. These are the required unit and counit triangles with
all the retained records. The same argument compares any two choices of
completion and proves the stated uniqueness. ∎

\pandocstatementheading{\protect\phantomsection\label{cor:analytic-wave-causal-restriction}Corollary 16.5 (Compatibility with causal restriction).}

For a connected causally convex globally hyperbolic open subset
\(U\subset M\), there is a canonical full comparison
\begin{equation}\protect\phantomsection\label{eq:analytic-wave-causal-restriction}{
\mathcal W_\omega(\mathcal A|_U)
\simeq
\operatorname{Res}_U\mathcal W_\omega(\mathcal A).
}\end{equation} It intertwines the calibrated local interface systems,
their roots, frames, both associators, full evaluation and all-section
point connections. It is natural for causal embeddings and has the exact
nested-restriction coherence in the normalized comparison quotient.

\emph{Proof.} The analytic restriction is the recomputed point
restriction of Proposition 15.4. Its complex monodromy is formed anew on
the selected complex neighborhood of \(U\), and the old action is pulled
back by the integrated inclusion.

The two sides recognize to the same physical-spin metric on \(U\).
Theorem 8.3 identifies their native packets by the relative graph
comparison \(T_{U,M}\), and Corollary 4.6 identifies their globally
admitted kernel classes on all of \(U^2\). In native coordinates the
local interface relation is
\begin{equation}\protect\phantomsection\label{eq:analytic-interface-relative-carrier}{
F_X^{\Sigma_U}
=T_{U,M}F_X^{\Sigma_M},
\qquad
K_X^{\Sigma_U}
=\operatorname{Ad}(T_{U,M})K_X^{\Sigma_M},
}\end{equation} after the simultaneous normalized presentation
comparisons already specified. The formulas use localized graph products
on the ray domain of \(U\). Native residue roots and evaluation frames
are transported by this same map, so the relative framing condition
remains unchanged. All point derivatives commute with the fixed-carrier
action on every complete section.

For nested causal opens, Corollary 8.4 gives the exact carrier cocycle,
while Proposition 15.4 gives the analytic recomputed-restriction
cocycle. Applying the displayed equations and the three stored
comparison identities shows that the two local routes have identical
normalized units and framed module maps. They therefore give the same
full comparison globally. The same argument with a supplied causal
embedding proves naturality. ∎

\pandocstatementheading{\protect\phantomsection\label{prop:analytic-wave-conditioned-families}Proposition 16.6 (Conditioned analytic families and finite jets).}

Suppose a coherent holomorphic family of analytic sources is supplied in
the sense stated after Paper 2, Theorem 5.6, with the conditioned local
operator hypotheses at the start of this section. Restrict its
parameters to an admitted real parameter manifold. Suppose its real
geometries are identified with a common smooth manifold and satisfy
Definition 13.1, with a supplied common spacelike Cauchy hypersurface
and actual smoothly identified spin bundles. Then the local calibrated
interfaces and the global completions form joint complete smooth
families of §13--§14. They commute with admitted physical and parameter
restrictions and with finite parameter jets on every retained finite
diagram.

On the common conditioned parents of the supplied family, each
stipulated finite set of complete coefficients and point and parameter
derivatives has a finite bound. The original analytic inputs and their
analytic comparisons retain their factorial estimates. The new real wave
interfaces and transferred full evaluations are asserted in the complete
smooth formal calculus and its joint smoothing quotient. On the wave
side a finite parameter jet means the Taylor restriction of this
constructed smooth family in its real parameters; no convergence of its
Taylor series or holomorphic family of whole Cauchy kernels is asserted.

\emph{Proof.} Choose a compact parameter, point and angular subsystem of
one of the supplied finite diagrams. Its analytic hypotheses give a
finite buffered cover, controlled coordinate and inverse images, root
and frame margins, and the actual holomorphic comparisons and counits.
Paper 3, Proposition 9.2, expresses each complete real-sector output
coefficient through finitely many input jets and the actual endpoint
maps. Its Proposition 9.4 constructs \(a_X\) by the initialized square
equation; differentiating that equation uses finitely many derivatives
of its coefficient and divisions controlled by the retained root margin.
The factor-frame normalization divides by the retained nonzero Hom-frame
value. Thus these operations have smooth parameter dependence and the
stated finite bounds. Their actual analytic construction commutes with
finite parameter jets on the supplied diagrams, as in Paper 2,
Proposition 5.7.

The common-Cauchy assumption supplies the compact causal parents of
Lemma 13.2. Theorems 13.6 and 14.3 provide the joint global scalar class
and the relative carrier factors in
\hyperref[eq:analytic-global-carrier-factorization]{the global carrier
factorization~(\ref*{eq:analytic-global-carrier-factorization})}. Choose their retained conic cutoffs on these parents
before the derivative orders are prescribed. Proposition 13.7 and
Theorem 14.3 then bound every prescribed phase, amplitude and
complete-coefficient derivative with finite input order. Parameter
differentiation of an oscillatory representative can raise its order, as
in §13; the assertion concerns the stated complete family calculus. All
remainders discarded from these family comparisons are jointly smooth.

Composition, inversion and the normalized-unit recursions use only
finitely many earlier coefficients at each prescribed depth. The same is
true of the differentiated connection gauge law, the square identity and
each stored-cell equation. Their finite parameter jets therefore agree
on every admitted comparison diagram. The original identities hold
before truncation, so their restrictions give identity, composition,
inverse and triangle laws at every finite order. Higher output orders
change the required finite input seminorms, not the chosen conditioned
parents.

On a noncompact real spacetime the comparison systems use local
parameter-point charts; each chart retains its own positive buffers.
Compact subsystems have finite such covers. No intersection of
infinitely many local parameter widths is used. Theorem 13.6 supplies
the global joint kernel class, independently of whether the complex
source monodromy can be organized as a single smooth global groupoid
family.

The point connections differentiate in spacetime. Differentiation in a
parameter also differentiates the chosen interface; the finite-jet
comparison is made in the supplied conditioned family. ∎

\protect\phantomsection\label{sec:analytic-smooth-terminal-comparison}

\subsection{16.4. The marked terminal
comparison}\label{the-marked-terminal-comparison}

For the compact connected analytic initial data of §10, we first
construct a marked inclusion into the smooth terminal development
(Corollary 16.7). Analytic persistence in Appendix A identifies the full
point domains through Theorem 16.8. Corollary 16.9 then compares the
terminal sources on that common domain.

\pandocstatementheading{\protect\phantomsection\label{cor:analytic-smooth-terminal-source-inclusion}Corollary 16.7 (Analytic and smooth marked terminal sources).}

Let \(\mathfrak d=(\Sigma,h,K,P_\Sigma)\) be the compact connected
analytic vacuum constraint data of Paper 2, Appendix A, at coefficient
zero, with its prescribed initial spin identification. Let
\(\mathcal A^{\max}_\omega\) be its terminal analytic source germ of
Paper 2, Corollary 7.5, and let \(S^{\max}_\infty\) be its terminal
smooth full source of Theorem 10.4. After retaining the initial marking
on the wave completion, there is a unique marked full Cauchy embedding
\begin{equation}\protect\phantomsection\label{eq:analytic-smooth-terminal-full-embedding}{
\mathcal W_\omega(\mathcal A^{\max}_\omega)
\longrightarrow S^{\max}_\infty.
}\end{equation} Its point map is the canonical open inclusion
\(M_\omega\subset M_{\mathrm{sm}}\). It identifies all ray labels and
retains the inclusion of their realized affine intervals. It is an
isomorphism precisely when that point inclusion is onto.

\emph{Proof.} Paper 2, Proposition A.2 and Theorem A.7, supply the
analytic maximal development and identify its underlying smooth
spacetime with the union of the analytic developments inside the smooth
maximal development. The initial hypersurface is Cauchy on both sides.
The actual spin inclusion is the unique lift extending the prescribed
initial identification, by its Lemma A.6 and the relative spin argument
of §10 above.

Lemma 3.5 makes this point inclusion causally convex. Theorem 9.4
therefore gives its unique full source lift. Theorem 16.4 identifies its
source with the wave completion of the terminal analytic source,
including the calibrated local records, and uniqueness preserves the
initial marking. The common Cauchy hypersurface gives the ray
identification and affine-domain inclusion by Proposition 3.6 and
Proposition 8.6. A full source embedding is an isomorphism exactly when
its physical point map is a spin isometry onto the target, proving the
final assertion. ∎

\protect\phantomsection\label{sec:analytic-smooth-marked-development-equivalence}

\subsection{16.5. Analytic and smooth marked
developments}\label{analytic-and-smooth-marked-developments}

Let \(\mathfrak d=(\Sigma,h,K,P_\Sigma)\) be the marked vacuum
constraint data of Definition 10.1, with \(\Sigma\) compact, connected
and real analytic and with \(h\) and \(K\) real analytic. Equip the
given spatial spin bundle \(P_\Sigma\) with its unique analytic covering
structure over the analytic oriented orthonormal frame bundle, obtained
by lifting frame charts. Write
\(\mathsf{Dev}^{\omega}_{\mathrm{geom}}(\mathfrak d)\) and
\(\mathsf{Dev}^{\infty}_{\mathrm{geom}}(\mathfrak d)\) for the analytic
and smooth geometric spin development categories, with the actual
initial point and spin markings of Definition 10.1. The analytic
category requires its initial embedding and spin identification to be
analytic; the smooth category is the geometric development category
defined there.

\pandocstatementheading{\protect\phantomsection\label{thm:analytic-smooth-marked-development-equivalence}Theorem 16.8 (Analytic and smooth marked development categories).}

Forgetting analyticity gives an equivalence
\begin{equation}\protect\phantomsection\label{eq:analytic-smooth-marked-development-equivalence}{
\mathsf{Dev}^{\omega}_{\mathrm{geom}}(\mathfrak d)
\simeq
\mathsf{Dev}^{\infty}_{\mathrm{geom}}(\mathfrak d).
}\end{equation} Its inverse equips a smooth development with the unique
analytic metric atlas and spin covering structure of Theorem A.4. Both
comparisons preserve the entire point manifold and the actual initial
markings. The equivalence is natural under isomorphisms of the analytic
constraint data with their specified spatial spin lifts.

\emph{Proof.} Theorem A.4 supplies an analytic structure for every
smooth development, with the same metric, point domain, initial
embedding and actual spin identification. This proves essential
surjectivity. A smooth marked isometric embedding between analytic
developments is analytic, and so is its prescribed spin lift, by Lemma
15.3. Its initial marking equations are unchanged. Thus forgetting
analyticity is fully faithful.

The unique maximal analytic atlas makes the inverse construction
independent of local gauge choices. The same smooth maps give its
arrows, with their uniquely determined analytic regularity, so identity
and composition are preserved. An isomorphism of the initial data acts
by reparametrizing the initial embedding and transporting the prescribed
initial spin identification. Neither operation changes the maximal
analytic atlas of the developed metric. The resulting comparison
functors therefore commute with forgetting analyticity and its inverse.
In particular, the classical smooth maximal development, with the actual
spin marking of Lemma 10.2, acquires a compatible analytic structure by
Theorem A.4. Every marked smooth embedding into it is analytic by Lemma
15.3, so the same object is terminal in the analytic geometric
development category. ∎

\pandocstatementheading{\protect\phantomsection\label{cor:analytic-smooth-maximal-source-isomorphism}Corollary 16.9 (Compatibility of analytic and smooth maximal sources).}

Under the analytic interface input contract of §16, let
\(\mathcal A^{\max}_\omega(\mathfrak d)\) and
\(S^{\max}_\infty(\mathfrak d)\) be the terminal sources of Corollary
16.7. Its canonical marked comparison is an isomorphism
\begin{equation}\protect\phantomsection\label{eq:analytic-smooth-maximal-source-isomorphism}{
\mathcal W_\omega\bigl(\mathcal A^{\max}_\omega(\mathfrak d)\bigr)
\xrightarrow{\ \sim\ }
S^{\max}_\infty(\mathfrak d).
}\end{equation} It identifies the entire maximal point domains and their
realized affine intervals, and preserves the actual spin maps, both Weyl
chiralities, finite-rank fields, complete evaluation and point
connections, calibrated roots, module frames and stored associators
through the comparisons of Theorem 16.4. It is natural under analytic
initial-data isomorphisms with their specified spatial spin lifts.

More generally, the analytic source-germ development categories of Paper
2, Theorem 7.4, at coefficient zero are equivalent to
\(\mathsf{Dev}_{\mathrm{src}}(\mathfrak d)\). In the operator
realization this equivalence is the marked restriction of
\(\mathcal W_\omega\).

\emph{Proof.} Equip the smooth maximal development \(M_{\mathrm{sm}}\)
with the analytic structure of Theorem A.4. It is then an analytic
development of the prescribed marked data. The analytic terminal
property of Paper 2, Theorem A.7, gives an embedding
\(j:M_{\mathrm{sm}}\to M_\omega\). The existing inclusion of Corollary
16.7 is denoted by \(i:M_\omega\to M_{\mathrm{sm}}\). Both preserve the
initial point and actual spin markings. Marked geometric uniqueness
gives
\begin{equation}\protect\phantomsection\label{eq:analytic-smooth-terminal-inverses}{
ij=I_{M_{\mathrm{sm}}},
\qquad
ji=I_{M_\omega}.
}\end{equation} Thus the inclusion is onto. Its full lift in Corollary
16.7 is an isomorphism by Theorem 9.4. The construction is the
calibrated comparison of Theorem 16.4, so it retains all the stated
structures. Equality of point domains gives equality of the realized
intervals, not only a bijection of their ray labels.

For the general category assertion, use Paper 2, Theorem 7.4, for
analytic marked source germs, Theorem 16.8 for marked geometric
developments, and Corollary 10.5 for smooth marked full sources. On
operator presentations, Theorem 16.4 identifies the composite with
\(\mathcal W_\omega\), including its local root and module comparisons
and the two stored associators. Initial-data-preserving embeddings have
causally convex images by Lemma 3.5, so they are precisely the admitted
arrows needed for these restrictions.

Finally, transport the initial markings by an isomorphism of the data.
The two paths in the proposed naturality square are full comparisons
over the same marked geometric isometry with the same actual spin lift.
The full Hom theorem makes them equal. ∎

\protect\phantomsection\label{sec:dependencies-and-scope}

\section{17. Dependencies and scope of the
correspondence}\label{dependencies-and-scope-of-the-correspondence}

\protect\phantomsection\label{sec:proof-dependencies}

\subsection{17.1. Proof dependencies}\label{proof-dependencies}

The table lists the local results used in each global construction. The
geometric, hyperbolic and maximal-development theorems used alongside
them are identified in the respective proofs.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Conclusion of this paper
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Series input used by its proof
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Additional dependence or scope
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Global scalar class, whole Cauchy characterization and real null
incidence, §2--§4 & The local scalar normal forms and singularity
conventions of Paper 3, §6, where invoked; the geometric and global
propagation arguments are given here & None from the analytic
correspondence or ordinary-pair coverage \\
Native construction, normalized full sources, recognition, full Hom and
causal restriction, §5--§9 & Paper 3's full Cartan equations in Theorem
2.9, smooth complete calculus and carrier identities in §6, finite-rank
models in Propositions 7.4--7.5, and normalization and rigidity in
Definitions 6.23 and 7.7 and Lemmas 7.8--7.10 & The global full Hom
theorem uses the evaluation- and connection-compatible normalization
records of Definition 7.1 \\
Terminal smooth marked source developments, §10 & The preceding full
embedding correspondence, together with the classical smooth
maximal-development theorem and the actual initial spin extension & An
ordinary-pair presentation of that terminal object additionally uses the
coverage input below \\
Effective descent, comparison and completion of a supplied admitted
ordinary-pair atlas, §11--§12 & Paper 3's executed ordinary displays in
Definition 8.1, Theorems 2.9 and 4.18, scale restoration in Proposition
5.6, and full local comparisons in Theorem 7.11; completion uses the
global construction of §§3--9 and the local wave comparisons of Paper 3,
§6 & Essential surjectivity for every smooth physical metric adds Paper
3, Theorem 5.7, including its protected extension in Appendix B \\
Joint kernels and full source comparisons for supplied common-Cauchy
families, §13--§14 & Paper 3's energy argument in Lemma 2.13, uniform
calculus in Lemma 6.4, complete positive normal symbol in Theorem 6.6,
and kernel, carrier and point-connection estimates in Propositions 6.11,
6.17 and 6.22; the common causal control and joint propagation are
proved here & The hypotheses concern supplied common-Cauchy
representatives and joint smoothing classes \\
Completion and comparison of supplied ordinary-pair atlas families,
Theorem 14.6 & The preceding family results, Paper 3's execution
theorem, common family collars in Theorem 2.14 and full comparison
estimates in Proposition 7.12 & Universal family coverage additionally
uses Paper 3, Propositions 5.8 and 8.4, with their selected extension
branch and common-parent quantifiers \\
Intrinsic scalar and full families on spacetime bundles, Theorems
14.13--14.15 & The preceding common-Cauchy family construction and full
Hom theorem, applied in adapted local bundle charts & Local
common-Cauchy admission is automatic for compact Cauchy fibers by
Proposition 14.12; arbitrary smooth base change uses the joint wavefront
condition. Universal ordinary-family coverage retains the separate input
above \\
Unmarked analytic source-germ correspondence, §15 & Paper 2's stated
local inputs in Propositions 2.1--2.3, its fixed-domain global full Hom
theorems, and its complexification and whole-real embedding lemmas &
Existence of an analytic source for every analytic metric uses the
existence direction of the analytic correspondence \\
Calibrated analytic-to-global-wave comparison, §§16.1--16.4 & The
preceding analytic correspondence and Paper 3, Propositions 9.2--9.6 and
Theorem 9.7, including the pinned Paper 1 analytic admission and actual
counit & Conditioned-family compatibility requires the supplied
holomorphic finite diagrams and their bounds; it is not inferred from
separate analytic fibers \\
Geometric analytic persistence and marked development equivalence,
Theorem A.4 and Theorem 16.8 & No series correspondence input & Compact
connected analytic vacuum data. Appendix A constructs the classical
analytic Cauchy collar and uses smooth geometric uniqueness, Grauert
approximation, local wave energy estimates and Alinhac--Métivier
analytic propagation. Lemmas 10.2 and 15.3 handle the actual spin
marking and analytic lifts \\
Analytic and smooth terminal source isomorphism, Corollary 16.9 & Paper
2's marked analytic source correspondence, the smooth full source
correspondence, and the calibrated analytic interface recorded above &
The geometric equivalence of Theorem 16.8 supplies equality of the
maximal point domains; the source inputs supply the comparison
preserving the complete records \\
\end{longtable}
}

The three predecessor manuscripts are used as named, unrefereed inputs
in the pinned versions (\hyperref[ref-IsthmusProjective2026]{Isthmus
2026a}; \hyperref[ref-IsthmusGlobal2026]{Isthmus 2026b};
\hyperref[ref-IsthmusSmooth2026]{Isthmus 2026c}).

The analytic realizations have distinct input requirements within Paper
2. Its independent geometric recognition in Theorem 3.11 uses the
whole-sky recognition and physical Hom input of Proposition 2.2. The
operator equivalence and incidence modules in Theorems 4.6 and 4.8
additionally use the normalized quantization and framed-module input of
Proposition 2.3. The original two-class atlas equivalence in Theorem 5.6
uses the constructor, decoder and actual counit input of Proposition
2.1. Theorem 15.2 retains these requirements when it compares the three
whole-real analytic realizations.

\protect\phantomsection\label{sec:classical-domain-and-further-structures}

\subsection{17.2. Classical domain and further
structures}\label{classical-domain-and-further-structures}

For the two-chirality vacuum correspondence, the smooth ordinary inputs
are the local executed pairs of Paper 3, whereas the analytic source
atlases retain the original analytic classes and their physical overlap
law. Their relationship is the structured correspondence of §16 on the
analytic locus. These are different presentations with a proved
comparison under the stated inputs; they are not obtained by identifying
their initial cohomology classes degree by degree.

The wave class and operator algebras in this correspondence are
auxiliary classical source structures. A physical quantum state and its
smooth two-point remainder are not source data, and the scalar auxiliary
commutator is not an identification of the Einstein gravitational phase
space or its quantum commutator. A quantization application would
require additional results on gravitational variations, gauge
equivalence, the relevant symplectic or Poisson structures, and their
compatibility with the source correspondence.

\paperleadin{Computational supplement.} The
\href{../computations/README.md}{supplement guide} gives exact finite
checks for the translated Fourier modes in Example 4.7, the carrier and
evaluation identities in Theorems 5.3 and 5.5, and the change of frame
in Lemma 16.2. The guide records the inputs, negative controls and
limits of each check. The version 1.0 supplement is
\href{https://github.com/lioristhmus/smooth-global-twistor-sources/releases/download/v1.0/smooth-global-twistor-sources-computations-v1.0.zip}{smooth-global-twistor-sources-computations-v1.0.zip}.
The version 1.0 release is available at
\url{https://github.com/lioristhmus/smooth-global-twistor-sources/releases/tag/v1.0}.

On a Kasner torus we compare scalar transport between Cauchy surfaces
with axis-mode Hankel solutions. At an off-surface point the evaluation
error against Hankel is \(2.41\times10^{-8}\), and the covariance
residual within the numerical transport is \(3.08\times10^{-9}\).
Localized frequency tests distinguish the two time branches, and
pairings with smooth tests detect the translated singularities of
Example 4.7. A final experiment compares three scalar presentations on
overlapping Kasner slabs. The
\href{../additional-computations/paper4-global-wave-additional-computations-2026-11-24-r2/README.md}{additional
supplement guide} accompanies
\href{https://github.com/lioristhmus/smooth-global-twistor-sources/releases/download/v1.1/paper4-global-wave-additional-computations-2026-11-24-r2.zip}{paper4-global-wave-additional-computations-2026-11-24-r2.zip}.

\protect\phantomsection\label{sec:googly-literature-scope}

\subsection{17.3. The contribution to the googly
programme}\label{the-contribution-to-the-googly-programme}

The term ``googly problem'' has been used for distinct mathematical
targets. Sharma constructs a twistor action equivalent to Euclidean
general relativity at zero cosmological constant, using a partially
integrable almost complex twistor geometry
(\hyperref[ref-Sharma2021]{Sharma 2021}, Proposition 2). That
variational result includes the non-self-dual sector; its boundary
conventions and Euclidean setting are part of the comparison. Adamo,
Araneda, Seet and Sharma give a Schwarzschild construction and state a
more specific solution-generating criterion: data on one twistor space,
holomorphic restrictions on those data, and an Einstein metric obtained
from the construction without separately solving field equations on
twistor space (\hyperref[ref-AdamoAranedaSeetSharma2026]{Adamo, Araneda,
Seet and Sharma 2026}, §1). These are the respective authors'
formulations and results, not interchangeable definitions.

The present smooth theorem uses the real CR input and Cauchy execution
of Paper 3, and its comparison with the analytic source category is
Theorem 16.4 under the additional analytic inputs. The construction
extends the local smooth records across the globally hyperbolic
spacetime by real wave propagation. Its holomorphic input enters at the
calibrated comparison of §16.

Noncommutative twistor structures and classical spacetime can coexist.
Marcolli and Penrose explicitly study quantized twistor-space
constructions that retain a classical underlying spacetime, and
distinguish their twistor programme from the ordinary ambitwistor route
(\hyperref[ref-MarcolliPenrose2021]{Marcolli and Penrose 2021},
§1.1--§1.2). The auxiliary wave structures used here have that same
classical status at the level of the recognized metric.

\protect\phantomsection\label{sec:compact-analytic-persistence}

\section{Appendix A. Analytic persistence for compact Cauchy
data}\label{appendix-a.-analytic-persistence-for-compact-cauchy-data}

Starting with the classical analytic Cauchy collar, we identify a
neighborhood of the marked initial surface in the given smooth
development. Grauert's finite-order approximation theorem
(\hyperref[ref-Grauert1958]{Grauert 1958}, Proposition 8) supplies
analytic spacelike surfaces approaching an intermediate Cauchy slice. On
these surfaces, finitely many smooth bounds give wave-coordinate
neighborhoods of uniform real width. The analytic propagation theorem
for nonlinear symmetric hyperbolic systems
(\hyperref[ref-AlinhacMetivier1984]{Alinhac and Métivier 1984}, Theorem
1.2.2) carries analyticity across the slice within these neighborhoods,
even if the analytic radii of the approaching data shrink.

We use signature \((+---)\) and the convention
\(K(X,Y)=-g(\nabla_Xn,Y)\) for the future unit normal. All developments
and initial hypersurfaces in this appendix are connected. Compact
hypersurfaces have no boundary.

\paperblockheading{\protect\phantomsection\label{sec:classical-analytic-cauchy-collars}Classical analytic Cauchy collars.}

Let \(\mathfrak d=(\Sigma,h,K,P_\Sigma)\) satisfy Definition 10.1, with
\(\Sigma\) compact and real analytic and with \(h\) and \(K\) real
analytic. The classical analytic Einstein Cauchy problem gives an
analytic vacuum collar of these data; see Fourès-Bruhat
(\hyperref[ref-FouresBruhat1952]{Fourès-Bruhat 1952}, Chapter IV, §1).
We give the Gaussian-coordinate construction, including the passage to a
collar of the entire initial hypersurface and its prescribed spin
marking.

\emph{Construction.} Seek \(g=\mathrm dt^2-h_t\) on
\((-\varepsilon,\varepsilon)\times\Sigma\), put
\(K_t=\tfrac12\partial_t h_t\) and
\(\tau_t=\operatorname{tr}_{h_t}K_t\), and impose
\begin{equation}\protect\phantomsection\label{eq:classical-analytic-gaussian-evolution}{\begin{gathered}
\partial_t h_t=2K_t, \\
\partial_t K_t=-\operatorname{Ric}(h_t)-\tau_tK_t
+2K_th_t^{-1}K_t, \\
(h_0,K_0)=(h,K).
\end{gathered}}\end{equation} Eliminating \(K_t\) gives the second-order system
\begin{equation}\protect\phantomsection\label{eq:classical-analytic-gaussian-ck}{\begin{gathered}
\partial_t^2h_t=-2\operatorname{Ric}(h_t)
-\tfrac12\operatorname{tr}_{h_t}(\partial_t h_t)\,\partial_t h_t
+(\partial_t h_t)h_t^{-1}(\partial_t h_t), \\
h_0=h,\quad \partial_t h_0=2K.
\end{gathered}}\end{equation} Its right side is analytic in the positive metric, its
first derivatives and its spatial derivatives of order two, and contains
no second normal derivative. Thus \(t=0\) is noncharacteristic for the
second-order Cauchy--Kowalevski theorem. It gives a unique analytic germ
in each analytic spatial chart. The equations are covariant under
time-independent spatial coordinate changes, so uniqueness identifies
these germs on overlaps. Choose a finite cover of \(\Sigma\) by chart
domains whose closures lie inside larger construction charts.
Compactness and germ uniqueness allow one common smaller time interval
on the closures and their overlaps. The local solutions therefore give
an analytic \(h_t\) on a product collar. Decreasing \(\varepsilon\)
makes \(h_t\) positive and uniformly comparable with \(h\) on the closed
smaller collar.

For these conventions the spatial Ricci components are
\begin{equation}\protect\phantomsection\label{eq:classical-analytic-spatial-ricci}{
\operatorname{Ric}(g)_{ij}
=\operatorname{Ric}(h_t)_{ij}+\partial_t(K_t)_{ij}
+\tau_t(K_t)_{ij}-2(K_t)_i{}^q(K_t)_{qj}=0.
}\end{equation} Set \(H=\operatorname{Ric}(g)_{00}\) and
\(M_i=\operatorname{Ric}(g)_{0i}\). The Gaussian curvature formulas and
the contracted Bianchi identity, with the spatial Ricci components zero,
give
\begin{equation}\protect\phantomsection\label{eq:classical-analytic-constraint-propagation}{
\begin{aligned}
H|_{t=0}&=R_h+(\operatorname{tr}_hK)^2-|K|_h^2=0,\\
M_i|_{t=0}&=\nabla^jK_{ij}-\partial_i\operatorname{tr}_hK=0,\\
\partial_tH&=2\nabla^iM_i-2\tau_tH,\\
\partial_tM_i&=\tfrac12\partial_iH-\tau_tM_i.
\end{aligned}
}\end{equation} Here the spatial derivatives and contractions at time
\(t\) use \(h_t\). The last two equations are a homogeneous analytic
first-order Cauchy system. Uniqueness with the displayed zero initial
data gives \(H=M_i=0\) after restriction to a smaller collar. Thus
\(\operatorname{Ric}(g)=0\) and the induced initial data are exactly
\((h,K)\).

The coordinate \(t\) is temporal, with future normal \(\partial_t\). For
a causal curve parametrized by \(t\), uniform comparison of \(h_t\) and
\(h\) bounds its spatial speed in \(h\). If an inextendible causal curve
had an endpoint of its \(t\) range in the interior of
\((-\varepsilon,\varepsilon)\), compactness of \(\Sigma\) and that speed
bound would give a limit point in the collar, where the curve could be
extended. Consequently every inextendible causal curve meets \(t=0\)
exactly once. The collar is globally hyperbolic with the entire
\(\Sigma\) as a Cauchy hypersurface.

Use the prescribed orientation and extend the given spatial spin bundle
with its actual initial marking by Lemma 10.2. The analytic oriented
orthonormal frame bundle supplies analytic charts on this spin covering
by local lifting, as in the proof of Lemma 15.3. The lifted group action
and initial marking are analytic because their frame maps are analytic
and the covering maps are local analytic diffeomorphisms. This produces
an analytic marked spin development on the same collar.

\pandocstatementheading{\protect\phantomsection\label{lem:analytic-cauchy-slice-approximation}Lemma A.1 (Analytic approximation of intermediate Cauchy hypersurfaces).}

Let \((M,g)\) be a smooth globally hyperbolic spacetime with compact
Cauchy hypersurfaces. Let \(t:M\to\mathbb R\) be a smooth Cauchy
temporal function, and write \(S_b=t^{-1}(b)\). Suppose that an open
subset \(W\subset M\) carries a compatible analytic structure in which
\(g|_W\) is analytic, and that \[
t^{-1}((b-\varepsilon,b))\subset W
\] for some \(\varepsilon>0\). For every finite integer \(m\), there are
compact analytic spacelike Cauchy hypersurfaces \(S_n\subset W\) lying
in \(\{t<b\}\) and converging to \(S_b\) in \(C^m\), as graphs in a
fixed smooth product neighborhood of \(S_b\).

\emph{Proof.} Use the temporal splitting to identify a neighborhood of
\(S_b\) with a product of an interval and a fixed compact
three-manifold. Choose \(b_n\uparrow b\) and positive
\(\delta_n\downarrow0\) such that \[
K_n=t^{-1}([b_n-2\delta_n,b_n+2\delta_n])
\subset t^{-1}((b-\varepsilon,b)).
\] The sets \(K_n\) are compact. Apply Grauert's proposition on the
analytic manifold \(W\) to the smooth real function \(t\). It gives an
analytic real function \(a_n\) whose difference from \(t\) is
arbitrarily small in \(C^m\) on \(K_n\). The proposition states its
derivative estimates in analytic coordinate charts. A finite covering of
\(K_n\) converts them to the fixed smooth product norm. The conversion
constants may depend on \(n\); the approximation errors can be chosen
after these constants and can be arbitrarily small.

Choose those errors so that \(\|a_n-t\|_{C^0(K_n)}<\delta_n/2\),
\(\partial_ta_n>1/2\), and \(\|a_n-t\|_{C^m(K_n)}\to0\). For \(m<1\),
carry out the construction in \(C^1\) as well. Since \(\mathrm dt\) is
uniformly timelike on a fixed compact neighborhood of \(S_b\), the
approximation can also ensure that \(\mathrm da_n\) is timelike with the
same time orientation throughout \(K_n\).

On each product line, \(a_n-b_n\) has opposite signs at
\(t=b_n-\delta_n\) and \(t=b_n+\delta_n\), and is strictly increasing.
Its zero set in this band is therefore a single graph
\begin{equation}\protect\phantomsection\label{eq:analytic-cauchy-slice-graphs}{
S_n=\{(s_n(x),x):x\in S_b\},
\qquad
\|s_n-b_n\|_{C^m}\longrightarrow0.
}\end{equation} The finite-order implicit-function estimates here use
\(\partial_ta_n>1/2\). The graph is compact and spacelike. It is an
analytic hypersurface in \(W\), because it is a regular level of
\(a_n\).

Every inextendible causal curve in \(M\) crosses the lower and upper
boundary of the displayed temporal band. Along its intervening segment,
\(a_n\) is strictly monotone, so it crosses \(S_n\) exactly once.
Monotonicity of \(t\) prevents another visit to that band. Hence \(S_n\)
is Cauchy in \(M\). Since \(b_n\to b\), the graphs converge to \(S_b\)
in \(C^m\). ∎

\pandocstatementheading{\protect\phantomsection\label{lem:uniform-local-wave-coordinate-collars}Lemma A.2 (Uniform local wave-coordinate collars).}

Let \(S_n\) be compact smooth spacelike Cauchy hypersurfaces converging
in \(C^{12}\), as graphs in a temporal product neighborhood, to a
compact smooth spacelike Cauchy hypersurface \(S_*\subset(M,g)\), where
\(g\) is smooth. There are \(r,a>0\) such that, for all sufficiently
large \(n\), one can choose finitely many intrinsic geodesic normal
charts \(z=(z^1,z^2,z^3)\) on \(S_n\), defined on \(B_{4r}\), whose
\(B_r\) images cover \(S_n\). The number of charts is independent of
\(n\). They have local wave coordinates \(y=(y^0,y^1,y^2,y^3)\)
satisfying
\begin{equation}\protect\phantomsection\label{eq:analytic-persistence-wave-coordinate-data}{
\begin{aligned}
&\Box_g y^\alpha=0,\qquad y^0|_{S_n}=0,
\qquad n_n y^0|_{S_n}=1,\\
&y^i|_{S_n}=z^i,\qquad n_n y^i|_{S_n}=0
\end{aligned}
}\end{equation} on \(B_{3r}\). Here \(n_n\) is the future unit normal.
The wave-coordinate images contain a neighborhood of
\([-a,a]\times\overline B_{2r}\). The coordinates have uniform real
collar widths, uniform bounds for their first two derivatives and
inverse first derivatives, and a uniform positive lower bound for
\(g^{-1}(\mathrm dy^0,\mathrm dy^0)\).

The choices and bounds require only finitely many smooth norms of the
hypersurface embeddings and the fixed metric on a compact neighborhood
of \(S_*\). If the induced metric on \(S_n\) is analytic, its intrinsic
normal coordinates are analytic on their real chart domains. No uniform
complex extension radius is required.

\emph{Proof.} Identify \(S_n\) with \(S_*\) by their graph projections.
The induced Riemannian metrics converge in \(C^{11}\) and the second
fundamental forms in \(C^{10}\). These finite orders suffice to choose
common real coordinate domains and to obtain the \(C^2\) wave-coordinate
bounds from the energy estimates below. Smooth dependence of the
Riemannian geodesic equation gives a common real normal-coordinate
radius and uniform inverse and finite derivative bounds. Fix \(r\) with
\(4r\) smaller than that radius. Now choose finitely many centers on
\(S_*\) with a covering margin at radius \(r\), and orthonormalize
transported frames for the induced metrics on \(S_n\). For large \(n\),
their \(B_r\) images cover \(S_n\). The radius \(r\) is fixed from this
point onward. If an induced metric is analytic, analytic dependence of
its geodesic equation makes the normal chart analytic on \(B_{4r}\).

The normal exponential map of the fixed Lorentz metric gives a tubular
neighborhood of the compact hypersurface \(S_*\). The normal fields of
\(S_n\) converge to that of \(S_*\), so the corresponding maps,
expressed on the fixed product with \(S_*\), converge in \(C^1\) on a
smaller closed collar. Decreasing its width makes all these maps
embeddings. In each intrinsic chart they give Gaussian coordinates
\((s,z)\) with \[
g=\mathrm ds^2-h_{n,s},
\] on fixed smaller cylinders. The coefficient bounds and strict
hyperbolicity constants on these cylinders are uniform in \(n\).

Construct the scalar wave solutions in the statement by the smooth
Cauchy theorem of §2. Give the time coordinate \(y^0\) data \((0,1)\) on
all of \(S_n\). Fix a cutoff \(\chi\in C^\infty_c(B_{4r})\) equal to one
on \(B_{3r}\) in the common chart domains. For each spatial coordinate
use data \((\chi z^i,0)\), extended by zero. For the local energy
estimate also solve the wave equation with time data \((0,\chi)\).

By the uniform bound on causal coordinate speeds, choose a common time
width for which the cylinder over \(B_{5r/2}\) lies in the domain of
dependence of the initial \(B_{3r}\). There the auxiliary time solution
equals \(y^0\) by Cauchy uniqueness. Since \(\operatorname{supp}\chi\)
has positive distance from \(\partial B_{4r}\), the same speed bound,
after shrinking the common width if necessary, keeps the auxiliary and
spatial solutions supported inside \(B_{4r}\) throughout the estimate.
The two coordinate constructions give uniform coefficient bounds through
at least order eight on these cylinders. The scalar energy identity,
commutation with spatial derivatives and Gronwall's inequality give the
local energy estimate (in the form displayed in Lemma 13.3), hence
uniform bounds for the solutions and their first time derivatives in
\(H^5\oplus H^4\) on smaller cylinders. Their constants depend only on
finitely many of the coefficient and data norms already controlled. The
wave equation expresses the second time derivative in terms of spatial
derivatives of order at most two and lower terms. Sobolev embedding in
three space dimensions therefore gives a uniform \(C^2\) bound for all
four solutions. No parameter differentiability theorem is needed for
this sequence of problems.

At \(s=0\) the map \((s,z)\mapsto y\) has derivative the identity. Its
uniform \(C^2\) bound implies \[
\|\mathrm dy-I\|\le C|s|
\] on a common cylinder over \(B_{5r/2}\). Decrease its time width until
the right-hand side is less than \(1/2\). On convex coordinate cylinders
the resulting lower Lipschitz bound gives injectivity as well as
invertibility of the derivative. The value and derivative estimates
imply that their images contain a neighborhood of
\([-a,a]\times\overline B_{2r}\) for a common smaller \(a>0\). Only time
widths have been decreased after fixing the covering by \(B_r\) balls.
The initial timelikeness of \(\mathrm dy^0\) and the same finite bounds
give its uniform timelike margin. This proves all the assertions. ∎

\pandocstatementheading{\protect\phantomsection\label{lem:analytic-propagation-through-limiting-slice}Lemma A.3 (Propagation through a limiting smooth hypersurface).}

Assume in Lemma A.2 that \(g\) is Ricci-flat, that each \(S_n\) is an
analytic hypersurface in an analytic metric region, and that its graph
lies strictly below \(S_*\) in the temporal product. Then \(g\) admits
compatible analytic metric charts on an open neighborhood of \(S_*\).

\emph{Proof.} Work in one of the wave-coordinate charts supplied by
Lemma A.2. Let \(h\) and \(K\) denote the induced tensors on \(S_n\) in
its intrinsic analytic coordinates. On the initial coordinate plane
\(y^0=0\),
\begin{equation}\protect\phantomsection\label{eq:analytic-persistence-initial-metric-data}{
g_{00}=1,
\qquad g_{0i}=0,
\qquad g_{ij}=-h_{ij},
\qquad \partial_0g_{ij}=-2K_{ij}.
}\end{equation} The harmonic coordinate identities
\(g^{\alpha\beta}\Gamma^\mu_{\alpha\beta}=0\) determine the other normal
derivatives:
\begin{equation}\protect\phantomsection\label{eq:analytic-persistence-initial-gauge-data}{
\partial_0g_{00}=2\operatorname{tr}_hK,
\qquad
\partial_0g_{0\ell}
=-h_{\ell i}h^{jk}\Gamma(h)^i_{jk}.
}\end{equation} Indeed, at the initial plane \(\Gamma^0_{ij}=K_{ij}\),
\(\Gamma^0_{00}=\tfrac12\partial_0g_{00}\),
\(\Gamma^i_{00}=-h^{ij}\partial_0g_{0j}\) and
\(\Gamma^i_{jk}=\Gamma(h)^i_{jk}\). Contracting gives the displayed
equations. Thus the initial metric and its complete first jet are
analytic. This conclusion uses the coordinate Cauchy data and the
harmonic identities directly; it does not require analyticity of the
newly constructed wave-coordinate map in a previously fixed smooth
chart.

For clarity, we give the symmetric hyperbolic reduction to which the
analytic propagation theorem applies. Write \(u=(g_{\alpha\beta})\) for
the ten metric components. In harmonic coordinates the vacuum equations
have the form
\begin{equation}\protect\phantomsection\label{eq:analytic-persistence-reduced-einstein-equation}{
g^{\mu\nu}\partial_\mu\partial_\nu u
=F(u,\partial u),
}\end{equation} where \(F\) is analytic on the open set of nondegenerate
metrics. Define
\begin{equation}\protect\phantomsection\label{eq:analytic-persistence-symmetric-variables}{\begin{gathered}
\beta^i=\frac{g^{0i}}{g^{00}}, \\
a^{ij}=\beta^i\beta^j-\frac{g^{ij}}{g^{00}}, \\
D=\partial_0+\beta^i\partial_i, \\
v=Du,\quad w_i=\partial_i u.
\end{gathered}}\end{equation} The matrix \((a^{ij})\) is positive definite because
\(\mathrm dy^0\) is timelike. The equations for \(U=(u,v,w_1,w_2,w_3)\)
can be written
\begin{equation}\protect\phantomsection\label{eq:analytic-persistence-symmetric-system}{
\begin{aligned}
Du&=v,\\
Dv-a^{ij}\partial_iw_j&=G(U),\\
a^{ij}(Dw_j-\partial_jv)&=G^i(U).
\end{aligned}
}\end{equation} Here \(G\) and \(G^i\) are analytic: derivatives of
\(\beta(u)\) are expressed using \(\partial_i u=w_i\) and \(Du=v\). In
matrix form the principal part is \(A^0(U)\partial_0+A^i(U)\partial_i\),
with symmetric matrices and \[
A^0=\operatorname{diag}(I,I,(a^{ij})\otimes I)>0.
\] The only off-diagonal spatial blocks couple \(v\) and \(w_j\) through
the matching entries \(-a^{ij}\). Thus this is an analytic symmetric
hyperbolic system in the precise sense used by Alinhac and Métivier. The
solution is already smooth and solves the full vacuum equations, so no
new reduced-solution or constraint-propagation argument is being
assumed.

The coordinate and cone bounds from Lemma A.2 give positive constants,
independent of \(n\) and of the finite chart index, for the smallest
eigenvalue of \(A^0\) and upper bounds for the spatial matrices. Retain
the radii \(r,2r\) of that lemma, and choose a small \(a_0>0\) below its
common time width. Set
\begin{equation}\protect\phantomsection\label{eq:analytic-persistence-lens}{
\phi(\zeta)=a_0\left(1-\frac{|\zeta|^2}{4r^2}\right),
\qquad
D_n=\{(y^0,y'):y'\in\overline B_{2r},\ 0\le y^0\le\phi(y')\}.
}\end{equation} Choose \(a_0\) so that this lens lies in the common box
and
\begin{equation}\protect\phantomsection\label{eq:analytic-persistence-spacelike-sweep}{
A^0-\mu\sum_i(\partial_i\phi)A^i>0
\qquad (0\le\mu\le1)
}\end{equation} throughout it. The compact lens is swept from its
initial disk by the spacelike hypersurfaces \(y^0=\mu\phi(y')\), with
their common boundary on \(y^0=0\). It is therefore a domain of
influence of the form required in Alinhac--Métivier, §1.1(c). Its
initial data are analytic on a larger disk by the two initial-jet
formulas. Their Theorem 1.2.2 makes \(U\), and hence the metric
components, analytic in the interior of the lens.

The lenses contain a common positive part of the normal collar. Indeed,
in the Gaussian coordinates \((s,z)\) used to construct a wave chart,
the initial data and uniform \(C^2\) bound give \[
\tfrac12s\le y^0(s,z)\le2s,
\qquad
|y'(s,z)-z|\le Cs^2
\qquad (s>0)
\] after a common shrinking. For \(|z|<r\) and \(0<s<c\), choose \(c>0\)
so that \(Cc^2<r/2\) and \(2c<a_0/4\). Then \(|y'|<3r/2\) and
\(\phi(y')\ge7a_0/16\), so the point is in the lens interior. The number
\(c\) is independent of \(n\) and of the finite chart index. The smaller
normal balls cover \(S_n\).

Since the hypersurfaces converge as graphs from the past, \(S_*\) lies
in this positive normal collar for all sufficiently large \(n\). Its
positive normal coordinates tend uniformly to zero: the tubular maps and
their inverses converge, and a point of \(S_*\) is in \(I^+(S_n)\) by
the temporal product lines. Hence every point of \(S_*\) lies in one of
the lens interiors. Finitely many charts cover \(S_*\) and supply
analytic metric charts on an open neighborhood of it.

On overlaps, including overlaps with the former analytic region, the
transition is a smooth local isometry between analytic metric
expressions. Lemma 15.3 makes it analytic. The charts are consequently
compatible. ∎

\pandocstatementheading{\protect\phantomsection\label{thm:compact-analytic-vacuum-persistence}Theorem A.4 (Analytic persistence on a smooth development).}

Let \(\mathfrak d=(\Sigma,h,K,P_\Sigma)\) be the marked vacuum
constraint data of Definition 10.1, with \(\Sigma\) compact, connected
and real analytic, \(h\) and \(K\) real analytic, and the given
\(P_\Sigma\) equipped with its analytic frame-covering structure. Every
smooth globally hyperbolic vacuum development \((M,g,\iota,P)\) of these
data has a unique compatible maximal real analytic atlas in which the
metric and initial embedding are analytic. Its given principal spin
bundle has the unique compatible analytic covering structure, and the
prescribed initial spin identification is analytic.

\emph{Proof.} The
\hyperref[sec:classical-analytic-cauchy-collars]{classical analytic
Cauchy construction above} gives an analytic marked vacuum collar of the
data. Smooth geometric uniqueness identifies a neighborhood of its
initial hypersurface with a neighborhood of \(\iota(\Sigma)\) in the
given development: embed both developments in their common smooth
maximal development and restrict to the intersection of their open
images (\hyperref[ref-Sbierski2016]{Sbierski 2016}, Theorem 2.8). Lemma
10.2 supplies the unique compatible spin comparison with the prescribed
initial marking. Push forward the analytic collar atlas. Thus \(g\) is
analytic in some compatible atlas on a neighborhood of the entire
initial hypersurface.

Let \(\mathcal O\subset M\) be the set of points admitting a
neighborhood with an analytic metric atlas compatible with the smooth
structure. It is open. Lemma 15.3 makes all such atlases compatible on
intersections, so \(\mathcal O\) has one maximal analytic atlas and
\(g|_{\mathcal O}\) is analytic.

Choose a smooth Cauchy temporal function \(t\) with
\(\iota(\Sigma)=t^{-1}(0)\), using Bernal--Sánchez
(\hyperref[ref-BernalSanchez2006]{Bernal and Sánchez 2006}, Theorem
1.2). Its temporal splitting identifies \(M\) with
\(\mathbb R\times\Sigma\); every closed finite time slab is compact. The
initial analytic neighborhood therefore contains a slab
\(t^{-1}([-\delta,\delta])\) for some \(\delta>0\).

Suppose that
\begin{equation}\protect\phantomsection\label{eq:analytic-persistence-first-slice}{
T=\sup\{b\ge0:t^{-1}([0,b])\subset\mathcal O\}
}\end{equation} is finite. It is positive, and
\(t^{-1}([0,T))\subset\mathcal O\). Lemma A.1, with \(m=12\), supplies
analytic spacelike Cauchy hypersurfaces \(S_n\subset\mathcal O\)
approaching \(t^{-1}(T)\) from its past in \(C^{12}\). Lemmas A.2 and
A.3 put \(t^{-1}(T)\) in \(\mathcal O\). Compactness of this
hypersurface and openness of \(\mathcal O\) give an additional time band
beyond \(T\) contained in \(\mathcal O\). Together with the already
admitted earlier slab this contradicts the definition of \(T\).

Hence every nonnegative time slab is analytic. The same argument with
reversed time proves the assertion on negative time slabs, so
\(\mathcal O=M\). The proof uses the nonlinear analytic propagation
theorem on uniformly controlled real wave-coordinate domains. It does
not require a lower bound for the analytic radius of the intermediate
data.

The maximal analytic atlas is unique by Lemma 15.3. The local smooth
isometry from the analytic Cauchy collar is analytic for this atlas,
again by that lemma; consequently \(\iota\) is analytic with its
prescribed initial analytic structure. The orthonormal frame bundle is
now analytic. Lift its charts through the given principal spin covering
to obtain its unique analytic covering structure. The group action and
the prescribed initial identification are analytic by local lifting of
their analytic frame maps, since the spin covering is locally an
analytic diffeomorphism. The initial marking fixes the lift as in Lemma
10.2, preserving the original principal spin bundle and its central
sign. ∎

\pandocstatementheading{\protect\phantomsection\label{rem:compact-analytic-persistence-scope}Remark A.5 (Scope of persistence).}

Analyticity is relative to the compatible atlas on the interior of the
given smooth development. The proof uses compactness to approximate an
entire intermediate Cauchy hypersurface and cross it in finitely many
uniform coordinate domains. The local analytic radii can shrink near a
maximal boundary; the argument gives no such crossing theorem for
noncompact initial data.

\protect\phantomsection\label{sec:ai-and-tool-use-disclosure}

\section{AI and tool use disclosure}\label{ai-and-tool-use-disclosure}

AI systems were used extensively throughout this research and the
preparation of this manuscript. The models used were GPT-6 Pro,
gpt-6.2-astra (high), Claude Fable 5.2 (xhigh), Claude Opus 5.5 (xhigh),
and Gemini 4 Carbon (high). We used Python for the exact finite checks and for numerical experiments
on wave propagation and transport. The computational supplements
document the software versions, execution environments, and reproduction
steps.

\protect\phantomsection\label{sec:references}


\begin{thebibliography}{}

\bibitem[]{ref-AdamoAranedaSeetSharma2026}\leavevmode\phantomsection\label{ref-AdamoAranedaSeetSharma2026}%
Tim Adamo, Bernardo Araneda, Sean Seet and Atul Sharma (2026).
\emph{Schwarzschild black holes from twistor space}. Preprint,
\href{https://arxiv.org/abs/2607.06236v2}{arXiv:2607.06236v2}, 30
September 2026.

\bibitem[]{ref-AlinhacMetivier1984}\leavevmode\phantomsection\label{ref-AlinhacMetivier1984}%
Serge Alinhac and Guy Métivier (1984). ``Propagation de l'analyticité
des solutions de systèmes hyperboliques non-linéaires.''
\emph{Inventiones Mathematicae} \textbf{75}, 189--204.
\href{https://doi.org/10.1007/BF01388563}{DOI}. The analytic system
theorem is Theorem 1.2.2, with domains of influence defined in §1.1(c).

\bibitem[]{ref-BarGinouxPfaeffle2007}\leavevmode\phantomsection\label{ref-BarGinouxPfaeffle2007}%
Christian Bär, Nicolas Ginoux and Frank Pfäffle (2007). \emph{Wave
Equations on Lorentzian Manifolds and Quantization}. ESI Lectures in
Mathematics and Physics, European Mathematical Society, 2007.
\href{https://doi.org/10.4171/037}{DOI} and
\href{https://arxiv.org/abs/0806.1036v1}{author version}.

\bibitem[]{ref-BarStrohmaier2019}\leavevmode\phantomsection\label{ref-BarStrohmaier2019}%
Christian Bär and Alexander Strohmaier (2019). ``An index theorem for
Lorentzian manifolds with compact spacelike Cauchy boundary.''
\emph{American Journal of Mathematics} \textbf{141}(5), 1421--1455.
\href{https://doi.org/10.1353/ajm.2019.0037}{DOI} and
\href{https://arxiv.org/abs/1506.00959v3}{author version}. The cited
Appendix A and Theorem A.1 are in arXiv:1506.00959v3.

\bibitem[]{ref-BernalSanchez2005}\leavevmode\phantomsection\label{ref-BernalSanchez2005}%
Antonio N. Bernal and Miguel Sánchez (2005). ``Smoothness of time
functions and the metric splitting of globally hyperbolic spacetimes.''
\emph{Communications in Mathematical Physics} \textbf{257}, 43--50.
\href{https://doi.org/10.1007/s00220-005-1346-1}{DOI} and
\href{https://arxiv.org/abs/gr-qc/0401112v3}{author text,
arXiv:gr-qc/0401112v3}.

\bibitem[]{ref-BernalSanchez2006}\leavevmode\phantomsection\label{ref-BernalSanchez2006}%
Antonio N. Bernal and Miguel Sánchez (2006). ``Further results on the
smoothability of Cauchy hypersurfaces and Cauchy time functions.''
\emph{Letters in Mathematical Physics} \textbf{77}, 183--197.
\href{https://doi.org/10.1007/s11005-006-0091-5}{DOI};
\href{https://arxiv.org/abs/gr-qc/0512095v1}{author version,
arXiv:gr-qc/0512095v1}. Theorem 1.2 gives a Cauchy temporal function
adapted to a prescribed spacelike Cauchy hypersurface.

\bibitem[]{ref-BrunettiFredenhagenVerch2003}\leavevmode\phantomsection\label{ref-BrunettiFredenhagenVerch2003}%
Romeo Brunetti, Klaus Fredenhagen and Rainer Verch (2003). ``The
Generally Covariant Locality Principle -- A New Paradigm for Local
Quantum Field Theory.'' \emph{Communications in Mathematical Physics}
\textbf{237}, 31--68.
\href{https://doi.org/10.1007/s00220-003-0815-7}{DOI};
\href{https://arxiv.org/abs/math-ph/0112041v1}{author version,
arXiv:math-ph/0112041v1}. Definition 2.1 and Theorem 2.2 refer to this
author version.

\bibitem[]{ref-BudicIsenbergLindblomYasskin1978}\leavevmode\phantomsection\label{ref-BudicIsenbergLindblomYasskin1978}%
Robert Budic, James Isenberg, Lee Lindblom and Philip B. Yasskin (1978).
``On the Determination of Cauchy Surfaces from Intrinsic Properties.''
\emph{Communications in Mathematical Physics} \textbf{61}, 87--95.
\href{https://doi.org/10.1007/BF01609469}{DOI};
\href{https://ccom.ucsd.edu/~lindblom/Publications/10_CommMathPhys.61.87.pdf}{author-hosted
article}. Theorem 1 is used in its smooth embedded form.

\bibitem[]{ref-ChernovNemirovski2018}\leavevmode\phantomsection\label{ref-ChernovNemirovski2018}%
Vladimir Chernov and Stefan Nemirovski (2018). ``Redshift and contact
forms.'' \emph{Journal of Geometry and Physics} \textbf{123}, 379--384.
\href{https://doi.org/10.1016/j.geomphys.2017.09.017}{DOI};
\href{https://arxiv.org/abs/1709.01741v1}{author version,
arXiv:1709.01741v1}.

\bibitem[]{ref-ChernovRudyak2008}\leavevmode\phantomsection\label{ref-ChernovRudyak2008}%
Vladimir V. Chernov (Tchernov) and Yuli B. Rudyak (2008). ``Linking and
Causality in Globally Hyperbolic Space-times.'' \emph{Communications in
Mathematical Physics} \textbf{279}, 309--354.
\href{https://doi.org/10.1007/s00220-008-0414-8}{DOI};
\href{https://arxiv.org/abs/math/0611111v3}{author version,
arXiv:math/0611111v3}.

\bibitem[]{ref-ChoquetBruhatGeroch1969}\leavevmode\phantomsection\label{ref-ChoquetBruhatGeroch1969}%
Yvonne Choquet-Bruhat and Robert Geroch (1969). ``Global aspects of the
Cauchy problem in general relativity.'' \emph{Communications in
Mathematical Physics} \textbf{14}, 329--335.
\href{https://doi.org/10.1007/BF01645389}{DOI}.

\bibitem[]{ref-Duistermaat1972}\leavevmode\phantomsection\label{ref-Duistermaat1972}%
J. J. Duistermaat (1972). ``Applications of Fourier integral
operators.'' \emph{Séminaire \mbox{Goulaouic--Schwartz}} (1971--1972), Exposé
XXVII, 1--24.
\href{https://www.numdam.org/article/SEDP_1971-1972____A27_0.pdf}{Primary
text};
\href{https://www.numdam.org/item/SEDP_1971-1972____A33_0.pdf}{errata}.

\bibitem[]{ref-FouresBruhat1952}\leavevmode\phantomsection\label{ref-FouresBruhat1952}%
Yvonne Fourès-Bruhat (1952). ``Théorème d'existence pour certains
systèmes d'équations aux dérivées partielles non linéaires.'' \emph{Acta
Mathematica} \textbf{88}, 141--225.
\href{https://doi.org/10.1007/BF02392131}{DOI};
\href{https://archive.ymsc.tsinghua.edu.cn/pacm_download/117/5764-11511_2006_Article_BF02392131.pdf}{original
article}. Chapter IV, §1 records analytic vacuum Cauchy existence and
geometric uniqueness.

\bibitem[]{ref-FullingNarcowichWald1981}\leavevmode\phantomsection\label{ref-FullingNarcowichWald1981}%
S. A. Fulling, F. J. Narcowich and R. M. Wald (1981). ``Singularity
structure of the two-point function in quantum field theory in curved
spacetime, II.'' \emph{Annals of Physics} \textbf{136}(2), 243--272.
\href{https://doi.org/10.1016/0003-4916(81)90098-1}{DOI}.

\bibitem[]{ref-GerardWrochna2014}\leavevmode\phantomsection\label{ref-GerardWrochna2014}%
Christian Gérard and Michał Wrochna (2014). ``Construction of Hadamard
states by pseudo-differential calculus.'' \emph{Communications in
Mathematical Physics} \textbf{325}, 713--755.
\href{https://doi.org/10.1007/s00220-013-1824-9}{DOI} and
\href{https://arxiv.org/abs/1209.2604v4}{arXiv:1209.2604v4}.

\bibitem[]{ref-Grauert1958}\leavevmode\phantomsection\label{ref-Grauert1958}%
Hans Grauert (1958). ``On Levi's Problem and the Imbedding of
Real-Analytic Manifolds.'' \emph{Annals of Mathematics} \textbf{68}(2),
460--472. \href{https://doi.org/10.2307/1970257}{DOI};
\href{https://www.math.ens.psl.eu/~benoist/refs/Grauert.pdf}{original
article}. Proposition 8, p.~471, supplies approximation in any
prescribed finite differentiability order.

\bibitem[]{ref-IsthmusProjective2026}\leavevmode\phantomsection\label{ref-IsthmusProjective2026}%
Lior Isthmus (2026a). \emph{A projective twistor correspondence for
local analytic Einstein germs}. Unrefereed preprint,
\href{https://hexagonmath.org/2611.00123v2}{Hexagon 2611.00123v2};
\href{https://doi.org/10.5281/zenodo.24197319}{manuscript version 1.1},
dated 13 November 2026.
\href{https://github.com/lioristhmus/projective-twistor-einstein-germs/blob/f866c0e88025753273d3a51cb80947cb9ccdd181/release/paper-v1.1/manuscript.md}{Archived
manuscript source}, commit
\texttt{f866c0e88025753273d3a51cb80947cb9ccdd181}.

\bibitem[]{ref-IsthmusGlobal2026}\leavevmode\phantomsection\label{ref-IsthmusGlobal2026}%
Lior Isthmus (2026b). \emph{Global twistor sources for analytic Einstein
spacetimes}. Unrefereed preprint,
\href{https://hexagonmath.org/2611.00425v2}{Hexagon 2611.00425v2},
posted 15 November 2026;
\href{https://doi.org/10.5281/zenodo.24239028}{manuscript version
1.0.1}, dated 13 November 2026.
\href{https://github.com/lioristhmus/global-twistor-sources/blob/cac46b4ee6c551d2ebf9401a5a73b3e37230ac6e/paper/manuscript.md}{Archived
manuscript source}, commit
\texttt{cac46b4ee6c551d2ebf9401a5a73b3e37230ac6e}.

\bibitem[]{ref-IsthmusSmooth2026}\leavevmode\phantomsection\label{ref-IsthmusSmooth2026}%
Lior Isthmus (2026c). \emph{A two-chirality twistor correspondence for
smooth Lorentzian Ricci-flat germs}. Unrefereed preprint,
\href{https://hexagonmath.org/2611.00698v2}{Hexagon 2611.00698v2},
posted 20 November 2026;
\href{https://doi.org/10.5281/zenodo.24385872}{manuscript version 1.0},
dated 19 November 2026.
\href{https://github.com/lioristhmus/smooth-twistor-germs/blob/5e3c45910dc3441386e81a171ef74330f2217b5f/paper/smooth-twistor-germs-en-v1.0.md}{Archived
manuscript source}, commit
\texttt{5e3c45910dc3441386e81a171ef74330f2217b5f}. The v2 posting
updates the bibliography format.

\bibitem[]{ref-MarcolliPenrose2021}\leavevmode\phantomsection\label{ref-MarcolliPenrose2021}%
Matilde Marcolli and Roger Penrose (2021). ``Gluing Non-commutative
Twistor Spaces.'' \emph{The Quarterly Journal of Mathematics}
\textbf{72}(1--2), 417--454.
\href{https://doi.org/10.1093/qmath/haab024}{DOI};
\href{https://authors.library.caltech.edu/records/a1a3t-zxy51}{author
repository}; \href{https://arxiv.org/abs/2012.02823v1}{author text,
arXiv:2012.02823v1}.

\bibitem[]{ref-Minguzzi2019}\leavevmode\phantomsection\label{ref-Minguzzi2019}%
Ettore Minguzzi (2019). ``Lorentzian causality theory.'' \emph{Living
Reviews in Relativity} \textbf{22}, article 3.
\href{https://doi.org/10.1007/s41114-019-0019-x}{DOI and publisher
text};
\href{https://s3.cern.ch/inspire-prod-files-7/7a575d682fd15aaad8463a778fac1609}{published
text}.

\bibitem[]{ref-Penrose2015}\leavevmode\phantomsection\label{ref-Penrose2015}%
Roger Penrose (2015). ``Palatial twistor theory and the twistor googly
problem.'' \emph{Philosophical Transactions of the Royal Society A}
\textbf{373}(2047), article 20140237.
\href{https://doi.org/10.1098/rsta.2014.0237}{DOI};
\href{https://pubmed.ncbi.nlm.nih.gov/26124255/}{PubMed abstract}. The
abstract states the interacting opposite-helicity target within the same
twistor conventions and the proposed role of holomorphic differential
operators.

\bibitem[]{ref-RadzikowskiVerch1996}\leavevmode\phantomsection\label{ref-RadzikowskiVerch1996}%
Marek J. Radzikowski (1996), with an appendix by Rainer Verch. ``A
local-to-global singularity theorem for quantum field theory on curved
space-time.'' \emph{Communications in Mathematical Physics}
\textbf{180}, 1--22. \href{https://doi.org/10.1007/BF02101180}{DOI and
publisher text}.

\bibitem[]{ref-Sbierski2016}\leavevmode\phantomsection\label{ref-Sbierski2016}%
Jan Sbierski (2016). ``On the Existence of a Maximal Cauchy Development
for the Einstein Equations: A Dezornification.'' \emph{Annales Henri
Poincaré} \textbf{17}(2), 301--329.
\href{https://arxiv.org/abs/1309.7591v3}{Accepted author manuscript,
arXiv:1309.7591v3};
\href{https://doi.org/10.1007/s00023-015-0401-5}{DOI}. The theorem
numbering refers to this accepted author manuscript.

\bibitem[]{ref-Sharma2021}\leavevmode\phantomsection\label{ref-Sharma2021}%
Atul Sharma (2021). \emph{Twistor action for general relativity}.
Preprint, \href{https://arxiv.org/abs/2104.07031v2}{arXiv:2104.07031v2},
28 July 2021. Proposition 2 and the discussion give the Euclidean
zero-cosmological-constant action comparison, with the stated boundary
conventions.

\bibitem[]{ref-Strohmaier2026}\leavevmode\phantomsection\label{ref-Strohmaier2026}%
Alexander Strohmaier (2026). \emph{Microlocal properties of Cauchy
evolution under metric variations}. Preprint,
\href{https://arxiv.org/abs/2611.12488v1}{arXiv:2611.12488v1}, 9
November 2026.

\bibitem[]{ref-WhitneyBruhat1959}\leavevmode\phantomsection\label{ref-WhitneyBruhat1959}%
Hassler Whitney and François Bruhat (1959). ``Quelques propriétés
fondamentales des ensembles analytiques-réels.'' \emph{Commentarii
Mathematici Helvetici} \textbf{33}, 132--160.
\href{https://www.math.ens.psl.eu/~benoist/refs/WhitneyBruhat.pdf}{Primary
text}; \href{https://doi.org/10.1007/BF02565913}{DOI}.

\end{thebibliography}
\end{document}